\documentclass[11pt,reqno]{amsart}

\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\newcounter{mainresult}
\newcounter{mainresultuse}

\newtheorem{mainthmbody}[mainresult]{Theorem}
\newtheorem{maincorbody}[mainresult]{Corollary}
\newenvironment{mainthm}[1]{%
  \stepcounter{mainresultuse}%
  \setcounter{mainresult}{\numexpr #1-1\relax}%
  \begin{mainthmbody}}{\end{mainthmbody}}
\newenvironment{maincor}[1]{%
  \stepcounter{mainresultuse}%
  \setcounter{mainresult}{\numexpr #1-1\relax}%
  \begin{maincorbody}}{\end{maincorbody}}

\numberwithin{equation}{section}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{corollary}[equation]{Corollary}

\newtheorem{conjecture}[equation]{Conjecture}

\newtheorem{hypothesis}[equation]{Hypothesis}
\theoremstyle{definition}

\newtheorem{convention}[equation]{Convention}
\newtheorem{example}[equation]{Example}
\newtheorem{observation}[equation]{Observation}

\theoremstyle{remark}
\newtheorem{remark}[equation]{Remark}
\newtheorem*{remark*}{Remark}

\makeatletter
\newcommand{\unnumberedsection}[2]{%
  \phantomsection
  \section*{#1}%
  \def\@currentlabel{#1}%
  \label{#2}}
\makeatother

\makeatletter
\providecommand{\sectionpath}{sections/}
\newcommand{\inputsection}[1]{%
  \@ifundefined{onlysections}{\input{\sectionpath#1}}{%
    \def\ms@want{#1}\let\ms@hit\relax
    \@for\ms@item:=\onlysections\do{\ifx\ms@item\ms@want\let\ms@hit\@empty\fi}%
    \ifx\ms@hit\@empty\input{\sectionpath#1}\fi}}
\makeatother

\newcommand{\paperdate}{14 December 2026}
\newcommand{\statusdate}{14 December 2026}
\newcommand{\archiveURL}{\url{https://huggingface.co/datasets/forlem/tunnell-type-criterion-research-record}}
\newcommand{\aiworkflows}{56}
\newcommand{\aiagents}{821}
\newcommand{\aiturns}{51\,200}
\newcommand{\aitoolcalls}{56\,800}
\newcommand{\aitokens}{114}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}                 
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Zp}{\mathbb{Z}_{p}}            
\newcommand{\Qp}{\mathbb{Q}_{p}}
\newcommand{\Cp}{\mathbb{C}_{p}}
\newcommand{\Zpl}{\mathbb{Z}_{(p)}}         
\newcommand{\Fp}{\mathbb{F}_{p}}
\newcommand{\Fq}{\mathbb{F}_{p^{2}}}        
\newcommand{\Fpbar}{\overline{\mathbb{F}}_{p}}
\newcommand{\pfrak}{\mathfrak{p}}           
\newcommand{\Fpfrak}{\mathbb{F}_{\mathfrak{p}}} 
\newcommand{\Kf}{K}                         
\newcommand{\cO}{\mathcal{O}}               
\newcommand{\sqmt}{\sqrt{-3}}               
\newcommand{\iotap}{\iota_{p}}              

\newcommand{\Ecm}{E}                        
\newcommand{\Ered}{\bar{E}}                 
\newcommand{\Lat}{L}                        
\newcommand{\OmL}{\Omega_{L}}               
\newcommand{\sigc}[1]{a_{#1}}               
\newcommand{\wpc}[1]{c_{#1}}                
\newcommand{\wpx}[1]{x_{#1}}                
\newcommand{\zec}[1]{b_{#1}}                
\newcommand{\sinv}[1]{s_{#1}}               
\newcommand{\finv}{f}                       
\newcommand{\fc}[1]{f_{#1}}                 
\newcommand{\Bn}[1]{B_{#1}}                 
\newcommand{\bet}{\beta}                    
\newcommand{\vz}{v_{0}}                     
\newcommand{\yz}{y_{0}}                     
\newcommand{\Th}{\Theta}                    
\newcommand{\Thv}[1]{\Theta_{#1}}           
\newcommand{\Thz}{\Theta_{v_{0}}}           
\newcommand{\RO}{R_{0}}                     
\newcommand{\coef}[1]{[#1]}                 
\newcommand{\red}[1]{\overline{#1}}         

\newcommand{\Hasse}[1]{D^{[#1]}}            
\newcommand{\Frob}{\operatorname{Frob}}     
\newcommand{\Fr}{\operatorname{Fr}}         
\newcommand{\legendre}[2]{\left(\frac{#1}{#2}\right)} 

\newcommand{\pst}{p^{*}}                    
\newcommand{\Ep}{E_{p^{*}}}                 
\newcommand{\OmN}{\Omega}                   
\newcommand{\LamP}{\Lambda(p)}              
\newcommand{\Hchar}{\Psi}                   
\newcommand{\fcond}{\mathfrak{f}}           
\newcommand{\NE}{N_{E}}                     
\newcommand{\aE}[1]{a_{#1}(E_{p^{*}})}      
\newcommand{\kidx}{k}                       
\newcommand{\aidx}{m_{p}}                   
\newcommand{\kval}{\tfrac{5}{6}(p+1)}
\newcommand{\aval}{\tfrac{5}{6}(p^{2}-1)}
\newcommand{\coefI}{a_{(5p-1)/6}}           
\newcommand{\coefII}{a_{5(p-1)/6}}          
\newcommand{\BI}{B_{(5p-7)/36}}
\newcommand{\BII}{B_{(5p-11)/36}}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\corank}{corank}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\ShaGlyph}{%
  \leavevmode\hbox{\kern0.03em
    \vrule width 0.07em height 0.68em depth 0pt\kern0.17em
    \vrule width 0.07em height 0.68em depth 0pt\kern0.17em
    \vrule width 0.07em height 0.68em depth 0pt\kern-0.55em
    \vrule width 0.55em height 0.07em depth 0pt\kern0.03em}}
\DeclareRobustCommand{\Sha}{\mathord{\text{\ShaGlyph}}}

\DeclareTextCommand{\textunderscore}{OT1}{\leavevmode\kern.06em
  \rlap{\kern-.06em\pdfliteral direct{3 Tr}%
    \fontfamily{cmtt}\fontseries{m}\fontshape{n}\selectfont\char95
    \pdfliteral direct{0 Tr}}%
  \vbox{\hrule width.3em}}

\UseLegacyTextSymbols

\hypersetup{pdftitle={A Tunnell-type criterion for the Mordell curves y\textasciicircum 2=x\textasciicircum 3-16p via Weierstrass sigma-coefficients},pdfauthor={Erick Holz},pdfsubject={AI-generated, AI-reviewed only},pdfkeywords={Weierstrass sigma function, Kronecker theta function, supersingular reduction, complex multiplication, Hecke characters, elliptic Gauss sums, central L-values, Mordell curves, Tunnell-type criterion}}

\begin{document}

\title[A Tunnell-type criterion via Weierstrass $\sigma$-coefficients]{A Tunnell-type criterion for the Mordell curves $y^2=x^3-16p$ via Weierstrass $\sigma$-coefficients}

\author{Erick Holz}
\address{Forlem Adventures GmbH, Berlin, Germany}
\email{hello@forlem.com}
\thanks{The mathematical content and the text of this paper were produced entirely by an AI system (Claude Opus~5.5, Anthropic). The results were found during a research project of Forlem Adventures GmbH on a new harness for AI-assisted scientific research. The work reported here was carried out in a research phase of that project; this phase tested how far an AI model gets in a general-purpose agent environment, without such a harness and with no human input beyond that described in the section ``Use of AI tools and provenance'' at the end of the paper. The author initiated the work and is responsible for its publication but made no contribution to its mathematical content. The proofs have been checked only by AI reviewers; no human has checked them. Details are given in that section.}

\date{\paperdate}



\begin{abstract}
Let $\sigma(z)=\sum a_nz^n$ be the Weierstrass $\sigma$-function of the curve $y^2=4x^3-\frac12$ ($j=0$). We prove that for every prime $p\equiv23\pmod{36}$ the central $L$-value of the Mordell curve $y^2=x^3-16p$ vanishes if and only if $p$ divides $a_{(5p-1)/6}$. Hence, by the theorem of Coates and Wiles, $p\mid a_{(5p-1)/6}$ if this curve has positive rank; conversely, $p\mid a_{(5p-1)/6}$ implies that the rank is at least $2$ if the Birch--Swinnerton-Dyer conjecture holds for the curve, or if the $\ell$-primary part of its Tate--Shafarevich group is finite for some prime $\ell\equiv1\pmod 3$. The criterion rests on a congruence modulo $p$, valid for all primes $p\equiv2\pmod 3$, $p\ge5$, between the Taylor coefficients of $1/\wp$ at the indices $(p-1)J$ and the squares $a_{J-1}^2$, $2\le J\le p-1$. This congruence follows from a duality of Frobenius--Cartier type, at supersingular primes, between the boundary coefficients and a block of the array of Taylor coefficients of the shifted Kronecker theta function, combined with an exact formula for its diagonal coefficients at a $\sqrt{-3}$-torsion point, which is closely related to a formula stated without proof by Rodriguez Villegas and Zagier. A congruence modulo $p$ for the sixth power of the algebraic part of the central value, which is closely related to congruences of Rubin (we prove it directly, as a consequence of an exact $p$-adic identity, which, if $p$ divides $a_{(5p-1)/6}$, also gives the divisibility of this sixth power by $p^6$ that the proof needs, and have only sketched how it might follow from them), and bounds for the size and the denominator of this algebraic part complete the proof. For primes $p\equiv31\pmod{36}$ we prove the analogous criterion conditionally on a hypothesis: that Yang's theta integral formula holds as stated also for $\mathbb{Q}(\sqrt{-3})$, in which $2$ is inert, and that two properties stated in one of his lemmas on splittings of the Weil representation hold at the place $2$. The mathematical content and the text of this paper were generated by an AI system; the proofs have been checked only by AI reviewers, and no human has checked them.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents


\section{Introduction}\label{sec:intro}

This paper gives a criterion of Tunnell's type for the vanishing of the central $L$-values of the Mordell curves $y^2=x^3-16p$, in terms of the Taylor coefficients of the Weierstrass $\sigma$-function of a fixed curve with $j=0$. The criterion is unconditional for primes $p\equiv23\pmod{36}$, which are inert in $\Q(\sqmt)$ (Theorem~\ref{thm:main1}), and, for primes $p\equiv31\pmod{36}$, conditional on a hypothesis on two results of Yang (Theorem~\ref{thm:main2}). For $p\equiv23\pmod{36}$, the criterion rests on a congruence modulo~$p$, valid for all primes $p\equiv2\pmod3$, $p\ge5$, between Taylor coefficients of $1/\wp$ and squares of Taylor coefficients of $\sigma$ (Theorem~\ref{thm:starstar}). This congruence is the diagonal case of a duality of Frobenius--Cartier type (the name is explained in Section~\ref{sec:charp}) for the shifted Kronecker theta function at supersingular primes (Theorem~\ref{thm:K}), combined with an exact formula for the diagonal Taylor coefficients of that function (Theorem~\ref{thm:D}). The split case is treated by a different method (Section~\ref{sec:split}).

\subsection{The criterion}\label{s01:subsec:criterion}

Let $\Ecm$ be the elliptic curve $y^2=4x^3-\frac12$ over $\Q$ (so $g_2=0$, $g_3=\frac12$, $j=0$), with complex multiplication by the ring of integers $\cO=\Z[\rho]$, $\rho=e^{2\pi i/3}$, of $\Kf=\Q(\sqmt)$ and with period lattice $\Lat=\OmL\cO$, $\OmL=2^{1/6}\Gamma(\frac13)^3/(2\pi)$. Let $\wp$, $\zeta$, $\sigma$ be the Weierstrass functions of $\Lat$, and write
\begin{equation}\label{s01:eq:expansions}
\sigma(z)=\sum_{n\ge1}\sigc{n}z^n,\qquad
\wp(z)=\frac{1}{z^{2}}+\sum_{k\ge2}\wpc{k}z^{2k-2},\qquad
\frac{1}{\wp(z)}=\sum_{m\ge2}\fc{m}z^m .
\end{equation}
These coefficients are rational; $\sigc{n}=0$ unless $n\equiv1\pmod6$, $\fc{m}=0$ unless $m\equiv2\pmod6$, and $\sigma(z)=z-\frac{1}{1680}z^7+\cdots$, $1/\wp(z)=z^2-\frac{1}{56}z^8+\cdots$ (Section~\ref{sec:normalizations}). For a prime $p$ and $u\in\Zpl$, $p\mid u$ means $v_p(u)\ge1$ (Convention~\ref{conv:divisibility}). If $p\ge5$ and $p\equiv2\pmod3$, then $p$ is inert in $\Kf$, $\Ecm$ has supersingular reduction at $p$ (as $x\mapsto x^3$ is bijective on $\Fp$, the reduction of $\Ecm$ modulo~$p$ has $p+1$ points over $\Fp$; cf.\ Lemma~\ref{lem:formal-group}(a)), and $\sigc{n}\in\Zpl$ for $n\le p$ and $\fc{m}\in\Zpl$ for $m\le p^2$ (Lemma~\ref{lem:integrality}). For primes $p\equiv31\pmod{36}$, the coefficients $\sigc{n}$ with $n\le p-2$ lie in $\Zpl$ as well (Lemma~\ref{lem:resolvent-integrality}(a)). All divisibilities and congruences modulo $p$ below concern such numbers.

For an odd prime $p$ let $\pst=(-1)^{(p-1)/2}p$, let $\Ep$ be the curve $y^2=x^3+16\pst$ (for $p\equiv3\pmod4$, as in Theorems~\ref{thm:main1} and~\ref{thm:main2}, this is the Mordell curve $y^2=x^3-16p$), let $\OmN$ be its N\'eron period, and let $\LamP=L(\Ep,1)/(2\OmN)$ (see \eqref{eq:Lambda-def}). Finally, let $\Bn{n}=(6n+1)!\,\sigc{6n+1}$ for $n\ge0$ (see \eqref{eq:Bn-def}). Thus $(\Bn{n})_{n\ge0}=(1,-3,-54,14\,904,1\,506\,600,\dots)$; according to \cite[A188798]{OEIS} these numbers are integers (we shall not use this).

\begin{mainthm}{1}\label{thm:main1}
Let $p\equiv23\pmod{36}$ be a prime. Then
\begin{equation}\label{eq:main1}
L(\Ep,1)=0\iff p\mid\coefI\iff p\mid\fc{5(p^2-1)/6}\iff p\mid\BI .
\end{equation}
\end{mainthm}

The last equivalence is immediate, because $\BI=\bigl(\frac{5p-1}{6}\bigr)!\,\coefI$ and $\frac{5p-1}{6}<p$. Thus one sequence $\Bn{0},\Bn{1},\Bn{2},\dots$, which does not depend on $p$, decides the vanishing of $L(\Ep,1)$ for all primes $p\equiv23\pmod{36}$. Since the sign of the functional equation of $\Ep$ is $+1$ (Lemma~\ref{lem:root-number}; the identification of this sign with the product of the local root numbers is taken from a secondary source, see Section~\ref{sec:rank}), the conditions in \eqref{eq:main1} are also equivalent to $\ord_{s=1}L(\Ep,s)\ge2$ (Corollary~\ref{cor:analytic-rank}). Among the primes $p\ge5$ with $p\equiv2\pmod3$, the class $p\equiv23\pmod{36}$ consists of those for which $\kval\equiv2\pmod6$; for $J=\kval$ this is the case of Theorem~\ref{thm:starstar} below that involves a $\sigma$-coefficient.

\begin{example}\label{s01:ex:p23}
For $p=23$ the indices are $\frac{5p-1}{6}=19$ and $\frac{5p-7}{36}=3$, and $\Bn{3}=19!\,\sigc{19}=14\,904=2^3\cdot3^4\cdot23$; by Theorem~\ref{thm:main1}, $L(y^2=x^3-368,1)=0$. In accordance with this, the curve $y^2=x^3-368$ has the rational points $(8,12)$ and $(32,180)$, which a computation shows to be independent (Appendix~\ref{sec:appendix}). For $p=59$ one has $59\mid\Bn{8}$, and again $L(\Ep,1)=0$.
\end{example}

\subsection{A congruence between \texorpdfstring{$1/\wp$}{1/wp} and \texorpdfstring{$\sigma^2$}{sigma squared}}\label{s01:subsec:congruence}

For a prime $p\ge5$ with $p\equiv2\pmod3$ the coefficient $\wpc{(p+1)/2}$ lies in $\Zpl$ (Lemma~\ref{lem:integrality}). Put $\bet=-\wpc{(p+1)/2}\bmod p\in\Fp$; by Proposition~\ref{prop:beta},
\begin{equation}\label{s01:eq:beta}
\bet=-\binom{(p-1)/2}{(p+1)/6}\Bigl(-\frac18\Bigr)^{(p+1)/6}\neq0\qquad\text{in }\Fp .
\end{equation}
In congruences modulo $p$, elements of $\Fp$ such as $\bet$ stand for residue classes (Convention~\ref{conv:divisibility}).

\begin{mainthm}{2}\label{thm:starstar}
Let $p\ge5$ be a prime with $p\equiv2\pmod3$. For every integer $J$ with $2\le J\le p-1$,
\begin{equation}\label{eq:starstar}
\fc{(p-1)J}\equiv
\begin{cases}
-\legendre{-2}{p}(J-1)!\,\sigc{J-1}^{2}\,\bet^{1-J}, & J\equiv2\pmod 6,\\[4pt]
0, & J\equiv5\pmod 6,
\end{cases}
\pmod p,
\end{equation}
and $\fc{(p-1)J}=\sigc{J-1}=0$ if $J\not\equiv2\pmod3$. In particular, for $p\ge11$,
\begin{equation}\label{eq:J8}
\fc{8(p-1)}\equiv-\legendre{-2}{p}\frac{1}{560\,\bet^{7}}
\equiv\legendre{-2}{p}\frac{(-8)^{7(p+1)/6}}{560\binom{(p-1)/2}{(p+1)/6}^{7}}\pmod p .
\end{equation}
\end{mainthm}

For $p\equiv23\pmod{36}$ let $\kidx=\kval$ and $\aidx=\aval=(p-1)\kidx$. Then $\kidx\equiv2\pmod6$, $\kidx\le p-1$ and $\kidx-1=\frac{5p-1}{6}$. Since $(\kidx-1)!$ is prime to $p$ and $\bet\ne0$, \eqref{eq:starstar} with $J=\kidx$ shows that $p\mid\fc{\aidx}$ if and only if $p\mid\coefI$; this is the second equivalence in \eqref{eq:main1}. For $p=23$ one has $\bet=19$ and $\legendre{-2}{23}=-1$, and \eqref{eq:J8} gives $\fc{176}\equiv14\pmod{23}$.

\subsection{Rational points, Selmer groups and the split case}\label{s01:subsec:rank}

As in Tunnell's theorem on congruent numbers \cite{Tun83}, one half of the resulting statement about rational points is unconditional.

\begin{maincor}{3}\label{cor:rank}
Let $p\equiv23\pmod{36}$ be a prime.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $\Ep(\Q)$ is infinite, then $p\mid\coefI$. Equivalently, if $p\nmid\coefI$, then $\Ep(\Q)$ is finite.
\item If $p\nmid\coefI$, then $\Sha(\Ep/\Q)$ is finite.
\item Assume the Birch--Swinnerton-Dyer conjecture for $\Ep$. If $p\mid\coefI$, then $\Ep(\Q)$ has rank at least $2$.
\item Let $\ell\equiv1\pmod3$ be a prime, and let $r_\ell$ be the $\Z_\ell$-corank of the $\ell^\infty$-Selmer group $\Sel_{\ell^\infty}(\Ep/\Q)$ (Section~\ref{sec:rank}). Then $r_\ell$ is even, and
\[
p\mid\coefI\iff r_\ell\ge2\iff\Sel_{\ell^\infty}(\Ep/\Q)\ \text{is infinite}.
\]
\item If $\Sha(\Ep/\Q)[\ell^\infty]$ is finite for one prime $\ell\equiv1\pmod3$, then $\rank\Ep(\Q)=r_\ell$, and $p\mid\coefI$ if and only if $\rank\Ep(\Q)\ge2$.
\end{enumerate}
\end{maincor}

Part (d), which needs no conjecture, is a version of (c) for Selmer groups (such primes $\ell$ exist, for instance $\ell=7$); by (e), the finiteness of the $\ell$-primary part of the Tate--Shafarevich group for one such prime $\ell$ suffices for the conclusion of (c). For all $2\,553$ primes $p\equiv23\pmod{36}$ below $10^6$ with $p\mid\coefI$, two independent rational points on $\Ep$ are known from computations (Appendix~\ref{sec:appendix}); with part~(a), this gives $p\mid\coefI\iff\rank\Ep(\Q)\ge2$ for all primes $p\equiv23\pmod{36}$ below $10^6$. These are checks at individual primes, not a proof of the implication in~(c).

For split primes we prove the analogous criterion under a hypothesis.

\begin{mainthm}{4}[conditional on Hypothesis~\ref{hyp:yang}]\label{thm:main2}
Assume Hypothesis~\ref{hyp:yang}, that is, that the theta integral formula
\cite[Thm.~2.6]{Yang97} holds, as stated there, in the case of $\Kf$
\textup{(}in which $2$ is inert\textup{)} used in Section~\ref{sec:split}, and
that \cite[Lemma~2.1]{Yang97} holds at the place~$2$ with the
properties \textup{(i)(b)} and \textup{(ii)} stated there.
Let $p\equiv31\pmod{36}$ be a prime. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\LamP$ is a nonnegative integer;
\item if $p\mid\coefII$, then $p\mid\LamP$;
\item the following equivalences hold:
\begin{equation}\label{eq:main2}
L(\Ep,1)=0\iff p\mid\coefII\iff p\mid\BII ;
\end{equation}
\item if $\Ep(\Q)$ is infinite, then $p\mid\coefII$.
\end{enumerate}
\end{mainthm}

If $p\mid\coefII$, part~(3) even gives $\LamP=0$; part~(2) is stated
separately because its proof does not use the bound of
Lemma~\ref{lem:split-bound}, and in the weaker form $v_p(\LamP^6)\ge6$ it
needs neither this bound nor the theorem of Manin and Drinfeld
(Remark~\ref{rem:split-no-MD}).
The last equivalence in \eqref{eq:main2} holds without the hypothesis, since
the factorial in the definition of $\BII$ is prime to $p$. Two auxiliary
results of \cite{Yang97}, Lemma~2.7 and Theorem~2.15(i), (ii), do not hold as
stated at the inert dyadic place (Remark~\ref{rem:yang-dyadic}). As far as we
have checked the dependencies of the proof of \cite[Thm.~2.6]{Yang97}, they
are not used there; but we have not checked that proof step by step. The
proof of \cite[Lemma~2.1]{Yang97} at nonsplit places refers to \cite{Kud94}
and \cite{HKS96}, which we have not consulted; we cite that lemma at the
nonsplit places other than~$2$, but at the place~$2$, where those two
auxiliary results do not hold as stated, we assume its properties
\textup{(i)(b)} and \textup{(ii)}. For these two reasons
Theorem~\ref{thm:main2} is stated conditionally. The minor open points among
the cited statements used in the proof are named where they enter and listed
in the section ``\ref{sec:status}''.

\subsection{Boundary and diagonal of the shifted Kronecker theta function}\label{s01:subsec:theta}

Let $\vz\in\C$ with $\wp(\vz)=0$ (modulo $\Lat$, these are the two nonzero $\sqmt$-torsion points of $\Ecm$), and let $\yz=\wp'(\vz)$, so that $\yz^2=-\frac12$. The \emph{shifted Kronecker theta function} has the expansion
\[
\Thz(z,w)=\frac{\sigma(z+w+\vz)}{\sigma(z+\vz)\,\sigma(w)}\,e^{-w\zeta(\vz)}=\frac1w+\sum_{j,b\ge0}\coef{z^jw^b}\Thz\,z^jw^b
\]
near $(0,0)$ (see \eqref{eq:theta-def}). Its coefficients with $b=0$ are those of $\zeta(z+\vz)-\zeta(\vz)$, and for even $M$
\begin{equation}\label{s01:eq:boundary}
\coef{z^M}\bigl(\zeta(z+\vz)-\zeta(\vz)\bigr)=-\frac{\yz}{2}\,\fc{M}
\end{equation}
(Lemma~\ref{lem:R0}). Thus the coefficients of $1/\wp$ sit on the boundary $b=0$ of the array of Taylor coefficients of $\Thz$. For primes $p\ge5$ with $p\equiv2\pmod3$, the following duality relates the boundary coefficients $\coef{z^M}\bigl(\zeta(z+\vz)-\zeta(\vz)\bigr)$ with $1\le M\le p^2-p-1$ and $p\nmid M$ to the block $0\le j,b\le p-2$ of the array, via the bijection $(j,b)\mapsto M=pj+p-1-b$.

\begin{mainthm}{5}\label{thm:K}
Let $p\ge5$ be a prime with $p\equiv2\pmod3$, let $\vz\in\C$ with $\wp(\vz)=0$ and $\yz=\wp'(\vz)$, let $\pfrak$ be a prime ideal of $\Zpl[\yz]$ above $p$, with residue field $\Fpfrak$, and let $\Frob(t)=t^p$ on $\Fpfrak$. Let $0\le j,b\le p-2$ and $M=pj+p-1-b$. Then $\coef{z^M}\bigl(\zeta(z+\vz)-\zeta(\vz)\bigr)$ and $\coef{z^jw^b}\Thz$ lie in $\Zpl[\yz]$, and their reductions modulo $\pfrak$ satisfy
\begin{equation}\label{eq:K}
\red{\coef{z^M}\bigl(\zeta(z+\vz)-\zeta(\vz)\bigr)}
=\frac{b!}{(-\bet)^{b}}\,\Frob\Bigl(\red{\coef{z^jw^b}\Thz}\Bigr)
\qquad\text{in }\Fpfrak .
\end{equation}
\end{mainthm}

Theorem~\ref{thm:K} is deduced in Section~\ref{sec:bridge} from an identity in characteristic $p$ that holds at every point $v\neq O$ of the reduction $\Ered$ of $\Ecm$, with the Frobenius image $\Fr(v)$ of $v$ on the right-hand side (Proposition~\ref{prop:K-charp}), by specializing to the reduction of $\vz$, where the terms of that identity are the reductions of the Taylor coefficients of $\Thz$ (Lemma~\ref{lem:theta-taylor}). A version for arbitrary elliptic curves over $\Zpl$ with supersingular reduction is discussed in Remark~\ref{rem:K-general}; it is not used in this paper. On the diagonal $j=b$, the Taylor coefficients of $\Thz$ are given exactly by the squares of the coefficients of $\sigma$.

\begin{mainthm}{6}\label{thm:D}
Let $\vz\in\C$ with $\wp(\vz)=0$ and $\yz=\wp'(\vz)$. Then for all $n\ge0$
\begin{equation}\label{eq:diag}
\coef{z^nw^n}\Thz(z,w)=-\frac{\yz}{2}\,\sigc{n}^{2}.
\end{equation}
Both sides lie in $\Q(\yz)\cong\Q(\sqrt{-2})$. The left-hand side is a polynomial in $\yz$ with rational coefficients that does not depend on $\vz$ (Lemma~\ref{lem:theta-taylor}(c)), and with this polynomial \eqref{eq:diag} also holds in the field $\Q[Y]/(Y^2+\frac12)$, where $\yz$ is the class of $Y$.
\end{mainthm}

Theorems~\ref{thm:K} and~\ref{thm:D} give Theorem~\ref{thm:starstar}: for $1\le n\le p-2$ and $j=b=n$ one has $M=(p-1)(n+1)$, the left-hand side of \eqref{eq:K} is $-\frac{\red{\yz}}{2}\,\red{\fc{(p-1)(n+1)}}$ by \eqref{s01:eq:boundary}, the right-hand side is $\frac{n!}{(-\bet)^n}\Frob\bigl(-\frac{\red{\yz}}{2}\red{\sigc{n}}^{\,2}\bigr)$ by \eqref{eq:diag}, and $\Frob(\red{\yz})=\legendre{-2}{p}\red{\yz}$ by Euler's criterion. Hence $\red{\fc{(p-1)(n+1)}}=\legendre{-2}{p}\frac{n!}{(-\bet)^n}\,\red{\sigc{n}}^{\,2}$, which gives \eqref{eq:starstar} for $J=n+1$ (Section~\ref{sec:bridge}).

\subsection{Outline of the proofs}\label{s01:subsec:outline}

Table~\ref{tab:structure} shows how the main results depend on each other and where they are proved. Section~\ref{sec:normalizations} fixes the normalizations, states the $p$-integrality of the coefficients that enter our congruences (with proofs in Appendix~\ref{sec:proofs-A}) and evaluates~$\bet$; Section~\ref{sec:bridge} relates the identity in characteristic~$p$ to the Taylor coefficients of $\Thz$ in characteristic~$0$ and proves Theorems~\ref{thm:K} and~\ref{thm:starstar}. Section~\ref{sec:split} uses Section~\ref{sec:normalizations}, Lemma~\ref{lem:root-number} and, in the proof of Lemma~\ref{lem:split-modularity}, steps of the proof of Lemma~\ref{lem:modularity}; of Sections~\ref{sec:charp}--\ref{sec:bridge} it uses only the classical Lemma~\ref{lem:sigma-theta}, and it does not use Theorems~\ref{thm:starstar}, \ref{thm:K} and~\ref{thm:D}. Section~\ref{sec:outlook} collects further results and open questions, among them a conjectural analogue for $j=1728$ (Conjecture~\ref{conj:lemniscatic}); the section ``\ref{sec:status}'' follows. Appendices~\ref{sec:proofs-A} and~\ref{sec:proofs-B} contain proofs of auxiliary results for Sections~\ref{sec:normalizations}--\ref{sec:rank}, Appendices~\ref{sec:split-arith} and~\ref{sec:split-local} the arithmetic and the local computations for Section~\ref{sec:split}, and Appendix~\ref{sec:appendix} the numerical checks; a supplement in the archive accompanying this paper contains the full tables and relates the names used in the proof documents on which this paper is based (Section~\ref{s01:subsec:status}) to the numbering of this paper.

\begin{table}[tb]
\caption{Logical structure of the main results.}\label{tab:structure}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.23\textwidth}l@{}}
\toprule
Result & Rests on & Condition & Proof in\\
\midrule
Theorem~\ref{thm:K} & Proposition~\ref{prop:K-charp}, Lemma~\ref{lem:theta-taylor} & -- & \S\S\ref{sec:charp}, \ref{sec:bridge}\\
Theorem~\ref{thm:D} & Lemmas~\ref{lem:heat}, \ref{lem:weight-one}, \ref{lem:factorization}; for the form in $\Q[Y]/(Y^2+\frac12)$ also Lemma~\ref{lem:theta-taylor}(c); \cite{WW} & -- & \S\ref{sec:diagonal}\\
Theorem~\ref{thm:starstar} & Theorems~\ref{thm:K}, \ref{thm:D}; Proposition~\ref{prop:beta}; Lemmas~\ref{lem:integrality}, \ref{lem:R0} & -- & \S\ref{sec:bridge}\\
Theorem~\ref{thm:main1} & Theorem~\ref{thm:starstar} with $J=\kidx$; Propositions~\ref{prop:sextic}, \ref{prop:denominator}, \ref{prop:size} & -- & \S\S\ref{sec:lvalue}, \ref{sec:mainI}\\
Corollary~\ref{cor:rank} & Theorem~\ref{thm:main1}; Lemma~\ref{lem:root-number}, Corollary~\ref{cor:analytic-rank}; \cite{CW77,Rub87,Rub91,DD10,Riz03} & (c): Birch--Swinnerton-Dyer conjecture; (e): $\Sha(\Ep/\Q)[\ell^\infty]$ finite & \S\ref{sec:rank}\\
Theorem~\ref{thm:main2} & \S\ref{sec:normalizations}; Lemmas~\ref{lem:theta-resolvent}, \ref{lem:split-modularity}, \ref{lem:split-bound}; Propositions~\ref{prop:split-gauss}, \ref{prop:root-formula}, \ref{prop:G0-form}; \cite{Yang97,MST06,Cre97,CW77} & Hypothesis~\ref{hyp:yang}(i), (ii) & \S\ref{sec:split}\\
\bottomrule
\end{tabularx}
\end{table}

\emph{Characteristic $p$ (Section~\ref{sec:charp}).} Let $\partial$ be the derivation with $\partial x=y$, $\partial y=6x^2$ on the reduced curve; it corresponds to $d/dz$. In characteristic $p$ the function $\partial^{p-1}x$ is the constant $\bet$ (Lemma~\ref{lem:xi}). Together with a differential equation of first order this yields a global identity (Lemma~\ref{lem:global-identity}), and Hasse derivatives, defined as reductions of $\partial^M/M!$ from characteristic $0$ (Lemma~\ref{lem:hasse}), turn it into Proposition~\ref{prop:K-charp}. Apart from the theorems of Wilson and Lucas, this part uses no results from the literature.

\emph{The diagonal (Section~\ref{sec:diagonal}).} Theorem~\ref{thm:D} is proved analytically, by a heat equation for the Kronecker theta function (Lemma~\ref{lem:heat}), an Eisenstein series of weight $1$ at the CM point (Lemma~\ref{lem:weight-one}) and one Poisson summation (Lemma~\ref{lem:factorization}); a second proof is indicated in Remark~\ref{rem:second-proof}. This part uses neither characteristic $p$ nor $L$-values, only classical facts from \cite{WW}.

\emph{$L$-values (Sections~\ref{sec:lvalue} and~\ref{sec:mainI}).} Let $p\equiv23\pmod{36}$. The $L$-function of $\Ep$ is that of a Hecke character of $\Kf$ of conductor $\sqmt\,p$ (Lemma~\ref{lem:hecke-char}). The method of Hecke and Kronecker, in the normalization of \cite[(1.0), Thm.~(1.1)(i), Prop.~(1.5)]{GS81} (Lemma~\ref{lem:kronecker}, Proposition~\ref{prop:hecke-kronecker}), leads to $S=12\sqrt3\cdot2^{1/3}p^{5/6}\LamP$ (Proposition~\ref{prop:formula4}) for an elliptic Gauss sum $S$: the sum of the values of $1/\wp$ at the points $\OmL s/p$, $s\in(\cO/p\cO)^\times$, weighted by a character of order $6$. In a Honda coordinate of the formal group (Lemma~\ref{lem:honda}), where multiplication by $-p$ reduces to $T\mapsto T^{p^2}$, the sum $S$ picks out, modulo~$p$, the single coefficient $\fc{\aidx}$ (Proposition~\ref{prop:resolvent}). The result is an exact identity in $\Cp$ (Proposition~\ref{prop:sextic}); it shows that $\LamP^6$ is a $p$-integral rational number with $\fc{\aidx}^6\equiv2^{14}3^9\LamP^6\pmod p$, and that $v_p(\LamP^6)\ge6$ if $p\mid\fc{\aidx}$. Moreover, $2^63^3\LamP^6$ is an integer (Proposition~\ref{prop:denominator}), and $\lvert\LamP\rvert\le0.142\,p$ (Proposition~\ref{prop:size}, which rests on the modularity of $\Ep$ with level $9p^2$, Lemma~\ref{lem:modularity}). So if $p\mid\fc{\aidx}$, the integer $2^63^3\LamP^6$ is divisible by $p^6$ and has absolute value less than $p^6$, hence vanishes; conversely, $\LamP=0$ implies $p\mid\fc{\aidx}$. Thus $p\mid\fc{\aidx}$ if and only if $L(\Ep,1)=0$ (Corollary~\ref{cor:vanishing}), and Theorem~\ref{thm:main1} follows with Theorem~\ref{thm:starstar} for $J=\kidx$. The implication ``$L(\Ep,1)=0\Rightarrow p\mid\coefI$'' does not use the size bound.

\emph{Corollary~\ref{cor:rank}} (Section~\ref{sec:rank}) follows from Theorem~\ref{thm:main1} with \cite[Thm.~1]{CW77} for (a), \cite[Thm.~A and Rem.~(3)]{Rub87} for (b), the root number $+1$ and the resulting parity of the analytic rank (Lemma~\ref{lem:root-number}, Corollary~\ref{cor:analytic-rank}) for (c), and in addition \cite[Thm.~11.4(ii)]{Rub91} and \cite[Thm.~1.4]{DD10} for (d), (e) (Proposition~\ref{prop:selmer}, Corollary~\ref{cor:selmer-rank}). As the root number is $+1$, the theorems of Gross--Zagier and Kolyvagin \cite{GZ86,Kol88} add nothing (Remark~\ref{rem:gzk}).

\emph{Theorem~\ref{thm:main2}} (Section~\ref{sec:split}) follows the pattern of \cite[\S\S3, 5]{RVZ95}: a $p$-adic congruence for the algebraic part of the central value and a bound for its size. Here the congruence comes not from a $p$-adic measure, as there, but from Yang's theta integral formula, which expresses $L(\Ep,1)$ through the squared absolute value of a theta value, together with a $p$-adic evaluation of that value. Under Hypothesis~\ref{hyp:yang}, with a suitable local function at the inert dyadic place (Lemma~\ref{lem:dyadic}) and with the eigencharacters at the other nonsplit places determined in Proposition~\ref{prop:eigencharacters}, the formula gives $\lvert T\rvert^2=\frac{3^{9/4}}{4\pi}\,p\,L(\Ep,1)$ for the value $T$ of a theta series at a CM point (Proposition~\ref{prop:root-formula}). This value is a nonzero multiple of an elliptic Gauss sum $G_0$ built from values of the suitably normalized $\sigma$-function at division points (Lemma~\ref{lem:theta-resolvent}), whose $p$-adic valuation detects whether $p\mid\coefII$ (Proposition~\ref{prop:split-gauss}, with the $p$-adic $\sigma$-function of \cite{MT91}, which we use in the form of \cite[Thm.~1.3]{MST06}). With $\LamP=G_0\overline{G_0}/(2^{7/3}3^{3/2}p^{5/6})$ (Proposition~\ref{prop:G0-form}) and the bound $\LamP<p$ (Lemma~\ref{lem:split-bound}, which rests on the modularity of $\Ep$ with level $9p^2$, Lemma~\ref{lem:split-modularity}), this leads to Theorem~\ref{thm:main2}.

\subsection{Relation to the literature}\label{s01:subsec:literature}

\emph{Tunnell-type statements.} Theorem~\ref{thm:main1} and Corollary~\ref{cor:rank} have the shape of Tunnell's criterion for congruent numbers \cite{Tun83}: one direction of the statement about rational points is unconditional by the theorem of Coates and Wiles \cite[Thm.~1]{CW77}, and the other one is conditional on the Birch--Swinnerton-Dyer conjecture or, by Corollary~\ref{cor:rank}(e), on the finiteness of the $\ell$-primary part of the Tate--Shafarevich group for one prime $\ell\equiv1\pmod3$. Tunnell's mechanism, modular forms of weight $3/2$, does not occur here; we use $p$-adic congruences. According to its review in zbMATH, Lu and Qin \cite{LQ25} give a formula of Tunnell's type for the Mordell curves $y^2=x^3+2n^3$, which are quadratic twists. For the quadratic twists $y^2=x^3-k^3$ with squarefree $k\equiv1\pmod4$ prime to~$6$, Frey \cite{Fre85} expresses the central $L$-value through the square of the $k$th Fourier coefficient $a(k)$ of a modular form of weight $3/2$ and proves that $3\mid a(k)$ if and only if this value vanishes or $3$ divides the order of the Tate--Shafarevich group; there the modulus is fixed, whereas in Theorem~\ref{thm:main1} it is the prime $p$ that defines the twist. By \cite[Cor.~2 and the sentence following its proof]{BF24}, the Birch--Swinnerton-Dyer formula holds for every elliptic curve over~$\Q$ with complex multiplication and nonzero central $L$-value. Together with the local data of $\Ep$ (Tamagawa numbers, torsion and real period), which are worked out in Section~\ref{sec:rank} for $p\equiv23\pmod{36}$ and, as far as we can see, are the same for $p\equiv31\pmod{36}$, this would give $\LamP=\#\Sha(\Ep/\Q)$ whenever $L(\Ep,1)\neq0$, hence the integrality of $\LamP$ expected in Remark~\ref{rem:Lambda-integral} and part~(1) of Theorem~\ref{thm:main2} without Hypothesis~\ref{hyp:yang}; this consequence has been checked by an AI review of the changes and again in the review of the final version (Section~\ref{s01:subsec:status}).

\emph{The split case and the obstruction at inert primes.} For primes $p\equiv1\pmod9$, which split in $\Kf$, Rodriguez Villegas and Zagier \cite[\S\S1, 3]{RVZ95} stated that $L(x^3+y^3=p,1)$ vanishes if and only if $p$ divides a certain coefficient of a fixed sequence (their ``third answer''), with a sketch of proof via Katz's $p$-adic measure and a size bound \cite[\S5]{RVZ95}. Theorem~\ref{thm:main2} is a statement of this type for sextic twists; a lemniscatic analogue is \cite[Thm.~1.1]{Nom22}. For $x^3+y^3=p$ itself, Nomoto \cite[Thm.~1.3]{Nom22} proves that rank~$2$ implies that $p$ divides the constant term of a polynomial defined by a recurrence of his own, different from that of \cite{RVZ95}, and the converse under the Birch--Swinnerton-Dyer conjecture. For Gross's curves with complex multiplication by $\Q(\sqrt{-q})$, a field of class number one in which the prime $q>3$ ramifies, a criterion of a related kind, a ``mod~$q$'' form of the Birch--Swinnerton-Dyer conjecture, is \cite[Thm.~3]{Rub83}. At inert primes the approach of \cite[\S3]{RVZ95} via Katz's $p$-adic measure is not available in this form: the explicit computations of Bannai and Kobayashi \cite[\S\S0.2, 4]{BK10} show that the two-variable generating function of the Eisenstein--Kronecker numbers is not integral at supersingular primes, its denominators growing along the diagonal (for proved valuation bounds, attained in certain cases, see \cite[Thm.~6.7]{BKY17}). In Theorem~\ref{thm:main1}, an inert counterpart of the ``third answer'', the missing measure is replaced by Theorems~\ref{thm:K} and~\ref{thm:D} and Proposition~\ref{prop:sextic}.

\emph{The boundary.} At inert primes, Rubin \cite[Thm.~4]{Rub83} proved Kummer-type congruences for special values of Hecke $L$-functions of CM elliptic curves twisted by characters that are tamely ramified at $p$; see also \cite{Box86a,Box86b,Kat81}. Proposition~\ref{prop:sextic} is closely related to Rubin's congruences; we have only sketched how it might follow from them (Remark~\ref{rem:rubin83}). We prove it directly, because we need the precise index $\aidx$, the identification with the single Taylor coefficient $\fc{\aidx}$, and the exact constant $2^{14}3^9$ relative to the N\'eron period. At split primes, Asai \cite{As07} expressed central $L$-values through elliptic Gauss sums (for $j=0$ and $j=1728$), and related congruences are due to \^Onishi and Sairaiji \cite[Thm.~7.1]{OS21} (for $j=1728$; they characterize the vanishing of the central value by the divisibility of a single Taylor coefficient) and Goto \cite[Thm.~2.5]{Go26} (for $j=0$; for the primes $\equiv4\pmod9$ they involve Taylor coefficients of $1/\wp$).

\emph{The duality.} Robert \cite[Thm.~8]{Rob80} and Gillard \cite[Thm.~1.1.2]{Gil82} proved, at supersingular primes, congruences between Eisenstein series of two different weights; in terms of the Kronecker theta function they concern only its boundary coefficients and do not reach the diagonal. Katz \cite{Kat81} shares tools with Section~\ref{sec:charp}, and Moreno Borrallo \cite{MB26} studies the integrality of $\sigma$ in a Honda coordinate at supersingular primes; we found neither Theorem~\ref{thm:K} nor Theorem~\ref{thm:starstar} in these papers (of \cite{MB26} we read the version of 25~November 2026; on the copy used see the section ``\ref{sec:ai}''). The element $\Xi=\partial^{p-2}x$ of Section~\ref{sec:charp} is, up to normalization, the function of Deuring that Cassels \cite[\S6]{Cas71} and Voloch \cite[\S\S0, 2]{Vol97} studied as an analogue of $\zeta$ in characteristic~$p$, and Lemma~\ref{lem:xi}(a) corresponds to the case of vanishing Hasse invariant of the lemma in \cite[\S2]{Vol97}; the results of \cite[Thm.~2]{Cas71} on Taylor coefficients modulo~$p$ concern ordinary reduction only. In the notation of \cite[\S1]{Kat21}, Proposition~\ref{prop:beta} gives $\bet=-\beta_p$ for $(\Ecm,dx/y)$, so that $\bet\neq0$ is also a special case of \cite[Thm.~3.1]{Kat21}. For $b=0$ and odd $j$, the congruence~\eqref{eq:K} concerns only the odd part of $\zeta(z+\vz)-\zeta(\vz)$; as far as we can see, this case can also be derived from \cite[Thm.~B]{GM26b}, with $d=6$, by Lemma~\ref{lem:R0} and the substitution $z=\sqrt2\,t$ (the lattice $\Lat/\sqrt2$ has $g_2=0$ and $g_3=4$; for $p=5$ this case is trivial). In a related note \cite[\S3]{GM26a}, the same author proves, for the Dixon elliptic functions on the Fermat cubic $x^3+y^3=1$ and primes $p\equiv2\pmod3$, a reflection identity in characteristic~$p$ of the same shape as the row $j=0$ of~\eqref{eq:K}, but for other functions and without Frobenius twist. Both texts are AI-assisted and have not been peer reviewed. Neither considers the function $\Thz$, the coefficients of $1/\wp$ or the diagonal, on which Theorem~\ref{thm:starstar} rests, and we have not found the other cases of Theorem~\ref{thm:K} there.

\emph{The diagonal.} Combined with \cite[Thm.~1.17]{BK10}, Theorem~\ref{thm:D} expresses central values of Hecke $L$-functions attached to $\Ecm$ through the squares $\sigc{n}^2$ (Remark~\ref{rem:Lvalue-form}, where this derivation is sketched). In this form it is closely related to \cite[Thm.~3, second formula]{RVZ95}, which is stated there without proof, with a reference to the methods of \cite{RVZ93}; the identification of the polynomials of \cite{RVZ95} with the coefficients of $\sigma$ is supported only numerically (Observation~\ref{obs:rvz}). The proof of Theorem~\ref{thm:D} in Section~\ref{sec:diagonal} is inspired by \cite[\S4]{RVZ93}; the second proof uses \cite[Prop.~1]{RVZ95}. Lemniscatic analogues in $L$-value form, proved by the method of \cite{RVZ93}, are \cite[Thm.~2.10]{Nom22} and \cite[Thm.~7.1]{Yuan26}. For the character $\psi$ of Remark~\ref{rem:Lvalue-form}, that of $x^3+y^3=1$, Nomoto \cite[Thms.~2.15 and~3.6]{Nom22} also proved, by the same method, formulas of the type of \cite[Thm.~3]{RVZ95}, with recurrences of his own. In the case $k\equiv2\pmod6$ of \cite[Thm.~3.6]{Nom22}, which corresponds to Remark~\ref{rem:Lvalue-form}, the proof there is given by reference to the case $k\equiv1\pmod6$, and the constant terms $y_{3m}(0)$ of the second recurrence there agree with $(-2)^m\Bn{m}$ for $0\le m\le200$ (exact computation). Up to this numerical identification and a comparison of normalizations that we have not carried out, the $L$-value form of Theorem~\ref{thm:D} is therefore also contained in \cite[Thm.~3.6]{Nom22}. For Gross's curves $A(q)$, $q\in\{11,19,43,67,163\}$, Rodriguez Villegas \cite[Thm.~3.1]{RV94} expressed the central values $L(\psi_q^{2k-1},k)$, $\psi_q$ the Hecke character of $A(q)$, through the squares of the Taylor coefficients of $e^{cu^2}\sigma(u)$ for a suitable constant~$c$ (the details of the derivation from \cite{RVZ93} are left to the reader there), and \cite[Thm.~4.2]{RV94} restates the factorization formula of \cite{RVZ93} in these terms; the field $\Kf$ is not covered there. The proof of Theorem~\ref{thm:starstar} uses Theorem~\ref{thm:D} not in $L$-value form but as an identity between Taylor coefficients at a point~$\vz$, in the subring $\Zpl[\yz]$ of $\Q(\yz)$, and reduces it modulo a prime above~$p$ (Section~\ref{sec:bridge}); we have found this form neither in \cite{Nom22} nor in \cite{RV94}.

\emph{Announced results of Kobayashi.} In three talks in 2026 (10~March, 1~June and 4~July; see \cite{Kob26talk}), S.~Kobayashi spoke about $p$-adic properties of the coefficients of $\sigma$ at supersingular primes. The abstract of the talk of 1~June 2026 states that for CM curves the squares of the $\sigma$-coefficients express special values of anticyclotomic $L$-functions, which appears to correspond to the $L$-value form of Theorem~\ref{thm:D}, and it announces ``more refined estimates and congruence relations'' in the supersingular case, motivated by Iwasawa theory at inert primes, and ``a supercongruence among special values of Eisenstein series at supersingular points''; the program of the talk of 4~July 2026 gives the same title and the same abstract, except that the clause ``which form the main topic of this talk'' is omitted. These results may contain Theorems~\ref{thm:starstar}, \ref{thm:K} or~\ref{thm:D} in whole or in part; as of 14~December 2026 we have found no written account, slides or video of the talks.

\emph{The literature search.} In the literature we searched up to 14~December 2026, we have not found Theorem~\ref{thm:starstar}, nor Theorem~\ref{thm:main1} or any criterion of its type at inert primes; of Theorem~\ref{thm:K} we have found only the special case noted above, and of Theorem~\ref{thm:D} only the $L$-value form discussed above. Given \cite{Rub83} and \cite[\S3]{RVZ95}, experts may regard Theorem~\ref{thm:main1} as expected. Parts (d) and (e) of Corollary~\ref{cor:rank} are direct consequences of Theorem~\ref{thm:main1} and known results. The type of Theorem~\ref{thm:main2} is known (\cite[\S3]{RVZ95} and \cite[Thm.~1.3]{Nom22} for the cubic twists $x^3+y^3=p$, which also have complex multiplication by~$\cO$; \cite{Yang97}, whose application \cite[Thm.~2.18]{Yang97} concerns fields in which $2$ splits), but we have not found it for the sextic twists~$\Ep$; for the primes $p\equiv31\pmod{36}$, which are $\equiv4\pmod9$, we have not examined whether the congruences of \cite[Thm.~2.5]{Go26}, together with a bound such as Lemma~\ref{lem:split-bound}, give a criterion of this type. The search was carried out by AI agents, in several rounds and in English, Japanese, Chinese and Korean, and the closest works found were compared with the statements of this paper by further AI agents; none of these comparisons found a main result anticipated as a whole. The search has limits: some databases were not accessible, most sources in Japanese, Chinese and Korean were not searched again after 12~December 2026, a negative result does not show that a statement is absent from the literature, and, for instance, we could not consult \cite{Fuj88}, an unpublished manuscript of K.~Bannai and S.~Kobayashi on the supersingular case or the doctoral thesis of K.~Nomoto (Kyushu University, 2023), and of \cite{Yag89} we could read only the first page and the list of references. Details are given in the section ``\ref{sec:status}''.

\subsection{Status of the results}\label{s01:subsec:status}

The mathematical content and the text of this paper were produced by an AI system; all proofs have been checked only by AI reviewers, all of them runs of the same model, and no human has checked them (see the sections ``\ref{sec:status}'' and ``\ref{sec:ai}''). The proofs were first written as proof documents, which are part of the archive accompanying this paper and were reviewed, partly in several rounds; these reviews concern the documents, of which Sections~\ref{sec:normalizations}--\ref{sec:split} and Appendices~\ref{sec:proofs-A}--\ref{sec:split-local} are a condensation. The text of the paper was examined separately. A draft, written on 10 and 11~December 2026, was examined by AI reviews on 11~December 2026; the revised text was examined on the same day by four reviews (two of the mathematics, one of the statements on status and one of the form) and then by a final examination of $25$ independent checks (a review of the mathematics of each of Sections~\ref{sec:intro}--\ref{sec:split} and of each appendix, three reviews based on the typeset paper alone, three independent recomputations, two checks of the citations, and checks of consistency, of the statements on status and of the form). In the final examination there were no fatal or serious findings, $59$ minor findings and $214$ findings concerning presentation; they were worked in or declined with a recorded reason, and the resulting changes were checked by six AI reviews of the differences and by one further review of the typeset paper alone; these reported no fatal or serious findings, $10$ minor findings and $31$ findings concerning presentation. On 12~December 2026 the resulting text was examined once more by a closing examination of $12$ independent AI checks, which reported one fatal and three serious findings, $24$ minor findings and $26$ findings concerning presentation; the fatal and the serious findings all concerned the same entry of a table of the supplement, an internal name, not the mathematics; further AI reviews rated all four serious by majority, and the name has been removed. Most of the resulting changes, together with a revision of the discussion of the literature made on the same day after a further literature search, were checked by one further AI review of the differences, which reported no fatal or serious findings, $6$ minor findings and $7$ findings concerning presentation. After a final revision, the text and the supplement were examined on the same day by a review of the final version of $11$ independent AI checks; one of them, the review of Sections~\ref{sec:charp}--\ref{sec:bridge}, was stopped by an automatic safeguard of the AI system and gave no result, and the text of these sections has not been changed since the closing examination. The other ten checks reported no fatal or serious findings, $15$ minor findings and $15$ findings concerning presentation; further AI reviews of the minor findings confirmed $11$ of them, rated $3$ as findings concerning presentation and refuted one, and they found $2$ further minor findings. These findings were worked in or declined with a recorded reason, and the resulting changes were checked by two further AI reviews of the differences; they reported no fatal or serious findings, $3$ minor findings, all confirmed by a further AI review, and $4$ findings concerning presentation; all of them were worked in. The changes made after these reviews, among them the statement of their result, are not covered by the reviews reported here (see the section ``\ref{sec:status}'').

In this paper the words \emph{Theorem}, \emph{Proposition}, \emph{Lemma} and \emph{Corollary} mean that a proof is given, that it has been examined by at least one AI review, and that no AI review has found a fatal or serious error in it. Theorems~\ref{thm:main1}, \ref{thm:starstar}, \ref{thm:K}, \ref{thm:D} and Corollary~\ref{cor:rank} are proved here, partly by citing results from the literature as black boxes, with references where they enter; Corollary~\ref{cor:rank}(c) is conditional on the Birch--Swinnerton-Dyer conjecture, Corollary~\ref{cor:rank}(e) on the finiteness of the $\ell$-primary part of the Tate--Shafarevich group for one prime $\ell\equiv1\pmod3$, and Theorem~\ref{thm:main2} on Hypothesis~\ref{hyp:yang}. Minor points that the reviewers regard as closable are still open for Theorem~\ref{thm:main2} (cited statements checked only at secondary sources, not against the original texts, or without consulting the sources of their proofs, and a routine identification that the sources do not state literally) and for the equivalence with $\ord_{s=1}L(\Ep,s)\ge2$ and Corollary~\ref{cor:rank}(c) (the sign of the functional equation as the product of the local root numbers, checked only at a secondary source); they are named in the proofs where they enter. Some textbook statements used in the proofs of Theorems~\ref{thm:main1} and~\ref{thm:main2}, among them Deuring's theorem, were checked only indirectly, not against the books; checking them against the books is an open minor point of both theorems (Table~\ref{tab:status}). The modularity statements used for these two theorems (Lemmas~\ref{lem:modularity} and~\ref{lem:split-modularity}) also carry residual risks without a finding, which are named in the section ``\ref{sec:status}''. Parts (d) and (e) of Corollary~\ref{cor:rank} rest on Theorem~\ref{thm:main1}, Lemma~\ref{lem:root-number} and results of Coates and Wiles, of Rubin and of Dokchitser and Dokchitser used as black boxes; apart from textbook statements that were not checked against the books (for instance \cite[Thm.~X.4.2]{AEC} in Section~\ref{sec:rank}), they have no open minor point of their own, and, unlike part~(c), they use the identification of the sign of the functional equation with the product of the local root numbers only through the proof of \cite[Thm.~1.4]{DD10}, not through a secondary source. Not all parts have been reviewed with the same depth. The section ``\ref{sec:status}'' lists, for each result, the checks carried out and the open points, and it describes the scope and the limits of our literature search; Appendix~\ref{sec:appendix} describes the numerical checks.

%

\section{Normalizations, integrality and the constant \texorpdfstring{$\beta$}{beta}}\label{sec:normalizations}
\suppressfloats[t]

This section fixes the notation of the paper (summarized in Table~\ref{s02:tab:notation}), states two basic facts on the lattice $\cO$ and on the periods, shows that the Taylor coefficients entering our congruences at inert primes are $p$-integral, and evaluates the constant~$\bet$. Apart from Lemmas~\ref{lem:rQ}, \ref{lem:periods}, \ref{lem:formal}(d) and the complex-analytic facts in Section~\ref{s02:ssec:further}, all arguments are formal computations with power series.

\begin{table}[ht]
\caption{Notation fixed in Section~\ref{sec:normalizations}.}\label{s02:tab:notation}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
Symbol & Meaning & Reference\\
\midrule
$\rho$, $\cO$, $\sqmt$, $\Kf$ & $e^{2\pi i/3}$, $\Z[\rho]$, $1+2\rho=i\sqrt3$, $\Q(\sqmt)$ & \S\ref{s02:ssec:curve}\\
$\Ecm$, $\Ered$ & $y^2=4x^3-\frac12$; its reduction modulo $p$ & \S\ref{s02:ssec:curve}\\
$\pst$, $\Ep$, $\OmN$, $\LamP$ & $(-1)^{(p-1)/2}p$; $y^2=x^3+16\pst$; N\'eron period; $L(\Ep,1)/(2\OmN)$ & \eqref{eq:Lambda-def}\\
$Q$, $r_Q(N)$ & $Q(m,l)=m^2+ml+l^2$; $\#\{(m,l)\in\Z^2:Q(m,l)=N\}$ & Lemma~\ref{lem:rQ}\\
$\Lat$, $\OmL$ & $\Lat=\OmL\cO$, $\OmL=(2g_3(\cO))^{1/6}=2^{1/6}\Gamma(\frac13)^3/(2\pi)$ & Lemma~\ref{lem:periods}\\
$\wp$, $\zeta$, $\sigma$ & Weierstrass functions of $\Lat$; their expansions at $0$ & Lemma~\ref{lem:formal}\\
$\wpc{k}$, $\wpx{n}$, $\zec{n}$ & $\wp=z^{-2}+\sum_{k\ge2}\wpc{k}z^{2k-2}$, $\wpx{n}=\coef{z^n}\wp$, $\zec{n}=\coef{z^n}\zeta$ & Lemma~\ref{lem:formal}\\
$\kappa$, $\sigc{n}$, $\sinv{m}$ & $\sigma=z\,e^{\kappa}=\sum_n\sigc{n}z^n$, $\sinv{m}=\coef{w^m}\,w/\sigma(w)$ & Lemma~\ref{lem:formal}\\
$\finv$, $\fc{m}$ & $\finv=1/\wp=\sum_m\fc{m}z^m$ & Lemma~\ref{lem:formal}\\
$F_n$, $z(s)$, $s(z)$, $\ell(s)$ & the coordinate $s=\wp^{-1/2}$ at the origin & Lemmas~\ref{lem:s-coordinate}, \ref{lem:integrality}\\
$A$, $\partial$, $\iota_0$ & $\Zpl[x,y]/(y^2-4x^3+\frac12)$; $\partial x=y$, $\partial y=6x^2$; expansion at $0$ & Lemma~\ref{lem:expansion}\\
$\bet$ & $-\wpc{(p+1)/2}\bmod p\in\Fp^\times$ ($p$ inert) & Proposition~\ref{prop:beta}\\
$\vz$, $\yz$ & $\wp(\vz)=0$; $\yz=\wp'(\vz)$, or the class of $Y$ in $\Q[Y]/(Y^2+\frac12)$ & \S\ref{s02:ssec:further}\\
$\Thv{v}$, $\Thz$ & shifted Kronecker theta function & \eqref{eq:theta-def}\\
$\kidx$, $\aidx$ & $\kval$, $\aval=(p-1)\kidx$ (for $p\equiv23\pmod{36}$) & \S\ref{s02:ssec:further}\\
$\Bn{n}$ & $(6n+1)!\,\sigc{6n+1}$ & \eqref{eq:Bn-def}\\
$p\mid u$, $\red{u}$ & $v_p(u)\ge1$; residue class in $\Fp$ & Convention~\ref{conv:divisibility}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{The curves, the lattice and the periods}\label{s02:ssec:curve}

Let $\rho:=e^{2\pi i/3}$, $\cO:=\Z[\rho]$, $\sqmt:=1+2\rho=i\sqrt3$ and $\Kf:=\Q(\sqmt)$. Unless stated otherwise, $p$ denotes a prime $p\ge5$; it is \emph{inert} (in~$\Kf$) if $p\equiv2\pmod 3$. Throughout,
\[
\Ecm\colon\ y^2=4x^3-\tfrac12\qquad\bigl(g_2=0,\ g_3=\tfrac12,\ j(\Ecm)=0\bigr),
\]
and $\Ered$ denotes its reduction modulo~$p$. For a prime $p\ge5$ let $\pst:=(-1)^{(p-1)/2}p$ and $\Ep\colon y^2=x^3+16\pst$; for $p\equiv3\pmod4$, in particular for $p\equiv23,31\pmod{36}$, this is the curve $y^2=x^3-16p$ of the title. Let $\OmN$ be the N\'eron period of $\Ep$, i.e., the integral of $\lvert\omega\rvert$ over $\Ep(\R)$ for a N\'eron differential~$\omega$ (for $p\equiv3\pmod4$ it is computed in Lemma~\ref{lem:periods}(iii) below), and
\begin{equation}\label{eq:Lambda-def}
\LamP:=\frac{L(\Ep,1)}{2\OmN} .
\end{equation}

\begin{lemma}\label{lem:rQ}
Let $\chi(d):=\legendre{d}{3}$ be the Legendre symbol modulo~$3$ \textup($d\in\Z$\textup), and let $Q(m,l):=m^2+ml+l^2=\lvert m-l\rho\rvert^2$. For every integer $N\ge1$,
\[
r_Q(N):=\#\{(m,l)\in\Z^2:\ Q(m,l)=N\}=6\sum_{d\mid N}\chi(d).
\]
\end{lemma}

\begin{lemma}[Lattice and periods]\label{lem:periods}
In this lemma, $(X,Y)$ are coordinates on $\Ecm\colon Y^2=4X^3-\frac12$, and $(x,y)$ are coordinates on $\Ep\colon y^2=x^3+16\pst$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $g_2(\cO)=0<g_3(\cO)$, where $g_3(\cO)=140\sum'_{\gamma\in\cO}\gamma^{-6}$ \cite[\S20$\cdot$22]{WW}. Hence $\OmL:=(2g_3(\cO))^{1/6}$ is a positive real number, and the lattice $\Lat:=\OmL\cO$ has $g_2(\Lat)=0$ and $g_3(\Lat)=\frac12$.
\item $\Ecm(\R)$ is the image of $\R/\OmL\Z$ under $z\mapsto(\wp_{\Lat}(z),\wp'_{\Lat}(z))$; it is connected, and
\[
\int_{\Ecm(\R)}\Bigl|\frac{dX}{Y}\Bigr|=\OmL=2\int_{1/2}^{\infty}\frac{dX}{\sqrt{4X^3-\frac12}}=\frac{2^{1/6}\,\Gamma(\frac13)^3}{2\pi}.
\]
\item Let $p\equiv3\pmod4$ be a prime, so that $\pst=-p$. In the coordinates $(x',y')$ with $x=4x'$ and $y=8y'+4$, the curve $\Ep$ is given by $y'^2+y'=x'^3+\frac{\pst-1}{4}$; this is a global minimal model with discriminant $-27p^2$ and N\'eron differential $dx'/(2y'+1)=dx/y$. The set $\Ep(\R)$ is connected, and $\OmN=2^{-1/6}p^{-1/6}\OmL$, i.e., $2\OmN=\Gamma(\frac13)^3/(\pi p^{1/6})$.
\end{enumerate}
\end{lemma}

The proofs of Lemmas~\ref{lem:rQ} and~\ref{lem:periods} are given in Appendix~\ref{sec:proofs-A}; the positivity of $g_3(\cO)$ follows there from an elementary estimate of the lattice sum, which uses only Lemma~\ref{lem:rQ}. Numerically, $\OmL=3.43463\ldots$. At complex arguments, $\wp,\zeta,\sigma$ denote the Weierstrass functions $\wp_\Lat,\zeta_\Lat,\sigma_\Lat$ of~$\Lat$ \cite[\S\S20$\cdot$2, 20$\cdot$4, 20$\cdot$42]{WW}, except where another lattice is specified explicitly; as elements of $\Q((z))$, the same letters denote the formal series of Section~\ref{s02:ssec:formal}, which are the expansions of $\wp_\Lat,\zeta_\Lat,\sigma_\Lat$ at~$0$ by Lemma~\ref{lem:formal}(d). For a Laurent series $g$, $\coef{z^n}g$ is its coefficient of~$z^n$ and $-\ord_zg$ its pole order.

\subsection{Formal Weierstrass series}\label{s02:ssec:formal}

\begin{lemma}\label{lem:formal}
Let $\wpc2:=0$, $\wpc3:=\frac1{56}$ and $\wpc{k}:=\frac{3}{(2k+1)(k-3)}\sum_{m=2}^{k-2}\wpc{m}\wpc{k-m}$ for $k\ge4$. In $\Q((z))$ let
\[
\wp:=z^{-2}+\sum_{k\ge2}\wpc{k}z^{2k-2},\qquad
\zeta:=z^{-1}-\sum_{k\ge2}\frac{\wpc{k}}{2k-1}\,z^{2k-1},
\]
$\wpx{n}:=\coef{z^n}\wp$, $\zec{n}:=\coef{z^n}\zeta$, $\kappa:=\int_0^z\bigl(\zeta(t)-t^{-1}\bigr)\,dt=\sum_{k\ge1}\zec{k-1}z^k/k$, $\sigma:=z\,e^{\kappa}$, $\sigc{n}:=\coef{z^n}\sigma$, $\sinv{m}:=\coef{w^m}\,w/\sigma(w)$, $\finv:=1/\wp$ and $\fc{n}:=\coef{z^n}\finv$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\wp''=6\wp^2$ and $\wp'^2=4\wp^3-\frac12$. Moreover $\zeta'=-\wp$, $\zec{-1}=1$, $\zec0=0$ and $\zec{n}=-\wpx{n-1}/n$ for $n\ge1$.
\item $\wpc{k}=0$ for $3\nmid k$. Hence $\wpx{n}\ne0$ only for $n=-2$ or $n\equiv4\pmod 6$; $\zec{n}\ne0$ only for $n=-1$ or $n\equiv5\pmod 6$; $\coef{z^k}\kappa\ne0$ only for $6\mid k$; $\sigc{n}\ne0$ only for $n\equiv1\pmod 6$; $\sinv{m}\ne0$ only for $6\mid m$; $\fc{n}\ne0$ only for $n\equiv2\pmod 6$.
\item $\sigc1=1$, $\sigc7=-\frac1{1680}$ and $7!\,\sigc7^2=\frac1{560}$; $\finv=z^2-\frac1{56}z^8+O(z^{14})$ and $\finv''=2-\finv^3$.
\item The series $\wp$, $\zeta$ and $\sigma$ are the expansions at~$0$ of the Weierstrass functions $\wp_\Lat$, $\zeta_\Lat$ and $\sigma_\Lat$ of the lattice $\Lat=\OmL\cO$; in particular, $\wp_\Lat''=6\wp_\Lat^2$ on $\C\setminus\Lat$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

Let $A:=\Zpl[x,y]/(y^2-4x^3+\frac12)$. It is free over $\Zpl[x]$ with basis $1,y$, so $A\subset A\otimes\Q=\Q[x,y]/(y^2-4x^3+\frac12)$, and every $h\in A\otimes\Q$ is uniquely $h=h_0(x)+h_1(x)\,y$ with $h_0,h_1\in\Q[x]$. Let $\partial$ be the derivation of $A\otimes\Q$ with $\partial x=y$, $\partial y=6x^2$; it respects the relation ($\partial(y^2-4x^3)=12x^2y-12x^2y=0$) and maps $A$ into~$A$. With $\deg x:=4$ and $\deg y:=3$ in $\Z/6$ the relation is homogeneous of degree~$0$; so $A$ (and likewise $A\otimes\Q$) is the direct sum of its homogeneous components $A_d$, $d\in\Z/6$, and $\partial$ is homogeneous of degree $-1$ ($\partial x=y$: $4\mapsto3$; $\partial y=6x^2$: $3\mapsto2$).

\begin{lemma}\label{lem:expansion}
The map $\iota_0\colon A\otimes\Q\to\Q((z))$, $x\mapsto\wp$, $y\mapsto\wp'$, is an injective ring homomorphism with $\iota_0\circ\partial=\frac{d}{dz}\circ\iota_0$. For $0\ne h=h_0(x)+h_1(x)\,y$ the pole order of $\iota_0(h)$ is $\max(2\deg h_0,\,2\deg h_1+3)$, where $\deg h_i$ is the degree of $h_i$ as a polynomial in~$x$ \textup(with $\deg0:=-\infty$\textup); its leading coefficient is that of $h_0$ if $2\deg h_0>2\deg h_1+3$, and $-2$ times that of $h_1$ otherwise. Moreover, $\iota_0$ maps homogeneous elements of degree $d$ into $z^d\,\Q((z^6))$, for every representative $d\in\Z$.
\end{lemma}

\begin{proof}
The map is well defined by Lemma~\ref{lem:formal}(a). Since $\frac{d}{dz}\iota_0(x)=\wp'=\iota_0(\partial x)$ and $\frac{d}{dz}\iota_0(y)=\wp''=6\wp^2=\iota_0(\partial y)$, the two derivations $\iota_0\circ\partial$ and $\frac{d}{dz}\circ\iota_0$ along $\iota_0$ agree on generators, hence coincide. Next, $\iota_0(x^i)=z^{-2i}(1+O(z))$ and $\iota_0(x^iy)=-2z^{-2i-3}(1+O(z))$; as the pole orders $2i$ and $2i+3$ have different parity, the leading terms of $h_0(x)$ and $h_1(x)y$ cannot cancel, which gives the pole order, the leading coefficient and the injectivity. The last assertion follows from $\wp\in z^{-2}\Q[[z^6]]$, $\wp'\in z^{-3}\Q[[z^6]]$ (Lemma~\ref{lem:formal}(b)) and $-2\equiv4$, $-3\equiv3\pmod 6$.
\end{proof}

\begin{lemma}\label{lem:s-coordinate}
Let $F(s):=(1-\frac{s^6}8)^{-1/2}=\sum_{n\ge0}F_ns^n$, so that $F_{6k}=\binom{2k}{k}32^{-k}$ and $F_n=0$ for $6\nmid n$; let
\[
z(s):=\sum_{n\ge0}\frac{F_n}{n+1}\,s^{n+1},
\]
and let $s(z)\in z\,\Q[[z]]$ be the compositional inverse of $z(s)$. Then $\wp=s(z)^{-2}$ and $\finv=s(z)^2$.
\end{lemma}

\begin{proof}
The series $s:=z\cdot(z^2\wp)^{-1/2}=\wp^{-1/2}$ (square root with constant term~$1$) satisfies $(ds/dz)^2=\wp'^2/(4\wp^3)=1-1/(8\wp^3)=1-s^6/8$ by Lemma~\ref{lem:formal}(a); hence $ds/dz=(1-s^6/8)^{1/2}$, the root with constant term~$1$. Therefore $\frac{d}{dz}\,z(s)=F(s)\,\frac{ds}{dz}=1$, so $z(s)=z$, i.e., $s=s(z)$.
\end{proof}

\subsection{Integrality}\label{s02:ssec:integrality}

\begin{lemma}\label{lem:integrality}
Let $p\equiv2\pmod3$ be a prime, $p\ge5$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $F_{pm-1}\equiv0\pmod p$ for all $m\ge1$.
\item The truncation $\ell(s):=\sum_{n+1<p^2}\frac{F_n}{n+1}s^{n+1}$ of $z(s)$ lies in $\Zpl[s]$, and the coefficients of $s(z)$ in degrees $<p^2$ lie in $\Zpl$. Moreover, the following numbers lie in $\Zpl$: $\wpx{n}$ for $n\le p^2-4$; $\fc{n}$ for $n\le p^2$; $\zec{n}$ for $n\le p^2-3$ with $p\nmid n$; $\coef{z^k}\kappa=\zec{k-1}/k$ for $k\le p$ \textup(and $\coef{z^p}\kappa=0$\textup); $\sigc{n}$ for $n\le p$; $\sinv{m}$ for $m\le p-1$. Finally, $\sigma/z\equiv\sum_{m<p}\kappa^m/m!\pmod{z^p}$ and $w/\sigma(w)\equiv\sum_{m<p}(-\kappa(w))^m/m!\pmod{w^p}$, and the coefficients of these sums in degrees $<p$ lie in $\Zpl$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

\begin{remark*}
For the inert primes $p\le29$, a direct computation shows that $\wpx{p^2-3}$ and $\fc{p^2+1}$ are the first coefficients of $\wp$ and of $\finv$ that are not $p$-integral; for these primes the bounds for $\wpx{n}$ and $\fc{n}$ in Lemma~\ref{lem:integrality}(b) cannot be improved.
\end{remark*}

\begin{lemma}\label{lem:divided-powers}
Let $p\equiv2\pmod3$ be a prime, $p\ge5$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $0\ne h\in A\otimes\Q$ be such that $\iota_0(h)$ has pole order $N\le p^2-2$ and $\coef{z^n}\iota_0(h)\in\Zpl$ for $-N\le n\le0$. Then $h\in A$.
\item $\partial^Mx/M!\in A$ for $0\le M\le p^2-4$.
\item $\partial^Mh/M!\in A$ for all $h\in A$ and $0\le M\le p^2-5$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

\begin{remark*}
By Lemma~\ref{lem:divided-powers}(c), for $0\le M\le p^2-5$ the operator $\partial^M/M!$ maps $A$ into $A$ and $pA$ into $pA$; so it induces an $\Fp$-linear operator $\Hasse{M}$ on $A/pA$. These are the Hasse derivatives of Section~\ref{sec:charp}; their properties (Lemma~\ref{lem:hasse}) are obtained as reductions of identities in characteristic~$0$.
\end{remark*}

\subsection{The constant \texorpdfstring{$\beta$}{beta}}\label{s02:ssec:beta}

Let $p\equiv2\pmod3$ be a prime, $p\ge5$. By Lemma~\ref{lem:integrality}(b), $\wpx{p-1}=\wpc{(p+1)/2}$ lies in $\Zpl$, and we put
\[
\bet:=-\red{\wpx{p-1}}=-\red{\wpc{(p+1)/2}}\in\Fp .
\]

\begin{proposition}\label{prop:beta}
Let $p\equiv2\pmod3$ be a prime, $p\ge5$. Then, in the sense of Convention~\textup{\ref{conv:divisibility}},
\begin{align*}
\bet&\equiv-F_{p+1}\equiv-\coef{x^{p-2}}\bigl(4x^3-\tfrac12\bigr)^{(p-1)/2}\\
&\equiv-\binom{(p-1)/2}{(p+1)/6}\Bigl(-\frac18\Bigr)^{(p+1)/6}\pmod p ;
\end{align*}
in particular $\bet\ne0$.
\end{proposition}

For example, $\bet=4,5,19$ for $p=5,11,23$.

\begin{proof}
Formal residues are invariant under a change of variable $z=s\,u(s)$ with $u\in\Q[[s]]$, $u(0)=1$: power series have no residue in either variable, so by linearity it suffices to consider $z^k\,dz$ with $k<0$; for $k\le-2$ this is $d\bigl(z^{k+1}/(k+1)\bigr)$, with residue $0$ in both variables, and $dz/z=ds/s+du/u$ has residue~$1$ in both. By Lemma~\ref{lem:s-coordinate}, $\wp=s^{-2}$, $dz=F(s)\,ds$ and $z=z(s)=s\,(1+U)$ with $U:=\sum_{n\ge6}\frac{F_n}{n+1}s^n$. Hence, in~$\Q$,
\[
\wpx{p-1}=\Res_z\wp\,z^{-p}\,dz=\Res_s s^{-p-2}(1+U)^{-p}F(s)\,ds=\coef{s^{p+1}}\bigl((1+U)^{-p}F\bigr).
\]
Modulo $s^{p+2}$, $U$ involves only the coefficients $F_n/(n+1)$ with $6\mid n$ and $n+1\le p+2$; then $n+1\equiv1\pmod 6$, so $n+1\ne p$, and these coefficients are $p$-integral. Therefore $(1+U)^p\equiv1+U^p\equiv1$ modulo $(p,s^{p+2})$, so $(1+U)^{-p}\equiv1$, and $\wpx{p-1}\equiv F_{p+1}\pmod p$. Let $m:=\frac{p-1}2$ and $r:=\frac{p+1}6$. As in the proof of Lemma~\ref{lem:integrality}(a) (Appendix~\ref{sec:proofs-A}), with $P=1-\frac{s^6}8$,
\[
F_{p+1}\equiv\coef{s^{p+1}}\bigl(P^mF(s^p)\bigr)=\coef{s^{6r}}P^m=\binom mr\Bigl(-\frac18\Bigr)^r\pmod p .
\]
Finally, $p-2=3(2r-1)$ and $m-(2r-1)=r$, so $\coef{x^{p-2}}(4x^3-\frac12)^m=\binom m{2r-1}4^{2r-1}(-\frac12)^r$, where $\binom m{2r-1}=\binom mr$ and $4^{2r-1}(-\frac12)^r=(-\frac18)^r4^{3r-1}=(-\frac18)^r2^{p-1}\equiv(-\frac18)^r\pmod p$. Since $0\le r\le m<p$, the binomial coefficient $\binom mr$ is prime to~$p$; hence $\bet\ne0$.
\end{proof}

\subsection{Torsion points, the theta function and the indices}\label{s02:ssec:further}

By Lemma~\ref{lem:cm-lattice}(d), scaled by $\OmL$, the zeros of $\wp$ are the points of $\pm\OmL\frac{1-\rho}3+\Lat$, that is, the points $v\notin\Lat$ with $\rho v-v\in\Lat$ (the nonzero $\sqmt$-torsion points of $\C/\Lat$). Throughout, $\vz$ denotes such a point and $\yz:=\wp'(\vz)$; then $\yz^2=-\frac12$ by Lemma~\ref{lem:formal}(a), (d), so $\Q(\yz)=\Q(\sqrt{-2})$. In algebraic statements, $\yz$ may also be read as the class of $Y$ in the field $\Q[Y]/(Y^2+\frac12)$, which is embedded into $\C$ by $Y\mapsto\wp'(\vz)$; where a specific representative $\vz$ is needed, it is fixed in the section concerned.

For $v\in\C\setminus\Lat$, the \emph{shifted Kronecker theta function} is
\begin{equation}\label{eq:theta-def}
\Thv{v}(z,w):=\frac{\sigma(z+w+v)}{\sigma(z+v)\,\sigma(w)}\,e^{-w\zeta(v)} .
\end{equation}
Near $(0,0)$ the function $\Thv{v}(z,w)-\frac1w$ is holomorphic, because $\sigma(z+w+v)\,e^{-w\zeta(v)}/\sigma(z+v)$ is holomorphic there and equals $1$ at $w=0$, and $\sigma(w)=w+O(w^2)$. Thus $\Thv{v}=\frac1w+\sum_{j,b\ge0}\coef{z^jw^b}\Thv{v}\,z^jw^b$; the first exponent always refers to~$z$. Theorems~\ref{thm:K} and~\ref{thm:D} concern $\Thz$.

For $p\equiv23\pmod{36}$ we put $\kidx:=\kval$ and $\aidx:=\aval=(p-1)\kidx$; then $\kidx-1=\frac{5p-1}6=6n+1$ with $n=\frac{5p-7}{36}$, and $\sigc{\kidx-1}=\coefI$. Finally, let
\begin{equation}\label{eq:Bn-def}
\Bn{n}:=(6n+1)!\,\sigc{6n+1}\qquad(n\ge0).
\end{equation}
The recursion of Lemma~\ref{lem:formal} gives $\Bn0,\dots,\Bn4=1,\,-3,\,-54,\,14\,904,\,1\,506\,600$; according to \cite[A188798]{OEIS} all $\Bn{n}$ are integers, which we neither prove nor use.

\begin{convention}\label{conv:divisibility}
For $u\in\Zpl$, ``$p\mid u$'' means $v_p(u)\ge1$, and $\red{u}$ (also $u\bmod p$) is the residue class of $u$ in $\Fp=\Zpl/p\Zpl$. For $u,u'\in\Zpl$, $u\equiv u'\pmod p$ means $p\mid u-u'$; if an element of $\Fp$ (such as~$\bet$) occurs in a congruence modulo~$p$, equality of residue classes in $\Fp$ is meant. For $p\equiv2\pmod3$, the numbers $\sigc{n}$ ($n\le p$) and $\fc{m}$ ($m\le p^2$) lie in $\Zpl$ by Lemma~\ref{lem:integrality}(b); statements such as $p\mid\sigc{\kidx-1}$, $p\mid\fc{\aidx}$ and the congruences for $\fc{(p-1)J}$ in Theorems~\ref{thm:main1} and~\ref{thm:starstar} are to be read in this sense.
\end{convention}

In particular, if $p\equiv2\pmod3$ and $6n+1<p$, then $(6n+1)!$ is prime to~$p$ and $\sigc{6n+1}\in\Zpl$, so $\Bn{n}\in\Zpl$ and $p\mid\sigc{6n+1}\iff p\mid\Bn{n}$. For $p\equiv23\pmod{36}$ and $n=\frac{5p-7}{36}$ this is the equivalence $p\mid\coefI\iff p\mid\BI$ in Theorem~\ref{thm:main1}.

Further notation is introduced where it is first needed: the Frobenius $\Frob(t)=t^p$ of the residue field $\Fpfrak$ in Theorem~\ref{thm:K}, the Hasse derivatives $\Hasse{M}$ and the Frobenius map $\Fr$ on points in Section~\ref{sec:charp}, the function $\RO$ in Section~\ref{sec:bridge}, and the Hecke character $\Hchar$, its conductor $\fcond$ and the embedding $\iotap$ in Section~\ref{sec:lvalue}.

%

\newcommand{\scE}{\mathrm{e}}        
\newcommand{\scAw}{\mathcal{A}_{w}}  
\newcommand{\scEv}{\mathrm{ev}}      

\section{A Frobenius--Cartier duality in characteristic \texorpdfstring{$p$}{p}}\label{sec:charp}

Throughout this section $p$ is a prime with $p\equiv2\pmod 3$ and $p\ge5$;
thus $p\equiv5\pmod 6$. We prove Proposition~\ref{prop:K-charp}, the
characteristic-$p$ form of Theorem~\ref{thm:K}: an identity in the coordinate
ring of the reduction $\Ered$ of $\Ecm$ modulo $p$, valid at every point
$v\ne O$ of $\Ered$. Theorem~\ref{thm:K} is deduced from it in
Section~\ref{sec:bridge}. For the state of verification see the section
``\ref{sec:status}''.

The element $\Xi=\partial^{p-2}x$ satisfies $\partial\Xi=\bet$
(Lemma~\ref{lem:xi}). Comparing principal parts at $O$ in an exact coordinate
(Lemma~\ref{lem:exact-coordinate}) turns this into a global identity which
expresses all $\bet^b\partial^{p-2-b}x$ through one truncated exponential
(Lemma~\ref{lem:global-identity}). Since $\Hasse{p}\Xi=-x^p$
(Lemma~\ref{lem:Dp-xi}), the Hasse derivative $\Hasse{p}$ acts on this
exponential like a derivation of a polynomial ring
(Lemma~\ref{lem:intertwining}). Applying $\Hasse{pj}$, evaluating at $v$ and
identifying the result with a Taylor coefficient (Lemma~\ref{lem:first-layer})
gives the proposition; the $p$-th powers in the exponential produce the
Frobenius twist $v\mapsto\Fr(v)$. The Hasse derivatives are reductions of the
divided powers $\partial^M/M!$ from characteristic~$0$ (Lemma~\ref{lem:hasse}),
so no formal group law in characteristic~$p$ is needed, and complex
multiplication enters only through $g_2=0$, i.e., through a grading
modulo~$6$. Besides Section~\ref{sec:normalizations} we use only Wilson's
theorem and two special cases of Lucas's theorem, verified in the proof of
Lemma~\ref{lem:hasse} in Appendix~\ref{sec:proofs-A}; part~(f) of that lemma,
which involves the complex function $\wp$, is not used in this section and
prepares Section~\ref{sec:bridge}. We call the identity of
Proposition~\ref{prop:K-charp} a Frobenius--Cartier duality. The name comes
from an earlier proof of this identity, which we do not reproduce: it used the
formal group law, the Cartier operator on differentials of the reduced curve
and the Riemann--Roch theorem. In the proof below, which treats only the curve
$\Ecm$, the divided powers and a grading modulo~$6$ take their place, and the
Cartier operator $C$ enters only implicitly, for instance through the
elementary formula \eqref{s03:eq:dp-1}: for $g\in\Fp((z))$ it is equivalent to
$C(g\,dz)=\bigl(-\frac{d^{p-1}g}{dz^{p-1}}\bigr)^{1/p}dz$, where
$C(z^{pj+p-1}\,dz)=z^j\,dz$ and $C(z^m\,dz)=0$ for $m\not\equiv-1\pmod p$.
Thus ``Cartier'' in the name refers to the Cartier operator, not to the
Cartier duality of finite flat group schemes.

\subsection{Setting}
With the ring $A$, its derivation $\partial$ and its grading as in
Section~\ref{sec:normalizations} and $A_{\Q}:=A\otimes\Q$, let
$R:=A/pA=\Fp[x,y]/(y^2-4x^3+\tfrac12)$, with the induced derivation $\partial$
($\partial x=y$, $\partial y=6x^2$) and grading $R=\bigoplus_{d\in\Z/6}R_d$
($\deg x=4$, $\deg y=3$; $\partial$ has degree $-1$). Every $h\in R$ is
uniquely $g_0(x)+g_1(x)\,y$ with $g_0,g_1\in\Fp[x]$, and $h\in R_d$ if and
only if each monomial $x^iy^{\epsilon}$ ($\epsilon\in\{0,1\}$) occurring in $h$
has $4i+3\epsilon\equiv d\pmod 6$; constants are homogeneous of degree~$0$,
and as $p\equiv5\pmod 6$,
\begin{equation}\label{s03:eq:degrees}
\partial^nx\in R_{4-n}\quad(n\ge0),\qquad\text{in particular}\quad
\partial^{p-2}x\in R_1 ,
\end{equation}
and $\partial^{p-1}x$ is homogeneous of degree~$0$. The ring $R$ is the
coordinate ring of the affine part of the reduction
$\Ered\colon y^2=4x^3-\frac12$ of $\Ecm$, a smooth curve as $p\ge5$. For
$v=(x_v,y_v)\in\Ered(\Fpbar)\setminus\{O\}$ and $h\in R$ let $h(v)\in\Fpbar$
be the value of $h$ at $v$, and $\Fr(v):=(x_v^p,y_v^p)$. The constant
$\bet\in\Fp^{\times}$ is that of Proposition~\ref{prop:beta}.

\subsection{An exact coordinate at the origin}
Let $F(s)=(1-\frac{s^6}{8})^{-1/2}=\sum_{n\ge0}F_ns^n\in\Zpl[[s^6]]$ and the
truncation $\ell(s)\in\Zpl[s]$ be as in Lemmas~\ref{lem:s-coordinate}
and~\ref{lem:integrality}, and let $s_{\Q}(z)$ be the compositional inverse of
$\sum_{n\ge0}\frac{F_n}{n+1}s^{n+1}$ (the series $s(z)$ of
Lemma~\ref{lem:s-coordinate}, written $s_{\Q}(z)$ here to separate it from
the series $s(z)$ over $\Fp$ below); then $\wp=s_{\Q}^{-2}$. By
Lemma~\ref{lem:integrality}, $F_{pm-1}\equiv0\pmod p$ for $m\ge1$, and
$s_{\Q}$ is $p$-integral modulo $z^{p^2}$. Let $\red F\in\Fp[[s^6]]$ be the
reduction of $F$; then $\red F^{-2}=\red P:=1-\frac{s^6}{8}$.

\begin{lemma}[Exact coordinate at $O$]\label{lem:exact-coordinate}
Put
\[
z:=\sum_{\substack{n\ge0\\ p\nmid n+1}}\frac{\red F_n}{n+1}\,s^{n+1}
+\sum_{m=1}^{p-1}\red{\Big(\frac{F_{pm-1}/p}{m}\Big)}\,s^{pm}\ \in\ \Fp[[s]],
\]
let $\iota\colon R\to\Fp((s))$ be the ring homomorphism with
$\iota(x)=s^{-2}$ and $\iota(y)=-2s^{-3}\red F(s)^{-1}$, and put
$\frac{d}{dz}:=\red F(s)^{-1}\frac{d}{ds}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\frac{dz}{ds}=\red F(s)$ exactly; $z\equiv\red\ell(s)\pmod{s^{p^2}}$;
$z\in s\,\Fp[[s^6]]$ and $z=s+O(s^7)$. Hence $\Fp((s))=\Fp((z))$, and
$\frac{d}{dz}$ is the formal derivative with respect to $z$ on $\Fp((z))$.
\item $\iota$ is well defined and injective, and
$\iota\circ\partial=\frac{d}{dz}\circ\iota$.
\item $\iota(x)=z^{-2}+\sum_{n\ge0}\xi_nz^n$ with $\xi_n\in\Fp$ and
$\xi_n=\red{\wpx{n}}$ for $n\le p^2-4$.
\item For $0\ne h=g_0(x)+g_1(x)y\in R$, the pole order of $\iota(h)$ in $z$
is $\max(2\deg g_0,\,2\deg g_1+3)$ \textup{(}with $\deg0:=-\infty$\textup{)}.
In particular, if $h\in R$ and $\iota(h)\in\Fp[[z]]$, then $h$ is the constant
$\coef{z^0}\iota(h)$.
\item $\iota(R_d)\subseteq z^d\,\Fp((z^6))$ for every representative $d\in\Z$
of a class in $\Z/6$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}. The coordinate $z$ is exact
in the following sense: under $\iota$, the invariant differential $dx/y$
corresponds to $d\iota(x)/\iota(y)=\red F(s)\,ds=dz$, so it has the primitive
$z$ in $\Fp((s))$; this rests on $\red F_{pm-1}=0$ for all $m\ge1$
(Lemma~\ref{lem:integrality}(a)).

We use two consequences of Wilson's theorem. Since
$\frac{d^{p-1}}{dz^{p-1}}z^m=m(m-1)\cdots(m-p+2)\,z^{m-p+1}$ and the $p-1$
consecutive integers $m,\dots,m-p+2$ miss exactly the residue class of $m+1$
modulo $p$, their product is $\equiv(p-1)!\equiv-1$ if $m\equiv-1\pmod p$, and
$\equiv0$ otherwise. Hence, for Laurent series with coefficients $h_m\in\Fp$,
\begin{equation}\label{s03:eq:dp-1}
\frac{d^{p-1}}{dz^{p-1}}\sum_mh_mz^m=-\sum_jh_{pj+p-1}\,z^{pj}.
\end{equation}
For $0\le b\le p-1$ we have
$(p-1)!=(p-1-b)!\prod_{i=1}^{b}(p-i)\equiv(-1)^b\,b!\,(p-1-b)!$, whence
\begin{equation}\label{s03:eq:factorial}
(p-1-b)!\,b!\equiv(-1)^{b+1},\qquad
(-1)^{p-b}(p-1-b)!\equiv\frac1{b!}\pmod p .
\end{equation}

\subsection{Hasse derivatives}
We define Hasse derivatives on $R$ by reduction from characteristic~$0$.
For $M\ge p$ they may depend on the lift $A$ of $R$, not only on $R$ and
$\partial$: the ring
\[
\Zpl[x,y]/\bigl(y^2-4x^3+px+\tfrac12+3p\bigr)\quad\text{with}\quad
\partial x=y,\ \ \partial y=6x^2-\tfrac p2
\]
has the same reduction $R$ and the same reduced derivation, but for $p=5$ it
gives $\Hasse{5}x=(3+3x^2)\,y$ instead of $3x^2y$. Throughout, $\Hasse{M}$ is
formed with the ring $A$ of Section~\ref{sec:normalizations}.

\begin{lemma}[Hasse derivatives from characteristic $0$]\label{lem:hasse}
For $0\le M\le p^2-5$ the map $\Hasse{M}\colon R\to R$,
$\Hasse{M}\red h:=\red{\partial^Mh/M!}$ for $h\in A$, is well defined
\textup{(}Lemma~\ref{lem:divided-powers}(c)\textup{)}, and, for
$M\le p^2-5$ and the other indices as stated:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Hasse{0}=\mathrm{id}$; $\Hasse{M}$ is $\Fp$-linear; $\Hasse{M}c=0$ for
constants $c$ and $M\ge1$; and $\Hasse{M}(gh)=\sum_{i+j=M}\Hasse{i}g\,\Hasse{j}h$.
\item $\Hasse{i}\Hasse{j}=\binom{i+j}{i}\Hasse{i+j}$ for $i+j\le p^2-5$, and
$\Hasse{M}\partial=\partial\Hasse{M}$.
\item $\Hasse{1}=\partial$ and $\Hasse{i}=\partial^i/i!$ for $i\le p-1$;
$\Hasse{pj+c}=\Hasse{pj}\Hasse{c}$ for $0\le c\le p-1$ and $pj+c\le p^2-5$;
and $\Hasse{pj}=(\Hasse{p})^j/j!$ for $0\le j\le p-1$.
\item $\Hasse{N}(h^p)=0$ for $p\nmid N$, $N\le p^2-5$; and
$\Hasse{pN}(h^p)=(\Hasse{N}h)^p$ for $pN\le p^2-5$.
\item $\Hasse{M}(R_d)\subseteq R_{d-M}$.
\item Let $\mathcal{O}'$ be the localization of the ring of integers of a
number field at a prime ideal above $p$ (for instance the localization of
$\Zpl[\yz]=\Zpl[\sqrt{-2}]$ at a prime ideal above $p$; note that
$\Z[\sqrt{-2}]$ is the ring of integers of $\Q(\sqrt{-2})$), viewed in $\C$ by
a fixed embedding, with residue field $k'$. Let $u\in\C\setminus\Lat$ with
$\wp(u),\wp'(u)\in\mathcal{O}'$, and let $\red u\in\Ered(k')$ be the
reduction of $(\wp(u),\wp'(u))$. Then for $0\le m\le p^2-5$ the Taylor
coefficient $\coef{t^m}\wp(u+t)$ lies in $\mathcal{O}'$, and its residue class
is $(\Hasse{m}x)(\red u)$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

\subsection{The element \texorpdfstring{$\Xi$}{Xi}}
Let $\Xi:=\partial^{p-2}x\in R$. The next two lemmas describe its expansion at
$O$ and its Hasse derivatives up to order $p$.

\begin{lemma}[The constant $\partial^{p-1}x=\bet$]\phantomsection\label{lem:xi}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\partial^{p-1}x=\bet$; in particular $\partial^{p-1}x$ is constant, and
$\partial^px=0$.
\item $\iota(\Xi)=\bet z+\tilde\Xi(z^p)$, where
$\tilde\Xi(Z)=\sum_{m\ge-1}\tilde\Xi_mZ^m\in\Fp((Z))$ satisfies
$\tilde\Xi_{-1}=1$ and $\tilde\Xi_m=0$ for $m\not\equiv5\pmod 6$; in
particular $\tilde\Xi_0=\tilde\Xi_1=0$.
\item $\Xi\in R_1$. Every $h\in R_d$ with $d\notin\{0,3\}$ lies in $xR$; in
particular $h(v)=0$ for every point $v\in\Ered(\Fpbar)\setminus\{O\}$ with
$x_v=0$. Hence $\Xi(\red{\vz})=0$ for both points $\red{\vz}=(0,\red{\yz})$
of $\Ered(\Fpbar)$, where $\red{\yz}^{\,2}=-\frac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:exact-coordinate}(b), (c),
$\iota(\partial^{p-1}x)=\frac{d^{p-1}}{dz^{p-1}}\big(z^{-2}+\sum_{n\ge0}\xi_nz^n\big)$;
the first term gives $(-2)(-3)\cdots(-p)\,z^{-p-1}=0$, the other terms give no
poles. By Lemma~\ref{lem:exact-coordinate}(d), (c) and Wilson's theorem,
$\partial^{p-1}x$ is the constant $(p-1)!\,\xi_{p-1}=-\red{\wpx{p-1}}=\bet$;
and $\partial^px=\partial\bet=0$.

(b) By (a), $\frac{d}{dz}\big(\iota(\Xi)-\bet z\big)=\iota(\partial\Xi)-\bet=0$,
and a Laurent series over $\Fp$ with vanishing derivative has only exponents
divisible by $p$. The term $z^{-2}$ of $\iota(x)$ contributes
$(-2)(-3)\cdots(-(p-1))\,z^{-p}=(-1)^{p-2}(p-1)!\,z^{-p}=z^{-p}$, the terms
$\xi_nz^n$ contribute no poles; so $\tilde\Xi_{-1}=1$ and $\tilde\Xi_m=0$ for
$m\le-2$. As $\Xi\in R_1$ by \eqref{s03:eq:degrees},
Lemma~\ref{lem:exact-coordinate}(e) gives $\iota(\Xi)\in z\,\Fp((z^6))$; so
$z^{pm}$ occurs only if $pm\equiv1\pmod 6$, i.e., $m\equiv5\pmod 6$.

(c) $\Xi\in R_1$ by \eqref{s03:eq:degrees}. Each monomial $x^iy^{\epsilon}$
occurring in $h\in R_d$ has $4i+3\epsilon\equiv d\pmod 6$; the monomials with
$i=0$ have degree $0$ or $3$. So if $d\notin\{0,3\}$, every monomial occurring
in $h$ has $i\ge1$, i.e., $h\in xR$.
\end{proof}

\begin{lemma}[$\Hasse{p}\Xi=-x^p$]\phantomsection\label{lem:Dp-xi}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Hasse{p}x=\gamma(x)\,y$ with $\gamma\in\Fp[x]$ of degree
$\frac{p-1}{2}$ and leading coefficient $\frac12$, in which only monomials
$x^i$ with $i\equiv2\pmod 3$ occur.
\item $\Hasse{1}\Xi=\bet$, $\Hasse{i}\Xi=0$ for $2\le i\le p-1$, and
$\Hasse{p}\Xi=-x^p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The element $\partial^px/p!\in A$ is homogeneous of degree
$4-p\equiv5\pmod 6$ (so that $\Hasse{p}x\in R_5$, in accordance with
Lemma~\ref{lem:hasse}(e)); write it as $g_0(x)+g_1(x)y$. The monomials $x^i$
have degree $4i\in\{0,2,4\}\pmod 6$, so $g_0=0$; and $x^iy$ has degree $5$ if and
only if $i\equiv2\pmod 3$. Let $\iota_0\colon A_{\Q}\to\Q((z))$, $x\mapsto\wp$,
$y\mapsto\wp'$, be the expansion at $0$; then
$\iota_0\circ\partial=\frac{d}{dz}\circ\iota_0$, and $\iota_0(g_1(x)y)$ has
pole order $2\deg g_1+3$ and leading coefficient $-2\,\mathrm{lc}(g_1)$
(Lemma~\ref{lem:expansion}). Since
$\iota_0(\partial^px/p!)=\frac1{p!}\frac{d^p}{dz^p}\wp=-(p+1)z^{-p-2}+O(1)$, we
get $2\deg g_1+3=p+2$ and $\mathrm{lc}(g_1)=\frac{p+1}{2}\equiv\frac12\pmod p$.
Now reduce modulo $p$.

(b) By Lemma~\ref{lem:hasse}(c) and Lemma~\ref{lem:xi}(a),
$\Hasse{i}\Xi=\partial^{i-1}\bet/i!$ for $1\le i\le p-1$; this is $\bet$ for
$i=1$ and $0$ for $i\ge2$. Let $G(x):=\int_0^x\gamma(t)\,dt\in\Fp[x]$ (the
denominators $i+1\le\frac{p+1}{2}$ are units). Then
$\partial G=G'(x)\,y=\Hasse{p}x$; the polynomial $G$ has degree
$\frac{p+1}{2}$ and leading coefficient $\frac{1/2}{(p+1)/2}\equiv1$, and only
monomials $x^{i+1}$ with $3\mid i+1$ occur, so $G$ is homogeneous of
degree~$0$. By Lemma~\ref{lem:hasse}(b),
$\Hasse{p}\Xi=\partial^{p-2}\Hasse{p}x=\partial^{p-1}G$. Write
$\iota(G)=\sum_mG_mz^m$; then $G_m=0$ unless $6\mid m$
(Lemma~\ref{lem:exact-coordinate}(e)), and, as $G$ has degree $\frac{p+1}{2}$
and leading coefficient~$1$ and $\iota(x)=z^{-2}(1+O(z))$
(Lemma~\ref{lem:exact-coordinate}(c)), we have $G_m=0$ for $m<-p-1$ and
$G_{-p-1}=1$. By \eqref{s03:eq:dp-1}, and as $-1,\,p-1\not\equiv0\pmod 6$,
\[
\iota(\partial^{p-1}G)=-G_{-p-1}z^{-2p}-G_{-1}z^{-p}-G_{p-1}+O(z^p)
=-z^{-2p}+O(z^p).
\]
On the other hand $\iota(x^p)=\iota(x)^p=z^{-2p}+\sum_{n\ge0}\xi_nz^{pn}$, as
$\xi_n\in\Fp$, and $\xi_0=\red{\wpx{0}}=0$ (Lemma~\ref{lem:formal}(b)). So
$\iota(\partial^{p-1}G+x^p)$ has neither a pole nor a constant term, and
$\partial^{p-1}G+x^p=0$ by Lemma~\ref{lem:exact-coordinate}(d).
\end{proof}

\subsection{The global identity}
Let $\scAw:=w^{-1}R[w]/w^{p-1}R[w]$ be the $R$-module of Laurent polynomials
$\sum_{b=-1}^{p-2}h_bw^b$ with $h_b\in R$; $\partial$ acts on it
coefficientwise. For $X$ in a commutative $\Zpl$-algebra let
$\scE(X):=\sum_{m=0}^{p-1}X^m/m!$ (truncated exponential). If $S$ is a
commutative $\Fp$-algebra and $X,Y\in wS[w]$, then
\begin{equation}\label{s03:eq:exp-rules}
\scE(X+Y)\equiv\scE(X)\,\scE(Y),\qquad
\scE\Big(\sum_{k=1}^{p-1}\frac{(-1)^{k-1}}{k}X^k\Big)\equiv1+X
\pmod{w^p},
\end{equation}
by comparing coefficients in $\exp(X+Y)=\exp(X)\exp(Y)$ and
$\exp\log(1+X)=1+X$ in $\Q[[X,Y]]$ (modulo $(X,Y)^p$ only denominators prime
to $p$ occur); and for a derivation $\partial$ of $S$, extended
coefficientwise,
$\partial\,\scE(X)=\partial X\cdot\big(\scE(X)-X^{p-1}/(p-1)!\big)$, as
$\partial(X^m/m!)=\partial X\cdot X^{m-1}/(m-1)!$. We define two elements of
$\scAw$:
\begin{align}
\mathcal{L}(w)&:=\Big(\sum_{m=0}^{p-1}\red{\sinv{m}}\,w^{m-1}\Big)\,
\scE(V),\qquad
V:=w\,\Xi-\sum_{k=2}^{p-1}\frac{w^k}{k!}\big(\partial^{k-2}x\big)^p,
\label{s03:eq:L}\\
\mathcal{R}(w)&:=\frac1w+\sum_{b=0}^{p-2}\bet^b\,w^b\,\partial^{p-2-b}x,
\label{s03:eq:R}
\end{align}
and we write $\mathcal{L}_b$, $\mathcal{R}_b$ ($-1\le b\le p-2$) for their
coefficients of $w^b$.

\begin{lemma}[Global identity]\label{lem:global-identity}
$\mathcal{L}=\mathcal{R}$ in $\scAw$. That is, $\mathcal{L}_{-1}=1$ and
$\mathcal{L}_b=\bet^b\,\partial^{p-2-b}x$ for $0\le b\le p-2$.
\end{lemma}

\begin{proof}
\emph{Step 1: a differential equation.} Since $\partial$ annihilates $p$-th
powers, Lemma~\ref{lem:xi}(a) gives $\partial V=w\,\partial\Xi=\bet w$, and
$\partial V\cdot V^{p-1}\in w^pR[w]$. So
$\partial\,\scE(V)\equiv\bet w\,\scE(V)\pmod{w^p}$, and as the
$\red{\sinv{m}}$ are constants, $\partial\mathcal{L}=\bet w\,\mathcal{L}$ in
$\scAw$. Similarly, by Lemma~\ref{lem:xi}(a),
\[
\partial\mathcal{R}=\sum_{b=0}^{p-2}\bet^bw^b\,\partial^{p-1-b}x
=\bet+\bet w\big(\mathcal{R}-w^{-1}\big)-\bet^{p-1}w^{p-1}x
=\bet w\,\mathcal{R}\quad\text{in }\scAw .
\]
Hence $\mathcal{N}:=\mathcal{L}-\mathcal{R}$ satisfies
$\partial\mathcal{N}_b=\bet\,\mathcal{N}_{b-1}$ for $-1\le b\le p-2$, where
$\mathcal{N}_{-2}:=0$.

\emph{Step 2: principal parts at $O$.} We apply $\iota$ coefficientwise. For a
Laurent series $g$ over $\Fp$ let $g^{(m)}(Z)$ be its $m$-th derivative,
evaluated at $Z$. As $\iota(\partial^mx)=\iota(x)^{(m)}(z)$ has coefficients
in $\Fp$, we have $\iota((\partial^mx)^p)=\iota(x)^{(m)}(z^p)$; with
Lemma~\ref{lem:xi}(b) this gives exactly
\[
\iota(V)=\bet zw+V^\sharp(z^p,w),\qquad
V^\sharp(Z,w):=w\,\tilde\Xi(Z)-\sum_{k=2}^{p-1}\frac{w^k}{k!}\,\iota(x)^{(k-2)}(Z),
\]
and by \eqref{s03:eq:exp-rules},
$\iota(\mathcal{L})=\scE(\bet zw)\,\mathcal{H}(z^p,w)$ with
$\mathcal{H}:=\big(\sum_m\red{\sinv{m}}w^{m-1}\big)\,\scE(V^\sharp)$. Since
$\tilde\Xi_{-1}=1$, $\tilde\Xi_m=0$ for $m\le-2$, and
$(Z^{-2})^{(k-2)}=(-1)^k(k-1)!\,Z^{-k}$, while the terms $\xi_nZ^n$ and
$\tilde\Xi_mZ^m$ ($n,m\ge0$) give no poles, we can write
$V^\sharp=\sum_{k=1}^{p-1}\frac{(-1)^{k-1}}{k}\big(\frac wZ\big)^k
+V^\sharp_{\mathrm{reg}}$ with $V^\sharp_{\mathrm{reg}}\in w\,\Fp[[Z]][w]$;
then \eqref{s03:eq:exp-rules}, with $S=\Fp((Z))$, gives
$\scE(V^\sharp)\equiv(1+\frac wZ)\,\scE(V^\sharp_{\mathrm{reg}})\pmod{w^p}$.
Recall that $\sigma(w)/w=\exp\kappa(w)$ with $\coef{w}\kappa=0$ and
$\coef{w^k}\kappa=\zec{k-1}/k=-\wpx{k-2}/(k(k-1))$ for $k\ge2$
(Lemma~\ref{lem:formal}); these coefficients are $p$-integral for $k\le p-1$
(Lemma~\ref{lem:integrality}), and we write $\red\kappa$ for the reduction of
$\kappa$ modulo $(p,w^p)$. By Lemma~\ref{lem:xi}(b) and
Lemma~\ref{lem:exact-coordinate}(c), the constant term of
$V^\sharp_{\mathrm{reg}}$ in $Z$ is
\[
w\,\tilde\Xi_0-\sum_{k=2}^{p-1}\frac{w^k}{k!}\,(k-2)!\,\xi_{k-2}
=-\sum_{k=2}^{p-1}\frac{\red{\wpx{k-2}}}{k(k-1)}\,w^k
\equiv\red\kappa(w)\pmod{w^p}.
\]
As $\kappa=O(w^2)$, we have $\sigma(w)/w\equiv\scE(\kappa(w))\pmod{w^p}$ with
$p$-integral coefficients (Lemma~\ref{lem:integrality}(b)); hence
\[
\Big(\sum_m\red{\sinv{m}}w^m\Big)\,\scE\big(\red\kappa(w)\big)\equiv1\pmod{w^p}.
\]
Since $V^\sharp_{\mathrm{reg}}\in w\,\Fp[[Z]][w]$, also
$\scE(V^\sharp_{\mathrm{reg}})\in\Fp[[Z]][w]$, and as $Z\mapsto0$ defines a
ring homomorphism $\Fp[[Z]][w]\to\Fp[w]$, the constant term of
$\scE(V^\sharp_{\mathrm{reg}})$ in $Z$ is the truncated exponential of that
of $V^\sharp_{\mathrm{reg}}$, hence $\equiv\scE(\red\kappa(w))\pmod{w^p}$. So
the principal part of $(1+\frac wZ)\,\scE(V^\sharp_{\mathrm{reg}})$ in $Z$ is
$\frac wZ\,\scE(\red\kappa(w))$ modulo $w^p$, and that of $\mathcal{H}$ is
\[
\Big(\sum_m\red{\sinv{m}}w^{m-1}\Big)\,\frac wZ\,\scE\big(\red\kappa(w)\big)
\equiv Z^{-1}\pmod{w^{p-1}};
\]
thus $\mathcal{H}-Z^{-1}$ is a power series in $Z$. As $\scE(\bet zw)$ is a
polynomial in $z$, the principal part of $\iota(\mathcal{L})$ in $z$
(coefficientwise in $w$) is that of $z^{-p}\scE(\bet zw)$, namely
$\sum_{m=0}^{p-2}\frac{\bet^m}{m!}w^mz^{m-p}$ (recall $w^{p-1}=0$ in $\scAw$).
By \eqref{s03:eq:factorial},
$\frac{d^{p-2-b}}{dz^{p-2-b}}z^{-2}=(-1)^{p-b}(p-1-b)!\,z^{b-p}=\frac1{b!}z^{b-p}$,
and the terms $\xi_nz^n$ give no poles; so $\iota(\mathcal{R})$ has the same
principal part. Thus no $\iota(\mathcal{N}_b)$ has a pole, and every
$\mathcal{N}_b$ is constant by Lemma~\ref{lem:exact-coordinate}(d).

\emph{Step 3: the constants.} Constants are annihilated by $\partial$, so
Step~1 gives $\bet\,\mathcal{N}_{b-1}=0$ for $0\le b\le p-2$, and
$\mathcal{N}_{-1}=\dots=\mathcal{N}_{p-3}=0$ because $\bet\ne0$. For
$\mathcal{N}_{p-2}$ we use the grading. By \eqref{s03:eq:degrees},
$\mathcal{R}_b=\bet^b\partial^{p-2-b}x\in R_{b+6-p}=R_{b+1}$. Writing
$V=\sum_kV_kw^k$, we have $V_1=\Xi\in R_1$ and
$V_k=-(\partial^{k-2}x)^p/k!\in R_{p(6-k)}=R_k$; so the coefficient of $w^n$
in $\scE(V)$ lies in $R_n$, and, as $\red{\sinv{m}}\ne0$ only for $6\mid m$
(Lemma~\ref{lem:formal}(b)), also $\mathcal{L}_b\in R_{b+1}$. Thus
$\mathcal{N}_{p-2}\in R_{p-1}=R_4$, and a constant of degree $4$ is $0$.
\end{proof}

\subsection{The first layer and the intertwining}
Let $\mathcal{Z}:=\Zpl[\rho_0,\pi_0,\pi_1,\pi_2,\dots]$ be the polynomial ring
in the indeterminates $\rho_0,\pi_0,\pi_1,\dots$. For $1\le k\le p-1$ let
$\Pi_k(z)\in\mathcal{Z}[z]$ be the polynomial of degree $\le p-1$ with
\begin{equation}\label{s03:eq:Ak}
\coef{z^0}\Pi_1:=\rho_0,\qquad
\coef{z^i}\Pi_k:=-\frac{\pi_{i+k-2}}{i!\,k!}\quad
\big(0\le i\le p-1,\ (i,k)\ne(0,1)\big),
\end{equation}
and for $0\le j\le p-1$ and $0\le b\le p-2$ put
\begin{equation}\label{s03:eq:Phi}
\Phi_{jb}:=\coef{z^jw^b}\,\Big(\sum_{m=0}^{p-1}\sinv{m}\,w^{m-1}\Big)\,
\scE\Big(\sum_{k=1}^{p-1}w^k\Pi_k(z)\Big)\ \in\ \mathcal{Z}.
\end{equation}
All denominators are $i!$, $k!$, $m!$ with $i,k,m\le p-1$, and the $\sinv{m}$
are $p$-integral (Lemma~\ref{lem:integrality}); so indeed
$\Phi_{jb}\in\mathcal{Z}$. We call the reductions
$\red\Phi_{jb}\in\Fp[\rho_0,\pi_0,\pi_1,\dots]$ the \emph{first layer}; the
term refers only to the index range of the definition, in which both
exponents of $z^jw^b$ are below~$p$. By Lemma~\ref{lem:theta-taylor}, the
specialization
of $\Phi_{jb}$ at $\rho_0=0$ and $\pi_i=\wp^{(i)}(\vz)$ ($i\ge0$) is the
Taylor coefficient $\coef{z^jw^b}\Thz$, for the same ranges of $j$ and $b$.

Let $\mathcal{P}:=\Zpl[\tilde\zeta,\wp_0,\wp_1,\dots]$ be the polynomial ring
in the indeterminates $\tilde\zeta,\wp_0,\wp_1,\dots$, with the derivation
$\mathfrak{d}$ given by $\mathfrak{d}\tilde\zeta=-\wp_0$ and
$\mathfrak{d}\wp_i=\wp_{i+1}$. For $-1\le b\le p-2$ put
\begin{equation}\label{s03:eq:Bb}
\mathcal{B}_b:=\coef{w^b}\,\Big(\sum_{m=0}^{p-1}\sinv{m}\,w^{m-1}\Big)\,
\scE\Big(w\tilde\zeta-\sum_{k=2}^{p-1}\frac{w^k}{k!}\wp_{k-2}\Big)\ \in\ \mathcal{P}.
\end{equation}
The degree of $\mathcal{B}_b$ in $\tilde\zeta$ is at most $b+1\le p-1$, and
$\mathfrak{d}$ does not raise the degree in $\tilde\zeta$.

\begin{lemma}[The first layer as Taylor coefficients]\label{lem:first-layer}
Let $\scEv\colon\mathcal{P}\to\mathcal{Z}$ be the ring homomorphism with
$\tilde\zeta\mapsto\rho_0$ and $\wp_i\mapsto\pi_i$ \textup{(}$i\ge0$\textup{)}.
Then $\scEv\big(\frac1{j!}\mathfrak{d}^j\mathcal{B}_b\big)=\Phi_{jb}$ for
$0\le j\le p-1$ and $0\le b\le p-2$, with $\Phi_{jb}$ as in
\eqref{s03:eq:Phi}.
\end{lemma}

\begin{proof}
Let $\mathcal{Z}_{\Q}:=\mathcal{Z}\otimes\Q$, let
$r(z):=\rho_0-\sum_{n\ge1}\frac{\pi_{n-1}}{n!}z^n\in\mathcal{Z}_{\Q}[[z]]$,
and let $\mathrm{T}\colon\mathcal{P}\to\mathcal{Z}_{\Q}[[z]]$ be the ring
homomorphism with $\tilde\zeta\mapsto r(z)$ and $\wp_i\mapsto-r^{(i+1)}(z)$.
Then $\mathrm{T}\circ\mathfrak{d}$ and $\frac{d}{dz}\circ\mathrm{T}$ are
derivations along $\mathrm{T}$ which agree on the generators
($\mathrm{T}(\mathfrak{d}\tilde\zeta)=-\mathrm{T}(\wp_0)=r'$ and
$\mathrm{T}(\mathfrak{d}\wp_i)=-r^{(i+2)}$), so they are equal; and evaluation
at $z=0$ turns $\mathrm{T}$ into $\scEv$, since $r(0)=\rho_0$ and
$-r^{(i+1)}(0)=\pi_i$. By Taylor's formula,
$\coef{z^j}\mathrm{T}(Q)=\frac1{j!}\scEv(\mathfrak{d}^jQ)$ for $Q\in\mathcal{P}$.
On the other hand,
\[
\mathrm{T}(\mathcal{B}_b)=\coef{w^b}\Big(\sum_m\sinv{m}w^{m-1}\Big)\,
\scE\Big(\sum_{k=1}^{p-1}w^k\,\frac{r^{(k-1)}(z)}{k!}\Big),
\]
and
$\coef{z^i}\frac{r^{(k-1)}}{k!}=\frac{(i+k-1)!}{i!\,k!}\coef{z^{i+k-1}}r
=\coef{z^i}\Pi_k$ for $0\le i\le p-1$. Only the coefficients of $z^i$ with
$i\le j\le p-1$ enter the coefficient of $z^j$; hence
$\coef{z^j}\mathrm{T}(\mathcal{B}_b)=\Phi_{jb}$ in $\mathcal{Z}_{\Q}$. Both
sides of the assertion lie in $\mathcal{Z}\subset\mathcal{Z}_{\Q}$.
\end{proof}

\begin{lemma}[Intertwining]\label{lem:intertwining}
Let $\scEv_R\colon\mathcal{P}\to R$ be the ring homomorphism which reduces
coefficients modulo $p$ and maps $\tilde\zeta\mapsto\Xi$ and
$\wp_i\mapsto(\partial^ix)^p$. Then $\scEv_R(\mathcal{B}_b)=\mathcal{L}_b$ for
$-1\le b\le p-2$, and $\Hasse{p}\,\scEv_R(Q)=\scEv_R(\mathfrak{d}Q)$ for
every $Q\in\mathcal{P}$ of degree $<p$ in $\tilde\zeta$. Consequently
$\Hasse{pj}\mathcal{L}_b=\scEv_R\big(\frac1{j!}\mathfrak{d}^j\mathcal{B}_b\big)$
for $0\le j\le p-2$ and $-1\le b\le p-2$.
\end{lemma}

\begin{proof}
The first assertion holds by construction: compare \eqref{s03:eq:Bb} with
\eqref{s03:eq:L}, and note that reduction modulo $p$ commutes with $\scE$,
whose denominators are prime to $p$. By linearity it suffices to prove the
second assertion for $Q=\tilde\zeta^mQ_1$ with $m\le p-1$ and
$Q_1\in\Zpl[\wp_0,\wp_1,\dots]$. As the reduction $\red Q_1$ has coefficients
in $\Fp$, we have $\scEv_R(Q)=\Xi^m h^p$ with
$h:=\red Q_1(x,\partial x,\partial^2x,\dots)$. By Lemma~\ref{lem:hasse}(a),
and by Lemma~\ref{lem:hasse}(d), which gives $\Hasse{i}(h^p)=0$ for $0<i<p$
and, with $N=1$ and part~(c), $\Hasse{p}(h^p)=(\partial h)^p$, we get
$\Hasse{p}(\Xi^mh^p)=\Hasse{p}(\Xi^m)\,h^p+\Xi^m\,(\partial h)^p$. By the
chain rule and by Lemma~\ref{lem:hasse}(a), respectively,
\[
(\partial h)^p=\scEv_R\Big(\sum_i\frac{\partial Q_1}{\partial\wp_i}\,\wp_{i+1}\Big)
=\scEv_R(\mathfrak{d}Q_1),\qquad
\Hasse{p}(\Xi^m)=\sum_{i_1+\dots+i_m=p}\ \prod_{l=1}^m\Hasse{i_l}\Xi .
\]
By Lemma~\ref{lem:Dp-xi}(b) only tuples with entries in $\{0,1,p\}$
contribute, and as $m<p$, such a tuple has exactly one entry $p$ and all
other entries $0$. Hence
$\Hasse{p}(\Xi^m)=m\,\Xi^{m-1}(-x^p)=\scEv_R(\mathfrak{d}\tilde\zeta^m)$, and
altogether $\Hasse{p}\scEv_R(Q)=\scEv_R(\mathfrak{d}Q)$. Since
$\mathcal{B}_b$ has degree $\le p-1$ in $\tilde\zeta$ and $\mathfrak{d}$ does
not raise this degree, iteration gives
$(\Hasse{p})^j\mathcal{L}_b=\scEv_R(\mathfrak{d}^j\mathcal{B}_b)$, and
$\Hasse{pj}=(\Hasse{p})^j/j!$ by Lemma~\ref{lem:hasse}(c).
\end{proof}

\subsection{The duality}
We now prove the characteristic-$p$ form of Theorem~\ref{thm:K}.

\begin{proposition}[Characteristic-$p$ form of Theorem~\ref{thm:K}]\label{prop:K-charp}
Let $v\in\Ered(\Fpbar)\setminus\{O\}$, let $0\le j,b\le p-2$, and put
$M:=pj+p-1-b$. Then $p\nmid M$, $M-1\le p^2-5$, and
\begin{equation}\label{s03:eq:K-charp}
-\frac{(\Hasse{M-1}x)(v)}{M}=\frac{b!}{(-\bet)^b}\;
\red\Phi_{jb}\Big|_{\rho_0=\Xi(v),\ \pi_i=(\partial^ix)(\Fr(v))\ (i\ge0)} .
\end{equation}
\end{proposition}

\begin{proof}
We have $M\equiv p-1-b\not\equiv0\pmod p$ and
$M-1\le p(p-2)+p-2=p^2-p-2\le p^2-5$. First let $j=0$, so that $M-1=p-2-b$.
By Lemma~\ref{lem:hasse}(c), $\Hasse{p-2-b}=\partial^{p-2-b}/(p-2-b)!$; with
\eqref{s03:eq:factorial}, Lemma~\ref{lem:global-identity} and $\bet\ne0$
(Proposition~\ref{prop:beta}) we obtain, in $R$,
\[
-\frac{\Hasse{p-2-b}x}{p-1-b}=-\frac{\partial^{p-2-b}x}{(p-1-b)!}
=(-1)^b\,b!\,\partial^{p-2-b}x=\frac{b!}{(-\bet)^b}\,\mathcal{L}_b .
\]
Now apply $\Hasse{pj}$. On the left, $\Hasse{pj}\Hasse{p-2-b}=\Hasse{M-1}$ by
Lemma~\ref{lem:hasse}(c), and $M\equiv p-1-b\pmod p$; on the right,
Lemma~\ref{lem:intertwining} applies. Thus, in $R$,
\[
-\frac{\Hasse{M-1}x}{M}=\frac{b!}{(-\bet)^b}\,
\scEv_R\Big(\frac1{j!}\,\mathfrak{d}^j\mathcal{B}_b\Big).
\]
Finally we evaluate at $v$. For $Q\in\mathcal{P}$, the value $\scEv_R(Q)(v)$
is $\red Q$ evaluated at $\tilde\zeta=\Xi(v)$ and $\wp_i=(\partial^ix)(v)^p$,
and $(\partial^ix)(v)^p=(\partial^ix)(\Fr(v))$ because $\partial^ix$ has
coefficients in $\Fp$. By Lemma~\ref{lem:first-layer}, the renaming
$\tilde\zeta\mapsto\rho_0$, $\wp_i\mapsto\pi_i$ takes
$Q=\frac1{j!}\mathfrak{d}^j\mathcal{B}_b$ to $\Phi_{jb}$, hence $\red Q$ to
$\red\Phi_{jb}$; so this value is that of $\red\Phi_{jb}$ at $\rho_0=\Xi(v)$
and $\pi_i=(\partial^ix)(\Fr(v))$.
\end{proof}


\newcommand{\sdH}{\mathbb{H}}               
\newcommand{\sdQ}{\mathrm{q}}               
\newcommand{\sdD}{\mathrm{D}}               
\newcommand{\sdLt}[1]{\mathbb{L}_{#1}}      
\newcommand{\sdLag}[1]{\mathrm{L}_{#1}}     
\newcommand{\sdK}{\mathcal{K}}              
\newcommand{\sdG}{\mathcal{G}}              
\newcommand{\sdE}{\mathcal{E}}              
\newcommand{\sdS}{\mathcal{S}}              
\newcommand{\sdIm}{\operatorname{Im}}
\newcommand{\sdSL}{\mathrm{SL}_2(\mathbb{Z})}
\newcommand{\sdTh}{\Theta^{\mathcal{O}}}    

\section{The diagonal identity}\label{sec:diagonal}

In this section we prove Theorem~\ref{thm:D}. Throughout, $\Lat=\OmL\cO$ is the lattice of Section~\ref{sec:normalizations}, with $g_2(\Lat)=0$ and $g_3(\Lat)=\frac12$; unless an index indicates otherwise, $\wp$, $\zeta$ and $\sigma$ are the Weierstrass functions of $\Lat$, and $\sigc{n}=\coef{z^n}\sigma\in\Q$ (Lemma~\ref{lem:formal}). The shifted Kronecker theta function $\Thv{v}$ is defined in~\eqref{eq:theta-def}. For instance, $\sigc{7}=-\frac{1}{1680}$ gives $\coef{z^7w^7}\Thz=-\yz/5\,644\,800$; and since $\sigc{n}=0$ for $n\not\equiv1\pmod 6$ (Lemma~\ref{lem:formal}), the diagonal coefficients vanish for these $n$.

The proof is complex-analytic and uses neither Section~\ref{sec:charp} nor the prime~$p$. By homogeneity it suffices to treat the lattice $\cO$ and the point $u_0=\frac{1-\rho}{3}$. By a heat equation (Lemmas~\ref{lem:heat} and~\ref{lem:translate}), the diagonal Taylor coefficients are nonholomorphic derivatives, at the CM point $\rho$, of an Eisenstein series of weight one which vanishes at $\rho$ (Lemma~\ref{lem:weight-one}); a modular substitution turns them into a lattice sum $\sdS_n$ with Laguerre weights. A Poisson summation (Lemma~\ref{lem:factorization}), inspired by the factorization formula of \cite[\S4]{RVZ93}, expresses $\coef{u_1^nu_2^n}\,\sigma(u_1)\sigma(u_2)$ through the same lattice sum; comparing the two gives Theorem~\ref{thm:D} up to a constant, which is computed at $n=1$. Besides elementary computations, the complex statement uses only classical facts quoted from \cite{WW} with exact places (Section~\ref{s04:sec:classical} and the proof of Lemma~\ref{lem:factorization}) and the positivity of $g_3(\cO)$ (Lemma~\ref{lem:periods}(i)). Several auxiliary results are classical: the heat equation of the Kronecker theta function (Lemma~\ref{lem:heat}), the $\sdQ$-expansion of $\vartheta'/\vartheta$ (Lemma~\ref{lem:log-derivative}), the Eisenstein series of weight one attached to $3$-division points and its relation to the theta series of $\cO$ (Lemma~\ref{lem:weight-one}(c)), the number of representations by $m^2+ml+l^2$ (Lemma~\ref{lem:rQ}), and the raising operators $\delta_k$ of Maass and Shimura with their action on $\sdQ^N$ (Lemma~\ref{lem:delta-n}). We include short proofs in order to fix the normalizations; the routine ones, for Lemmas~\ref{lem:sigma-theta}, \ref{lem:log-derivative} and~\ref{lem:delta-n}, are given in Appendix~\ref{sec:proofs-A}.

\subsection{Classical facts}\label{s04:sec:classical}

Throughout this section, $\tau$ is a point of the upper half-plane $\sdH$, $\tau_2:=\sdIm\tau$, $\sdQ:=e^{2\pi i\tau}$ and $\sdLt{\tau}:=\Z+\Z\tau$. For a lattice $\Gamma\subset\C$ we write $\sigma_\Gamma,\zeta_\Gamma,\wp_\Gamma$ for its Weierstrass functions and $\eta_\Gamma\colon\Gamma\to\C$, $\eta_\Gamma(\omega):=\zeta_\Gamma(u+\omega)-\zeta_\Gamma(u)$, for its quasi-period map, extended $\R$-linearly to $\C=\Gamma\otimes_\Z\R$. We use the following classical facts.
\begin{enumerate}[label=(W\arabic*),ref=(W\arabic*),leftmargin=*]
\item\label{s04:W1} For $\omega\in\Gamma$, $\sigma_\Gamma(u+\omega)=\pm e^{\eta_\Gamma(\omega)(u+\omega/2)}\sigma_\Gamma(u)$, with the sign $-$ exactly for $\omega\in\Gamma\smallsetminus2\Gamma$; the zeros of $\sigma_\Gamma$ are the points of $\Gamma$, all simple; and $\sigma_\Gamma(u)=u+O(u^5)$ \cite[\S20$\cdot$421 with Example~1 there, and \S20$\cdot$411; \S20$\cdot$42]{WW}. (Example~1 there is stated with half-periods; its conversion to the present notation, and the derivation of the expansion of $\sigma_\Gamma$ from the product, are given in Appendix~\ref{sec:proofs-A}.)
\item\label{s04:W2} (Legendre's relation.) If $(\omega_1,\omega_2)$ is a basis of $\Gamma$ with $\sdIm(\omega_2/\omega_1)>0$, then $\eta_\Gamma(\omega_1)\omega_2-\eta_\Gamma(\omega_2)\omega_1=2\pi i$ \cite[\S20$\cdot$411; for the orientation \S20$\cdot$12, Note]{WW}.
\item\label{s04:W3} (Homogeneity.) For $c\in\C^\times$ one has $\sigma_{c\Gamma}(cu)=c\,\sigma_\Gamma(u)$, $\zeta_{c\Gamma}(cu)=c^{-1}\zeta_\Gamma(u)$, $\wp_{c\Gamma}(cu)=c^{-2}\wp_\Gamma(u)$, $\eta_{c\Gamma}(cu)=c^{-1}\eta_\Gamma(u)$, $g_2(c\Gamma)=c^{-4}g_2(\Gamma)$ and $g_3(c\Gamma)=c^{-6}g_3(\Gamma)$; this is immediate from the definitions as lattice sums and products \cite[\S\S20$\cdot$2, 20$\cdot$22, 20$\cdot$4, 20$\cdot$42]{WW}.
\end{enumerate}
Let
\[
  \vartheta(u,\tau):=\sum_{\nu\in\Z+\frac12}\exp\bigl(\pi i\nu^2\tau+2\pi i\nu(u+\tfrac12)\bigr),
\]
and let a prime denote $\partial/\partial u$.
\begin{enumerate}[label=(T\arabic*),ref=(T\arabic*),leftmargin=*]
\item\label{s04:T1} $\vartheta$ is holomorphic on $\C\times\sdH$ and odd in $u$ (the substitution $\nu\mapsto-\nu$ produces the factor $e^{-2\pi i\nu}=-1$).
\item\label{s04:T2} $\vartheta(u+1,\tau)=-\vartheta(u,\tau)$ and $\vartheta(u+\tau,\tau)=-e^{-\pi i\tau-2\pi iu}\vartheta(u,\tau)$ (shift $\nu\mapsto\nu+1$).
\item\label{s04:T3} The zeros of $\vartheta(\cdot,\tau)$ are exactly the points of $\sdLt{\tau}$, all simple; in particular $\vartheta'(0,\tau)\ne0$ \cite[\S21$\cdot$12]{WW}, where, in the notation of \cite[\S21$\cdot$11]{WW} with $q=e^{\pi i\tau}$, $\vartheta(u,\tau)=-\vartheta_1(\pi u|\tau)$. (Directly: by~\ref{s04:T2}, $\frac{1}{2\pi i}\oint\vartheta'/\vartheta=1$ along the boundary of a period parallelogram, and $\vartheta(0,\tau)=0$ by~\ref{s04:T1}.)
\item\label{s04:T4} $\vartheta(u,\tau+1)=e^{\pi i/4}\vartheta(u,\tau)$ (for $\nu=l+\frac12$ one has $\nu^2=l^2+l+\frac14$ with $l^2+l$ even).
\end{enumerate}

\begin{lemma}\label{lem:sigma-theta}
Let $\Gamma=\sdLt{\tau}$ and $\eta_1:=\eta_\Gamma(1)$. Then
\[
  \sigma_\Gamma(u)=e^{\eta_1u^2/2}\,\frac{\vartheta(u,\tau)}{\vartheta'(0,\tau)},\qquad
  \zeta_\Gamma(u)=\eta_1u+\frac{\vartheta'(u,\tau)}{\vartheta(u,\tau)} .
\]
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

\subsection{The lattice of Eisenstein integers}\label{s04:sec:O}

Recall that $\rho=e^{2\pi i/3}$ and $\cO=\Z[\rho]=\sdLt{\rho}$. For $d\in\Z$ let $\chi(d):=\legendre{d}{3}$ be the Legendre symbol modulo $3$, as in Lemma~\ref{lem:rQ}, and for $(m,l)\in\Z^2$ put $Q(m,l):=m^2+ml+l^2=\lvert m-l\rho\rvert^2$. Thus $r_Q(N)$ in Lemma~\ref{lem:rQ} is the number of $(m,l)\in\Z^2$ with $Q(m,l)=N$.

\begin{lemma}\label{lem:cm-lattice}
Let $\Gamma=\cO=\sdLt{\rho}$, so that $\tau_2=\frac{\sqrt3}{2}$, let $u_0:=\frac{1-\rho}{3}$ and $\eta_1:=\eta_\cO(1)$. In this lemma, Weierstrass functions without index are those of $\cO$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item $\rho\cO=\cO$; $\sigma(\rho u)=\rho\,\sigma(u)$, $\zeta(\rho u)=\rho^{-1}\zeta(u)$, $\wp(\rho u)=\rho^{-2}\wp(u)$; $g_2(\cO)=0\ne g_3(\cO)$; and $\coef{u^n}\sigma=0$ for $n\not\equiv1\pmod6$.
\item $\eta_\cO(\rho)=\bar\rho\,\eta_1$ and $\eta_1=2\pi/\sqrt3=\pi/\tau_2$.
\item $\rho u_0=u_0+\rho$; $u_0\notin\cO$; $\wp(u_0)=0$; $\zeta(u_0)-\eta_1u_0=\frac{2\pi i}{3}$; and $\wp'(u_0)^2=-g_3(\cO)$.
\item The $\sqmt$-torsion points of $\C/\cO$, i.e., the classes of the solutions $v\notin\cO$ of $\rho v\equiv v\pmod\cO$, are $\pm u_0+\cO$; they are exactly the zeros of $\wp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\rho\cO=\Z\rho+\Z\rho^2=\cO$, and~\ref{s04:W3} with $c=\rho$ gives the three formulas. Hence $g_2(\cO)=g_2(\rho\cO)=\rho^{-4}g_2(\cO)$, so $g_2(\cO)=0$; and $g_3(\cO)>0$ by Lemma~\ref{lem:periods}(i) in Section~\ref{sec:normalizations} (an elementary estimate of the lattice sum). With $\zeta_6:=-\rho^2$ and $\sigma$ odd, $\sigma(\zeta_6u)=\zeta_6\sigma(u)$, so that $(\zeta_6^n-\zeta_6)\coef{u^n}\sigma=0$.

(b) For $\omega\in\cO$, (a) gives $\eta_\cO(\rho\omega)=\zeta(\rho u+\rho\omega)-\zeta(\rho u)=\rho^{-1}\eta_\cO(\omega)$; in particular $\eta_\cO(\rho)=\bar\rho\,\eta_1$. Now~\ref{s04:W2} for the basis $(1,\rho)$ gives $\eta_1\rho-\bar\rho\,\eta_1=2\pi i$, and $\rho-\bar\rho=i\sqrt3$.

(c) $\rho(1-\rho)/3=(1+2\rho)/3=u_0+\rho$, and $u_0\notin\cO$. Hence $\wp(u_0)=\wp(\rho u_0)=\rho^{-2}\wp(u_0)$, so $\wp(u_0)=0$. From $\zeta(u_0+\rho)=\zeta(\rho u_0)=\bar\rho\,\zeta(u_0)$ and $\zeta(u_0+\rho)=\zeta(u_0)+\bar\rho\,\eta_1$ we get $\zeta(u_0)=\frac{\bar\rho}{\bar\rho-1}\eta_1=\bigl(\frac12+\frac{\sqrt3}{6}i\bigr)\eta_1$, while $u_0=\frac12-\frac{\sqrt3}{6}i$; with (b), $\zeta(u_0)-\eta_1u_0=\frac{\sqrt3}{3}i\,\eta_1=\frac{2\pi i}{3}$. Finally $\wp'^2=4\wp^3-g_3(\cO)$ by (a) and the differential equation of $\wp$ \cite[\S20$\cdot$22]{WW}.

(d) $(1-\rho)u_0=-\rho\in\cO$, and the kernel of multiplication by $1-\rho$ on $\C/\cO$ has $\lvert1-\rho\rvert^2=3$ elements. The integral of $\wp'/\wp$ along the boundary of a period parallelogram without zeros and poles on it vanishes by periodicity; so $\wp$ has as many zeros as poles in the parallelogram, namely two (a double pole at $0$). The points $\pm u_0$ are zeros by (c), as $\wp$ is even, and they are distinct modulo $\cO$, since $2u_0\notin\cO$.
\end{proof}

\subsection{The heat equation}\label{s04:sec:heat}

Let
\[
  \sdK(u,v;\tau):=\frac{\vartheta'(0,\tau)\,\vartheta(u+v,\tau)}{\vartheta(u,\tau)\,\vartheta(v,\tau)},
\]
a meromorphic function on $\C^2\times\sdH$.

\begin{lemma}\label{lem:heat}
$\partial_u\partial_v\sdK=2\pi i\,\partial_\tau\sdK$.
\end{lemma}

\begin{proof}
By~\ref{s04:T2}, $\sdK(u+1,v;\tau)=\sdK(u,v;\tau)$ and $\sdK(u+\tau,v;\tau)=e^{-2\pi iv}\sdK(u,v;\tau)$. Differentiating the second relation with respect to $u$ and $v$, and totally with respect to $\tau$, gives
\[
  \sdK_{uv}(u+\tau,v;\tau)=e^{-2\pi iv}\bigl(\sdK_{uv}-2\pi i\,\sdK_u\bigr)(u,v;\tau),\qquad
  \sdK_\tau(u+\tau,v;\tau)=e^{-2\pi iv}\bigl(\sdK_\tau-\sdK_u\bigr)(u,v;\tau).
\]
Hence $\Phi:=\sdK_{uv}-2\pi i\,\sdK_\tau$ satisfies $\Phi(u+1)=\Phi(u)$ and $\Phi(u+\tau)=e^{-2\pi iv}\Phi(u)$. Fix $\tau$ and $v\notin\sdLt{\tau}$. The poles of $\sdK(\cdot,v;\tau)$ lie in $\sdLt{\tau}$. Near $u=0$ the function $\sdK-\frac1u$ is holomorphic in $(u,v,\tau)$, because $u\sdK=\vartheta'(0,\tau)\,\frac{u}{\vartheta(u,\tau)}\,\frac{\vartheta(u+v,\tau)}{\vartheta(v,\tau)}$ is holomorphic with value $1$ at $u=0$; since $\frac1u$ is annihilated by $\partial_u\partial_v$ and by $\partial_\tau$, the function $\Phi$ is holomorphic at $u=0$, and by its quasi-periodicity everywhere. Write $\Phi=\sum_{n\in\Z}\phi_ne^{2\pi inu}$. The second relation gives $\phi_n(\sdQ^n-e^{-2\pi iv})=0$, and $\sdQ^n=e^{-2\pi iv}$ would mean $v\in-n\tau+\Z$. Hence $\Phi=0$.
\end{proof}

\begin{lemma}\label{lem:translate}
Let $(r,s)\in\Z^2$, $u_{r,s}(\tau):=\frac{r\tau+s}{3}$ and $\sdG(u,v;\tau):=\sdK\bigl(u+u_{r,s}(\tau),v;\tau\bigr)\,e^{2\pi irv/3}$. We have $u+u_{r,s}(\tau)\in\sdLt{\tau}$ if and only if $u=(m-\frac s3)+(n-\frac r3)\tau$ with $m,n\in\Z$. Since $\tau\notin\R$, for $(r,s)\not\equiv(0,0)\pmod3$ this happens at $u=0$ for no $\tau\in\sdH$, and, given $\tau_*\in\sdH$, for no $(u,\tau)$ near $(0,\tau_*)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item $\partial_u\partial_v\sdG=2\pi i\,\partial_\tau\sdG$.
\item Let $\tau_*\in\sdH$ with $u_{r,s}(\tau_*)\notin\sdLt{\tau_*}$. Near $(0,0,\tau_*)$ one has $\sdG=\frac1v+\sum_{i,j\ge0}g_{ij}(\tau)u^iv^j$ with holomorphic functions $g_{ij}$, and with $\sdD:=\frac{1}{2\pi i}\frac{d}{d\tau}$
\[
  g_{nn}=\frac{(2\pi i)^{2n}}{(n!)^2}\,\sdD^ng_{00},\qquad
  g_{00}(\tau)=\sdE^{(r,s)}(\tau):=\frac{\vartheta'}{\vartheta}\bigl(u_{r,s}(\tau),\tau\bigr)+\frac{2\pi ir}{3}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $\partial_u\partial_v\sdG=\bigl(\sdK_{uv}+\frac{2\pi ir}{3}\sdK_u\bigr)e^{2\pi irv/3}$ and $\partial_\tau\sdG=\bigl(\sdK_\tau+\frac r3\sdK_u\bigr)e^{2\pi irv/3}$, with $\sdK$ and its derivatives taken at $(u+u_{r,s}(\tau),v;\tau)$; now use Lemma~\ref{lem:heat}.

(b) Near $(0,0,\tau_*)$ the poles of $\sdG$ lie on $v=0$, with principal part $\frac1v$, independent of $u$ and $\tau$, and $\frac1v$ satisfies (a). Comparing coefficients in (a) gives $(i+1)(j+1)g_{i+1,j+1}=2\pi i\,g_{ij}'$, and induction gives the formula for $g_{nn}$. Finally $\sdG(0,v;\tau)=\frac1v\bigl(1+v\frac{\vartheta'}{\vartheta}(u_{r,s}(\tau),\tau)+O(v^2)\bigr)\bigl(1+\frac{2\pi ir}{3}v+O(v^2)\bigr)$.
\end{proof}

\subsection{An Eisenstein series of weight one}\label{s04:sec:eisenstein}

For a lattice $\Gamma$ and $u\in\C\smallsetminus\Gamma$ let $\sdE(\Gamma,u):=\zeta_\Gamma(u)-\eta_\Gamma(u)$. This function is $\Gamma$-periodic in $u$, depends only on $\Gamma$, and satisfies $\sdE(c\Gamma,cu)=c^{-1}\sdE(\Gamma,u)$ for $c\in\C^\times$ by~\ref{s04:W3}.

\begin{lemma}\label{lem:log-derivative}
For $|\sdIm u|<\sdIm\tau$,
\[
  \frac{\vartheta'(u,\tau)}{\vartheta(u,\tau)}=\pi\cot\pi u+4\pi\sum_{n,k\ge1}\sdQ^{nk}\sin(2\pi ku).
\]
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

\begin{lemma}\label{lem:weight-one}
Let $(r,s)\in\Z^2$ with $(r,s)\not\equiv(0,0)\pmod 3$, and let $\sdE^{(r,s)}$ be as in Lemma~\ref{lem:translate}.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item $\sdE^{(r,s)}(\tau)=\sdE\bigl(\sdLt{\tau},\frac{r\tau+s}{3}\bigr)$; it depends only on $(r,s)\bmod3$ and is holomorphic on $\sdH$.
\item For $\gamma=\left(\begin{smallmatrix}\alpha_1&\alpha_2\\ \alpha_3&\alpha_4\end{smallmatrix}\right)\in\sdSL$ and $j_\gamma(\tau):=\alpha_3\tau+\alpha_4$ one has $\sdE^{(r,s)}(\gamma\tau)=j_\gamma(\tau)\,\sdE^{(r',s')}(\tau)$ with $(r',s')=(r\alpha_1+s\alpha_3,\,r\alpha_2+s\alpha_4)$.
\item $\sdE^{(0,1)}(\tau)=\frac{\pi}{\sqrt3}\,\theta_Q(\tau)$, where $\theta_Q(\tau):=\sum_{(m,l)\in\Z^2}\sdQ^{\,Q(m,l)}$.
\item $\sdE^{(-1,1)}(\rho)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\Gamma=\sdLt{\tau}$. By~\ref{s04:W2}, $\eta_\Gamma(u_{r,s}(\tau))=\frac s3\eta_1+\frac r3\eta_\Gamma(\tau)=\eta_1u_{r,s}(\tau)-\frac{2\pi ir}{3}$; together with Lemma~\ref{lem:sigma-theta} this gives the formula. Changing $(r,s)$ by $3\Z^2$ changes $u_{r,s}(\tau)$ by an element of $\Gamma$. Holomorphy follows from $\vartheta(u_{r,s}(\tau),\tau)\ne0$, by~\ref{s04:T3}, since $u_{r,s}(\tau)\notin\sdLt{\tau}$ (Lemma~\ref{lem:translate}).

(b) $\sdLt{\gamma\tau}=j_\gamma(\tau)^{-1}\sdLt{\tau}$ and $\frac{r\gamma\tau+s}{3}=j_\gamma(\tau)^{-1}\frac{r'\tau+s'}{3}$; now use (a) and the homogeneity of $\sdE$.

(c) By Lemma~\ref{lem:log-derivative} at $u=\frac13$, with $\pi\cot\frac\pi3=\frac{\pi}{\sqrt3}$ and $\sin\frac{2\pi k}{3}=\frac{\sqrt3}{2}\chi(k)$, we get $\sdE^{(0,1)}=\frac{\pi}{\sqrt3}\bigl(1+6\sum_{N\ge1}\sum_{d\mid N}\chi(d)\,\sdQ^N\bigr)$. Now use Lemma~\ref{lem:rQ}.

(d) For $(r,s)=(-1,1)$ we have $u_{-1,1}(\rho)=u_0$ as in Lemma~\ref{lem:cm-lattice}. By Lemma~\ref{lem:sigma-theta} and Lemma~\ref{lem:cm-lattice}(c), $\sdE^{(-1,1)}(\rho)=\zeta_\cO(u_0)-\eta_1u_0-\frac{2\pi i}{3}=0$.
\end{proof}

\subsection{Nonholomorphic derivatives and a factorization}\label{s04:sec:delta}

On smooth, not necessarily holomorphic functions of $\tau\in\sdH$ let $\sdD:=\frac{1}{2\pi i}\frac{\partial}{\partial\tau}$, with the Wirtinger derivative $\frac{\partial}{\partial\tau}:=\frac12\bigl(\frac{\partial}{\partial\operatorname{Re}\tau}-i\frac{\partial}{\partial\sdIm\tau}\bigr)$; thus $\frac{\partial\tau_2}{\partial\tau}=\frac{1}{2i}$, and on holomorphic functions $\sdD$ is the operator of Lemma~\ref{lem:translate}. For $\gamma\in\sdSL$ (notation as in Lemma~\ref{lem:weight-one}(b)) one has $\sdD[f(\gamma\tau)]=j_\gamma(\tau)^{-2}(\sdD f)(\gamma\tau)$, since $\gamma\tau$ is holomorphic in $\tau$. For $k\in\R$ put $\delta_k:=\sdD-\frac{k}{4\pi\tau_2}$, let $\delta^n:=\delta_{2n-1}\circ\dots\circ\delta_3\circ\delta_1$ (with $\delta^0$ the identity), and for $k\in\Z$ let $(f|_k\gamma)(\tau):=j_\gamma(\tau)^{-k}f(\gamma\tau)$. Let $\sdLag{n}(X):=\sum_{i=0}^n\binom ni\frac{(-X)^i}{i!}$ be the Laguerre polynomial of degree $n$.

\begin{lemma}\label{lem:delta-n}
Let $f$ be a smooth function on $\sdH$ and $n\ge0$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item $\delta^nf=\sum_{i=0}^n\binom ni\frac{n!}{i!}\Bigl(-\frac{1}{4\pi\tau_2}\Bigr)^{n-i}\sdD^if$.
\item $\delta_k(f|_k\gamma)=(\delta_kf)|_{k+2}\gamma$ for $k\in\Z$ and $\gamma\in\sdSL$; hence $\delta^n(f|_1\gamma)=(\delta^nf)|_{2n+1}\gamma$.
\item $\delta^n(\sdQ^N)=\bigl(-\frac{1}{4\pi\tau_2}\bigr)^n\,n!\,\sdLag{n}(4\pi N\tau_2)\,\sdQ^N$ for $N\ge0$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-A}.

\begin{lemma}\label{lem:factorization}
For $\tau\in\sdH$, $u_1,u_2\in\C$ and $\lambda=\lambda(m,l):=m\tau-l$,
\[
  \vartheta(u_1,\tau)\,\vartheta(u_2,-\bar\tau)
  =-\frac{e^{-\pi(u_1+u_2)^2/(2\tau_2)}}{\sqrt{2\tau_2}}
  \sum_{(m,l)\in\Z^2}(-1)^{m+l+ml}\,e^{-\pi|\lambda|^2/(2\tau_2)}\,e^{-\pi(\bar\lambda u_1+\lambda u_2)/\tau_2}.
\]
\end{lemma}

\begin{proof}
The product equals the absolutely convergent sum of $\exp\bigl(\pi i\nu^2\tau-\pi i\mu^2\bar\tau+2\pi i\nu(u_1+\frac12)+2\pi i\mu(u_2+\frac12)\bigr)$ over $\nu,\mu\in\Z+\frac12$. Put $\nu=\mu+m$ with $m\in\Z$ and $U:=u_1+u_2$; since $\tau-\bar\tau=2i\tau_2$, the exponent becomes $\pi im^2\tau+2\pi im(u_1+\frac12)-2\pi\tau_2\mu^2+2\pi i\mu(m\tau+U+1)$. For $\xi\in\C$ and $g(t):=e^{-2\pi\tau_2t^2+2\pi it\xi}$, Poisson summation gives $\sum_{\mu\in\Z+\frac12}g(\mu)=\sum_{l\in\Z}(-1)^l\hat g(l)$ with $\hat g(l)=(2\tau_2)^{-1/2}e^{-\pi(\xi-l)^2/(2\tau_2)}$. This is the transformation formula $(-it)^{1/2}\,\vartheta_2(z\mid t)=e^{it'z^2/\pi}\,\vartheta_4(zt'\mid t')$, $t'=-1/t$, of \cite[\S21$\cdot$51]{WW}, which holds for all $z\in\C$, taken at $t=2i\tau_2$ and $z=\pi\xi$. With $\xi=m\tau+U+1$ and $l\mapsto l+1$ we obtain
\[
  \vartheta(u_1,\tau)\,\vartheta(u_2,-\bar\tau)=-\frac{1}{\sqrt{2\tau_2}}\sum_{m,l\in\Z}(-1)^{l+m}e^{\pi im^2\tau+2\pi imu_1}\,e^{-\pi(\lambda+U)^2/(2\tau_2)}.
\]
Finally, $\lambda^2-2i\tau_2m^2\tau=|\lambda|^2-2iml\tau_2$ gives $\pi im^2\tau-\frac{\pi\lambda^2}{2\tau_2}=-\frac{\pi|\lambda|^2}{2\tau_2}+\pi iml$, and $2i\tau_2m-\lambda=-\bar\lambda$ gives $2\pi imu_1-\frac{\pi\lambda U}{\tau_2}=-\frac{\pi}{\tau_2}(\bar\lambda u_1+\lambda u_2)$.
\end{proof}

\subsection{Proof of the diagonal identity}\label{s04:sec:proof}

Let $u_0=\frac{1-\rho}{3}$ be as in Lemma~\ref{lem:cm-lattice}. From here to the end of Step~7 below, Weierstrass functions without index are those of $\cO$, and $\eta_1=\eta_\cO(1)$. Let
\[
  \sdTh(u,v):=\frac{\sigma(u+v+u_0)}{\sigma(u+u_0)\,\sigma(v)}\,e^{-v\zeta(u_0)}
  =\frac1v+\sum_{i,j\ge0}\sdTh_{ij}\,u^iv^j
\]
be the shifted Kronecker theta function of $\cO$ at $u_0$ (the expansion holds near $(0,0)$ because $u_0\notin\cO$), and put $d_n:=\sdTh_{nn}$ and $\sigc{n}^{\cO}:=\coef{u^n}\sigma$.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
\emph{Step 1: the case $n=1$.} Expanding in $v$, $\log\frac{\sigma(u+u_0+v)}{\sigma(u+u_0)}=v\,\zeta(u+u_0)-\frac{v^2}{2}\wp(u+u_0)+O(v^3)$, and $v/\sigma(v)=1+O(v^6)$ by Lemma~\ref{lem:cm-lattice}(a). Hence the coefficient of $v$ in $\sdTh$ is $\frac12\bigl(\zeta(u+u_0)-\zeta(u_0)\bigr)^2-\frac12\wp(u+u_0)$. Since $\wp(u_0)=0$ (Lemma~\ref{lem:cm-lattice}(c)), we have $\zeta(u+u_0)-\zeta(u_0)=-\wp(u_0)u+O(u^2)=O(u^2)$, and we get $d_1=-\frac12\wp'(u_0)$.

\emph{Step 2: the diagonal as nonholomorphic derivatives.} Take $(r,s)=(-1,1)$ in Lemma~\ref{lem:translate}, so that $u_{-1,1}(\rho)=u_0$. Lemma~\ref{lem:sigma-theta} gives $\frac{\sigma(u+v+u_0)}{\sigma(u+u_0)\sigma(v)}=\sdK(u+u_0,v;\rho)\,e^{\eta_1v(u+u_0)}$ and $\zeta(u_0)=\eta_1u_0+\frac{\vartheta'}{\vartheta}(u_0,\rho)$. Hence
\[
  \sdTh(u,v)=\sdG(u,v;\rho)\,e^{\eta_1uv}\,e^{-v\sdE^{(-1,1)}(\rho)}=\sdG(u,v;\rho)\,e^{\eta_1uv}
\]
by Lemma~\ref{lem:weight-one}(d). The term $\frac1ve^{\eta_1uv}$ does not contribute to the diagonal. By Lemma~\ref{lem:translate}(b), which applies since $u_0\notin\cO$, and $\eta_1=\pi/\tau_2$ (Lemma~\ref{lem:cm-lattice}(b)),
\begin{equation}\label{s04:eq:step2}
  d_n=\sum_{i=0}^n\frac{(\pi/\tau_2)^{n-i}}{(n-i)!}\,\frac{(2\pi i)^{2i}}{(i!)^2}\,\sdD^i\sdE^{(-1,1)}(\rho)
  =\frac{(2\pi i)^{2n}}{(n!)^2}\,\bigl(\delta^n\sdE^{(-1,1)}\bigr)(\rho),
\end{equation}
by Lemma~\ref{lem:delta-n}(a), because $(2\pi i)^2\bigl(-\frac{1}{4\pi\tau_2}\bigr)=\frac{\pi}{\tau_2}$.

\emph{Step 3: a modular substitution.} For $\gamma=\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)$ and $(r,s)=(0,1)$ we have $(r',s')=(-1,1)$ in Lemma~\ref{lem:weight-one}(b), so $\sdE^{(-1,1)}=\sdE^{(0,1)}|_1\gamma$. By Lemma~\ref{lem:delta-n}(b),
\[
  \bigl(\delta^n\sdE^{(-1,1)}\bigr)(\rho)=(1-\rho)^{-1-2n}\bigl(\delta^n\sdE^{(0,1)}\bigr)(\tau'),\qquad
  \tau':=\gamma\rho=\frac{\rho}{1-\rho}=\frac{\rho-1}{3},\quad \sdIm\tau'=\frac{1}{2\sqrt3}.
\]

\emph{Step 4: Laguerre form.} Let $Q=Q(m,l)$ be as in Section~\ref{s04:sec:O}. By Lemma~\ref{lem:weight-one}(c) and Lemma~\ref{lem:delta-n}(c), applied termwise (the series $\theta_Q$ converges locally uniformly together with all its derivatives), with $4\pi\sdIm\tau'=\frac{2\pi}{\sqrt3}$ and $e^{2\pi iQ\tau'}=(-1)^Qe^{-\pi Q/\sqrt3}$, we get
\[
  \bigl(\delta^n\sdE^{(0,1)}\bigr)(\tau')=\frac{\pi}{\sqrt3}\Bigl(-\frac{\sqrt3}{2\pi}\Bigr)^nn!\,\sdS_n,\qquad
  \sdS_n:=\sum_{(m,l)\in\Z^2}(-1)^Q\,\sdLag{n}\Bigl(\frac{2\pi Q}{\sqrt3}\Bigr)e^{-\pi Q/\sqrt3}.
\]

\emph{Step 5: the diagonal as a lattice sum.} Since $(2\pi i)^2\bigl(-\frac{\sqrt3}{2\pi}\bigr)=2\sqrt3\,\pi$ and $(1-\rho)^2=-3\rho$, Steps~2--4 give
\begin{equation}\label{s04:eq:dn}
  d_n=\frac{\pi}{\sqrt3}\,\frac{1}{1-\rho}\Bigl(-\frac{2\pi}{\sqrt3}\Bigr)^n\rho^{2n}\,\frac{\sdS_n}{n!}.
\end{equation}

\emph{Step 6: the same lattice sum from $\sigma$.} We apply Lemma~\ref{lem:factorization} with $\tau=\rho$. As $-\bar\rho=1+\rho$, \ref{s04:T4} gives $\vartheta(u_2,\rho)=e^{-\pi i/4}\vartheta(u_2,-\bar\rho)$. With Lemma~\ref{lem:sigma-theta} and $\eta_1=\pi/\tau_2$ we obtain
\[
  \sigma(u_1)\,\sigma(u_2)=C_\vartheta\,e^{-\pi u_1u_2/\tau_2}\sum_{(m,l)\in\Z^2}(-1)^{m+l+ml}\,e^{-\pi|\lambda|^2/(2\tau_2)}\,e^{-\pi(\bar\lambda u_1+\lambda u_2)/\tau_2},
\]
with $C_\vartheta:=-e^{-\pi i/4}(2\tau_2)^{-1/2}\vartheta'(0,\rho)^{-2}\ne0$. The series converges locally uniformly on $\C^2$, and termwise
\[
  \coef{u_1^nu_2^n}\,e^{-\pi u_1u_2/\tau_2-\pi(\bar\lambda u_1+\lambda u_2)/\tau_2}=\frac{(-\pi/\tau_2)^n}{n!}\,\sdLag{n}\Bigl(\frac{\pi|\lambda|^2}{\tau_2}\Bigr).
\]
At $\tau=\rho$ we have $|\lambda|^2=|m\rho-l|^2=Q(m,l)$, $\pi/\tau_2=2\pi/\sqrt3$ and $(-1)^{m+l+ml}=(-1)^Q$. Therefore
\begin{equation}\label{s04:eq:an2}
  \bigl(\sigc{n}^{\cO}\bigr)^2=\coef{u_1^nu_2^n}\,\sigma(u_1)\sigma(u_2)=C_\vartheta\Bigl(-\frac{2\pi}{\sqrt3}\Bigr)^n\frac{\sdS_n}{n!}.
\end{equation}

\emph{Step 7: comparison.} The expressions~\eqref{s04:eq:dn} and~\eqref{s04:eq:an2} contain the same lattice sum $\sdS_n$, and $C_\vartheta\ne0$. Hence $d_n=C'_\vartheta\rho^{2n}(\sigc{n}^{\cO})^2$ for all $n\ge0$, also when $\sdS_n=0$, where $C'_\vartheta:=\pi/(\sqrt3(1-\rho)C_\vartheta)$. For $n=1$, $\sigc{1}^{\cO}=1$ (by~\ref{s04:W1}) and Step~1 give $C'_\vartheta\rho^2=-\frac12\wp'(u_0)$. Thus $d_n=-\frac12\wp'(u_0)\rho^{2(n-1)}(\sigc{n}^{\cO})^2$. If $\sigc{n}^{\cO}\ne0$, then $n\equiv1\pmod6$ by Lemma~\ref{lem:cm-lattice}(a), and $\rho^{2(n-1)}=1$. Therefore
\begin{equation}\label{s04:eq:diagO}
  d_n=-\tfrac12\,\wp_\cO'(u_0)\,\bigl(\sigc{n}^{\cO}\bigr)^2\qquad(n\ge0).
\end{equation}

\emph{Step 8: passage to $\Lat$ and to all zeros of $\wp_\Lat$.} Let $\vz\in\C$ with $\wp_\Lat(\vz)=0$, and $\yz=\wp_\Lat'(\vz)$. By Lemma~\ref{lem:cm-lattice}(d) and~\ref{s04:W3} with $c=\OmL$, $\vz\in\pm\OmL u_0+\Lat$. For $\vz=\OmL u_0$, \ref{s04:W3} gives $\Thz(\OmL u,\OmL v)=\OmL^{-1}\sdTh(u,v)$, hence $\coef{z^nw^n}\Thz=\OmL^{-2n-1}d_n$; moreover $\sigc{n}=\OmL^{1-n}\sigc{n}^{\cO}$ and $\yz=\OmL^{-3}\wp_\cO'(u_0)$. Inserting this into~\eqref{s04:eq:diagO} gives $\coef{z^nw^n}\Thz=-\frac{\yz}{2}\sigc{n}^2$. For $-\vz$: as $\sigma_\Lat$ and $\zeta_\Lat$ are odd, $\Thv{-\vz}(z,w)=-\Thz(-z,-w)$; so the diagonal coefficients change sign, and so does $\yz$. For $\vz+\omega$ with $\omega\in\Lat$: by~\ref{s04:W1}, $\frac{\sigma_\Lat(z+w+\vz+\omega)}{\sigma_\Lat(z+\vz+\omega)}=e^{\eta_\Lat(\omega)w}\frac{\sigma_\Lat(z+w+\vz)}{\sigma_\Lat(z+\vz)}$, and this factor cancels against $e^{-w\zeta_\Lat(\vz+\omega)}=e^{-w\zeta_\Lat(\vz)-w\eta_\Lat(\omega)}$; so $\Thz$ and $\yz$ depend only on $\vz\bmod\Lat$. This proves Theorem~\ref{thm:D} in $\C$.

\emph{The identity in $\Q[Y]/(Y^2+\frac12)$.} By Lemma~\ref{lem:theta-taylor}(c), which does not depend on the present section, and in the notation of that lemma, $\coef{z^jw^b}\Thz=\mathcal{C}_{jb}\bigl(P_0(0,\yz),P_1(0,\yz),\dots\bigr)$ for every $\vz$ with $\wp_\Lat(\vz)=0$ and $\yz=\wp_\Lat'(\vz)$, with polynomials $\mathcal{C}_{jb}$ over $\Q$ that do not depend on $\vz$. Now let $\yz$ be the class of $Y$ in the field $\Q[Y]/(Y^2+\frac12)$, and put $c_{nn}:=\mathcal{C}_{nn}\bigl(P_0(0,\yz),P_1(0,\yz),\dots\bigr)$ in this field; this is the left-hand side of~\eqref{eq:diag} in the sense of Theorem~\ref{thm:D}. Since $\wp_\Lat'(\OmL u_0)^2=-\frac12$ (Section~\ref{sec:normalizations}), there is a field homomorphism $\Q[Y]/(Y^2+\frac12)\to\C$ with $\yz\mapsto\wp_\Lat'(\OmL u_0)$; it is injective, maps $c_{nn}$ to $\coef{z^nw^n}\Thv{\OmL u_0}$ and fixes $\sigc{n}\in\Q$. By the complex case it maps $c_{nn}+\frac{\yz}{2}\sigc{n}^2$ to $0$; hence $c_{nn}=-\frac{\yz}{2}\sigc{n}^2$ in $\Q[Y]/(Y^2+\frac12)$.
\end{proof}

\begin{remark}\label{s04:rem:use}
In Section~\ref{sec:bridge}, Theorem~\ref{thm:D} is used at a point $\vz$ with $\wp(\vz)=0$; there, for $n\le p-2$, both sides lie in the subring $\Zpl[\yz]$ of $\Q(\yz)$ (Lemmas~\ref{lem:theta-taylor}(d) and~\ref{lem:integrality}(b)), and the identity is reduced modulo a prime above $p$ and combined with Theorem~\ref{thm:K}, which gives Theorem~\ref{thm:starstar}.
\end{remark}

\subsection{Further remarks}\label{s04:sec:remarks}

\begin{remark}[A second proof]\label{rem:second-proof}
Theorem~\ref{thm:D} has a second proof, which is neither used nor reproduced in this paper. It combines the heat equation (Lemma~\ref{lem:translate} with $(r,s)=(1,2)$) and the expansion of a form of weight one in the disk coordinate around $\rho$ \cite[Prop.~1]{RVZ95} with the theta series $\theta_Q$, Mehler's formula \cite[(18.18.28)]{DLMF} and two one-dimensional Poisson summations. Its full text is part of the archive accompanying this paper (see the section ``\ref{sec:data}''); for its status we refer to the section ``\ref{sec:status}''.
\end{remark}

\begin{remark}[$L$-value form]\label{rem:Lvalue-form}
Theorem~\ref{thm:D} can be written in terms of central values of Hecke $L$-functions. We sketch this; it is not used in this paper, and for its status we refer to the section ``\ref{sec:status}''. Let $A_\Lat:=\sqrt3\,\OmL^2/(2\pi)$ be the area of $\C/\Lat$ divided by $\pi$, let $\vz:=\OmL u_0$, and let $e^*_{a,b}(z_0):=e^*_{a,b}(z_0,0;\Lat)$ be the Eisenstein--Kronecker numbers of $\Lat$ \cite[Def.~1.5]{BK10}. By Lemma~\ref{lem:cm-lattice}(b), (c) we have $\zeta_\cO(u_0)=\eta_1\bar u_0$, hence $\zeta(\vz)=\overline{\vz}/A_\Lat$ by~\ref{s04:W3}; moreover $e_2^*(\Lat):=\lim_{s\to0+}\sum_{\omega\in\Lat\smallsetminus\{0\}}\omega^{-2}\lvert\omega\rvert^{-2s}$ vanishes, since the substitution $\omega\mapsto\rho\omega$ multiplies this sum by $\rho^{-2}\ne1$. With these two facts, \cite[Thm.~1.17]{BK10} gives
\[
  n!\,A_\Lat^n\,\coef{z^nw^n}\Thz=e^*_{n,n+1}(\vz)\qquad(n\ge0).
\]
Let $\psi$ be the Hecke character of $\Kf$ with $\psi((\alpha))=\alpha$ for $\alpha\in\cO$, $\alpha\equiv1\pmod3$, and let $L(\psi^k,s):=\sum_{\mathfrak a}\psi(\mathfrak a)^kN\mathfrak a^{-s}$, summed over the nonzero ideals $\mathfrak a\subseteq\cO$ prime to $3$ and continued analytically. We have $\vz+\Lat=\OmL(1-\bar\rho)^{-1}(1+\sqmt\,\cO)$; every ideal prime to $3$ has exactly three generators $\alpha\equiv1\pmod{\sqmt}$, and for $n\equiv1\pmod 3$ they contribute the same term $\OmL^{-1}(1-\rho)^{-n}(1-\bar\rho)^{n+1}\,\bar\alpha^{2n+1}/N\alpha^{n+1}$, where $(1-\rho)^{-n}(1-\bar\rho)^{n+1}=\sqmt$ for $n\equiv1\pmod 6$, as $1-\rho=\sqrt3\,e^{-\pi i/6}$. Grouping accordingly the terms of the series defining $e^*_{n,n+1}(\vz)$, i.e., of the sum over $\omega\in\Lat$ of $\overline{(\vz+\omega)}^{\,n}(\vz+\omega)^{-n-1}$ (regularized as in \cite{BK10}), and using that complex conjugation permutes the ideals prime to $3$ and preserves the condition $\alpha\equiv1\pmod 3$ on generators, one obtains $e^*_{n,n+1}(\vz)=3\sqmt\,\OmL^{-1}L(\psi^{2n+1},n+1)$ for $n\equiv1\pmod 6$. With Theorem~\ref{thm:D} and $\yz=\wp'(\OmL u_0)=-i/\sqrt2$ (Lemma~\ref{lem:torsion-point}(iii), as $\OmL u_0\equiv-\OmL/\sqmt\pmod\Lat$) this becomes
\begin{equation}\label{s04:eq:Lvalue}
  L(\psi^{2n+1},n+1)=\frac{n!\,A_\Lat^n\,\OmL}{6\sqrt6}\,\sigc{n}^2\qquad(n\equiv1\pmod 6).
\end{equation}
For $n=1$ the right-hand side is $A_\Lat\OmL/(6\sqrt6)=0.7599657\ldots$; a numerical comparison with the central value of the newform of weight $4$ and level $9$ agrees to $60$ digits.
\end{remark}

For the Hecke character of the curve $x^3+y^3=1$, Rodriguez Villegas and Zagier write normalized central values $L^{\mathrm{RVZ}}_k$ of the $L$-functions of its powers as squares of the values at $0$ of three sequences of recursively defined polynomials; the second formula of \cite[Thm.~3]{RVZ95} is $L^{\mathrm{RVZ}}_{6m+2}=b^{\mathrm{RVZ}}_{3m}(0)^2$, with $b^{\mathrm{RVZ}}_k$ the polynomials of the second sequence. It is stated there without proof; the authors indicate that it can be obtained by the methods of \cite{RVZ93}. Here $L^{\mathrm{RVZ}}_k=3\nu\bigl(\frac{2\pi}{3\sqrt3\,\Omega_{\mathrm{RVZ}}^2}\bigr)^{k-1}\frac{(k-1)!}{\Omega_{\mathrm{RVZ}}}\,L(\psi^{2k-1},k)$, with $\nu=2$ for $k\equiv2\pmod6$ and $\nu=1$ otherwise, $\Omega_{\mathrm{RVZ}}=\Gamma(\frac13)^3/(2\pi\sqrt3)$, and $\psi$ the character of Remark~\ref{rem:Lvalue-form} \cite[\S\S2, 3]{RVZ95}. Since $\OmL=2^{1/6}\sqrt3\,\Omega_{\mathrm{RVZ}}$, \eqref{s04:eq:Lvalue} with $n=6m+1$ reads $L^{\mathrm{RVZ}}_{6m+2}=4^m\Bn{m}^2$, with $\Bn{m}=(6m+1)!\,\sigc{6m+1}$ as in~\eqref{eq:Bn-def} (not the numbers called $B_n$ in \cite{RVZ95}). Thus Theorem~\ref{thm:D} is closely related to the second formula of \cite[Thm.~3]{RVZ95}; passing from one to the other requires the conversion of Remark~\ref{rem:Lvalue-form} and the identity of Observation~\ref{obs:rvz}, which we know only numerically. Theorem~\ref{thm:D} itself involves no $L$-values: it is an identity in $\Q(\yz)$ between Taylor coefficients of one explicit function.

\begin{observation}\label{obs:rvz}
By exact computation, $b^{\mathrm{RVZ}}_{3m}(0)=(-2)^m\,\Bn{m}$ for $0\le m\le1\,000$; for $m\le4$ this also agrees with the table in \cite{RVZ95}. We have no proof of this identity for general $m$.
\end{observation}


\section{The bridge between characteristic \texorpdfstring{$0$}{0} and characteristic \texorpdfstring{$p$}{p}}\label{sec:bridge}

In this section we pass from the identity in characteristic~$p$ of Proposition~\ref{prop:K-charp} to Taylor coefficients in characteristic~$0$ and prove Theorems~\ref{thm:K} and~\ref{thm:starstar}. The link is Lemma~\ref{lem:theta-taylor}: at a point $\vz$ with $\wp(\vz)=0$, the Taylor coefficients of $\Thz$ in the relevant range are $p$-integral, and their reductions are obtained from the first layer of Section~\ref{sec:charp} by the substitution $\rho_0=0$, $\pi_i=(\partial^ix)(0,\red{\yz})$. This gives Theorem~\ref{thm:K}. Lemma~\ref{lem:R0} expresses the even Taylor coefficients of $\RO(z)=\zeta(z+\vz)-\zeta(\vz)=\coef{w^0}\Thz$ through those of $1/\wp$; with it we obtain the diagonal form of Theorem~\ref{thm:K}, Corollary~\ref{cor:F3}, and the diagonal identity of Theorem~\ref{thm:D} then gives Theorem~\ref{thm:starstar}. Notation is that of Sections~\ref{sec:normalizations} and~\ref{sec:charp}, and congruences modulo~$p$ are meant in the sense of Convention~\ref{conv:divisibility}. The index ranges used in Sections~\ref{sec:normalizations}--\ref{sec:bridge}, with the statements that permit them, are collected in Table~\ref{sB:tab:ranges}, and the boundary cases in Appendix~\ref{sB:sec:ranges}. For the status of verification we refer to the section ``\ref{sec:status}''.

\subsection{Taylor coefficients of the shifted Kronecker theta function}

Parts (a)--(c) of the next lemma do not involve a prime. For part~(d), let $p\equiv2\pmod 3$ be a prime, $p\ge5$, and let $\mathcal Z=\Zpl[\rho_0,\pi_0,\pi_1,\dots]$, the polynomials $\Pi_k(z)\in\mathcal Z[z]$ ($1\le k\le p-1$), the truncated exponential $\mathrm e$ and the elements $\Phi_{jb}\in\mathcal Z$ ($0\le j\le p-1$, $0\le b\le p-2$) be as in Section~\ref{sec:charp}, before Lemma~\ref{lem:first-layer}; the reductions $\red{\Phi}_{jb}$ form the first layer.

\begin{lemma}[Taylor coefficients of $\Thz$; integrality and reduction]\label{lem:theta-taylor}
Let $\vz\in\C$ with $\wp(\vz)=0$ and $\yz:=\wp'(\vz)$, so that $\yz^2=-\frac12$. For $i\ge0$ let $P_i:=\partial^ix\in\Z[x,y]$, computed in the polynomial ring $\Z[x,y]$ with the derivation $\partial x=y$, $\partial y=6x^2$ \textup{(}without using the equation of $\Ecm$\textup{)}, and let $\pi^{(0)}_i:=P_i(0,\yz)\in\Z[\yz]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\wp^{(i)}(\vz)=\pi^{(0)}_i$ for all $i\ge0$.
\item Near $(z,w)=(0,0)$, $w\ne0$,
\[
\Thz(z,w)=\frac{1}{\sigma(w)}\exp\Bigl(\sum_{k\ge1}\frac{w^k}{k!}\,\RO^{(k-1)}(z)\Bigr),
\qquad
\RO(z):=\zeta(z+\vz)-\zeta(\vz)=\sum_{n\ge1}\frac{-\pi^{(0)}_{n-1}}{n!}\,z^n .
\]
\item For all $j\ge0$ and $b\ge-1$ there is a polynomial $\mathcal C_{jb}\in\Q[\pi_0,\pi_1,\dots]$, independent of $\vz$, such that $c_{jb}:=\coef{z^jw^b}\Thz=\mathcal C_{jb}(\pi^{(0)}_0,\pi^{(0)}_1,\dots)$ \textup{(}the two indices distinguish $c_{jb}$ from the coefficients $\wpc{k}$ of $\wp$\textup{)}. In particular, $c_{jb}$ depends only on $\yz$.
\item Let $p\equiv2\pmod 3$ be a prime, $p\ge5$. For $0\le j\le p-1$ and $0\le b\le p-2$,
\[
c_{jb}=\Phi_{jb}\big|_{\rho_0=0,\ \pi_i=\pi^{(0)}_i}\in\Zpl[\yz].
\]
Let $\pfrak$ be a prime ideal of $\Zpl[\yz]$ containing $p$, with residue field $\Fpfrak$, let $\red{\yz}$ be the residue class of $\yz$, and $\red{\vz}:=(0,\red{\yz})\in\Ered(\Fpfrak)$. Then the residue class of $\pi^{(0)}_i$ is $(\partial^ix)(\red{\vz})$ for all $i\ge0$, and
\[
\red{c}_{jb}=\red{\Phi}_{jb}\big|_{\rho_0=0,\ \pi_i=(\partial^ix)(\red{\vz})}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $h\in\Z[x,y]$, the derivative of $h(\wp(v),\wp'(v))$ with respect to $v$ is $(\partial h)(\wp(v),\wp'(v))$, by the chain rule and $\wp''=6\wp^2$ on $\C\setminus\Lat$ (Lemma~\ref{lem:formal}(d), which rests on the differential equation of~$\wp$ \cite[\S20$\cdot$22]{WW}), as in the proof of Lemma~\ref{lem:hasse}(f). By induction, $\wp^{(i)}(v)=P_i(\wp(v),\wp'(v))$ for $v\notin\Lat$; take $v=\vz$.

(b) As $\vz\notin\Lat$, $\sigma(z+\vz)\ne0$ for small $|z|$, and the Taylor expansion of a local branch of $\log\sigma$ gives $\log\sigma(z+\vz+w)-\log\sigma(z+\vz)=\sum_{k\ge1}\frac{w^k}{k!}\,\frac{d^k}{dz^k}\log\sigma(z+\vz)$ for small $|z|$ and $|w|$. Since $(\log\sigma)'=\sigma'/\sigma=\zeta$ and $\zeta'=-\wp$ on $\C\setminus\Lat$ \cite[\S\S20$\cdot$4, 20$\cdot$42]{WW}, the term $k=1$ is $w\zeta(z+\vz)$, which together with the factor $e^{-w\zeta(\vz)}$ in \eqref{eq:theta-def} gives $w\RO(z)$, and the terms $k\ge2$ are $\frac{w^k}{k!}\zeta^{(k-1)}(z+\vz)=\frac{w^k}{k!}\RO^{(k-1)}(z)$. Finally $\RO(0)=0$ and $\RO^{(n)}(0)=\zeta^{(n)}(\vz)=-\wp^{(n-1)}(\vz)=-\pi^{(0)}_{n-1}$ for $n\ge1$, by (a).

(c) Near $w=0$ we have $1/\sigma(w)=\sum_{m\ge0}\sinv{m}w^{m-1}$, by the definition of the $\sinv{m}$ and Lemma~\ref{lem:formal}(d). By (b), for $i\ge0$, $k\ge1$ and $(i,k)\ne(0,1)$,
\begin{equation}\label{s05:eq:Rk}
\coef{z^i}\frac{\RO^{(k-1)}(z)}{k!}=\frac{(i+k-1)!}{i!\,k!}\,\coef{z^{i+k-1}}\RO=-\frac{\pi^{(0)}_{i+k-2}}{i!\,k!},
\end{equation}
while $\coef{z^0}\RO=0$. For indeterminates $\pi_0,\pi_1,\dots$, $j\ge0$ and $b\ge-1$ put
\[
\mathcal C_{jb}:=\coef{z^jw^b}\,\Bigl(\sum_{m\ge0}\sinv{m}w^{m-1}\Bigr)\exp\Bigl(-\sum_{(i,k)}\frac{\pi_{i+k-2}}{i!\,k!}\,z^iw^k\Bigr)\in\Q[\pi_0,\pi_1,\dots],
\]
where $(i,k)$ runs over the pairs with $i\ge0$, $k\ge1$ and $(i,k)\ne(0,1)$; as every term of the exponent has $z$-degree at least~$0$ and $w$-degree at least~$1$, only finitely many terms contribute to this coefficient. By (b) and \eqref{s05:eq:Rk}, $c_{jb}=\mathcal C_{jb}(\pi^{(0)}_0,\pi^{(0)}_1,\dots)$. The polynomial $\mathcal C_{jb}$ is built from the rational numbers $\sinv{m}$ and from factorials only, so it does not depend on $\vz$. Since $\pi^{(0)}_i=P_i(0,\yz)$, $c_{jb}$ depends only on $\yz$.

(d) Write $X:=\sum_{k\ge1}w^k\RO^{(k-1)}(z)/k!$, so that $\Thz=\bigl(\sum_m\sinv{m}w^{m-1}\bigr)\exp X$. Every monomial of $X^m$ has $w$-degree at least $m$, and the first factor starts with $w^{-1}$. Hence for $b\le p-2$ the coefficient of $w^b$ involves only the powers $X^m$ with $m\le b+1\le p-1$, the terms of $X$ with $k\le p-1$ and the $\sinv{m}$ with $m\le p-1$; for $j\le p-1$ the coefficient of $z^j$ involves only the $z$-degrees $\le p-1$ of these terms. So $\exp$ may be replaced by $\mathrm e$, and by \eqref{s05:eq:Rk} and the definition of $\Pi_k$ the part of $\RO^{(k-1)}(z)/k!$ of $z$-degree $\le p-1$ is $\Pi_k(z)$ at $\rho_0=0$, $\pi_i=\pi^{(0)}_i$; the value $\rho_0=0$ accounts for $\coef{z^0}\RO=0$. This gives the formula for $c_{jb}$, and $c_{jb}\in\Zpl[\yz]$ because $\Phi_{jb}$ has coefficients in $\Zpl$ and $\pi^{(0)}_i\in\Z[\yz]$. The derivation of $\Z[x,y]$ induces the derivation $\partial$ of $A$ and of $R=A/pA$, so the image of $P_i$ in $R$ is $\partial^ix$. As $\red{\yz}^{\,2}=-\frac12$, the point $\red{\vz}$ lies on $\Ered$, and the residue class of $\pi^{(0)}_i=P_i(0,\yz)$ is $(\partial^ix)(\red{\vz})$. Reducing the formula for $c_{jb}$ modulo $\pfrak$ gives the last assertion.
\end{proof}

\begin{remark}\label{s05:rem:bridge}
The proof uses the numbers $\pi^{(0)}_i=\wp^{(i)}(\vz)\in\Z[\yz]$ and the factors $1/(i!\,k!)$ with $i,k\le p-1$, which are $p$-integral, not the coefficients $\coef{z^n}\RO=-\pi^{(0)}_{n-1}/n!$, which need not be $p$-integral: $\pi^{(0)}_{p-1}$ reduces to $(\partial^{p-1}x)(\red{\vz})=\bet\ne0$ (Lemma~\ref{lem:xi}(a), Proposition~\ref{prop:beta}), so $\coef{z^p}\RO$ does not lie in the localization of $\Zpl[\yz]$ at $\pfrak$. For $i\ge p$, $\pi^{(0)}_i$ reduces to $0$, since $\partial^px=0$ in $R$.
\end{remark}

\begin{lemma}\label{lem:R0}
In the notation of Lemma~\ref{lem:theta-taylor}, for $z$ near~$0$,
\[
\RO(z)=\frac14\int_0^z\finv(t)^2\,dt-\frac{\yz}{2}\,\finv(z).
\]
In particular, $\coef{z^M}\RO=-\frac{\yz}{2}\fc{M}$ for every even $M\ge0$, and $\coef{w^0}\Thz=\RO$.
\end{lemma}

\begin{proof}
We use the addition theorem $\zeta(z+v)-\zeta(z)-\zeta(v)=\frac12\,\frac{\wp'(z)-\wp'(v)}{\wp(z)-\wp(v)}$ \cite[\S20$\cdot$53, Example~2]{WW}. It is an exercise there; it follows by differentiating the identity $\wp(z)-\wp(v)=-\sigma(z+v)\sigma(z-v)/(\sigma(z)^2\sigma(v)^2)$ of Example~1 there logarithmically with respect to $z$ and to $v$ and adding. Example~1 is an exercise as well; it follows from the main text of \cite[\S20$\cdot$53]{WW}: for $v\notin\Lat$, the elliptic function $z\mapsto\wp(z)-\wp(v)$ has, modulo~$\Lat$, the zeros $\pm v$ (counted with multiplicity) and a double pole at~$0$, so it is a constant multiple of $\sigma(z+v)\sigma(z-v)/\sigma(z)^2$, and the constant is $-\sigma(v)^{-2}$ because $(\wp(z)-\wp(v))\,\sigma(z)^2\to1$ as $z\to0$ and $\sigma$ is odd. With $v=\vz$ and $\wp(\vz)=0$ it gives $\RO=G-\frac{\yz}{2}\finv$ with $G:=\zeta+\wp'/(2\wp)$. The function $G$ is odd and holomorphic at $0$, since the principal parts $z^{-1}$ of $\zeta$ and $-z^{-1}$ of $\wp'/(2\wp)$ cancel; hence $G(0)=0$. By Lemma~\ref{lem:formal}(a),
\[
G'=-\wp+\frac{\wp''\wp-\wp'^2}{2\wp^2}=-\wp+\frac{6\wp^3-4\wp^3+\frac12}{2\wp^2}=\frac{1}{4\wp^2}=\frac{\finv^2}{4},
\]
which proves the formula for $\RO$ near~$0$. As $\finv$ is even, $\int_0^z\finv^2$ is odd, and the second statement follows. Finally, $w/\sigma(w)=1+O(w^6)$ by Lemma~\ref{lem:formal}(b), so Lemma~\ref{lem:theta-taylor}(b) gives $\coef{w^0}\Thz=\coef{w^1}\bigl(\frac{w}{\sigma(w)}\exp(w\RO(z)+O(w^2))\bigr)=\RO(z)$.
\end{proof}

\subsection{From characteristic \texorpdfstring{$p$}{p} to characteristic \texorpdfstring{$0$}{0}}

Let $p$, $\vz$, $\yz$, $\pfrak$ and $\Fpfrak$ be as in Lemma~\ref{lem:theta-taylor}, and $\Frob(t)=t^p$ on $\Fpfrak$. In \eqref{eq:K} we have $\zeta(z+\vz)-\zeta(\vz)=\RO(z)$ and $\coef{z^jw^b}\Thz=c_{jb}$; so Theorem~\ref{thm:K} asserts that, for $0\le j,b\le p-2$ and $M:=pj+p-1-b$, the numbers $\coef{z^M}\RO$ and $c_{jb}$ lie in $\Zpl[\yz]$ and $\overline{\coef{z^M}\RO}=b!\,(-\bet)^{-b}\,\Frob(\red{c}_{jb})$ in $\Fpfrak$.

\begin{proof}[Proof of Theorem~\ref{thm:K}]
We fix an embedding $\Fpfrak\subset\Fpbar$; $\Frob$ is compatible with it. We apply Proposition~\ref{prop:K-charp} at the point $v=\red{\vz}=(0,\red{\yz})\ne O$, where $\Xi(\red{\vz})=0$ by Lemma~\ref{lem:xi}(c). On its right-hand side, $\red{\Phi}_{jb}$ has coefficients in $\Fp$, and $(\partial^ix)(\Fr(\red{\vz}))=(\partial^ix)(\red{\vz})^p$ because $\partial^ix$ has coefficients in $\Fp$. Hence the right-hand side equals
\[
\frac{b!}{(-\bet)^b}\,\Frob\Bigl(\red{\Phi}_{jb}\big|_{\rho_0=0,\ \pi_i=(\partial^ix)(\red{\vz})}\Bigr)=\frac{b!}{(-\bet)^b}\,\Frob\bigl(\red{c}_{jb}\bigr)
\]
by Lemma~\ref{lem:theta-taylor}(d), which also gives $c_{jb}\in\Zpl[\yz]$. On the left-hand side, $\RO'(z)=-\wp(z+\vz)$, so $\coef{z^M}\RO=-\frac1M\coef{t^{M-1}}\wp(\vz+t)$, and $p\nmid M$ since $M\equiv p-1-b\not\equiv0\pmod p$. By Lemma~\ref{lem:theta-taylor}(a), $\coef{t^m}\wp(\vz+t)=\wp^{(m)}(\vz)/m!=(\partial^mx/m!)(0,\yz)$, as in the proof of Lemma~\ref{lem:hasse}(f), and $\partial^mx/m!\in A$ for $m\le p^2-4$ (Lemma~\ref{lem:divided-powers}(b)). For $m=M-1\le p^2-p-2\le p^2-5$ this coefficient therefore lies in $\Zpl[\yz]$. By Lemma~\ref{lem:hasse}(f), applied to the localization of $\Zpl[\yz]$ at $\pfrak$ (as $2\yz=\pm\sqrt{-2}$ and $2\in\Zpl^{\times}$, we have $\Zpl[\yz]=\Zpl[\sqrt{-2}]$, so this is the localization of the ring of integers $\Z[\sqrt{-2}]$ of $\Q(\sqrt{-2})$ at a prime ideal above $p$, with residue field $\Fpfrak$) and to the point $(\wp(\vz),\wp'(\vz))=(0,\yz)$, whose reduction is $\red{\vz}$, it reduces to $(\Hasse{M-1}x)(\red{\vz})$. Thus $\coef{z^M}\RO\in\Zpl[\yz]$, and its residue class $-(\Hasse{M-1}x)(\red{\vz})/M$ is the left-hand side of Proposition~\ref{prop:K-charp} at $v=\red{\vz}$. So the left-hand and right-hand sides of \eqref{eq:K} are those of the identity of Proposition~\ref{prop:K-charp} at $v=\red{\vz}$, and \eqref{eq:K} follows.
\end{proof}

On the diagonal $j=b$, Theorem~\ref{thm:K} takes the following form.

\begin{corollary}\label{cor:F3}
Let $p$, $\vz$, $\yz$ and $\pfrak$ be as in Lemma~\ref{lem:theta-taylor}. For $1\le n\le p-2$,
\[
\overline{\fc{(p-1)(n+1)}}=-\frac{2}{\red{\yz}}\cdot\frac{n!}{(-\bet)^{n}}\cdot\Frob\bigl(\red{c}_{nn}\bigr)\qquad\text{in }\Fpfrak .
\]
\end{corollary}

\begin{proof}
Take $j=b=n$ in Theorem~\ref{thm:K}. Then $M=(p-1)(n+1)$ is even, so $\coef{z^M}\RO=-\frac{\yz}{2}\fc{M}$ by Lemma~\ref{lem:R0}, and $\fc{M}\in\Zpl$ by Lemma~\ref{lem:integrality}(b), as $M\le(p-1)^2<p^2$. Finally, $\red{\yz}\ne0$ since $\red{\yz}^{\,2}=-\frac12$.
\end{proof}

\subsection{The congruence}

Corollary~\ref{cor:F3} and the diagonal identity of Theorem~\ref{thm:D} give Theorem~\ref{thm:starstar}.

\begin{proof}[Proof of Theorem~\ref{thm:starstar}]
Let $p\ge5$ be a prime with $p\equiv2\pmod 3$, let $2\le J\le p-1$, and let $\bet\in\Fp^{\times}$ be the constant of Proposition~\ref{prop:beta}. We prove \eqref{eq:starstar} and the vanishing for $J\not\equiv2\pmod 3$, and at the end \eqref{eq:J8}. Choose $\vz$ and $\pfrak$ as in Lemma~\ref{lem:theta-taylor} and put $n:=J-1$, so that $1\le n\le p-2$. By Theorem~\ref{thm:D} at the chosen point $\vz$, $c_{nn}=-\frac{\yz}{2}\sigc{n}^2$. Here $c_{nn}\in\Zpl[\yz]$ by Lemma~\ref{lem:theta-taylor}(d) and $\sigc{n}\in\Zpl$ by Lemma~\ref{lem:integrality}(b), so this identity holds in $\Zpl[\yz]\subset\C$ and may be reduced modulo $\pfrak$: $\red{c}_{nn}=-\frac{\red{\yz}}{2}\,\red{a}_n^{\,2}$ with $\red{a}_n\in\Fp$. Since $-\frac12=-2\cdot(\frac12)^2$, Euler's criterion gives $\red{\yz}^{\,p}=\red{\yz}\,(\red{\yz}^{\,2})^{(p-1)/2}=\red{\yz}\,(-\frac12)^{(p-1)/2}=\legendre{-2}{p}\red{\yz}$, so $\Frob(\red{c}_{nn})=-\legendre{-2}{p}\frac{\red{\yz}}{2}\,\red{a}_n^{\,2}$, and Corollary~\ref{cor:F3} gives, in $\Fp\subseteq\Fpfrak$,
\[
\overline{\fc{(p-1)J}}=\legendre{-2}{p}\,\frac{n!}{(-\bet)^{n}}\,\red{a}_n^{\,2}.
\]
If $J\equiv2\pmod 6$, then $n$ is odd and $(-\bet)^{-n}=-\bet^{-n}$, which gives the first case. If $J\equiv5\pmod 6$, then $n\equiv4\pmod 6$ and $\sigc{n}=0$ by Lemma~\ref{lem:formal}(b). If $J\not\equiv2\pmod 3$, then $(p-1)J\equiv4J\not\equiv2\pmod 6$ (as $p\equiv5\pmod 6$) and $J-1\not\equiv1\pmod 6$, so $\fc{(p-1)J}=\sigc{J-1}=0$ by Lemma~\ref{lem:formal}(b). Only $\Frob(\red{\yz})/\red{\yz}=\legendre{-2}{p}$ enters, so the result does not depend on the choice of $\vz$ and $\pfrak$ (there are two choices of $\pfrak$ if $\legendre{-2}{p}=1$).

Finally let $p\ge11$ and $J=8$, so that $J\le p-1$ and $J\equiv2\pmod 6$. By Lemma~\ref{lem:formal}(c), $7!\,\sigc{7}^2=\frac{1}{560}$, and $560=2^4\cdot5\cdot7$ is prime to $p$; so the first case of \eqref{eq:starstar} gives the first congruence in \eqref{eq:J8}. By Proposition~\ref{prop:beta}, $\bet\equiv-\binom{(p-1)/2}{(p+1)/6}(-\tfrac18)^{(p+1)/6}$, where the binomial coefficient is prime to $p$ as $\bet\ne0$. Hence $\bet^{7}\equiv-\binom{(p-1)/2}{(p+1)/6}^{7}(-\tfrac18)^{7(p+1)/6}$, and inserting this into the first congruence gives the second.
\end{proof}


\newcommand{\sfSgn}{\mathfrak{s}}   
\newcommand{\sfChi}{\chi_{p}}       
\newcommand{\sfEs}{E_{1}^{*}}       
\newcommand{\sfHon}{\mathfrak{g}}   
\newcommand{\sfHc}{\mathfrak{h}}    
\newcommand{\sfTc}{\mathcal{T}}     
\newcommand{\sfFE}{\mathfrak{F}}    
\newcommand{\sfRes}[3]{\Bigl(\frac{#1}{#2}\Bigr)_{\!#3}} 

\section{The \texorpdfstring{$L$}{L}-value side}\label{sec:lvalue}

Throughout this section $p\equiv23\pmod{36}$ is a prime. We express $\LamP$ through an elliptic Gauss sum $S$ over $\Ecm[p]$, by the method of Hecke and Kronecker in the normalization of \cite{GS81} (Proposition~\ref{prop:formula4}), and evaluate $S$ $p$-adically in a Honda coordinate (Proposition~\ref{prop:sextic}). The resulting congruence is closely related to the congruences of Rubin \cite[Thm.~4]{Rub83}; we have only sketched how it might follow from them (Remark~\ref{rem:rubin83}). Theorems~\ref{thm:starstar}, \ref{thm:K} and~\ref{thm:D} are not used in this section. Numerical checks of its main steps are listed in Appendix~\ref{sec:appendix}. How far the cited textbook statements have been checked is recorded in the section ``\ref{sec:status}''.

\subsection{Notation}\label{s06:sec:periods}

Let $q:=p^2$, $\rho:=e^{2\pi i/3}$, $\cO=\Z[\rho]$, $\sqmt:=1+2\rho$ and $\Kf=\Q(\sqmt)$; $\mu_n$ is the group of $n$-th roots of unity and $N$ the norm of $\Kf/\Q$. As $p\equiv23\pmod{36}$, we have $p\equiv3\pmod4$, so $\pst=-p$ and $\Ep\colon y^2=x^3-16p$; and $p\equiv5\pmod6$ is inert in $\Kf$, with $\cO/p\cong\Fq$. As in Section~\ref{sec:normalizations}, $\Ecm\colon y^2=4x^3-\frac12$, $\Lat=\OmL\cO$, $\OmN$ is the N\'eron period of $\Ep$, $\LamP$ is given by \eqref{eq:Lambda-def}, $\kidx=\kval$ and $\aidx=\aval=(p-1)\kidx$. Subscripts indicate the lattice ($\wp_{\cO}$, $\zeta_{\cO}$, $\wp_{\Lat}$), and $\eta_{\cO}(\gamma):=\zeta_{\cO}(z+\gamma)-\zeta_{\cO}(z)$ for $\gamma\in\cO$. We use the homogeneity relations $\wp_{c\Gamma}(cz)=c^{-2}\wp_{\Gamma}(z)$, $\wp'_{c\Gamma}(cz)=c^{-3}\wp'_{\Gamma}(z)$ and $g_k(c\Gamma)=c^{-2k}g_k(\Gamma)$ ($k=2,3$), which are immediate from the definitions as lattice sums.

\subsection{The Hecke character}\label{s06:sec:hecke}

For $\alpha\in\cO$ prime to $\sqmt$ let $\sfSgn(\alpha)\in\{\pm1\}$ with $\sfSgn(\alpha)\equiv\alpha\pmod{\sqmt}$ (note $\cO/\sqmt\cong\F_3$). For $\alpha$ prime to $p$ let $\sfChi(\alpha)\in\mu_6$ with $\sfChi(\alpha)\equiv\alpha^{(q-1)/6}\pmod p$; it exists and is unique, because $(\cO/p)^\times$ is cyclic of order $q-1$, $6\mid q-1$, and $\mu_6$ injects into $(\cO/p)^\times$ (Lemma~\ref{lem:arith-O}(i)). Both are multiplicative. Let $\fcond:=\sqmt\,p$ and $\varphi:=\sfSgn\,\sfChi^5$, and for $\alpha\in\cO$ prime to $\fcond$ put
\begin{equation}\label{s06:eq:Psi}
\Hchar((\alpha)):=\varphi(\alpha)\,\alpha .
\end{equation}

\begin{lemma}[Arithmetic of $\cO$]\label{lem:arith-O}
\textup{(i)} Reduction maps $\mu_6$ bijectively onto $(\cO/3)^\times$ and injectively into $(\cO/p)^\times$; $\sfSgn(u)=u^3$ for $u\in\mu_6$.
\textup{(ii)} $\frac{q-1}{6}\equiv4\pmod6$, so $\sfChi(u)=u^4$ for $u\in\mu_6$; $\sfChi$ maps $(\cO/p)^\times$ onto $\mu_6$, and $\sfChi(n)=1$ for $n\in\Z$ with $p\nmid n$.
\textup{(iii)} $\varphi(u)=u^{-1}$ for $u\in\mu_6$.
\textup{(iv)} $\sfChi(\sqmt)=1$, and $\sfSgn(-1)=\sfSgn(2)=\sfSgn(p)=-1$.
\end{lemma}

\begin{lemma}\label{lem:traces}
If $\pi\in\cO$ and $N\pi=\ell$ is a prime $\ne3$, then the six associates $u\pi$, $u\in\mu_6$, have pairwise distinct traces.
\end{lemma}

\smallskip\noindent\emph{Cited results.} A prime element $\pi$ of $\cO$ is \emph{primary} if $\pi\equiv2\pmod3$; by Lemma~\ref{lem:arith-O}(i), every prime element of norm $\ne3$ has exactly one primary associate, and rational primes $\ell\equiv2\pmod3$ are primary. For a prime element $\pi$ with $6\mid N\pi-1$ and $\alpha$ prime to $\pi$, the symbol $\sfRes{\alpha}{\pi}{6}\in\mu_6$ is defined by $\sfRes{\alpha}{\pi}{6}\equiv\alpha^{(N\pi-1)/6}\pmod\pi$, and $\sfRes{\alpha}{\pi}{3}:=\sfRes{\alpha}{\pi}{6}^2$, $\sfRes{\alpha}{\pi}{2}:=\sfRes{\alpha}{\pi}{6}^3$.
\begin{itemize}[leftmargin=2.8em,nosep]
\item[(DE)] (Deuring) If $E'/\Q$ has complex multiplication by $\cO$, there is a Hecke character $\psi_{E'}$ of $\Kf$ with $L(E'/\Q,s)=L(\psi_{E'},s)$ \cite[II.10.5(b)]{ATAEC} (see also \cite[\S6, p.~207]{Shi71}), where $L(\psi_{E'},s)$ is the product of $(1-\psi_{E'}(\mathfrak q)N\mathfrak q^{-s})^{-1}$ over the prime ideals $\mathfrak q$ prime to the conductor \cite[Ch.~II, \S10]{ATAEC}. If $E'$ has good reduction at $\mathfrak q$, then $\psi_{E'}(\mathfrak q)\in\cO$ generates $\mathfrak q$ \cite[Thm.~II.9.1, Prop.~II.10.4, Cor.~II.10.4.1]{ATAEC}.
\item[(PC)] Let $D\in\Z\setminus\{0\}$, let $\ell\equiv1\pmod3$ be a prime with $\ell\nmid6D$, and let $\pi$ be primary with $N\pi=\ell$. Then $y^2=x^3+D$ has exactly $\ell+1+\sfRes{4D}{\pi}{6}^{-1}\pi+\sfRes{4D}{\pi}{6}\,\bar\pi$ projective points over $\F_\ell$ \cite[Ch.~18, \S3, Thm.~4]{IR} (the inverse of $\sfRes{4D}{\pi}{6}\in\mu_6$ is its complex conjugate).
\item[(CR)] (Cubic reciprocity) If $\pi_1,\pi_2$ are primary prime elements with $N\pi_1\ne N\pi_2$ and $6\mid N\pi_i-1$ for $i=1,2$, then $\sfRes{\pi_1}{\pi_2}{3}=\sfRes{\pi_2}{\pi_1}{3}$ \cite[Ch.~9, \S3, Thm.~1]{IR}.
\item[(QR)] (Quadratic reciprocity) $\legendre{\pst}{\ell}=\legendre{\ell}{p}$ for odd primes $\ell\ne p$.
\end{itemize}

\begin{lemma}[Characters of $y^2=x^3+D$]\label{lem:deuring-chars}
For $D\in\Z\setminus\{0\}$ let $\psi_D$ be the character attached by \textup{(DE)} to $E_D\colon y^2=x^3+D$.
\textup{(a)} If $\pi$ is primary and $N\pi=\ell$ is a prime with $\ell\equiv1\pmod3$ and $\ell\nmid6D$, then $\psi_D((\pi))=-\sfRes{4D}{\pi}{6}^{-1}\pi$. If $\ell\equiv2\pmod3$ is a prime with $\ell\nmid6D$, then $\psi_D((\ell))=-\ell$.
\textup{(b)} $\psi_{16}((\alpha))=u_\alpha^{-1}\alpha$ for $\alpha\in\cO$ prime to $6$, where $u_\alpha\in\mu_6$ and $u_\alpha\equiv\alpha\pmod3$.
\textup{(c)} $\psi_{16\pst}(\mathfrak a)=\psi_{16}(\mathfrak a)\,\sfChi(\psi_{16}(\mathfrak a))^5$ for every ideal $\mathfrak a$ prime to $6p$.
\end{lemma}

\begin{lemma}[The Hecke character $\Hchar$]\label{lem:hecke-char}
\textup{(i)} $\Hchar$ is well defined on the ideals prime to $\fcond$, and it is a Hecke character \textup{(}Gr\"ossencharacter\textup{)} modulo $\fcond$ of infinity type $\alpha\mapsto\alpha$, i.e., $\Hchar((\alpha))=\alpha$ for $\alpha\equiv1\ \mathrm{mod}^\times\fcond$.
\textup{(ii)} The conductor of $\Hchar$ is exactly $\fcond=\sqmt\,p$.
\textup{(iii)} $\Hchar(\mathfrak a)=\psi_{16\pst}(\mathfrak a)$ for every ideal $\mathfrak a$ prime to $6p$.
\textup{(iv)} $L(\Ep,s)=L(\Hchar,s):=\sum_{(\mathfrak a,\fcond)=1}\Hchar(\mathfrak a)N\mathfrak a^{-s}$ for $\operatorname{Re}s>\frac32$. Thus $\aE{n}=\sum_{N\mathfrak a=n,\,(\mathfrak a,\fcond)=1}\Hchar(\mathfrak a)\in\Z$ for $n\ge1$, and $L(\overline{\Hchar},s)=L(\Hchar,s)$.
\end{lemma}

Lemmas~\ref{lem:arith-O}--\ref{lem:hecke-char} are proved in Appendix~\ref{sec:proofs-B}; Lemmas~\ref{lem:deuring-chars}(a) and~\ref{lem:hecke-char}(iv) by comparing Euler factors, the latter with the minimal model of Lemma~\ref{lem:periods}(iii) at $2$, $3$ and~$p$.

\subsection{An elliptic Gauss sum and the central value}\label{s06:sec:complex}

For $z\in\C\setminus\cO$ and $\operatorname{Re}s>\frac32$ let $H_1(z,s):=\sum_{\gamma\in\cO}(\bar z+\bar\gamma)\,|z+\gamma|^{-2s}$; this is the function $H_1(z,0,s,\cO)$ of \cite[(1.0)]{GS81}. By \cite[Thm.~(1.1)(i)]{GS81}, $\Gamma(s)H_1(z,s)$ extends to an entire function of $s$; let $\sfEs(z):=H_1(z,1)$ be the value of the continuation.

\begin{lemma}[The Kronecker function of $\cO$]\label{lem:kronecker}
\textup{(i)} $\sfEs(z)=\zeta_{\cO}(z)-\frac{2\pi}{\sqrt3}\,\bar z$.
\textup{(ii)} $\sfEs$ is $\cO$-periodic and odd, and $\sfEs(\rho z)=\rho^{-1}\sfEs(z)$.
\textup{(iii)} Let $2v\notin\cO$. For $z\notin\pm v+\cO$ we have $\wp_{\cO}(z)\ne\wp_{\cO}(v)$ and
\[\sfEs(z+v)-\sfEs(z-v)=2\sfEs(v)-\frac{\wp'_{\cO}(v)}{\wp_{\cO}(z)-\wp_{\cO}(v)},\]
where the fraction is read as $0$ for $z\in\cO$.
\end{lemma}

\begin{proof}
(i) By \cite[Prop.~(1.5)]{GS81}, $\sfEs(z)=\zeta_{\cO}(z)-z\,s_2(\cO)-\bar z/A(\cO)$, where $A(\cO)=\frac{\sqrt3}{2\pi}$ is the area of $\C/\cO$ divided by $\pi$, and $s_2(\cO)$ is the limit for $s\to0^+$ of $\sum'_{\gamma\in\cO}\gamma^{-2}|\gamma|^{-2s}$. For $\operatorname{Re}s>0$, as $\gamma\mapsto\rho\gamma$ is a bijection of $\cO\setminus\{0\}$ preserving $|\gamma|$, this sum equals $\rho^{-2}$ times itself; as $\rho^{-2}\ne1$, it vanishes, and $s_2(\cO)=0$. (ii) By Lemma~\ref{lem:cm-lattice}(b), $\eta_{\cO}(1)=\frac{2\pi}{\sqrt3}$ and $\eta_{\cO}(\rho)=\bar\rho\,\eta_{\cO}(1)$, so the additive maps $\eta_{\cO}$ and $\gamma\mapsto\frac{2\pi}{\sqrt3}\bar\gamma$ agree on $\cO$. Now use (i), the oddness of $\zeta_{\cO}$, $\zeta_{\cO}(\rho z)=\rho^{-1}\zeta_{\cO}(z)$ (Lemma~\ref{lem:cm-lattice}(a)) and $\bar\rho=\rho^{-1}$. (iii) Modulo $\cO$, the function $\wp_{\cO}-\wp_{\cO}(v)$ has only the double pole at $0$, hence exactly two zeros counted with multiplicity; these are $\pm v$, which are distinct modulo $\cO$ as $2v\notin\cO$; hence both are simple, and $\wp'_{\cO}(v)\ne0$. So $G(z):=\zeta_{\cO}(z+v)-\zeta_{\cO}(z-v)-2\zeta_{\cO}(v)+\wp'_{\cO}(v)/(\wp_{\cO}(z)-\wp_{\cO}(v))$ is $\cO$-periodic, with possible poles only at $\pm v$ and $0$ modulo $\cO$. The residues cancel at $v$ ($-1$ and $+1$) and at $-v$ ($+1$ and $-1$), and $G$ is holomorphic at $0$; so $G$ is constant, equal to $G(0)=0$. By (i), the terms in $\bar z$ and $\bar v$ cancel in $\sfEs(z+v)-\sfEs(z-v)-2\sfEs(v)$.
\end{proof}

\begin{proposition}[Hecke--Kronecker]\label{prop:hecke-kronecker}
\[L(\Ep,1)=\frac{1}{6\fcond}\sum_{c\in(\cO/\fcond)^\times}\overline{\varphi}(c)\,\sfEs(c/\fcond).\]
\end{proposition}

\begin{proof}
For $\operatorname{Re}s>\frac32$, each ideal prime to $\fcond$ has six generators, so $L(\overline{\Hchar},s)=\frac16\sum_\alpha\overline{\varphi}(\alpha)\,\bar\alpha\,|\alpha|^{-2s}$, the sum over all $\alpha\in\cO$ prime to $\fcond$. Writing $\alpha=c+\fcond\gamma$ with $c$ in a set of representatives of $(\cO/\fcond)^\times$ and $\gamma\in\cO$, we obtain $L(\overline{\Hchar},s)=\frac16\bar\fcond|\fcond|^{-2s}\sum_c\overline{\varphi}(c)H_1(c/\fcond,s)$. The right-hand side is entire in $s$ (as $1/\Gamma$ is entire), so it continues $L(\Ep,s)=L(\overline{\Hchar},s)$ (Lemma~\ref{lem:hecke-char}(iv)); at $s=1$, $\bar\fcond|\fcond|^{-2}=1/\fcond$ and $H_1(z,1)=\sfEs(z)$.
\end{proof}

\begin{lemma}\label{lem:crt}
Let $e_1:=-1$ and $e_2:=-\frac{p+1}{3}\sqmt$. Then $pe_1+\sqmt\,e_2=1$, and $c\mapsto(u,s)$, where $u\in\{\pm1\}$, $u\equiv ce_1\pmod{\sqmt}$ and $s\equiv ce_2\pmod p$, is a bijection $(\cO/\fcond)^\times\to\{\pm1\}\times(\cO/p)^\times$ \textup{(}here and in the sums below, $s$ denotes an element of $(\cO/p)^\times$, not the complex variable of $H_1(z,s)$\textup{)} with $c/\fcond\equiv u/\sqmt+s/p\pmod\cO$ and $\overline{\varphi}(c)=-u\,\sfChi(s)$.
\end{lemma}

\begin{proof}
We have $\sqmt\,e_2=p+1$ and $c/\fcond=ce_1/\sqmt+ce_2/p$; as $e_1$, $e_2$ are units modulo $\sqmt$ resp.\ $p$, the map is bijective by the Chinese remainder theorem. Moreover, with the sign character $\sfSgn$ of Section~\ref{s06:sec:hecke}, $\overline{\varphi}=\sfSgn\sfChi^{-5}=\sfSgn\sfChi$, $u=\sfSgn(-c)=-\sfSgn(c)$, and $\sfChi(s)=\sfChi(c)\sfChi(-\frac{p+1}{3})\sfChi(\sqmt)=\sfChi(c)$ by Lemma~\ref{lem:arith-O}(ii), (iv).
\end{proof}

\begin{lemma}[A $\sqmt$-torsion point]\label{lem:torsion-point}
Let $v_1:=1/\sqmt$. \textup{(i)} $\rho v_1\equiv v_1\pmod\cO$, $2v_1\notin\cO$, $3v_1\in\cO$, and $v_1\equiv-u_0\pmod\cO$ with $u_0=\frac{1-\rho}{3}$ as in Lemma~\ref{lem:cm-lattice}. \textup{(ii)} $\wp_{\cO}(v_1)=0=\sfEs(v_1)$; thus $\OmL v_1$ is one of the points $\vz$ of Section~\ref{sec:normalizations}. \textup{(iii)} $\wp'_{\cO}(v_1)^2=-g_3(\cO)$, and $Y_0:=\wp'_{\Lat}(\OmL v_1)$ satisfies $Y_0^2=-\frac12$; in fact $Y_0=+i/\sqrt2$. \textup{(iv)} $\sfEs(z+v_1)-\sfEs(z-v_1)=-\wp'_{\cO}(v_1)/\wp_{\cO}(z)$ for $z\notin\pm v_1+\cO$, where the right-hand side is read as $0$ for $z\in\cO$.
\end{lemma}

\begin{proof}
(i) $\rho v_1-v_1=(\rho-1)/\sqmt=-\rho^2$, and $u_0+v_1=-\rho$. (ii) By (i) and Lemma~\ref{lem:cm-lattice}(a), the value $\wp_{\cO}(v_1)$ equals $\wp_{\cO}(\rho v_1)=\rho^{-2}\wp_{\cO}(v_1)$ and hence vanishes; in the same way, $\sfEs(v_1)=\rho^{-1}\sfEs(v_1)$ by Lemma~\ref{lem:kronecker}(ii). Moreover, $\wp_{\Lat}(\OmL v_1)=\OmL^{-2}\wp_{\cO}(v_1)$. (iii) As $g_2(\cO)=0$ (Lemma~\ref{lem:periods}(i)), $\wp'_{\cO}(v_1)^2=-g_3(\cO)$; and $Y_0=\OmL^{-3}\wp'_{\cO}(v_1)$, $\OmL^6=2g_3(\cO)$. For the sign: $h(t):=\wp_{\cO}(-it)$ is real for $0<t\le1/\sqrt3$ (as $\bar\cO=\cO$ and $\wp_{\cO}$ is even) and has no poles or critical points there (these would require $-2it\in\cO\cap i\R=\sqmt\,\Z$). Since $h(t)\to-\infty$ for $t\to0$ and $h(1/\sqrt3)=\wp_{\cO}(v_1)=0$, $h$ is increasing, so $h'(1/\sqrt3)=-i\wp'_{\cO}(v_1)>0$ and $Y_0\in i\R_{>0}$. (iv) This is Lemma~\ref{lem:kronecker}(iii) for $v=v_1$, with (ii).
\end{proof}

Each $\alpha\in\cO$ acts on $\Ecm$ by an endomorphism $[\alpha]$ defined over $\Kf$, with $[\rho](x,y)=(\rho x,y)$; on $\C/\Lat$ it is $z\mapsto\alpha z$, as $\wp_{\Lat}(\rho z)=\rho\wp_{\Lat}(z)$ and $\wp'_{\Lat}(\rho z)=\wp'_{\Lat}(z)$. For $s\in(\cO/p)^\times$ with lift $\tilde s\in\cO$ let $P_s\in\Ecm[p]$ be the point with parameter $\OmL\tilde s/p$, so that $x(P_s)=\wp_{\Lat}(\OmL\tilde s/p)$; then $s\mapsto P_s$ extends to an isomorphism $\cO/p\to\Ecm[p]$ of $\cO$-modules. As $3v_1\in\cO$ and $p\nmid3\tilde s$, we have $\tilde s/p\notin\pm v_1+\cO$, so $x(P_s)=\OmL^{-2}\wp_{\cO}(\tilde s/p)\ne0$ by Lemmas~\ref{lem:kronecker}(iii) and~\ref{lem:torsion-point}(ii). With the sextic character $\sfChi$ of Section~\ref{s06:sec:hecke}, put
\begin{equation}\label{eq:gauss-sum}
S:=\sum_{s\in(\cO/p)^\times}\frac{\sfChi(s)}{x(P_s)} .
\end{equation}

\begin{proposition}\label{prop:formula2}
\[L(\Ep,1)=\frac{\OmL\,Y_0}{6\sqmt\,p}\,S=\frac{\OmL}{6\sqrt6\,p}\,S.\]
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:hecke-kronecker}, Lemma~\ref{lem:crt} and Lemma~\ref{lem:torsion-point}(iv),
\[L(\Ep,1)=\frac{1}{6\fcond}\sum_{s}\sfChi(s)\sum_{u=\pm1}(-u)\,\sfEs\Bigl(uv_1+\frac{\tilde s}{p}\Bigr)=\frac{\wp'_{\cO}(v_1)}{6\fcond}\sum_{s}\frac{\sfChi(s)}{\wp_{\cO}(\tilde s/p)};\]
insert $\wp_{\cO}(\tilde s/p)=\OmL^2x(P_s)$, $\wp'_{\cO}(v_1)=\OmL^3Y_0$, $\fcond=\sqmt\,p$ and $Y_0/\sqmt=1/\sqrt6$.
\end{proof}

\begin{proposition}\label{prop:formula4}
$S=12\sqrt3\cdot2^{1/3}\cdot p^{5/6}\cdot\LamP$. Moreover $S\in\Qbar\cap\R$, $\LamP\in\Qbar$, and
\begin{equation}\label{eq:S6}
S^6=2^{14}\,3^9\,p^5\,\LamP^6 .
\end{equation}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:formula2} and Lemma~\ref{lem:periods}(iii), $S=\frac{6\sqrt6\,p}{\OmL}\cdot2\cdot2^{-1/6}p^{-1/6}\OmL\cdot\LamP$, and $(12\sqrt3\cdot2^{1/3})^6=2^{14}3^9$. The sum $S$ is algebraic, as torsion points of $\Ecm$ have algebraic coordinates, and it is real, since $L(\Ep,s)$ has real coefficients, so that its continuation is real on the real axis, and $\OmL,\OmN>0$. For \eqref{eq:S6} only $Y_0^2=-\frac12$ is needed.
\end{proof}

\subsection{The \texorpdfstring{$p$}{p}-adic evaluation}\label{s06:sec:padic}

Lemmas~\ref{lem:formal-group}--\ref{lem:p-torsion} and Proposition~\ref{prop:resolvent} below hold, with the same proofs, for every prime $p\equiv2\pmod3$, $p\ge5$ (then $p$ is inert in $\Kf$ and $\cO/p\cong\Fq$); in this subsection, the congruence $p\equiv23\pmod{36}$ is used only from Proposition~\ref{prop:sextic} on.

Fix an embedding $\iotap\colon\Qbar\hookrightarrow\Cp$; $v_p$ is the valuation of $\Cp$ with $v_p(p)=1$, and $\mathfrak m:=\{v_p>0\}$. Let $\mathcal{W}$ be the ring of integers of $\Qp(\iotap\rho)$, the unramified quadratic extension of $\Qp$, with residue field $\Fq$. For $s\in\cO/p$ with lift $\tilde s$, let $\hat s\in\mu_{q-1}\cup\{0\}$ be the Teichm\"uller representative of $\iotap(\tilde s)\bmod p$; $s\mapsto\hat s$ maps $(\cO/p)^\times$ bijectively onto $\mu_{q-1}$. Algebraic points of $\Ecm$ are viewed in $\Ecm(\Cp)$ via $\iotap$.

\emph{The formal group.} In the model $y_W^2=x^3-\frac18$ of $\Ecm$ ($y_W=y/2$), whose discriminant $-\frac{27}{4}$ is a unit at $p$ (so it has good reduction at $p$), put $t:=-x/y_W=-2x/y$ and $w_W:=-1/y_W$. Then $w_W=t^3\mathcal Y(\nu)$ with $\nu:=-t^6/8$ and $\mathcal Y=1+\nu\mathcal Y^3$, so that $\mathcal Y=\sum_{k\ge0}\frac{1}{2k+1}\binom{3k}{k}\nu^k\in\Z[[\nu]]$ (Lagrange inversion); moreover $1/x=t^2\mathcal Y(\nu)$, and $dx/y=\omega(t)\,dt$ with $\omega=\mathcal Y/(3-2\mathcal Y)\in\Z[\frac12][[t]]$. The formal group law $F_t$ of $\Ecm$ in the parameter $t$ has coefficients in $\Z[\frac12]$ and the logarithm $\ell_t(t):=\int_0^t\omega$ \cite[Prop.~IV.1.1 and Ch.~IV, \S\S1, 4, 5]{AEC}. With $F$ and the inverse series $s(z)$ of Lemma~\ref{lem:s-coordinate}, written $s_{\Q}(z)$ here as in Section~\ref{sec:charp} to separate it from the elements $s\in\cO/p$, we have $x=s_{\Q}(z)^{-2}$ and $dz=F(s_{\Q}(z))\,ds_{\Q}(z)$; hence $y=-2s_{\Q}(z)^{-3}F(s_{\Q}(z))^{-1}$, $t=s_{\Q}(z)F(s_{\Q}(z))$ and $dx/y=dz$, so $\ell_t(t)=z$ and $1/x=\sum_m\fc{m}\,\ell_t(t)^m$ in $\Q[[t]]$. An endomorphism $e$ of a formal group with logarithm $\lambda$ over a field of characteristic $0$ satisfies $\lambda\circ e=e'(0)\lambda$ (compare the coefficients of $z_1z_2^{n-1}$ in the additivity of $\lambda\circ e\circ\lambda^{-1}$); so $e$ is determined by $e'(0)$.

For a finite extension $M\subset\Cp$ of $\Qp$ with maximal ideal $\mathfrak m_M$, reduction $\Ecm(M)\to\Ered(k_M)$ is a homomorphism whose kernel $E_1(M)$ consists of $O$ and the points with $v_p(x)<0$, and $P\mapsto t(P)$ is an isomorphism of $E_1(M)$ onto $\mathfrak m_M$ with the group law $F_t$, with inverse $t\mapsto(t/w_W(t),-1/w_W(t))$ in the coordinates $(x,y_W)$ \cite[Prop.~VII.2.1, VII.2.2]{AEC}. Power series with integral coefficients and without constant term converge at points of $\mathfrak m_M$ (see \cite[p.~383]{LT65}), and evaluation respects sums and products. It also respects composition, by truncation: replacing the series $\mathcal A$, $\mathcal B$ by their parts of degree $<n$ changes both $(\mathcal A\circ\mathcal B)(\xi)$ and $\mathcal A(\mathcal B(\xi))$ only by elements of valuation at least $n\min_iv_p(\xi_i)$, and for polynomials the two agree. Let $E_1:=\bigcup_ME_1(M)$.

\begin{lemma}\label{lem:formal-group}
\textup{(a)} $\#\Ered(\Fp)=p+1$, the $p$-th power Frobenius $\Fr$ of $\Ered$ satisfies $\Fr^2=[-p]$, and $\Ered[p](\Fpbar)=\{O\}$. \textup{(b)} $[-p]_{F_t}(t)\equiv t^q\pmod p$. \textup{(c)} $\ell_t(t)+p^{-1}\ell_t(t^q)\in\Zpl[[t]]$.
\end{lemma}

\begin{proof}
(a) As $x\mapsto x^3-\frac18$ is bijective on $\Fp$, $\#\Ered(\Fp)=1+\sum_{c\in\Fp}\#\{y_W:y_W^2=c\}=p+1$; so the trace of Frobenius is $0$, and $\Fr^2+p=0$ \cite[Thm.~V.2.3.1]{AEC}. As $\Fr$ is bijective on $\Ered(\Fpbar)$, so is $[-p]$. (b) As $F_t$ has coefficients in $\Z[\frac12]\subset\Zpl$, its reduction $\bar F_t$ is the formal group law of $\Ered$ in the parameter $t$, and $[-p]_{F_t}\bmod p=[-p]_{\bar F_t}$. Let $Q:=(t/w_W(t),-1/w_W(t))$, read modulo $p$, be the generic point of $\Ered$ over $\Fp((t))$; then $t([-p]Q)=[-p]_{\bar F_t}(t)$. By (a), $[-p]Q=\Fr^2(Q)$, and as the coordinates of $Q$ have coefficients in $\Fp$, $\Fr^2(Q)$ arises from $Q$ by substituting $t^q$ for $t$; so $[-p]_{\bar F_t}(t)=t^q$. (c) We have $\ell_t\circ[-p]_{F_t}=-p\,\ell_t$, and $[-p]_{F_t}(t)=t^q+pr(t)$ with $r\in\Zpl[[t]]$ by (b). By Taylor's formula,
\[\ell_t(t^q+pr)-\ell_t(t^q)=\sum_{k\ge1}\frac{p^k}{k}\,r^k\,\frac{\omega^{(k-1)}}{(k-1)!}(t^q),\]
where $\omega^{(k-1)}/(k-1)!$ has integral coefficients and $v_p(p^k/k)\ge1$. So $-p\,\ell_t(t)-\ell_t(t^q)\in p\Zpl[[t]]$.
\end{proof}

\emph{Honda coordinate.} Let $\sfHon(T):=\sum_{k\ge0}T^{q^k}/(-p)^k$. Then $\sfHon(T)+p^{-1}\sfHon(T^q)=T$, and $\sfHon(\zeta T)=\zeta\sfHon(T)$ for $\zeta\in\mu_{q-1}$.

\begin{lemma}[Functional equation lemma]\label{s06:lem:fel}
Let $\sfFE$ be the set of $\lambda\in \mathcal{W}[\frac1p][[T]]$ with $\lambda(0)=0$ and $\lambda(T)+p^{-1}\lambda(T^q)\in \mathcal{W}[[T]]$. Then $\sfFE$ is a $\mathcal{W}$-module, $\sfHon\circ\theta\in\sfFE$ for $\theta\in T\mathcal{W}[[T]]$, and $\sfHon^{-1}\circ\lambda\in \mathcal{W}[[T]]$ for $\lambda\in\sfFE$.
\end{lemma}

This is a case of Hazewinkel's functional equation lemma \cite[pp.~74--75]{Haz79}, with $B=\mathcal W$, $\mathfrak a=p\mathcal W$, $\sigma=\mathrm{id}$, $q=p^2$, $s_1=-\frac1p$ and $s_i=0$ for $i\ge2$ in the notation there (its condition (2.2) holds, as $b^q\equiv b\pmod p$ for $b\in\mathcal W$): there, (2.7) gives the second assertion, (2.6) the third, without condition on the linear term of $\lambda$, and (2.8) is the congruence used in the first step of our proof, which is given in Appendix~\ref{sec:proofs-B}. For $\lambda$ with linear term in $\mathcal{W}^\times$ see also \cite[pp.~220--222, Lemmas~2.3, 2.4]{Hon70}.

\begin{lemma}[Honda coordinate]\label{lem:honda}
\textup{(a)} $\sfHc:=\sfHon^{-1}\circ\ell_t$ lies in $\Zpl[[t]]$, $\sfHc(t)=t+O(t^2)$, and $\sfHc^{-1}\in\Zpl[[T]]$.
\textup{(b)} $G(T_1,T_2):=\sfHc\bigl(F_t(\sfHc^{-1}(T_1),\sfHc^{-1}(T_2))\bigr)$ is a formal group law over $\Zpl$ with logarithm $\sfHon$.
\textup{(c)} For $c\in \mathcal{W}$, $[c]_G:=\sfHon^{-1}\circ(c\,\sfHon)\in \mathcal{W}[[T]]$ is an endomorphism of $G$; $c\mapsto[c]_G$ is a ring homomorphism, and $[\zeta]_G(T)=\zeta T$ for $\zeta\in\mu_{q-1}$.
\textup{(d)} $[-p]_G=\sfHc\circ[-p]_{F_t}\circ\sfHc^{-1}\equiv T^q\pmod p$, and $[-p]_G(T)=-pT+\sum_{j\ge1}\gamma_jT^{1+j(q-1)}$ with $\gamma_j\in\Zpl$, $\gamma_1\equiv1$ and $\gamma_j\equiv0\pmod p$ for $j\ge2$.
\textup{(e)} For the power series $1/x=t^2\mathcal Y(\nu)$ we have $(1/x)\circ\sfHc^{-1}=\sum_{m\ge0}f'_mT^m$ with $f'_m\in\Zpl$, and $f'_m=\fc{m}$ for $m\le q$.
\end{lemma}

\begin{proof}
(a) $\ell_t\in\sfFE$ by Lemma~\ref{lem:formal-group}(c); apply Lemma~\ref{s06:lem:fel}. The coefficients of $\sfHc$ are rational, and $\ell_t$, $\sfHon$ have linear term $1$. (b) $\sfHon\circ G=\ell_t\circ F_t\circ(\sfHc^{-1}\times\sfHc^{-1})=\sfHon(T_1)+\sfHon(T_2)$. (c) $c\,\sfHon\in\sfFE$, so Lemma~\ref{s06:lem:fel} applies; the rest follows from $\sfHon\circ[c]_G=c\,\sfHon$ and $\sfHon(\zeta T)=\zeta\sfHon(T)$. (d) Both series are endomorphisms of $G$ with linear term $-p$, hence equal. Let $H:=\sfHc^{-1}(T)\in\Zpl[[T]]$ (by (a)). Then $[-p]_{F_t}(H)\equiv H^q\pmod p$ by Lemma~\ref{lem:formal-group}(b), and $H^q\equiv H(T^q)\pmod p$, as $c^q\equiv c\pmod p$ for $c\in\Zpl$; since $\sfHc$ has coefficients in $\Zpl$, we get $[-p]_G=\sfHc([-p]_{F_t}(H))\equiv\sfHc(H(T^q))=T^q\pmod p$. As $[-p]_G$ commutes with $[\zeta]_G$, only exponents $\equiv1\pmod{q-1}$ occur. From $\sfHon^{-1}(X)=X+p^{-1}X^q+O(X^{2q-1})$ we get $\gamma_1=1-p^{q-1}$; and $\gamma_j\in\Q\cap \mathcal{W}=\Zpl$. (e) $t^2\mathcal Y(\nu)$ has coefficients in $\Z[\frac12]$, and $\sfHc^{-1}$ is integral. As $\ell_t=\sfHon\circ\sfHc$, we get $(1/x)\circ\sfHc^{-1}=\sum_m\fc{m}\sfHon(T)^m$, where $\sfHon(T)^m=T^m+O(T^{m+q-1})$ and $\fc{0}=\fc{1}=0$ (Lemma~\ref{lem:formal}).
\end{proof}

For $P\in E_1$ let $\sfTc(P):=\sfHc(t(P))\in\mathfrak m$.

\begin{lemma}[$p$-torsion]\label{lem:p-torsion}
\textup{(a)} The $q-1$ points $P\ne O$ of $\Ecm[p](\Cp)$ lie in $E_1$. \textup{(b)} $\sfTc([\alpha]P)=[\iotap\alpha]_G(\sfTc(P))$ for $P\in E_1$ and $\alpha\in\cO$. \textup{(c)} $\sfTc([\tilde s]P)=\hat s\,\sfTc(P)$ for $P\in\Ecm[p]$ and $s\in\cO/p$. \textup{(d)} There is $\varpi\in p\Zp$ with $\sfTc(P)^{q-1}=\varpi$ for all $P\ne O$ in $\Ecm[p]$; writing $\varpi=p(1+\delta)$, we have $v_p(\delta)\ge1$.
\end{lemma}

\begin{proof}
(a) $P$ is defined over some $M$, and its reduction lies in $\Ered[p]=\{O\}$ (Lemma~\ref{lem:formal-group}(a)). (b) For $\alpha=m+n\rho$ ($m,n\in\Z$), the series $[\alpha]_{F_t}(t):=F_t\bigl([m]_{F_t}(t),[n]_{F_t}(\iotap(\rho)\,t)\bigr)\in \mathcal{W}[[t]]$ is, since $t([\rho]P)=\iotap(\rho)\,t(P)$, the expansion of $[\alpha]$: $t([\alpha]P)=[\alpha]_{F_t}(t(P))$ on $E_1$. As $\omega$ is a power series in $t^6$, we have $\ell_t(\iotap(\rho)\,t)=\iotap(\rho)\,\ell_t(t)$; since $\ell_t$ is a logarithm of $F_t$, it follows that $\ell_t\circ[\alpha]_{F_t}=m\,\ell_t+n\,\iotap(\rho)\,\ell_t=\iotap(\alpha)\,\ell_t$. As $\ell_t=\sfHon\circ\sfHc$, this gives $\sfHon\circ\sfHc\circ[\alpha]_{F_t}\circ\sfHc^{-1}=\iotap(\alpha)\,\sfHon$, i.e., $\sfHc\circ[\alpha]_{F_t}\circ\sfHc^{-1}=[\iotap\alpha]_G$. As evaluation respects composition, $\sfTc([\alpha]P)=\sfHc\bigl([\alpha]_{F_t}(t(P))\bigr)=[\iotap\alpha]_G(\sfTc(P))$. (c) Write $\iotap\tilde s=\hat s+p\varepsilon'$ with $\varepsilon'\in \mathcal{W}$. By Lemma~\ref{lem:honda}(c), $[\iotap\tilde s]_G=G\bigl([\hat s]_G,[\varepsilon']_G\circ[p]_G\bigr)$, and $[p]_G(\sfTc(P))=\sfTc([p]P)=0$ by (b); so (b), $[\hat s]_G(T)=\hat sT$ and $G(T,0)=T$ give the claim. (d) Let $P\ne O$ in $\Ecm[p]$. Then $\sfTc(P)\ne0$, as $t(P)\ne0$ and $\sfHc$ is invertible, and $[-p]_G(\sfTc(P))=\sfTc([-p]P)=0$ by (b). By Lemma~\ref{lem:honda}(d), $[-p]_G(T)=T\,\mathcal P(T^{q-1})$ with $\mathcal P(X):=-p+\sum_{j\ge1}\gamma_jX^j$, so $X_0:=\sfTc(P)^{q-1}$ satisfies $\mathcal P(X_0)=0$ and $v_p(X_0)>0$. If $v_p(X_0)<1$, the term $\gamma_1X_0$ would have smaller valuation than all other terms; so $v_p(X_0)\ge1$. On $\{X\in\Cp:v_p(X)\ge1\}$, the map $\Phi(X):=\gamma_1^{-1}\bigl(p-\sum_{j\ge2}\gamma_jX^j\bigr)$ satisfies $v_p(\Phi(X)-\Phi(X'))\ge v_p(X-X')+2$ and maps $p\Zp$ into itself; so its unique fixed point there lies in $p\Zp$, and $X_0=\Phi(X_0)$ is this fixed point. Hence $\varpi:=X_0\in p\Zp$ does not depend on $P$, and $\varpi\equiv p/\gamma_1\equiv p\pmod{p^2}$.
\end{proof}

\begin{proposition}[Resolvent]\label{prop:resolvent}
Let $P'\ne O$ in $\Ecm[p](\Cp)$, $\sfTc_1:=\sfTc(P')$, $r\in\Z$, and let $m\in\{0,\dots,q-2\}$ with $m\equiv-r\pmod{q-1}$. Then
\[\sum_{s\in(\cO/p)^\times}\frac{\hat s^{\,r}}{x([\tilde s]P')}=(q-1)\,\sfTc_1^{\,m}\,U_m,\qquad U_m:=\sum_{j\ge0}f'_{m+j(q-1)}\,\varpi^j\in\Zp,\]
and $U_m\equiv\fc{m}\pmod p$.
\end{proposition}

\begin{proof}
For $Q\in E_1$, $1/x(Q)=w_W(t(Q))/t(Q)=\sum_nf'_n\sfTc(Q)^n$ by Lemma~\ref{lem:honda}(e) and the compatibility with composition, the series converging absolutely; by Lemma~\ref{lem:p-torsion}(c), $1/x([\tilde s]P')=\sum_nf'_n\hat s^{\,n}\sfTc_1^{\,n}$. As $\hat s$ runs through $\mu_{q-1}$, $\sum_s\hat s^{\,r+n}$ equals $q-1$ if $n\equiv-r\pmod{q-1}$ and $0$ otherwise; so by Lemma~\ref{lem:p-torsion}(d) the sum is
\[(q-1)\sum_{j\ge0}f'_{m+j(q-1)}\,\sfTc_1^{\,m+j(q-1)}=(q-1)\,\sfTc_1^{\,m}\,U_m .\]
As $f'_n\in\Zpl$ and $\varpi\in p\Zp$, we get $U_m\in\Zp$ and $U_m\equiv f'_m=\fc{m}\pmod p$.
\end{proof}

\begin{proposition}\label{prop:sextic}
With $\delta$ as in Lemma~\ref{lem:p-torsion}(d) and $U_{\aidx}$ as in Proposition~\ref{prop:resolvent}, in $\Cp$
\begin{equation}\label{eq:sextic-exact}
(q-1)^6\,(1+\delta)^5\,U_{\aidx}^6=2^{14}\,3^9\,\iotap\bigl(\LamP\bigr)^6 .
\end{equation}
Consequently $\LamP^6\in\Q$, $v_p(\LamP^6)\ge0$, and $\fc{\aidx}^6\equiv2^{14}3^9\LamP^6\pmod p$ in $\Zpl$. If $p\mid\fc{\aidx}$, then $v_p(\LamP^6)\ge6$; if $\LamP=0$, then $p\mid\fc{\aidx}$.
\end{proposition}

Here $\fc{\aidx}\in\Zpl$ by Lemma~\ref{lem:integrality}(b), and divisibility by $p$ is meant as in Convention~\ref{conv:divisibility}.

\begin{proof}
The elements $\iotap(\sfChi(s))$ and $\hat s^{(q-1)/6}$ of $\mu_6\subset \mathcal{W}$ are congruent modulo $p$, hence equal, since $\mu_6$ injects into $(\mathcal{W}/p)^\times$ (differences of distinct sixth roots of unity have norm $1$, $3$ or $4$). As $P_s=[\tilde s]P_1$, $\iotap(P_s)=[\tilde s]P'$ with $P':=\iotap(P_1)$. Proposition~\ref{prop:resolvent} with $r=\frac{q-1}{6}$ and $m=\aidx=\frac56(q-1)$ gives $\iotap(S)=(q-1)\sfTc_1^{\,\aidx}U_{\aidx}$, and $\sfTc_1^{\,6\aidx}=\varpi^5=p^5(1+\delta)^5$. Hence $\iotap(S^6)=p^5(q-1)^6(1+\delta)^5U_{\aidx}^6$, and \eqref{eq:S6} gives \eqref{eq:sextic-exact}.

Every $\tau\in\Gal(\Qbar/\Kf)$ commutes with the endomorphisms $[\alpha]$, which are defined over $\Kf$; since $\Ecm[p]$ is free of rank one over $\cO/p$, $\tau$ acts on it by multiplication by some $u_\tau\in(\cO/p)^\times$. So $\tau(S)=\sum_s\sfChi(s)/x(P_{u_\tau s})=\sfChi(u_\tau)^{-1}S$, and $S^6\in\Kf$. As $\iotap(S^6)\in\Qp$ and $\iotap(\sqmt)\notin\Qp$ ($p$ is inert in $\Kf$), $S^6\in\Q$, and $\LamP^6\in\Q$ by \eqref{eq:S6}. Since $(q-1)^6(1+\delta)^5\equiv1\pmod p$, \eqref{eq:sextic-exact} gives $v_p(\LamP^6)=6v_p(U_{\aidx})\ge0$ and $2^{14}3^9\LamP^6\equiv U_{\aidx}^6\equiv\fc{\aidx}^6\pmod{\mathfrak m}$, i.e., modulo $p$ in $\Zpl$. If $p\mid\fc{\aidx}$, then $v_p(U_{\aidx})\ge1$; if $\LamP=0$, then $U_{\aidx}=0$, so $p\mid\fc{\aidx}$.
\end{proof}

\begin{remark}[Relation to Rubin's congruences]\label{rem:rubin83}
Proposition~\ref{prop:sextic} is closely related to the congruences of Rubin \cite[Thm.~4]{Rub83}. They concern elliptic curves with complex multiplication by the ring of integers of an imaginary quadratic field of class number one, at primes of good reduction not dividing the number of roots of unity, inert primes included, and their proof uses the mechanism of Section~\ref{s06:sec:padic}: a Lubin--Tate coordinate, eigenspaces of $\mu_{q-1}$ and evaluation at torsion points \cite[\S\S3--5]{Rub83}. For $\Kf$, $\mathfrak p=(p)$ and a tame character attached to $\Hchar$, a comparison of the weights $1$ and $\aidx+1$ in that theorem should relate $L(\Ep,1)/\OmN$ to $\fc{\aidx}$ modulo $\mathfrak p$, up to a $p$-adic unit that we have not computed. We have only sketched how Proposition~\ref{prop:sextic} might follow in this way; so we do not claim that it, with the index $\aidx$, the single Taylor coefficient $\fc{\aidx}$ of $1/\wp$, the constant $2^{14}3^9$ relative to the N\'eron period and the exact identity \eqref{eq:sextic-exact}, can be read off from \cite[Thm.~4]{Rub83}, nor that the two statements are equivalent. A further possibly related paper is \cite{Yag89}, which cites \cite{Rub83}; of it, only the first page, the list of references and the review in zbMATH were accessible to us. Judging from these, it concerns special values of partial $L$-functions of the Hecke character of an elliptic curve with complex multiplication and formal groups of height two, as they occur at primes of supersingular reduction; it may contain results close to Proposition~\ref{prop:sextic}.
\end{remark}


\newcommand{\sgTh}{\theta_{\Hchar}}   
\newcommand{\sgPhi}{\Phi_{\cO}}       

\section{Denominators, a size bound and the proof of Theorem~1}\label{sec:mainI}

Throughout this section $p\equiv23\pmod{36}$ is a prime, so that $\pst=-p$ and $p$ is inert in $\Kf$. We use the notation of Section~\ref{sec:lvalue}, in particular the Hecke character $\Hchar$ of conductor $\fcond=\sqmt\,p$ (Lemma~\ref{lem:hecke-char}), $\iotap$ and $v_p$, and the sum $S$ of the values $\chi_p(s)/x(P_s)$ over $s\in(\cO/p)^\times$ in \eqref{eq:gauss-sum}, which satisfies $S^6=2^{14}\,3^9\,p^5\,\LamP^6$ by \eqref{eq:S6}.

By Proposition~\ref{prop:sextic}, $\LamP^6\in\Q$ and $v_p(\iotap(\LamP))\ge0$; $\LamP=0$ implies $p\mid\fc{\aidx}$; and $p\mid\fc{\aidx}$ implies $v_p(\iotap(\LamP)^6)\ge6$. To show that $\LamP=0$ in the last case, we bound the denominator of $\LamP^6$ (Section~\ref{s07:sec:denominators}) and the size of $\LamP$ (Sections~\ref{s07:sec:modularity} and~\ref{s07:sec:size}); with Theorem~\ref{thm:starstar} for $J=\kidx$ this gives Theorem~\ref{thm:main1} (Section~\ref{s07:sec:proof}).

\subsection{A denominator bound}\label{s07:sec:denominators}
At each prime $\ell\ne p$, the denominator of $\LamP^6$ is controlled by the $x$-coordinates of the points of order~$p$.

\begin{lemma}\phantomsection\label{lem:denominators}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function $\tau(s):=\chi_p(s)/x(P_s)$ on $(\cO/p)^\times$ is constant on the orbits of $\mu_6$, and $\mu_6$ acts freely on $(\cO/p)^\times$. Hence $S=6S'$, where $S'$ is the sum of $\tau(s)$ over a set of representatives of these orbits.
\item Let $\ell\ne p$ be a prime, let $w$ be an extension of the $\ell$-adic valuation $v_\ell$ to $\Qbar$, and let $P\in\Ecm[p]$, $P\ne O$. Then $w(x(P))=0$ if $\ell\ge3$, and $w(x(P))=-\frac13$ if $\ell=2$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:proofs-B}.

\begin{proposition}\label{prop:denominator}
$\LamP^6\in\Q$ and $2^6\,3^3\,\LamP^6\in\Z$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:sextic}, $\LamP^6\in\Q$ and $v_p(\LamP^6)=v_p(\iotap(\LamP)^6)\ge0$. Let $\ell\ne p$ and $w$ be as in Lemma~\ref{lem:denominators}(b). Since the values $\chi_p(s)$ are roots of unity, Lemma~\ref{lem:denominators} gives $w(S)=w(6)+w(S')\ge w(6)-\max_sw(x(P_s))$, that is, $w(S)\ge0$, $1$, $\frac43$ for $\ell\ge5$, $\ell=3$, $\ell=2$, respectively. By \eqref{eq:S6}, $v_\ell(\LamP^6)=6w(S)-14w(2)-9w(3)$, which is $\ge0$, $-3$, $-6$ in these three cases.
\end{proof}

\subsection{The modularity of \texorpdfstring{$\Ep$}{E(p*)} at level \texorpdfstring{$9p^2$}{9p\textasciicircum 2}}\label{s07:sec:modularity}
Put $\NE:=9p^2$, so that $\sqrt{\NE}=3p$. For a cusp form $g(z)=\sum_{n\ge1}a(n,g)e^{2\pi inz}$ of weight $2$ on $\Gamma_0(N)$ let $(g|W_N)(z):=N^{-1}z^{-2}g(-1/(Nz))$ be its image under the Fricke involution, so that $W_N^2=1$ \cite[Ch.~II, \S2.4]{Cre97}. A \emph{newform} is a normalized ($a(1,g)=1$) Hecke eigenform in the new subspace \cite[Def.~1.21]{DDT}. We use the following results from the literature; $d_K=-3$ denotes the discriminant of $\Kf$.
\begin{itemize}[leftmargin=3.2em,labelsep=0.6em]
\item[(Sh)] \cite[Lemma~3; \S6 and Thm.~2]{Shi71}. Let $E'/\Q$ be an elliptic curve with $\End(E')\otimes\Q\cong\Kf$ (endomorphisms over $\C$). By Deuring, $L(E',s)=L(\lambda,s)$ for a primitive Hecke character $\lambda$ of $\Kf$ with conductor $\mathfrak c$, normalized by $\lambda((\alpha))=\alpha$ for $\alpha\equiv1\ \operatorname{mod}^{\times}\mathfrak c$. With $M:=|d_K|\,N\mathfrak c$ the series $\sum_{(\mathfrak a,\mathfrak c)=1}\lambda(\mathfrak a)e^{2\pi iN\mathfrak a\,z}$ lies in $S_2(\Gamma_0(M))$, and there is an elliptic curve $E^{\mathrm{Sh}}\subset J_0(M)$ defined over $\Q$ and isogenous over $\Q$ to $E'$.
\item[(NF)] \cite[Rem.~1.45 (p.~44), p.~45 (after Lemma~1.46), Prop.~1.49 (p.~46)]{DDT}. $J_0(M)$ is isogenous over $\Q$ to $\prod_{[g]}A_{[g]}^{d(M/N_g)}$, where $[g]$ runs over the Galois orbits of newforms $g$ of level $N_g\mid M$, $A_{[g]}:=A_g$ (which depends only on $[g]$), and $d(n)$ is the number of divisors of $n$. The abelian variety $A_g$ is simple over $\Q$ of dimension $[\Q(a(n,g):n\ge1):\Q]$; if $g$ has rational coefficients, it is an elliptic curve $E_g$. That the isogeny is defined over $\Q$ is how it is used in \cite[sketch of proof of Prop.~1.53]{DDT}; for $J_1(N)$ this is stated in \cite[Prop.~(2.3)]{Rib80}. The proof there, which uses degeneracy maps over $\Q$, optimal quotients and the decomposition of the cusp forms by newforms of levels $N'\mid N$, carries over to $J_0(N)$ when $\Gamma_1(N)$ and $J_1(N)$ are replaced by $\Gamma_0(N)$ and $J_0(N)$ and the corresponding decomposition of $S_2(\Gamma_0(N))$ (Atkin--Lehner theory, \cite[Thm.~1.22]{DDT}) is used.
\item[(Ca)] \cite[\S0.8, Cor., p.~411]{Car86}. If $g\in S_2(\Gamma_0(N))$ is a newform with rational coefficients and $E_g$ is the associated elliptic curve over $\Q$, then $L(E_g,s)=L(g,s)$, and $E_g$ has conductor $N$. Elliptic curves that are isogenous over $\Q$ have the same $L$-function \cite[p.~49]{DDT}.
\item[(Cr)] Let $g\in S_2(\Gamma_0(N))$ be a newform with rational coefficients. (i) $g|W_N=\varepsilon_Ng$ with $\varepsilon_N\in\{\pm1\}$, that is, $g(-1/(Nz))=\varepsilon_NNz^2g(z)$ \cite[Ch.~II, p.~29]{Cre97}, \cite[p.~34]{DDT}. (ii) $a(\ell^2,g)=a(\ell,g)^2-\ell$ for primes $\ell\nmid N$, and $a(\ell,g)^2=1$ for primes $\ell\,\|\,N$ \cite[(2.6.1), (2.6.2)]{Cre97}, \cite[Thm.~1.26, Thm.~1.27(b)]{DDT}. (iii) $L(g,s)$ is entire, and the function $L^*(g,s):=N^{s/2}(2\pi)^{-s}\Gamma(s)L(g,s)$ satisfies $L^*(g,s)=\int_0^\infty g(iy/\sqrt N)\,y^{s-1}\,dy$ and $L^*(g,2-s)=-\varepsilon_NL^*(g,s)$ \cite[(2.8.1), (2.8.5), (2.8.6)]{Cre97}; thus $-\varepsilon_N$ is the sign of the functional equation of $L(g,s)$ \cite[Ch.~II, p.~28]{Cre97}.
\end{itemize}

\begin{lemma}\label{lem:modularity}
The series
\[
\sgTh(z):=\sum_{(\mathfrak a,\fcond)=1}\Hchar(\mathfrak a)\,e^{2\pi iN\mathfrak a\,z}=\sum_{n\ge1}\aE{n}\,e^{2\pi inz}
\]
is a newform in $S_2(\Gamma_0(\NE))$, and $L(\sgTh,s)=L(\Ep,s)=L(\Hchar,s)$. Moreover $\sgTh|W_{\NE}=\varepsilon_N\,\sgTh$ with $\varepsilon_N\in\{\pm1\}$; we put $W:=-\varepsilon_N$, the sign of the functional equation of $L(\sgTh,s)$.
\end{lemma}

\begin{proof}
The two series agree, and their coefficients are the integers $\aE{n}$, by Lemma~\ref{lem:hecke-char}(iv).

\emph{Step 1 (Shimura's curve).} The automorphism $(x,y)\mapsto(\rho x,y)$ of $\Ep$ has order~$3$, so $\End(\Ep)\otimes\Q\cong\Kf$. Let $\lambda$ and $\mathfrak c$ be as in (Sh) for $E'=\Ep$. By Lemma~\ref{lem:hecke-char}(i), (ii), (iv), $\Hchar$ is primitive of conductor $\fcond$, with $\Hchar((\alpha))=\alpha$ for $\alpha\equiv1\ \operatorname{mod}^{\times}\fcond$, and $L(\Hchar,s)=L(\Ep,s)$, which equals $L(\lambda,s)$ by (Sh). Both sides are Euler products that converge absolutely for $\operatorname{Re}s>\frac32$, so their factors at each rational prime $\ell$ coincide. For a prime $\ell$ prime to $\mathfrak c\fcond$ this gives $\lambda((\ell))=\Hchar((\ell))$ if $\ell$ is inert, and $\{\lambda((\pi)),\lambda((\bar\pi))\}=\{\Hchar((\pi)),\Hchar((\bar\pi))\}$ if $\ell=\pi\bar\pi$ splits. Some power $\pi^m$ is $\equiv1\ \operatorname{mod}^{\times}\mathfrak c\fcond$, so $\lambda((\pi))/\pi$ and $\Hchar((\pi))/\pi$ are roots of unity. If $\lambda((\pi))=\Hchar((\bar\pi))$, then $\pi/\bar\pi\in\mu_6$ and $(\pi)=(\bar\pi)$, which is impossible for split $\ell$. Hence $\lambda(\mathfrak q)=\Hchar(\mathfrak q)$ for all prime ideals $\mathfrak q$ outside the finite set $\mathcal X$ of prime ideals above the rational primes $\ell$ that are not prime to $\mathfrak c\fcond$; in particular, $\mathcal X$ contains the prime divisors of $\mathfrak c\fcond$. Both characters have infinity type $\alpha\mapsto\alpha$, so for $\gamma\in\cO$ prime to $\mathfrak c\fcond$ the quotient $\lambda((\gamma))/\Hchar((\gamma))$ depends only on $\gamma\bmod\mathfrak c\fcond$. By the Chinese remainder theorem, every class in $(\cO/\mathfrak c\fcond)^\times$ contains an element $\alpha$ that is prime to all prime ideals in $\mathcal X$; then $(\alpha)$ is a product of prime ideals outside $\mathcal X$, and $\lambda((\alpha))=\Hchar((\alpha))$. As $\cO$ is a principal ideal domain, $\lambda$ and $\Hchar$ therefore agree on all ideals prime to $\mathfrak c\fcond$. The primitive character belonging to a character modulo $\mathfrak c\fcond$ is unique. Indeed, $\gamma\mapsto\lambda((\gamma))/\gamma$ and $\gamma\mapsto\Hchar((\gamma))/\gamma$ are characters of $(\cO/\mathfrak c)^\times$ and $(\cO/\fcond)^\times$ with conductors $\mathfrak c$ and $\fcond$, respectively, and they agree on $(\cO/\mathfrak c\fcond)^\times$; and if a character of $(\cO/\mathfrak m)^\times$ factors through $(\cO/\mathfrak a)^\times$ and through $(\cO/\mathfrak b)^\times$, then, by the Chinese remainder theorem, it also factors through $(\cO/(\mathfrak a+\mathfrak b))^\times$, so that its conductor is unique. Hence $\lambda=\Hchar$ and $\mathfrak c=\fcond$, without a density theorem (Shimura makes the same comparison at almost all prime ideals in \cite[proof of Thm.~2]{Shi71}). Thus $M=3\cdot N\fcond=9p^2=\NE$, and (Sh) gives an elliptic curve $E^{\mathrm{Sh}}\subset J_0(\NE)$ over $\Q$ that is isogenous over $\Q$ to $\Ep$.

\emph{Step 2 (a newform).} Composing the inclusion $E^{\mathrm{Sh}}\hookrightarrow J_0(\NE)$ with an isogeny as in (NF) and a suitable projection gives a nonzero homomorphism $E^{\mathrm{Sh}}\to A_g$ over $\Q$ for some newform $g$ of level $N_g\mid\NE$. As $E^{\mathrm{Sh}}$ and $A_g$ are simple over $\Q$, it is an isogeny. Hence $\dim A_g=1$, $g$ has rational coefficients, and $\Ep$, $E^{\mathrm{Sh}}$ and $A_g=E_g$ are isogenous over $\Q$.

\emph{Step 3 (the coefficients).} By (Ca) and Lemma~\ref{lem:hecke-char}(iv), $L(g,s)=L(E_g,s)=L(\Ep,s)=L(\Hchar,s)$. These Dirichlet series converge absolutely for $\operatorname{Re}s>\frac32$, so $a(n,g)=\aE{n}$ for all $n\ge1$, that is, $g=\sgTh$.

\emph{Step 4 (the level).} We have $\aE{3}=\aE{9}=\aE{p}=\aE{p^2}=0$: the only ideals of norm $3$, $9$ and $p^2$ are $(\sqmt)$, $(3)$ and $(p)$, none of which is prime to $\fcond$, and there is no ideal of norm $p$ because $p$ is inert. If $3\nmid N_g$, then (Cr)(ii) gives $\aE{9}=\aE{3}^2-3=-3$; if $3\,\|\,N_g$, it gives $\aE{3}^2=1$. Both are false, so $9\mid N_g$. In the same way, with $p$ and $p^2$ in place of $3$ and $9$, $p^2\mid N_g$. Since $N_g\mid9p^2$, we get $N_g=\NE$.

\emph{Step 5.} The assertion on $W_{\NE}$ is (Cr)(i) with $N=\NE$.
\end{proof}

\begin{remark}\label{s07:rem:modularity}
(i) That the character (nebentypus) of $\sgTh$ is trivial, as asserted in (Sh), can also be seen directly: for $a\in\Z$ prime to $3p$, Lemma~\ref{lem:arith-O}(ii), (iv) gives $\Hchar((a))=\legendre{a}{3}a$, so Shimura's character $a\mapsto\legendre{-3}{a}\Hchar((a))/a$ \cite[Lemma~3]{Shi71} is trivial. (ii) By (Ca), $\NE$ is the conductor of $E_g$ and hence of the isogenous curve $\Ep$, since for every prime $\ell'$ the exponent of the conductor at $\ell'$ depends only on the Galois representation $V_\ell=T_\ell\otimes_{\Z_\ell}\Q_\ell$ for a prime $\ell\ne\ell'$, and an isogeny over $\Q$ induces isomorphisms $V_\ell(E_g)\cong V_\ell(\Ep)$. (iii) In this section only $W\in\{\pm1\}$ is used; that $W$ equals the root number $W(\Ep)=+1$ of Lemma~\ref{lem:root-number} is shown in Remark~\ref{rem:sign-W}.
\end{remark}

\subsection{A size bound}\label{s07:sec:size}
For $t>0$ let $\sgPhi(t):=\sum_{0\ne\alpha\in\cO}|\alpha|^{-1}e^{-|\alpha|^2t}$, and let $r(n)$ denote the number of ideals of $\cO$ of norm $n$.

\begin{lemma}\phantomsection\label{lem:L-series}
\begin{enumerate}[label=\textup{(\alph*)}]
\item With $W\in\{\pm1\}$ as in Lemma~\ref{lem:modularity},
\[
L(\Ep,1)=(1+W)\sum_{n\ge1}\frac{\aE{n}}{n}\,e^{-2\pi n/(3p)} .
\]
\item $|\aE{n}|\le\sqrt n\,r(n)$ for all $n\ge1$, and $\sum_{n\ge1}\frac{|\aE{n}|}{n}e^{-nt}\le\frac16\sgPhi(t)$ for $t>0$.
\item For $t>0$,
\[
\sgPhi(t)<\frac{2\pi}{\sqrt3}\Bigl[\Bigl(1+\frac1{\sqrt3}\Bigr)^2+\sqrt{\frac{\pi}{t}}+\frac1{\sqrt3}\log\Bigl(1+\frac1t\Bigr)\Bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (b) and (c) are proved in Appendix~\ref{sec:proofs-B}, without using (a).

(a) By Lemma~\ref{lem:modularity}, $\sgTh$ is a newform in $S_2(\Gamma_0(\NE))$ with rational coefficients $\aE{n}$ and $\sgTh|W_{\NE}=\varepsilon_N\,\sgTh$. The entire function $L(\sgTh,s)$ (see (Cr)(iii)) and the analytic continuation of $L(\Hchar,s)=L(\Ep,s)$ used in Section~\ref{sec:lvalue} (Proposition~\ref{prop:hecke-kronecker}) agree for $\operatorname{Re}s>\frac32$, hence everywhere; in particular $L(\Ep,1)=L(\sgTh,1)$. For $y>0$ let $F(y):=\sgTh(iy/(3p))=\sum_n\aE{n}e^{-2\pi ny/(3p)}$. The relation $\sgTh(-1/(\NE z))=\varepsilon_N\NE z^2\sgTh(z)$ of (Cr)(i) at $z=iy/(3p)$ gives $F(1/y)=W\,y^2F(y)$. By (Cr)(iii), splitting the integral at $y=1$ and substituting $y\mapsto1/y$ on $(0,1)$,
\[
L^*(\sgTh,s)=\int_0^\infty F(y)\,y^{s-1}\,dy=\int_1^\infty F(y)\bigl(y^{s-1}+W\,y^{1-s}\bigr)\,dy .
\]
Both integrals converge absolutely for every $s\in\C$, since $F(y)=O(e^{-2\pi y/(3p)})$ as $y\to\infty$ and $F(y)=W\,y^{-2}F(1/y)=O(y^{-2}e^{-2\pi/(3py)})$ as $y\to0$; the first equality holds for $\operatorname{Re}s>\frac32$ by termwise integration and then for all $s$ by analytic continuation, and the second holds for all $s$ by the substitution. At $s=1$ we integrate termwise, using $\int_1^\infty e^{-2\pi ny/(3p)}\,dy=\frac{3p}{2\pi n}e^{-2\pi n/(3p)}$, and use $L(\sgTh,1)=\frac{2\pi}{3p}L^*(\sgTh,1)$; this gives (a). Termwise integration is allowed: the integrals of the absolute values of the terms add up to $\frac{3p}{2\pi}\sum_n\frac{|\aE{n}|}{n}e^{-2\pi n/(3p)}$, which is finite by (b) and (c) (compare the proof of \cite[Prop.~2.10.1]{Cre97}).
\end{proof}

\begin{proposition}\label{prop:size}
For every prime $p\equiv23\pmod{36}$,
\begin{align*}
|\LamP|\le T(p)&:=0.24200\,p^{2/3}+p^{1/6}\bigl(0.49161+0.11408\log(1+0.47747\,p)\bigr)\\
&\le0.4036\,p^{2/3}\le0.142\,p .
\end{align*}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:L-series} with $t=2\pi/\sqrt{\NE}=2\pi/(3p)$. Since $|1+W|\le2$, parts (a) and (b) give $|L(\Ep,1)|\le\frac13\sgPhi(t)$, and part (c) gives
\[
|L(\Ep,1)|<\frac{2\pi}{3\sqrt3}\Bigl[\sqrt{3p/2}+\Bigl(1+\frac1{\sqrt3}\Bigr)^2+\frac1{\sqrt3}\log\Bigl(1+\frac{3p}{2\pi}\Bigr)\Bigr].
\]
Dividing by $2\OmN=\Gamma(\frac13)^3/(\pi p^{1/6})$ (Lemma~\ref{lem:periods}(iii)), we obtain $|\LamP|<C_0\,p^{1/6}[\cdots]$ with the same bracket and $C_0:=2\pi^2/(3\sqrt3\,\Gamma(\frac13)^3)=0.19758756\ldots$. Rounding up, $C_0\sqrt{3/2}\le0.24200$, $C_0(1+\frac1{\sqrt3})^2\le0.49161$, $C_0/\sqrt3\le0.11408$ and $\frac{3}{2\pi}\le0.47747$; this gives $|\LamP|\le T(p)$. Now $T(p)=(0.24200+h_T(p))\,p^{2/3}$ with $h_T(p):=(0.49161+0.11408\log(1+0.47747\,p))/\sqrt p$. The function $h_T$ is decreasing for $p>0$, since $2p^{3/2}h_T'(p)<0.22816-0.49161<0$, and $h_T(23)<0.16159$. Hence $T(p)\le0.4036\,p^{2/3}$ for $p\ge23$, and $0.4036\cdot23^{-1/3}<0.142$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main1}}\label{s07:sec:proof}
We now combine the denominator bound, the size bound and Proposition~\ref{prop:sextic}.

\begin{corollary}\label{cor:vanishing}
For every prime $p\equiv23\pmod{36}$,
\[
p\mid\fc{\aidx}\iff\LamP=0\iff L(\Ep,1)=0 .
\]
\end{corollary}

\begin{proof}
The second equivalence holds because $\OmN\ne0$ (Lemma~\ref{lem:periods}(iii)). If $\LamP=0$, then $p\mid\fc{\aidx}$ by Proposition~\ref{prop:sextic}. Conversely, let $p\mid\fc{\aidx}$. Then $v_p(\iotap(\LamP)^6)\ge6$ by Proposition~\ref{prop:sextic}, so the integer $2^6\,3^3\,\LamP^6$ of Proposition~\ref{prop:denominator} is divisible by $p^6$. By Proposition~\ref{prop:size}, its absolute value is at most $1728\,(0.142\,p)^6<0.015\,p^6<p^6$. Hence it vanishes, and $\LamP=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
Since $p\equiv23\pmod{36}$, we have $\frac{p+1}6\equiv4\pmod 6$, so $\kidx=5\cdot\frac{p+1}6\equiv20\equiv2\pmod 6$; moreover $2\le\kidx\le p-1$ (as $p\ge11$) and $\aidx=(p-1)\kidx$. Theorem~\ref{thm:starstar} with $J=\kidx$ gives
\[
\fc{\aidx}\equiv-\legendre{-2}{p}\,(\kidx-1)!\,\sigc{\kidx-1}^2\,\bet^{1-\kidx}\pmod p ,
\]
where $(\kidx-1)!$ is prime to $p$ and $\bet\ne0$ (Proposition~\ref{prop:beta}). Here $\sigc{\kidx-1}$ and $\fc{\aidx}$ lie in $\Zpl$ (Lemma~\ref{lem:integrality}(b)), and divisibility by $p$ is meant as in Convention~\ref{conv:divisibility}. Since $\kidx-1=\frac{5p-1}6$, we obtain $p\mid\fc{\aidx}\iff p\mid\coefI$. Together with Corollary~\ref{cor:vanishing}, this proves
\[
L(\Ep,1)=0\iff p\mid\coefI\iff p\mid\fc{\aidx} .
\]
Finally, $5p-7\equiv5\cdot23-7=108\equiv0\pmod{36}$, so $\frac{5p-7}{36}$ is an integer, and $6\cdot\frac{5p-7}{36}+1=\frac{5p-1}6$, so that \eqref{eq:Bn-def} gives $\BI=\bigl(\frac{5p-1}6\bigr)!\,\coefI$, where $\bigl(\frac{5p-1}6\bigr)!$ is prime to $p$. Hence $\BI\in\Zpl$, and $p\mid\BI\iff p\mid\coefI$. This completes the proof of \eqref{eq:main1}.
\end{proof}


\section{Root number, rank and Selmer groups}\label{sec:rank}

In this section $p\equiv23\pmod{36}$ is prime, except where $p\equiv31\pmod{36}$ is stated explicitly (in Lemma~\ref{lem:root-number}, which is used in this form in Section~\ref{sec:split}, and in Remark~\ref{rem:selmer-further}(iii) and the last sentence of Remark~\ref{s08:rem:bsd}); $\kidx=\kval$, so that $\kidx-1=\frac{5p-1}{6}$, $\aidx=\aval$, and $\Ep\colon y^2=x^3-16p$, with Fourier coefficients $\aE{n}$; divisibility by $p$ is meant as in Convention~\ref{conv:divisibility}. We derive Corollary~\ref{cor:rank} from Theorem~\ref{thm:main1} and the root number of $\Ep$, together with results of Coates--Wiles, Rubin and Dokchitser--Dokchitser; nothing in this section is used in the proof of Theorem~\ref{thm:main1}. Of the two implications
\begin{align}
L(\Ep,1)=0\;&\Longrightarrow\;p\mid\coefI,\label{s08:eq:dir1}\\
p\mid\coefI\;&\Longrightarrow\;L(\Ep,1)=0\label{s08:eq:dir2}
\end{align}
contained in Theorem~\ref{thm:main1}, \eqref{s08:eq:dir1} rests only on Proposition~\ref{prop:sextic} and Theorem~\ref{thm:starstar} (with $J=\kidx$), whereas \eqref{s08:eq:dir2} also needs Propositions~\ref{prop:denominator} and~\ref{prop:size}, hence Lemma~\ref{lem:modularity}. For the status of verification see the section ``\ref{sec:status}''.

\subsection{The root number}
For an elliptic curve $E'/\Q$ and a place $v\le\infty$ of $\Q$, let $W_v(E')\in\{\pm1\}$ be the local root number, defined by the $\varepsilon$-factor of the Weil--Deligne representation, and $W(E')=\prod_vW_v(E')$ the global root number \cite[\S1, (1.1)--(1.2), p.~122]{Roh93}. We use:
\begin{enumerate}[label=\textup{(RN\arabic*)},leftmargin=*]
\item\label{s08:it:R1} \cite[\S1; Prop.~1, p.~123; Prop.~2(iv), (v), p.~126]{Roh93}: $W_v(E')$ depends only on the isomorphism class of $E'$ over $\Q_v$; $W_\infty(E')=-1$; $W_\ell(E')=1$ if $E'$ has good reduction at $\ell$; and if $\ell>3$, $E'$ has potentially good reduction at $\ell$, and $e:=12/\gcd(v_\ell(\Delta),12)\in\{2,6\}$ for the discriminant $\Delta$ of some Weierstrass equation of $E'$ over $\Q_\ell$, then $W_\ell(E')=\legendre{-1}{\ell}$.
\item\label{s08:it:R2} \cite[\S1, p.~2]{Riz03}: if $N$ is the conductor of $E'$, then $L^*(E',s):=N^{s/2}(2\pi)^{-s}\Gamma(s)L(E',s)$ is entire, and
\begin{equation}\label{s08:eq:FG}
L^*(E',2-s)=W(E')\,L^*(E',s).
\end{equation}
Rizzo deduces this from the modularity theorem \cite{BCDT01} (citing a survey of its proof) and refers to the literature for the fact that the sign of the functional equation is $\prod_vW_v(E')$; in our own arguments we use this fact only through his statement.
\end{enumerate}

\begin{lemma}\label{lem:root-number}
Let $p\equiv23$ or $31\pmod{36}$ be prime. Then $W_\infty(\Ep)=-1$, $W_2(\Ep)=W_3(\Ep)=+1$, $W_p(\Ep)=\legendre{-1}{p}=-1$, and $W_\ell(\Ep)=+1$ for all primes $\ell\nmid6p$; hence $W(\Ep)=+1$. More precisely, $\Ep$ has good reduction at $2$ and at all $\ell\nmid6p$ and potentially good reduction at $p$ with $e=6$, and over $\Q_3$ it is isomorphic to $E^{(1)}\colon y^2=x^3+1$ if $p\equiv23\pmod{36}$ and to $E^{(-1)}\colon y^2=x^3-1$ if $p\equiv31\pmod{36}$.
\end{lemma}

\begin{proof}
We use the quantities $b_i,c_4,c_6,\Delta$ of a Weierstrass model and the rule $\Delta'=u^{-12}\Delta$ for a change of variables with scaling factor $u$ \cite[Ch.~III, \S1]{AEC} (here $b_i$, $c_4$, $c_6$ are not the coefficients $\zec{n}$ and $\wpc{k}$ of Section~\ref{sec:normalizations}). For $y^2=x^3+D$ one has $b_2=b_4=b_8=0$, $b_6=4D$, $c_4=0$, $c_6=-864D$ and $\Delta=-432D^2$; for $D=-16p$, $c_6=2^93^3p$ and $\Delta=-2^{12}3^3p^2$. In both classes $p>3$ and $p\equiv3\pmod4$.

\emph{Case $\ell\nmid6p$.} The model is integral and $\ell\nmid\Delta$, so the reduction is good and $W_\ell=1$ by \ref{s08:it:R1}.

\emph{Case $\ell=2$.} The substitution $x=4x'$, $y=8y'+4$ gives the integral model $y'^2+y'=x'^3-\frac{p+1}{4}$ of Lemma~\ref{lem:periods}(iii), with $b_2=b_4=b_8=0$, $b_6=-p$ and odd discriminant $-27p^2=2^{-12}\Delta$; so the reduction is good and $W_2=1$.

\emph{Case $\ell=p$.} Over $\Q_p(\varpi_p)$ with $\varpi_p^6=p$, the substitution $x=\varpi_p^2X$, $y=\varpi_p^3Y$ gives $Y^2=X^3-16$, whose discriminant $-2^{12}3^3$ is a $p$-unit; so the reduction is potentially good, $e=12/\gcd(2,12)=6$, and $W_p=\legendre{-1}{p}=-1$ by \ref{s08:it:R1}.

\emph{Case $\ell=3$.} First, $(\Z_3^\times)^6=1+9\Z_3$. Indeed, $\Z_3^\times=\{\pm1\}\times(1+3\Z_3)$, and the $3$-adic logarithm maps $1+3\Z_3$ isomorphically onto $3\Z_3$ and $1+9\Z_3$ onto $9\Z_3$; as $2\in\Z_3^\times$, the sixth powers in $1+3\Z_3$ correspond to $6\cdot3\Z_3=9\Z_3$. If $p\equiv23\pmod{36}$, then $p\equiv5\pmod9$ and $-16p\equiv1\pmod9$, so $-16p=\nu^6$ with $\nu\in\Z_3^\times$; if $p\equiv31\pmod{36}$, then $p\equiv4\pmod9$ and $16p\equiv1\pmod9$, so $-16p=-\nu^6$ with $\nu\in\Z_3^\times$. In either case $x=\nu^2X$, $y=\nu^3Y$ gives the isomorphism with $E^{(1)}$ or $E^{(-1)}$ over $\Q_3$, and $W_3(\Ep)=W_3(E^{(\pm1)})$ by \ref{s08:it:R1}. By \cite[Lemma~4.1]{VA11}, in the case of an integer $D$ prime to $3$, $W_3(y^2=x^3+D)=-1$ if and only if $D\equiv5$ or $7\pmod9$; as $\pm1\equiv1$ or $8\pmod9$, we get $W_3(E^{(\pm1)})=+1$. The same value follows from Table~II of \cite[\S1.1, pp.~3--4]{Riz03}, on which \cite[Lemma~4.1]{VA11} is based; for the reading of that table when $c_4=0$ see Appendix~\ref{sec:proofs-B}.

Finally, $W(\Ep)=W_\infty W_2W_3W_p\prod_{\ell\nmid6p}W_\ell=(-1)(+1)(+1)(-1)=+1$.
\end{proof}

\subsection{Parity of the analytic rank}

\begin{corollary}\label{cor:analytic-rank}
Let $p\equiv23\pmod{36}$. Then $\ord_{s=1}L(\Ep,s)$ is even, and
\[
p\mid\coefI\iff p\mid\fc{\aidx}\iff\ord_{s=1}L(\Ep,s)\ge2 .
\]
If $\Ep(\Q)$ is infinite, then $\ord_{s=1}L(\Ep,s)\ge2$.
\end{corollary}

\begin{proof}
By \eqref{s08:eq:FG} and Lemma~\ref{lem:root-number}, $L^*(\Ep,1+t)=L^*(\Ep,1-t)$; the value of $N$ is not needed. As the Euler product of $L(\Ep,s)$ converges and is nonzero for $\operatorname{Re}s>\frac32$, $L^*(\Ep,s)\not\equiv0$. So the order of $L^*(\Ep,s)$ at $s=1$ is finite and even, and so is that of $L(\Ep,s)$, because $N^{s/2}(2\pi)^{-s}\Gamma(s)$ is holomorphic and nonzero at $s=1$. This entire function $L(\Ep,s)$ coincides with the continuation used in Theorem~\ref{thm:main1}, since both are entire and agree for $\operatorname{Re}s>\frac32$ (as in the proof of Lemma~\ref{lem:L-series}). By Theorem~\ref{thm:main1}, $p\mid\coefI\iff p\mid\fc{\aidx}\iff\ord_{s=1}L(\Ep,s)\ge1$, which by parity means $\ord_{s=1}L(\Ep,s)\ge2$. If $\Ep(\Q)$ is infinite, then $L(\Ep,1)=0$ by \cite[Thm.~1]{CW77} ($\Ep$ has complex multiplication by the maximal order $\cO$ of $\Kf$, see Lemma~\ref{lem:selmer-2}(a), and $\Kf$ has class number~$1$), so the order is at least $2$.
\end{proof}

The implication ``$\Leftarrow$'' uses only \eqref{s08:eq:dir1}. The implication ``$\Rightarrow$'' uses \eqref{s08:eq:dir2}, and it and the last assertion use the parity, i.e., \ref{s08:it:R2}, where the identification of the sign of the functional equation with $\prod_vW_v(\Ep)$ is taken from the secondary source \cite[\S1]{Riz03} (see the section ``\ref{sec:status}''); the last assertion does not use Theorem~\ref{thm:main1}.

\begin{remark}\label{rem:sign-W}
The sign $W=-\varepsilon_N$ of Lemma~\ref{lem:modularity}, which enters Lemma~\ref{lem:L-series}(a) through the factor $1+W$, equals $W(\Ep)=+1$: by Lemma~\ref{lem:modularity}, $L(\theta_{\Hchar},s)=L(\Ep,s)$, and the level $9p^2$ is the conductor of $\Ep$ (by \cite[\S0.8, Cor., p.~411]{Car86}; see Remark~\ref{s07:rem:modularity}(ii)), so \cite[(2.8.5), (2.8.6), p.~29]{Cre97} and \eqref{s08:eq:FG} give $W\,L^*(\Ep,s)=W(\Ep)\,L^*(\Ep,s)$, where $L^*(\Ep,s)\not\equiv0$ (proof of Corollary~\ref{cor:analytic-rank}); Proposition~\ref{prop:size} needs only $\lvert1+W\rvert\le2$.
\end{remark}

\subsection{Selmer groups}
For a field $F\subset\Qbar$ let $G_F:=\Gal(\Qbar/F)$. For a prime $\ell$ and $F\in\{\Q,\Kf\}$, the Selmer group $\Sel_{\ell^\infty}(\Ep/F)$ is the kernel of $H^1(F,\Ep[\ell^\infty])\to\prod_vH^1(F_v,\Ep)$; it is cofinitely generated over $\Z_\ell$, as follows from the finiteness of the $\ell$-Selmer group \cite[Thm.~X.4.2]{AEC}, and
\begin{equation}\label{s08:eq:kummer}
0\to\Ep(F)\otimes\Q_\ell/\Z_\ell\to\Sel_{\ell^\infty}(\Ep/F)\to\Sha(\Ep/F)[\ell^\infty]\to0
\end{equation}
is exact. Let $r_\ell:=\corank_{\Z_\ell}\Sel_{\ell^\infty}(\Ep/\Q)=\rank\Ep(\Q)+\delta_\ell$, where $\delta_\ell$ is the number of copies of $\Q_\ell/\Z_\ell$ in $\Sha(\Ep/\Q)[\ell^\infty]$. This is $\operatorname{rk}_\ell(\Ep/\Q)$ in the notation of \cite[\S1]{DD10}, and $\Sel_{\ell^\infty}(\Ep/\Q)$ is infinite if and only if $r_\ell\ge1$. For a prime $\mathfrak q$ of $\cO$, let $S_{\mathfrak q}$ be the kernel of $H^1(\Kf,\Ep[\mathfrak q^\infty])\to\prod_vH^1(\Kf_v,\Ep)$. For $\mathfrak q\nmid6$ this is Rubin's group $S$, and $0\to\Ep(\Kf)\otimes_{\cO}\Kf_{\mathfrak q}/\cO_{\mathfrak q}\to S_{\mathfrak q}\to\Sha(\Ep/\Kf)[\mathfrak q^\infty]\to0$ is exact \cite[p.~59]{Rub91}. Let $G=\Gal(\Kf/\Q)=\{1,c\}$, and let $\psi$ be the Hecke character of $\Ep/\Kf$ as in \cite[p.~58]{Rub91}, so that $L(\Ep/\Kf,s)=L(\psi,s)L(\bar\psi,s)$.

\begin{lemma}\label{lem:selmer-1}
Let $\ell\equiv1\pmod3$ be prime. Then $\ell\ge7$, $\ell\nmid6p$, $\ell\cO=\mathfrak l\bar{\mathfrak l}$ with $\mathfrak l\ne\bar{\mathfrak l}$ and $\cO_{\mathfrak l}=\Z_\ell$, and $\Ep$ has good ordinary reduction at $\ell$, i.e., $\ell\nmid\aE{\ell}$. Such primes exist for every $p$, e.g., $\ell=7$; by Dirichlet's theorem there are infinitely many.
\end{lemma}

\begin{proof}
A prime $\ell\equiv1\pmod3$ is not $2$, $3$ or $5$, so $\ell\ge7$. For a prime $\ell\nmid6$, $\ell$ splits in $\Kf$ if and only if $\legendre{-3}{\ell}=\legendre{\ell}{3}=1$, i.e., $\ell\equiv1\pmod3$; then $\ell$ is unramified of residue degree $1$. As $p\equiv2\pmod3$, $\ell\ne p$; so $\ell\nmid\Delta=-2^{12}3^3p^2$, and the reduction at $\ell$ is good. By Deuring's theorem \cite[Thm.~II.9.1, Prop.~II.10.4, Cor.~II.10.4.1 and II.10.5(b)]{ATAEC} and Lemma~\ref{lem:hecke-char}(iii), (iv), $\pi=\Hchar(\mathfrak l)$ and $\pi'=\Hchar(\bar{\mathfrak l})$ generate $\mathfrak l$ and $\bar{\mathfrak l}$, and comparing Euler factors at $\ell$ gives $\aE{\ell}=\pi+\pi'$. If $\ell\mid\aE{\ell}$, then $\pi'\in\mathfrak l$, so $\bar{\mathfrak l}\subseteq\mathfrak l$, which is absurd.
\end{proof}

\begin{lemma}\label{lem:selmer-2}
Let $\ell\ge5$ be prime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a ring isomorphism $\iota\colon\cO\to\End(\Ep)$ \textup{(}endomorphisms over $\Qbar$\textup{)} with $\iota(\rho)(x,y)=(\rho x,y)$, and $\sigma\circ\iota(\alpha)\circ\sigma^{-1}=\iota(\sigma\alpha)$ for $\sigma\in G_{\Q}$. The action $c^*$ of $c$ on $H^1(\Kf,\Ep[\ell^\infty])$ preserves $\Sel_{\ell^\infty}(\Ep/\Kf)$, and $c^*\iota(\alpha)=\iota(\bar\alpha)c^*$.
\item Restriction maps $\Sel_{\ell^\infty}(\Ep/\Q)$ isomorphically onto the group of $c^*$-invariants in $\Sel_{\ell^\infty}(\Ep/\Kf)$, and the $\Z_\ell$-corank of $\Sel_{\ell^\infty}(\Ep/\Kf)$ is $2r_\ell$.
\item If $\ell\cO=\mathfrak l\bar{\mathfrak l}$ with $\mathfrak l\ne\bar{\mathfrak l}$, then $\Sel_{\ell^\infty}(\Ep/\Q)\cong S_{\mathfrak l}$ as $\Z_\ell$-modules; in particular, $S_{\mathfrak l}$ is infinite if and only if $r_\ell\ge1$.
\end{enumerate}
\end{lemma}

The proof, a Galois descent from $\Kf$ to $\Q$, is given in Appendix~\ref{sec:proofs-B}.

\begin{lemma}\label{lem:selmer-3}
$L(\bar\psi,1)=L(\psi,1)=L(\Ep,1)$ and $L(\Ep/\Kf,1)=L(\Ep,1)^2$. In particular, $L(\Ep,1)=0\iff L(\bar\psi,1)=0\iff L(\Ep/\Kf,1)=0$.
\end{lemma}

\begin{proof}
By Deuring's theorem \cite[II.10.5(b)]{ATAEC} and Lemma~\ref{lem:hecke-char}, $\psi$ is $\Hchar$ or $\bar\Hchar$, depending on the embedding $\Kf\subset\C$. Now use $L(\Hchar,s)=L(\bar\Hchar,s)=L(\Ep,s)$ (Lemma~\ref{lem:hecke-char}(iv)) and $L(\Ep/\Kf,s)=L(\psi,s)L(\bar\psi,s)$.
\end{proof}

\begin{proposition}\label{prop:selmer}
Let $p\equiv23\pmod{36}$, and let $\ell\equiv1\pmod 3$ be prime, so that $\ell\nmid6p$ and $\Ep$ has good ordinary reduction at $\ell$ (Lemma~\ref{lem:selmer-1}). Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $r_\ell$ is even;
\item if $p\nmid\coefI$, then $\Sel_{\ell^\infty}(\Ep/\Q)$ is finite;
\item if $p\mid\coefI$, then $r_\ell\ge2$.
\end{enumerate}
In particular, without assuming the Birch--Swinnerton-Dyer conjecture, $p\mid\coefI\iff r_\ell\ge2\iff\Sel_{\ell^\infty}(\Ep/\Q)$ is infinite. Parts \textup{(a)} and \textup{(b)} hold for every prime $\ell$.
\end{proposition}

\begin{proof}
(a) By \cite[Thm.~1.4]{DD10} (for $\ell=2$ due to Monsky \cite{Mon96}, as stated in \cite[\S4.6]{DD10}), $r_\ell=\operatorname{rk}_\ell(\Ep/\Q)$ is even if and only if the global root number, which in \cite{DD10} is defined as $\prod_vW_v(\Ep)$, equals $1$; by Lemma~\ref{lem:root-number} it does. This holds for every prime $\ell$. Our argument does not use \ref{s08:it:R2}; note, however, that \cite{DD10} prove their Theorem~1.4 in the form $\operatorname{rk}_\ell(E'/\Q)\equiv\ord_{s=1}L(E',s)\pmod2$ for every elliptic curve $E'/\Q$ \cite[Thm.~4.19]{DD10}, so that the identification of the sign of the functional equation with $\prod_vW_v(E')$ enters through their proof.

(b) If $p\nmid\coefI$, then $L(\Ep,1)\ne0$ by \eqref{s08:eq:dir1}. So $\Ep(\Q)$ is finite by \cite[Thm.~1]{CW77}, and $\Sha(\Ep/\Q)$ is finite by \cite[Thm.~A and Rem.~(3)]{Rub87}; by \eqref{s08:eq:kummer}, $\Sel_{\ell^\infty}(\Ep/\Q)$ is finite for every prime $\ell$.

(c) If $p\mid\coefI$, then $L(\Ep,1)=0$ by \eqref{s08:eq:dir2}, so $L(\bar\psi,1)=0$ by Lemma~\ref{lem:selmer-3}. The hypotheses of \cite[Thm.~11.4(ii)]{Rub91} hold for $\Ep/\Kf$ and the prime $\mathfrak l$ \cite[pp.~58--60]{Rub91}: complex multiplication by the ring of integers $\cO$ (Lemma~\ref{lem:selmer-2}(a)), class number $1$, $\mathfrak l\nmid\#\cO^\times=6$, and $\mathfrak l\ne\bar{\mathfrak l}$ (Lemma~\ref{lem:selmer-1}). Hence $\Ep(\Kf)$ or $\Sha(\Ep/\Kf)[\mathfrak l^\infty]$ is infinite. In both cases $S_{\mathfrak l}$ is infinite: in the first, $\Ep(\Kf)$ modulo torsion is a nonzero free module over the principal ideal domain $\cO$, so $\Ep(\Kf)\otimes_{\cO}\Kf_{\mathfrak l}/\cO_{\mathfrak l}$ is infinite. By Lemma~\ref{lem:selmer-2}(c), $r_\ell\ge1$, and by (a), $r_\ell\ge2$.

Finally, (c) gives $p\mid\coefI\Rightarrow r_\ell\ge2\Rightarrow r_\ell\ge1$, and (b) gives $r_\ell\ge1\Rightarrow p\mid\coefI$.
\end{proof}

\begin{corollary}\label{cor:selmer-rank}
Let $p\equiv23\pmod{36}$. If $\Sha(\Ep/\Q)[\ell^\infty]$ is finite for one prime $\ell\equiv1\pmod 3$, then $\rank\Ep(\Q)=r_\ell$ is even, and $p\mid\coefI\iff\rank\Ep(\Q)\ge2$. The implication ``$\Leftarrow$'' holds without any assumption on $\Sha$.
\end{corollary}

\begin{proof}
If $\Sha(\Ep/\Q)[\ell^\infty]$ is finite, then $\delta_\ell=0$, so that the rank of $\Ep(\Q)$ equals $r_\ell$, and the assertions follow from parts (a) and (c) of Proposition~\ref{prop:selmer}. Conversely, if the rank is at least $2$, then $\Ep(\Q)$ is infinite, so $L(\Ep,1)=0$ by \cite[Thm.~1]{CW77}, and $p\mid\coefI$ by \eqref{s08:eq:dir1}.
\end{proof}

\begin{remark}\label{rem:selmer-further}
(i) Without Theorem~\ref{thm:main1}: if $\Ep(\Q)$ is infinite, then $r_\ell\ge\rank\Ep(\Q)\ge1$, hence $r_\ell\ge2$ for every prime $\ell$ by Proposition~\ref{prop:selmer}(a).
(ii) Part (c) of Proposition~\ref{prop:selmer} also holds for primes $\ell\ge5$ with $\ell\equiv2\pmod3$ and $\ell\ne p$, and for $\ell=p$ with the caveat stated below. This rests on Rubin's result for nonsplit primes, which we have checked only in its wording (see the section ``\ref{sec:status}''). For such $\ell$, $\mathfrak q:=\ell\cO$ is prime, $\mathfrak q\nmid6$, and $S_{\mathfrak q}=\Sel_{\ell^\infty}(\Ep/\Kf)$ has $\Z_\ell$-corank $2r_\ell$ by Lemma~\ref{lem:selmer-2}(b). If $p\mid\coefI$, then $L(\Ep/\Kf,1)=0$ by \eqref{s08:eq:dir2} and Lemma~\ref{lem:selmer-3}, and \cite[Thm.~11.18(ii)]{Rub91} (cf.\ Thm.~11.1(ii) there) shows that $\Ep(\Kf)$ or $\Sha(\Ep/\Kf)[\mathfrak q^\infty]$, hence $S_{\mathfrak q}$, is infinite; so $r_\ell\ge1$, and $r_\ell\ge2$ by part (a). With part (b), $p\mid\coefI\iff r_\ell\ge2$ for every prime $\ell\ge5$ (for $\ell=p$ with this caveat). The caveat for $\ell=p$ is this: the reduction at $p$ is additive, and although Rubin's statement does not require good reduction, his proof treats bad reduction only by a brief reduction to good reduction via a twist \cite[p.~65]{Rub91}. For $\ell\in\{2,3\}$, \cite[\S11]{Rub91} does not apply ($\ell$ divides $\#\cO^\times$). Part (c) holds for every prime $\ell$, including $2$, $3$ and $p$, by the rank zero $\ell$-converse theorem of Burungale and Tian: for an elliptic curve $E'$ over $\Q$ with complex multiplication and any prime $\ell$, \cite[Thm.~1.1]{BT26} states that $\corank_{\Z_\ell}\Sel_{\ell^\infty}(E'/\Q)=0$ implies $\ord_{s=1}L(E',s)=0$, with no condition on the reduction at $\ell$. As $\Ep$ has complex multiplication by $\cO$ (the ring isomorphism of Lemma~\ref{lem:selmer-2}(a), whose construction does not depend on~$\ell$), $r_\ell=0$ implies $L(\Ep,1)\ne0$. If $p\mid\coefI$, then $L(\Ep,1)=0$ by \eqref{s08:eq:dir2}, so $r_\ell\ge1$, and $r_\ell\ge2$ by part (a). With part (b), $p\mid\coefI\iff r_\ell\ge2$ therefore holds for every prime $\ell$, and for $\ell=p$ without the caveat above. We have checked only the statement of \cite[Thm.~1.1]{BT26}, not its proof.
(iii) For $p\equiv31\pmod{36}$, the same argument with Theorem~\ref{thm:main2} in place of Theorem~\ref{thm:main1} and Lemma~\ref{lem:split-hecke} in place of Lemma~\ref{lem:hecke-char} (Lemma~\ref{lem:root-number} covers this case) should give, conditionally on Hypothesis~\ref{hyp:yang}, $p\mid\coefII\iff r_\ell\ge2$ for all primes $\ell\equiv1\pmod3$, including $\ell=p$ (which then splits in $\Kf$; Lemma~\ref{lem:selmer-1} does not apply to it, but \cite[Thm.~11.4(ii)]{Rub91} does not require good reduction). We have not worked this out.
\end{remark}

\subsection{The rank}

\begin{proof}[Proof of Corollary~\ref{cor:rank}]
If $\Ep(\Q)$ is infinite, then $L(\Ep,1)=0$ by \cite[Thm.~1]{CW77}, and $p\mid\coefI$ by \eqref{s08:eq:dir1}; this is (a). If $p\nmid\coefI$, then $L(\Ep,1)\ne0$ by \eqref{s08:eq:dir1}, and $\Sha(\Ep/\Q)$ is finite by \cite[Thm.~A and Rem.~(3)]{Rub87}; this is (b). If the Birch--Swinnerton-Dyer conjecture holds for $\Ep$, in the form $\rank\Ep(\Q)=\ord_{s=1}L(\Ep,s)$, then $p\mid\coefI$ implies $\rank\Ep(\Q)\ge2$ by Corollary~\ref{cor:analytic-rank}; this is (c). Parts (d) and (e), the Selmer form, are Proposition~\ref{prop:selmer} together with Corollary~\ref{cor:selmer-rank}. If the conjecture in (c) is taken to include the finiteness of $\Sha(\Ep/\Q)$, then (c) also follows from (e), applied with $\ell=7$, without Corollary~\ref{cor:analytic-rank}.
\end{proof}

Parts (a) and (b) use only \eqref{s08:eq:dir1}, hence neither Proposition~\ref{prop:size} nor the root number. Part (c), proved as above from the form $\rank\Ep(\Q)=\ord_{s=1}L(\Ep,s)$ of the conjecture, uses \eqref{s08:eq:dir2} and, through Corollary~\ref{cor:analytic-rank}, the identification of the sign of the functional equation with $\prod_vW_v(\Ep)$ taken from \cite[\S1]{Riz03} (see the section ``\ref{sec:status}''). Parts (d) and (e) use \eqref{s08:eq:dir2} and Lemma~\ref{lem:root-number}, but not this identification directly: in our argument only the product of the local root numbers enters, through \cite[Thm.~1.4]{DD10}, whose proof (given as \cite[Thm.~4.19]{DD10}) takes the identification as known. So if the Birch--Swinnerton-Dyer conjecture is taken to include the finiteness of $\Sha(\Ep/\Q)$, the conclusion of (c) follows from (e) without taking this identification from the secondary source \cite[\S1]{Riz03}.

\begin{remark}\label{rem:rank-details}
Unconditionally, Corollary~\ref{cor:rank} does not show that $p\mid\coefI$ implies that $\Ep(\Q)$ is infinite. Numerically, analytic rank $4$ occurs: for $p=3299$ the order of $L(\Ep,s)$ at $s=1$ is numerically $4$. The points $(44,180)$, $(65,471)$, $(92,852)$ and $(180,2404)$ on $y^2=x^3-52\,784$ are independent (certified with exact arithmetic: $\Ep(\Q)$ has no torsion, see Remark~\ref{s08:rem:bsd}, and the images of the four points in $\prod_\ell\Ep(\F_\ell)/2\Ep(\F_\ell)\cong\F_2^5$, $\ell\in\{5,11,17,23,29\}$, are linearly independent; their height pairing matrix has determinant $57.98\ldots$, computed numerically), so $\rank\Ep(\Q)\ge4$; a $2$-descent with PARI/GP \cite{PARI} gives $\rank\Ep(\Q)=4$, where the upper bound assumes the generalized Riemann hypothesis. Numerical evidence for $p\mid\coefI\iff\rank\Ep(\Q)\ge2$ at all primes $p\equiv23\pmod{36}$ below $10^6$ is given in Appendix~\ref{sec:appendix}.
\end{remark}

\begin{remark}\label{rem:gzk}
The theorems of Gross--Zagier \cite{GZ86} and Kolyvagin \cite{Kol88} concern curves of analytic rank at most $1$. Here the analytic rank is $0$ or at least $2$ (Corollary~\ref{cor:analytic-rank}). In the first case \cite{CW77} and \cite{Rub87} already give the finiteness of $\Ep(\Q)$ and $\Sha(\Ep/\Q)$; in the second, these theorems say nothing. So they contribute nothing to Corollary~\ref{cor:rank}.
\end{remark}

\begin{remark}\label{s08:rem:bsd}
Let $L(\Ep,1)\ne0$. Then $\Ep(\Q)$ and $\Sha(\Ep/\Q)$ are finite \cite[Thm.~1]{CW77}, \cite[Thm.~A and Rem.~(3)]{Rub87}, and the Birch--Swinnerton-Dyer conjecture for $\Ep$ predicts $\LamP=\#\Sha(\Ep/\Q)$. Indeed, $\Ep(\R)$ is connected and $\OmN$ is the N\'eron period (Lemma~\ref{lem:periods}(iii)), so the conjectured formula is $L(\Ep,1)/\OmN=\#\Sha(\Ep/\Q)\prod_\ell c_\ell/\#\Ep(\Q)_{\mathrm{tors}}^2$ with the Tamagawa numbers $c_\ell$; here $\Ep(\Q)_{\mathrm{tors}}$ is trivial and $\prod_\ell c_\ell=c_3c_p=2$. In detail, the reduction is good outside $3p$ (Lemma~\ref{lem:root-number}). At $p$ it has Kodaira type II, as the minimal model of Lemma~\ref{lem:periods}(iii) has $v_p(\Delta)=2$; so $c_p=1$. Over $\Q_3$, $\Ep$ is isomorphic to $y^2=x^3+1$ (Lemma~\ref{lem:root-number}), which after $x\mapsto x-1$ reads $y^2=x^3-3x^2+3x$ and has type III at $3$ by Tate's algorithm \cite[Ch.~IV, \S9]{ATAEC} ($b_2=-12$, $b_8=-9$); so $c_3=2$. A rational point of order $2$ would have $x^3=16p$, and one of order $3$ would have $x=0$, hence $y^2=-16p$, or $x^3=64p$; none of this is possible, as $-16p<0$ and as $16p$ and $64p$ are not cubes in $\Q$ (their $p$-adic valuation is $1$). Since $x\mapsto x^3$ is bijective on $\F_\ell$ for $\ell\equiv2\pmod3$, we have $\#\Ep(\F_5)=6$ and $\#\Ep(\F_{11})=12$, and reduction modulo $5$ and $11$ \cite[Prop.~VII.3.1(b)]{AEC} excludes rational points of any other prime order. The prediction agrees with the values $\LamP\in\{1,4\}$ for $L(\Ep,1)\ne0$ in Table~\ref{tab:examples} and with Remark~\ref{rem:Lambda-integral}; if it holds, the congruences of Remark~\ref{rem:Ca-squared} relate $\coefI$ to $\#\Sha(\Ep/\Q)$ modulo~$p$. Apart from the triviality of $\Ep(\Q)_{\mathrm{tors}}$, whose proof above does not use $L(\Ep,1)\ne0$ and applies without change to primes $p\equiv31\pmod{36}$, and which is used in Remark~\ref{rem:rank-details} and in Appendix~\ref{sec:appendix}, this remark is used elsewhere in the paper only in the discussion of \cite{BF24} in Section~\ref{sec:intro}.
\end{remark}

\newcommand{\siSig}{\tilde{\sigma}}                     
\newcommand{\siF}{\mathcal{F}}                          
\newcommand{\siFt}{\tilde{\mathcal{F}}}                 
\newcommand{\siLog}{\mathcal{L}}                        
\newcommand{\siChi}{\chi_{\mathrm{ns}}}                 
\newcommand{\siRes}[2]{(#1/#2)_{6}}                     
\newcommand{\siKo}{K^{1}}                               
\newcommand{\siW}{\mathbb{W}}                           
\newcommand{\siPair}[2]{\langle\!\langle #1,#2\rangle\!\rangle}
\newcommand{\siHe}{\mathcal{R}}                         
\newcommand{\siChar}{\operatorname{char}}               
\newcommand{\siTam}{\operatorname{Tam}}
\newcommand{\siMeas}{\operatorname{meas}}
\newcommand{\siT}{\omega_{\mathrm{T}}}                  

\section{The split case \texorpdfstring{$p\equiv31\pmod{36}$}{p congruent to 31 mod 36}}\label{sec:split}

Throughout this section $p\equiv31\pmod{36}$ is a prime; it splits in $\Kf$, and $\Ecm$ has good ordinary reduction at $p$. We prove Theorem~\ref{thm:main2} under Hypothesis~\ref{hyp:yang}, that is, assuming that the theta integral formula of Yang \cite[Thm.~2.6]{Yang97}, which we use as a black box, holds, as stated there, in our situation, where $2$ is inert in $\Kf$, and that \cite[Lemma~2.1]{Yang97}, which fixes the normalization of the Weil representation in that formula, holds at the place~$2$ with its properties (i)(b) and (ii).

The proof has four steps. (1) A theta series $T_{\siChi}(\tau_u)$ at a CM point (the notation is fixed in Section~\ref{s09:ss:notation}) is a nonzero multiple of an elliptic Gauss sum $G_0$ formed with values of $\siSig$ at $\bar\lambda$-division points (Lemma~\ref{lem:theta-resolvent}). (2) The $p$-adic valuation of $G_0$ detects whether $p\mid\coefII$ (Proposition~\ref{prop:split-gauss}); here the $p$-adic $\sigma$-function of \cite{MT91} enters. (3) Under Hypothesis~\ref{hyp:yang}, Yang's formula gives $|T_{\siChi}(\tau_u)|^2=\frac{3^{9/4}}{4\pi}pL(\Ep,1)$ (Proposition~\ref{prop:root-formula}); the local computations are Proposition~\ref{prop:eigencharacters} and Lemmas~\ref{lem:dyadic} and~\ref{lem:inertia}. (4) Hence $|G_0|^2=2^{7/3}3^{3/2}p^{5/6}\LamP$ (Proposition~\ref{prop:G0-form}), and the integrality of $G_0$ together with the bound $\LamP<p$ (Lemma~\ref{lem:split-bound}), which rests on the modularity of $\Ep$ at level $9p^2$ (Lemma~\ref{lem:split-modularity}), gives Theorem~\ref{thm:main2}; assertion~(1) also uses the rationality of $\LamP$ (theorem of Manin and Drinfeld), and assertion~(4) the theorem of Coates and Wiles. This section uses Section~\ref{sec:normalizations}, Lemma~\ref{lem:root-number} and the notation of Section~\ref{sec:rank} for root numbers; of Sections~\ref{sec:charp}--\ref{sec:bridge} it uses only the classical Lemma~\ref{lem:sigma-theta}; and the proof of Lemma~\ref{lem:split-modularity} follows that of Lemma~\ref{lem:modularity}, with the cited results (Sh), (NF), (Ca), (Cr) of Section~\ref{sec:mainI}. Most proofs of the auxiliary results are given in Appendices~\ref{sec:split-arith} and~\ref{sec:split-local}.

Besides the hypothesis, a few further points remain open; each is named where it enters, and all are listed in the section ``\ref{sec:status}''. That the sign of the functional equation of $L(\Ep,s)$ is the product of the local root numbers has been checked only in secondary sources; within this section it is used only in Remark~\ref{rem:split-BSD}, not in the proof of Theorem~\ref{thm:main2} (see the proof of Lemma~\ref{lem:yang-condition}). We cite \cite[Lemma~2.1]{Yang97} at the places $\infty$, $3$ and $\ell\equiv2\pmod3$, $\ell\ge5$; its proof refers to \cite{Kud94} and \cite{HKS96}, which we have not consulted (Remark~\ref{s09:rem:hypothesis}). Several classical formulas and standard facts are cited at places that we have not checked against the original texts, or are used without a checked reference. The routine identification used for the rationality of $\LamP$ is not stated literally in the sources we used.

\subsection{Notation}\label{s09:ss:notation}

Let $\rho=e^{2\pi i/3}$, $\cO=\Z[\rho]$ and $\sqmt=1+2\rho$; $\pi\in\cO$ is \emph{primary} if $\pi\equiv2\pmod3$. We have $p\equiv3\pmod4$, $p\equiv4\pmod9$, $\frac{p-1}6\equiv5\pmod6$ and $\frac{p-1}3\equiv1\pmod3$. Put $n_j:=j\frac{p-1}6$ for $j\in\{1,5\}$; then $n_5=\frac56(p-1)\equiv1\pmod6$, $n_5\le p-2$ and $n_5=6\cdot\frac{5p-11}{36}+1$, so $\coefII=\sigc{n_5}$ and $\BII=n_5!\,\coefII$. The notation of this section is collected in Table~\ref{tab:split-notation} in Appendix~\ref{sec:split-arith}.

Fix $u\in\Z$ with $u^2-u+1\equiv0\pmod{p^2}$; modulo $p^2$ the solutions are $u$ and $1-u$. Put $\tau_u:=(u+\rho)/p^2$, $\bar\lambda_u:=(p,u+\rho)$ and $\lambda_u:=\overline{\bar\lambda_u}=(p,\rho-u+1)$; thus $\lambda_{1-u}=\bar\lambda_u$, and by Hensel's lemma $\rho\equiv u-1$ and $\sqmt\equiv2u-1$ modulo $\lambda_u^2$. Let $\bar\lambda$ generate $\bar\lambda_u$ and $\lambda:=\overline{\bar\lambda}$, so that $\lambda\bar\lambda=p$.

For a prime ideal $\mathfrak l\nmid6$ and an $\mathfrak l$-adic unit $x$, let $\siRes{x}{\mathfrak l}\in\mu_6$ be the root of unity congruent to $x^{(N\mathfrak l-1)/6}$ modulo $\mathfrak l$ (unique, as $\mu_6\to(\cO/\mathfrak l)^\times$ is injective), and $(x/\mathfrak l)_2:=\siRes{x}{\mathfrak l}^3$, $(x/\mathfrak l)_3:=\siRes{x}{\mathfrak l}^2$. As $\overline{\siRes{x}{\mathfrak l}}=\siRes{\bar x}{\bar{\mathfrak l}}$, we have $\siRes{b}{\bar\lambda_u}=\siRes{b}{\lambda_u}^{-1}$ for $b\in\Z$ prime to $p$. For $j\in\{1,5\}$ the Dirichlet character $\chi_j:=\siRes{\cdot}{\bar\lambda_u}^{j}$ modulo $p$ has order $6$ and satisfies $\chi_j(b)\equiv b^{n_j}\pmod{\bar\lambda_u}$ and $\chi_j(-1)=(-1)^{j(p-1)/6}=-1$. We write $\siChi:=\chi_5=\siRes{\cdot}{\lambda_u}$ (``ns'' for ``nonstructural''): it is the character that occurs at $p$ in Yang's formula (Lemma~\ref{lem:inertia}), whereas for the \emph{structural} character $\chi_1$ the corresponding Gauss sum vanishes for reasons of symmetry (Proposition~\ref{prop:split-gauss}(1)). Let $\chi_{-4}=\legendre{-1}{\cdot}$ and $\chi_{-8}=\legendre{-2}{\cdot}$; on $\Z_2^\times$, $\chi_{-8}(m)$ is $1$ for $m\equiv1,3$ and $-1$ for $m\equiv5,7\pmod8$, and $\chi_{-8}(m)\legendre{2}{m}=\chi_{-4}(m)$. For a Dirichlet character $\chi''$ modulo $p$ let
\[
T_{\chi''}(\tau):=\sum_{m\ge1}\chi_{-4}(m)\chi''(m)\,e^{2\pi im^2\tau/8},\qquad g(\bar\chi''):=\sum_{b\bmod p}\bar\chi''(b)\,e^{2\pi ib/p};
\]
thus $|g(\bar\chi'')|=\sqrt p$ for primitive $\chi''$.

As in Section~\ref{sec:normalizations}, $\Lat=\OmL\cO$ has $g_2=0$ and $g_3=\frac12$, and $\sigma(z)=\sum_n\sigc{n}z^n$; here $\sigc{n}=0$ unless $n\equiv1\pmod6$, since $\sigma(\xi z)=\xi\sigma(z)$ for $\xi\in\mu_6$. For a lattice $L'$ let $\operatorname{vol}(L')$ be the area of $\C/L'$; so $\operatorname{vol}(\Lat)=\frac{\sqrt3}2\OmL^2$. (In Section~\ref{sec:lvalue}, $A$ denotes this area divided by $\pi$.) For $w\in\Lat$ let $\kappa(w):=\zeta(z+w)-\zeta(z)$ (the quasi-period map; it is $\eta_{\Lat}$ of Section~\ref{sec:diagonal}, not the series $\kappa$ of Lemma~\ref{lem:formal}), and let $\varepsilon_{\Lat}(w)$ be $1$ if $w\in2\Lat$ and $-1$ otherwise; then $\sigma(z+w)=\varepsilon_{\Lat}(w)e^{\kappa(w)(z+w/2)}\sigma(z)$ \cite[\S20$\cdot$421 with Example~1 there, and \S20$\cdot$411]{WW}. Put
\[
\siSig(z;L'):=e^{-\pi|z|^2/(2\operatorname{vol}(L'))}\,\sigma(z;L'),\qquad\siSig:=\siSig(\cdot\,;\Lat);
\]
then $\siSig(cz;cL')=c\,\siSig(z;L')$ for $c\in\C^\times$. The number $z_1:=2p\OmL/\bar\lambda^2$ represents a point $P\in\Ecm[\bar\lambda]\smallsetminus\{O\}$, as $\bar\lambda z_1=2\OmL\lambda\in\Lat$ and $z_1\notin\Lat$. The \emph{elliptic Gauss sums} are $G_0^{(j)}:=\sum_{b=1}^{p-1}\bar\chi_j(b)\,\siSig(bz_1)$ for $j\in\{1,5\}$, and $G_0:=G_0^{(5)}$. We fix an embedding $\iotap\colon\Qbar\hookrightarrow\Cp$ with $v_p(\iotap(\bar\lambda))=1$, where $v_p(p)=1$; then $\iotap(\Kf)\subset\Qp$, $\iotap(\rho)\equiv-u\pmod p$, and $\iotap\circ\bar\chi_j=\siT^{-n_j}$, where $\siT$ is the Teichm\"uller character of $\Fp^\times$. Let $\mathfrak m_{\Cp}$ be the maximal ideal of the ring of integers of $\Cp$.

The curve $\Ep$ is $y^2=x^3-16p$ (here $\pst=-p$), with complex multiplication by $\cO$. Let $\OmN$ be its N\'eron period, $\LamP=L(\Ep,1)/(2\OmN)$, $\NE$ its conductor, $W_v(\Ep)$ and $W(\Ep)$ its local and global root numbers as in Section~\ref{sec:rank}, and $\aE{q}$ its Frobenius traces. Let $\Hchar=\prod_v\Hchar_v$ be the Hecke character of $\Ep$ over $\Kf$, viewed on the idele class group, with $\Hchar_\infty(z)=z^{-1}$; put $\Hchar(\mathfrak q):=\Hchar_{\mathfrak q}(\pi)$ for an unramified prime $\mathfrak q=(\pi)$, and let $\fcond$ be the conductor of $\Hchar$ (see Lemma~\ref{lem:split-hecke}(c)). Yang's unitary character is $\chi:=\Hchar\,\|\cdot\|_{\A_{\Kf}}^{1/2}$ (for the choice of $\Hchar$ rather than $\overline{\Hchar}$ see Remark~\ref{rem:choice-chi}); thus $\chi_\infty(z)=|z|/z$, $\chi(\mathfrak q)=\Hchar(\mathfrak q)N\mathfrak q^{-1/2}$, and $\chi_v=\Hchar_v$ on local units. As $\Kf_{\lambda_u}=\Qp$, the restriction $\chi':=\chi_{\lambda_u}|_{\Zp^\times}=\Hchar_{\lambda_u}|_{\Zp^\times}$ is, by Lemma~\ref{lem:split-hecke}(c), a Dirichlet character modulo $p$; Lemma~\ref{lem:inertia} identifies it with $\siChi$.

\subsection{Arithmetic of the twisted curve}\label{s09:ss:arith}

We use Lemma~\ref{lem:periods}: parts (i) and (ii) give $g_3(\cO)>0$ and $\OmL=(2g_3(\cO))^{1/6}=2^{1/6}\Gamma(\frac13)^3/(2\pi)$, and part (iii), which holds for every prime $p\equiv3\pmod4$, gives a global minimal model of $\Ep$ with discriminant $-27p^2$ and N\'eron differential $dx/y$, and $2\OmN=\Gamma(\frac13)^3/(\pi p^{1/6})$.

\begin{lemma}\label{lem:split-lattice}
We have $\Delta(\Lat):=g_2(\Lat)^3-27g_3(\Lat)^2=-\frac{27}4$, and if $\Z+\Z\tau=c\Lat$ with $\operatorname{Im}\tau>0$ and $c\in\C^\times$, then $|\eta(\tau)|^{24}=\frac{27}4|c|^{-12}(2\pi)^{-12}$, with the Dedekind eta function $\eta$.
\end{lemma}

\begin{proof}
The first assertion follows from $g_2(\Lat)=0$ and $g_3(\Lat)=\frac12$, the second from $\Delta(c\Lat)=c^{-12}\Delta(\Lat)$ and Jacobi's product formula $\Delta(\Z+\Z\tau)=(2\pi)^{12}\eta(\tau)^{24}$ \cite[Chs.~IV--VIII]{Cha} (location not checked against the text).
\end{proof}

\begin{lemma}\phantomsection\label{lem:split-local}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Ep$ has good reduction at every prime $\ell\notin\{3,p\}$, and $\aE{2}=0$.
\item At $p$ the reduction has Kodaira type II and conductor exponent $f_p=2$. Over $\Q_3$, $\Ep$ is isomorphic to $y^2=x^3-1$, of type III with $f_3=2$. Hence $\NE=9p^2$.
\end{enumerate}
\end{lemma}

The proof, by Tate's algorithm, is given in Appendix~\ref{sec:split-arith}. The root number of $\Ep$ is $W(\Ep)=+1$ (Lemma~\ref{lem:root-number}).

\begin{lemma}\phantomsection\label{lem:split-hecke}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L(\Ep,s)=L(\Hchar,s)$. For a prime $\mathfrak q=(\pi)$ of degree one with $q=N\mathfrak q\notin\{2,3,p\}$, $\Hchar(\mathfrak q)$ is the root of $X^2-\aE{q}X+q$ lying in $\mathfrak q$; in particular $\Hchar(\mathfrak q)\in\cO$. $\Hchar$ is unramified at all primes not dividing $3p$, and $\Hchar(\bar{\mathfrak a})=\overline{\Hchar(\mathfrak a)}$ for ideals $\mathfrak a$ prime to $3p$; moreover $\Hchar\circ c=\overline{\Hchar}$ as idele class characters, where $c$ denotes complex conjugation.
\item $\chi_\infty(z)=|z|/z$, the restriction of $\chi$ to $\A_\Q^\times$ is the quadratic character $\varepsilon_{\Kf/\Q}$, and $L(s,\chi)=L(\Ep,s+\frac12)$ as finite Euler products; in particular $L(\frac12,\chi)=L(\Ep,1)$. Moreover $\chi_2$ is unramified, with $\chi_2(2)=-1$.
\item The conductor of $\Hchar$ and of $\chi$ is $\fcond=\sqmt\,\lambda\bar\lambda$: the exponent is $1$ at each of the three primes dividing $3p$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:split-arith}.

\subsection{An elliptic Gauss sum}\label{s09:ss:gauss}

\begin{lemma}\label{lem:theta-resolvent}
For $j\in\{1,5\}$ one has
\[
T_{\chi_j}(\tau_u)=\frac{\pi i\,\eta(\tau_u)^3\,\bar\lambda^2}{g(\bar\chi_j)\,p^2\,\OmL}\,G_0^{(j)},
\]
and the factor in front of $G_0^{(j)}$ is nonzero; in particular $T_{\chi_j}(\tau_u)=0$ if and only if $G_0^{(j)}=0$.
\end{lemma}

\begin{proof}
For a primitive odd character $\chi''$ modulo $p$ we have $\sum_{b\bmod p}\bar\chi''(b)e^{2\pi ibm/p}=\chi''(m)g(\bar\chi'')$, and the cosine terms cancel, so $\chi''(m)=\frac{i}{g(\bar\chi'')}\sum_b\bar\chi''(b)\sin(2\pi bm/p)$. With Jacobi's series $\vartheta_1(z|\tau):=2\sum_{m\ge1}\chi_{-4}(m)e^{2\pi im^2\tau/8}\sin(\pi mz)$ (in the notation of \cite[\S21$\cdot$11]{WW} used in Section~\ref{sec:diagonal} this is $\vartheta_1(\pi z|\tau)$; so the function $\vartheta(z,\tau)$ of Section~\ref{sec:diagonal} is $-\vartheta_1(z|\tau)$) this gives
\begin{equation}\label{s09:eq:T-theta}
T_{\chi_j}(\tau)=\frac{i}{2g(\bar\chi_j)}\sum_{b=1}^{p-1}\bar\chi_j(b)\,\vartheta_1\bigl(\tfrac{2b}p\big|\tau\bigr).
\end{equation}
For $L_\tau:=\Z+\Z\tau$ we have $\sigma(z;L_\tau)=e^{\kappa_\tau(1)z^2/2}\vartheta_1(z|\tau)/\vartheta_1'(0|\tau)$ by Lemma~\ref{lem:sigma-theta} (whose theta function is $-\vartheta_1$), where $\kappa_\tau$ is the quasi-period map of $L_\tau$, and $\vartheta_1'(0|\tau)=2\pi\eta(\tau)^3$ \cite[Chs.~IV--VIII]{Cha} (location not checked against the text). Next, $L_u:=L_{\tau_u}=p^{-2}\bar\lambda^2\cO$: $\tau_u$ is a root of the primitive form $p^2\tau^2+(1-2u)\tau+(u^2-u+1)/p^2$ of discriminant $-3$, and $p^2L_u=p^2\Z+(u+\rho)\Z$ is an $\cO$-ideal of index $p^2$ (as $\rho(u+\rho)=(u-1)(u+\rho)-(u^2-u+1)$) contained in $\bar\lambda^2\cO$, which also has index $p^2$ (as $u+\rho\equiv0\pmod{\bar\lambda}$, $N(u+\rho)\equiv0\pmod{p^2}$ and $u+\rho\not\equiv0\pmod{\lambda}$). For any lattice $L'$ the $\R$-linear extension of its quasi-period map is $\kappa'(w)=e_1w+e_2\bar w$, and Legendre's relation $\kappa'(\omega_1)\omega_2-\kappa'(\omega_2)\omega_1=2\pi i$ for a basis $(\omega_1,\omega_2)$ of $L'$ with $\operatorname{Im}(\omega_2/\omega_1)>0$ \cite[\S20$\cdot$411; for the orientation \S20$\cdot$12, Note]{WW} gives $e_2=\pi/\operatorname{vol}(L')$; if $\rho L'=L'$, then $\zeta(\rho z)=\rho^{-1}\zeta(z)$ gives $e_1=0$. Hence, for $L'\in\{L_u,\Lat\}$,
\begin{equation}\label{s09:eq:kappa}
\kappa'(w)=\pi\bar w/\operatorname{vol}(L'),
\end{equation}
and $\vartheta_1(z|\tau_u)=2\pi\eta(\tau_u)^3\siSig(z;L_u)$ for real $z$. With $c:=\bar\lambda^2/(p^2\OmL)$ we have $L_u=c\Lat$ and $\frac{2b}p=c\,bz_1$, so $\siSig(\frac{2b}p;L_u)=c\,\siSig(bz_1)$, and \eqref{s09:eq:T-theta} gives the formula. The factor is nonzero, since $\eta$ has no zeros and $|g(\bar\chi_j)|=\sqrt p$.
\end{proof}

\begin{lemma}\label{lem:mazur-tate}
Let $(x,y)=(\wp,\wp')$ be the coordinates of $\Ecm\colon y^2=4x^3-\frac12$, and let $t=-2x/y$ be the parameter of the formal group $\hat E$ of $\Ecm$ (for the model $y_W^2=x^3-\frac18$, $y_W=y/2$, of Section~\ref{sec:lvalue} this is $t=-x/y_W$, with invariant differential $\omega_{\mathrm{inv}}=dx/(2y_W)=dx/y$), and $z(t)=\log_{\hat E}(t)\in t+t^2\Q[[t]]$. If $p\equiv1\pmod3$ and $p\ge7$, then $\siF(t):=\sigma(z(t))\in t+t^2\Zp[[t]]$.
\end{lemma}

\begin{lemma}\label{lem:canonical-coordinate}
Via $\iotap$, $\Zp=\cO_{\bar\lambda_u}$, and the action of $\cO$ on the height-one formal group $\hat E$ over $\Zp$ extends continuously to endomorphisms $[a]$, $a\in\Zp$, with $\log_{\hat E}\circ[a]=a\log_{\hat E}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $s(t):=\frac1{p-1}\sum_{\xi\in\mu_{p-1}}\xi^{-1}[\xi](t)\in t+t^2\Zp[[t]]$ is a coordinate with $s\circ[\xi]=\xi s$ for $\xi\in\mu_{p-1}$. \textup{(}It is unrelated to the coordinate $s$ of Lemma~\textup{\ref{lem:s-coordinate}} and to the numbers $\sinv{m}$ of Section~\textup{\ref{sec:normalizations}}.\textup{)}
\item $\iotap(\Ecm[\bar\lambda])\subset\hat E(\mathfrak m_{\Cp})$, and in the coordinate $s$ its points $\ne O$ are the $\siT(b)s_P$, $b\in\Fp^\times$, where $s_P:=s(\iotap P)$ has $v_p(s_P)=\frac1{p-1}$; for $b\in\Z$ prime to $p$, $s(\iotap(bP))=\siT(b)s_P$. Moreover, $\ker[p]$ has exactly $p$ elements in $\hat E(\mathfrak m_{\Cp})$, so $\iotap(\Ecm[\bar\lambda])$ is the set of points of $\iotap(\Ecm[p])$ that reduce to $O$.
\item If $\alpha_1\in\cO$ and $\alpha_1\equiv1\pmod{\bar\lambda}$, then $[\alpha_1]$ is the identity on $\hat E[\bar\lambda]$.
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:resolvent-integrality}
Let $\siLog(s):=\log_{\hat E}(t(s))$ and $\siFt(s):=\siF(t(s))=\sigma(\siLog(s))=\sum_j\tilde a_js^j\in s+s^2\Zp[[s]]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\siLog(s)\in s+s^p\Qp[[s^{p-1}]]$; hence $\tilde a_j=\sigc{j}$ for $1\le j\le p-2$, and these $\sigc{j}$ lie in $\Zp$.
\item $\tilde a_j=0$ for $j\not\equiv1\pmod6$.
\item For $1\le\nu\le p-2$ let $G_p(\nu):=\sum_{b\in\Fp^\times}\siT(b)^{-\nu}\siFt(\siT(b)s_P)$. Then $G_p(\nu)=(p-1)s_P^{\nu}(\sigc{\nu}+h_\nu)$ with $v_p(h_\nu)\ge1$; so $v_p(G_p(\nu))=\frac{\nu}{p-1}$ if $p\nmid\sigc{\nu}$, and $v_p(G_p(\nu))\ge\frac{\nu}{p-1}+1$ if $p\mid\sigc{\nu}$.
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:compare}
For $1\le b\le p-1$ the number $\siSig(bz_1)$ is algebraic, and $\iotap(\siSig(bz_1))=\siFt(\siT(b)s_P)$. Consequently $\iotap(G_0^{(j)})=G_p(n_j)$ for $j\in\{1,5\}$.
\end{lemma}

The proofs of Lemmas~\ref{lem:mazur-tate}--\ref{lem:compare} are given in Appendix~\ref{sec:split-arith}. Lemma~\ref{lem:mazur-tate} rests on \cite[Thm.~1.3]{MST06}, the form of the result of \cite{MT91} given there, and Lemma~\ref{lem:canonical-coordinate} on Lubin--Tate theory. The proof of Lemma~\ref{lem:compare} uses the identities (F1) $\sigma(mz)=\psi_m(z)\sigma(z)^{m^2}$ for $m\in\Z$, with the division polynomial $\psi_m\in\Q[\wp,\wp']$, and (F2) $\sigma(\alpha_1z)=\psi_{\alpha_1}(z)\sigma(z)^{N\alpha_1}$ for $\alpha_1\in\cO$, with $\psi_{\alpha_1}\in\Kf[\wp,\wp']$; both also hold with $\siSig$ in place of $\sigma$. (These $\psi_m$ are not the additive characters $\psi_v$ of Section~\ref{s09:ss:yang}.) It characterizes $X:=\siSig(z_1)$ by two relations among values at $P$: (R1) $X^{p(p+2)}\psi_{p+1}(P)=1$ and $X^{p(p-2)}\psi_{p-1}(P)=-1$, which follow from (F1) and \eqref{sD:eq:quasi}, as $pz_1\in2\Lat$ and $z_1\overline{pz_1}\in\R$; and (R2) $X^{N\alpha_1-1}\psi_{\alpha_1}(P)=1$ for an element $\alpha_1=a'+b'\rho\in\cO$ with $\alpha_1\equiv1\pmod{\bar\lambda}$ and $\alpha_1\equiv2\pmod\lambda$ fixed there, which follows from (F2) and \eqref{sD:eq:quasi}, as $w:=(\alpha_1-1)z_1\in2\Lat$ and $\operatorname{Im}(z_1\bar w)/\operatorname{vol}(\Lat)=-4b'$. We use (F1), (R1) and (R2) below.

\begin{proposition}\phantomsection\label{prop:split-gauss}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $G_0^{(1)}=0$, and $T_{\chi_1}(\tau_u)=0$.
\item $v_p(\iotap(G_0))=\frac56$ if $p\nmid\coefII$, and $v_p(\iotap(G_0))\ge\frac{11}6$ if $p\mid\coefII$.
\item If $T_{\siChi}(\tau_u)=0$, then $p\mid\coefII$.
\item \textup{(a)} $G_0$ is integral at all places above primes $\ell\nmid6p$. \textup{(b)} $v_p(\iotap(\overline{G_0}))\ge0$. \textup{(c)} $G_0=6\sum_{b\in\Fp^\times/\mu_6}\bar\chi_{\mathrm{ns}}(b)\,\siSig(bz_1)$. \textup{(d)} At every place above $2$, resp.\ $3$, $v_2(G_0)\ge\frac76$, resp.\ $v_3(G_0)\ge\frac34$ \textup{(}with $v_\ell(\ell)=1$\textup{)}; the same holds for $\overline{G_0}$.
\item If $\gamma\in\Gal(\Qbar/\Kf)$ and $\gamma(P)=cP$ with $c\in\Z$ prime to $p$, then $\gamma(G_0)=\siChi(c)\,G_0$; in particular $G_0^6\in\Kf$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \eqref{sD:eq:quasi}, as $pz_1\in2\Lat$ and $z_1\overline{pz_1}\in\R$, the number $\siSig(kz_1)$ depends only on $k\bmod p$ for $k\in\Z$; we use this when reindexing.

(1), (4)(c). For $\xi\in\mu_6$ choose $b_\xi\in\Z$ with $b_\xi\equiv\xi\pmod{\bar\lambda}$. Then $w:=(b_\xi-\xi)bz_1\in2\Lat$, and the phase in \eqref{sD:eq:quasi} for $\siSig(b_\xi bz_1)=\siSig(\xi bz_1+w)$ is $\exp(\pi ib^2|z_1|^2b_\xi\operatorname{Im}(\xi)/\operatorname{vol}(\Lat))=e^{4\pi i\epsilon b^2b_\xi}=1$ with $\epsilon\in\{0,\pm1\}$; with $\siSig(\xi z)=\xi\siSig(z)$ we get $\siSig(b_\xi bz_1)=\xi\siSig(bz_1)$. Since $\chi_j(b_\xi)\equiv\xi^{n_j}\pmod{\bar\lambda}$, $\chi_j(b_\xi)=\xi^{n_j}$, and reindexing $b\mapsto b_\xi b$ gives $G_0^{(j)}=\xi^{1-n_j}G_0^{(j)}$. For $j=1$, $n_1\equiv5\pmod6$, so a primitive $\xi$ gives $G_0^{(1)}=0$, and $T_{\chi_1}(\tau_u)=0$ by Lemma~\ref{lem:theta-resolvent}. For $j=5$ the summands are constant on the cosets $b\mu_6$; this is (4)(c).

(2) By Lemmas~\ref{lem:compare} and~\ref{lem:resolvent-integrality}(c) with $\nu=n_5\le p-2$: $\iotap(G_0)=G_p(n_5)$, and $n_5/(p-1)=\frac56$. (3) If $T_{\siChi}(\tau_u)=0$, then $G_0=0$ by Lemma~\ref{lem:theta-resolvent}, and (2) excludes $p\nmid\coefII$.

(4)(b) $\overline{\siSig(z)}=\siSig(\bar z)$ as $\bar\Lat=\Lat$, so $\overline{G_0}=\sum_b\siChi(b)\siSig(b\bar z_1)$, where $\bar z_1=2p\OmL/\lambda^2$ represents $\bar P\in\Ecm[\lambda]$. Under $\iotap$, $\bar P$ reduces to a point $\tilde{\bar P}$ of order $p$, since the kernel of reduction on $\Ecm[p]$ is $\Ecm[\bar\lambda]$ (Lemma~\ref{lem:canonical-coordinate}(b)). The relation (R1) holds for $\bar z_1$ as well, and $\psi_{p+1}(\bar P)$ is a $p$-adic unit: the division polynomials of a model with good reduction are integral \cite[Exercise~3.7]{AEC} (location not checked against the text; the $\psi_m$ used here and those of \cite{AEC} agree up to the sign $(-1)^{m+1}$), and the reduction of $\psi_{p+1}$ does not vanish at $\tilde{\bar P}$, since $(p+1)\tilde{\bar P}=\tilde{\bar P}\ne O$ (see the proof of Lemma~\ref{sD:lem:claim}). Hence $v_p(\iotap(\siSig(\bar z_1)))=0$, and $\siSig(b\bar z_1)=\psi_b(\bar P)\siSig(\bar z_1)^{b^2}$ with integral $\psi_b(\bar P)$ gives (4)(b).

(4)(a), (d). Let $\ell\ne p$ and let $\mathfrak L$ be a place of $\Qbar$ above $\ell$. By Lemma~\ref{sD:lem:claim}, $v_{\mathfrak L}(\siSig(z_R))=-\frac1{12}v_\ell(\Delta(\Lat))$ for every $z_R\in\{bz_1,b\bar z_1\}$, $1\le b\le p-1$; by Lemma~\ref{lem:split-lattice} this is $\frac16$ for $\ell=2$, $-\frac14$ for $\ell=3$ and $0$ for $\ell\ge5$. So all summands of $G_0$ and $\overline{G_0}$ are integral above $\ell\ge5$, $\ell\ne p$, which is (4)(a); with (4)(c), $v_2(G_0)\ge1+\frac16$ and $v_3(G_0)\ge1-\frac14$, and the same for $\overline{G_0}$, as complex conjugation permutes the places above $2$, resp.\ $3$.

(5) By the proof of Lemma~\ref{lem:compare}, $X=\siSig(z_1)$ is the only solution of (R1), (R2), so $X=\mathcal M(P)$ for a fixed Laurent monomial $\mathcal M$ in $\psi_{p\pm1}(P)$, $\psi_{\alpha_1}(P)$ with coefficients in $\Kf$. For $\gamma\in\Gal(\Qbar/\Kf)$, $\gamma(P)\in\Ecm[\bar\lambda]\cong\Z/p\Z$, so $\gamma(P)=cP$, and $\siSig(cz_1)$ satisfies (R1), (R2) for $cP$ (as $pcz_1\in2\Lat$, $cz_1\overline{pcz_1}\in\R$ and $\operatorname{Im}(cz_1\overline{cw})/\operatorname{vol}(\Lat)=-4c^2b'$ with $w$, $b'$ as in (R2)). Hence $\gamma(X)=\siSig(cz_1)$, and by (F1) $\gamma(\siSig(bz_1))=\psi_b(cP)\siSig(cz_1)^{b^2}=\siSig(cbz_1)$. As $\siSig(kz_1)$ depends only on $k\bmod p$, $\gamma(G_0)=\sum_b\bar\chi_{\mathrm{ns}}(b)\siSig(cbz_1)=\siChi(c)G_0$. Since $\siChi(c)^6=1$, we get $\gamma(G_0^6)=G_0^6$ for all $\gamma\in\Gal(\Qbar/\Kf)$, i.e., $G_0^6\in\Kf$.
\end{proof}

\par\vskip 0pt plus 4\baselineskip\penalty-100\vskip 0pt plus -4\baselineskip
\vskip 4\baselineskip\penalty9999\vskip -4\baselineskip\vskip 0pt
\subsection{Modularity and a size bound}\label{s09:ss:bound}

\begin{lemma}\label{lem:split-modularity}
Let
\[
\theta_\Hchar(z):=\sum_{(\mathfrak a,\fcond)=1}\Hchar(\mathfrak a)\,e^{2\pi iN\mathfrak a\,z},
\]
the sum over the integral ideals of $\cO$ prime to $\fcond=\sqmt\,\lambda\bar\lambda$ \textup{(}Lemma~\textup{\ref{lem:split-hecke}(c))}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\theta_\Hchar(z)=\sum_{n\ge1}\aE{n}e^{2\pi inz}$ is a newform in $S_2(\Gamma_0(\NE))$, $\NE=9p^2$, and $L(\theta_\Hchar,s)=L(\Ep,s)=L(\Hchar,s)$; in particular $L(\Ep,s)$ continues to an entire function.
\item $\Ep$ is isogenous over $\Q$ to the elliptic curve $E_{\theta_\Hchar}$ attached to the rational newform $\theta_\Hchar$, as in Section~\textup{\ref{sec:mainI}}.
\item $\theta_\Hchar|W_{\NE}=\varepsilon_N\,\theta_\Hchar$ with $\varepsilon_N\in\{\pm1\}$. Put $W:=-\varepsilon_N$ and
\[
L^*(\Ep,s):=\NE^{s/2}(2\pi)^{-s}\Gamma(s)L(\Ep,s).
\]
Then
\[
L^*(\Ep,2-s)=W\,L^*(\Ep,s),\qquad L(\Ep,1)=(1+W)\sum_{n\ge1}\frac{\aE{n}}n\,e^{-2\pi n/(3p)} .
\]
In particular $W=+1$ if $L(\Ep,1)\ne0$.
\end{enumerate}
\end{lemma}

The proof, given in Appendix~\ref{sec:split-arith}, follows that of Lemma~\ref{lem:modularity} with the cited results of Shimura, Darmon--Diamond--Taylor, Ribet, Carayol and Cremona used there. It identifies Shimura's Hecke character with $\Hchar$ without a density argument; the ideals of norm $p$ and $p^2$ are $\lambda$, $\bar\lambda$, $\lambda^2$, $(p)$ and $\bar\lambda^2$, none of them prime to $\fcond$, and the nebentypus is trivial. That the sign $W$ equals the root number $W(\Ep)$ is not used here (see Remark~\ref{rem:split-BSD}).

\begin{lemma}\label{lem:split-bound}
For every prime $p\equiv31\pmod{36}$,
\begin{gather*}
|L(\Ep,1)|\le\sqrt{6p}\,\bigl(4+\log(0.152\,p)\bigr),\\
|\LamP|\le0.4003\,p^{2/3}\bigl(4+\log(0.152\,p)\bigr)<p .
\end{gather*}
\end{lemma}

The proof is given in Appendix~\ref{sec:split-arith}. It starts from the series in Lemma~\ref{lem:split-modularity}(c), uses only $|1+W|\le2$, and bounds $|\aE{n}|$ by Hasse's bound $|\aE{q}|\le2\sqrt q$ at the primes $q$ of good reduction, a standard fact for which we have not checked a reference against the text.

\subsection{Yang's formula}\label{s09:ss:yang}

We use the setting of \cite{Yang97}. In the notation there, the CM field is $\Kf$ and the totally real field is $\Q$; Yang's $\delta$ and $\Delta$ are $\sqmt$ and $-3$, and we write $-3$ for $\Delta$, which denotes discriminants elsewhere in this section. Let $\siKo$ be the norm-one torus of $\Kf/\Q$, $\siKo_v$ its local points, $[\siKo]:=\siKo(\Q)\backslash\siKo(\A)$ and $\nu(z):=z/\bar z$. Yang's character $\eta$ of $[\siKo]$ is trivial (this $\eta$ is not the Dedekind eta function of Lemma~\ref{lem:split-lattice}), and $\alpha:=\frac16$. The additive characters are $\psi_\infty(x)=e^{2\pi ix}$ and $\psi_\ell(x)=e^{-2\pi i\{x\}_\ell}$, with the $\ell$-adic fractional part $\{x\}_\ell$, so $\prod_v\psi_v=1$ on $\Q$; $\psi_{\Kf_v}:=\psi_v\circ\Tr$; measures are self-dual. Let $\siW=\Kf$ with the symplectic form $\siPair{x}{y}=\frac\alpha2\Tr(\sqmt x\bar y)$, polarized as $\siW=\Q\sqmt\oplus\Q$ with $e_W=\sqmt$ and $f_W=-1/(3\alpha)=-2$, so $\siPair{e_W}{f_W}=1$. Let $\omega_{\alpha,\chi}$ be the Weil representation of $\siKo_v$ on $S(\Q_v)$ in the Schr\"odinger model \cite[(2.20)]{Yang97}, normalized by the splitting of \cite[Lemma~2.1]{Yang97}. There $H:=U(1,1)$ is the isometry group of $\Kf\oplus\Kf$ with the skew-Hermitian form $\sqmt x_1\bar x_2-\sqmt y_1\bar y_2$ \cite[p.~29]{Yang97} (denoted $G(W+W_-)$ there), whose symplectic $\Q$-space is $\siW+\siW_-$, with $\frac\alpha2\Tr$ of that form \cite[p.~30]{Yang97}. The splitting for $H$ is fixed by requiring that $\phi\mapsto(h\mapsto\omega(h)\phi(0))$ maps into the induced representation $I(0,\chi)$ (\emph{loc.\ cit.}, (i)(b); part (i)(a) fixes the action of the other member of the dual pair), and that of $\siKo$ is pulled back along the embedding $i\colon\siKo\times\siKo\to H$ (\emph{loc.\ cit.}, (ii), also locally). $L(s,\cdot)$ denotes finite Euler products \cite[(0.9)]{Yang97}. The remaining quantities in Yang's formula are, by \cite[Thm.~1.11 and its proof]{Yang97} and, for the theta integral of $\varphi=\otimes_v\varphi_v\in S(\A)$, by \cite[(2.13), (2.14)]{Yang97},
\begin{gather*}
c(s)=\prod_{v\in S_1}(1+q_v^{-2s-1})^{-1}\prod_{v\in S_2}\frac{q_v^{-n_v}}{(1-q_v^{-1})(1-q_v^{-2s-1})},\\
\siTam(\siKo)=\frac{\prod_{v\text{ nonsplit}}\siMeas(\siKo_v)\prod_{v\text{ split}}\siMeas(\Z_v^\times)}{\siMeas([\siKo])},\qquad\theta_\varphi(1)(1)=\int_{[\siKo]}\sum_{r\in\Q}(\omega_{\alpha,\chi}(g)\varphi)(r)\,dg,
\end{gather*}
where $S_1$, resp.\ $S_2$, is the set of inert, resp.\ split, places at which $\chi$ is ramified, and for $v=\ell\in S_2$, $n_v$ is the least $n$ such that the components of $\chi$ at $v$ are trivial on $1+\ell^n\Z_\ell$.

Yang's condition \cite[(2.7)]{Yang97}, which we call \textup{(Y2.7)}, asks that $\varepsilon(\frac12,\chi_v,\frac12\psi_{\Kf_v})\,\chi_v(\sqmt)=\varepsilon_v(\alpha):=(\alpha,-3)_v$ at every place $v$. Yang's condition \cite[(2.18)]{Yang97}, which we call \textup{(Y2.18)}, asks that $\langle\omega_{\alpha,\chi}(g,1)\varphi_v,\varphi_v\rangle=\Phi_{\bar\eta,v}(i(g,1),0)$ for all $g\in\siKo_v$, with $\Phi_{\bar\eta}$ as in \cite[(1.14), (1.15)]{Yang97}; Yang states it globally, and since both sides factor into local terms the local version suffices. At nonsplit places $\Phi_{\bar\eta,v}$ is the section of \cite[(1.3)]{Yang97}, so the right-hand side is $\bar\eta_v(g)$, that is, $1$ for $\eta=1$, and (Y2.18) means that $\varphi_v$ is a unitary eigenfunction with trivial eigencharacter: \cite[Cor.~2.4]{Yang97} gives one direction under (Y2.7), and the converse follows from the Cauchy--Schwarz inequality. At split places $\Phi_{\bar\eta,v}=\Phi_{v,f}$ by \cite[(1.14), (1.15)]{Yang97}, and (Y2.18) is supplied by \cite[Cor.~2.12--2.14]{Yang97} (see Table~\ref{s09:tab:local}).

\begin{hypothesis}\phantomsection\label{hyp:yang}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The formula \cite[Thm.~2.6, (2.19)]{Yang97}, which we call \textup{(Y2.19)}, holds in the following case, which is covered by its statement there: $\Kf/\Q$ \textup{(}where $2$ is inert\textup{)}, $\eta=1$, the character $\chi=\Hchar\|\cdot\|_{\A_{\Kf}}^{1/2}$ of Section~\textup{\ref{s09:ss:notation}}, $\alpha=\frac16$ and every $\varphi=\otimes_v\varphi_v$ satisfying \textup{(Y2.18)} at all places: if $\varepsilon(\frac12,\chi)=1$ and $\alpha$ satisfies \textup{(Y2.7)} at all places, then
\begin{equation}\label{s09:eq:yang}
\siTam(\siKo)\,c(0)\,\frac{L(\frac12,\chi)}{L(1,\varepsilon_{\Kf/\Q})}=\frac{2}{\siMeas([\siKo])^2}\,\bigl|\theta_\varphi(1)(1)\bigr|^2 .
\end{equation}
\item \cite[Lemma~2.1]{Yang97} holds locally at the place $v=2$ with the properties \textup{(i)(b)} and \textup{(ii)} there: the splitting over $H(\Q_2)$ for which $\phi\mapsto(h\mapsto\omega(h)\phi(0))$ maps into $I(0,\chi_2)$ exists, and the splitting of $\siKo_2$ pulled back along $i\colon\siKo\times\siKo\to H$ makes the diagram of \cite[Lemma~2.1(ii)]{Yang97} commute.
\end{enumerate}
\end{hypothesis}

\begin{remark}\label{s09:rem:hypothesis}
The statement of \cite[Thm.~2.6]{Yang97} has no restriction at places above $2$. By \cite[p.~43]{Yang97} it follows from \cite[Thm.~2.5, (2.4), (2.17)]{Yang97}; the part of \cite[Thm.~2.5]{Yang97} that is used rests on \cite[(0.12), Lemma~2.1]{Yang97}, the holomorphy at $s=0$ (due to Langlands), the Siegel--Weil formula \cite[Thm.~2.2]{Yang97} and \cite[Thm.~1.11]{Yang97}, while \cite[Lemma~1.3]{Yang97} and the addendum to \cite[Lemma~1.9]{Yang97} are needed only at almost all places. Neither \cite[Lemma~2.7]{Yang97} nor \cite[Thm.~2.15]{Yang97}, which, read literally, fail at the inert dyadic place of $\Kf/\Q$ (Remark~\ref{rem:yang-dyadic}), enters, and (Y2.7) is not used in passing from (Y2.18) to (Y2.19). We have not checked the proof of \cite[Thm.~2.6]{Yang97} step by step, nor the sources it uses for the Siegel--Weil formula \cite[Thm.~2.2]{Yang97}, for the unfolding \cite[(2.17)]{Yang97} and for the basic identity \cite[(1.2)]{Yang97}; hence part (i) of the hypothesis. Part (ii) is used in Lemma~\ref{lem:dyadic}(ii). The proof of \cite[Lemma~2.1]{Yang97} at nonsplit places refers to \cite{Kud94} and \cite{HKS96}, which we have not consulted, and \cite[\S\S2.1, 2.8]{GT} cover the existence and parametrization of such splittings in residue characteristic $2$, but not literally the properties (i)(b) and (ii). At the place $2$, where \cite[Lemma~2.7]{Yang97} and \cite[Thm.~2.15]{Yang97}, read literally, fail, we therefore assume the properties (i)(b) and (ii) of \cite[Lemma~2.1]{Yang97} as well. At the other nonsplit places $\infty$, $3$ and $\ell\equiv2\pmod3$, where the eigencharacters of Proposition~\ref{prop:eigencharacters} agree with those computed in \cite{Yang99} (see the comments after that proposition), \cite[Lemma~2.1]{Yang97} enters Proposition~\ref{prop:eigencharacters} as a citation, with the same unconsulted proof.
\end{remark}

\begin{lemma}\label{lem:yang-condition}
$\varepsilon(\frac12,\chi)=+1$, and $\alpha=\frac16$ satisfies \textup{(Y2.7)} at all places.
\end{lemma}

\begin{proof}
By \cite[pp.~26, 29]{Yang97}, $\varepsilon(\frac12,\chi)=\prod_v\varepsilon(\frac12,\chi_v,\frac12\psi_{\Kf_v})$ is the product of Tate's local root numbers, independent of the choice of the additive character. The right-hand side of (Y2.7) is $(\frac16,-3)_v$.
At $v=2$, $\chi_2$ and $\psi_{\Kf_2}$ are unramified, so $\varepsilon(\frac12,\chi_2,\psi_{\Kf_2})=1$, $\varepsilon(\frac12,\chi_2,\frac12\psi_{\Kf_2})=\chi_2(\frac12)=-1$ and $\chi_2(\sqmt)=1$; on the right-hand side, $(\frac16,-3)_2=(6,-3)_2=(2,-3)_2(3,-3)_2=-1$, as $\frac16\in6(\Q_2^\times)^2$, $-3\equiv5\pmod8$ and $(a,-a)_2=1$.
At $v=\infty$: with $\psi_{\C}:=\psi_\infty\circ\Tr$ and the self-dual measure $2\,dx\,dy$, the function $z\,e^{-2\pi|z|^2}$ has Fourier transform $i\,\bar w\,e^{-2\pi|w|^2}$, so Tate's local functional equation gives $\varepsilon(\frac12,(z/|z|)^{\pm1},\psi_{\C})=i$; the factor $\frac12$ changes nothing, as $\chi_\infty(\frac12)=1$; and $\chi_\infty(\sqmt)=|\sqmt|/\sqmt=-i$. So the left-hand side of (Y2.7) at $\infty$ is $i\cdot(-i)=1=\operatorname{sign}\alpha$. For $\psi_\infty(x)=e^{-2\pi ix}$ the local constant would be $-i$ (see Remark~\ref{rem:choice-chi}). The same result follows from \cite[(1.1), (1.2), Lemma~1.1]{Yang99}, by which, for $\chi_\infty=|z|/z$, the trivial character occurs in $\omega_{\alpha,\chi,\infty}$ if and only if $\alpha>0$.
At odd inert $\ell$ ($\ell\equiv2\pmod3$, $\ell\ge5$), $\chi_\ell$ and $\frac12\psi_{\Kf_\ell}$ are unramified (Lemma~\ref{lem:split-hecke}), so $\varepsilon(\frac12,\chi_\ell,\frac12\psi_{\Kf_\ell})=1$, $\chi_\ell(\sqmt)=1$ as $\sqmt$ is a unit, and $(\frac16,-3)_\ell=1$.
At split $\ell$, including $p$, (Y2.7) holds by \cite[Lemma~2.3(iii)]{Yang97}; in fact both sides are $1$: $(\frac16,-3)_\ell=1$ as $-3$ is a square in $\Q_\ell$, and the left-hand side is $\chi_w(-1)^2=1$ for a place $w\mid\ell$ of $\Kf$.
At $v=3$: by Lemma~\ref{lem:split-hecke}(b), (c), $\chi_3$ is trivial on $1+\sqmt\cO_{\Kf_3}$ and equals $(\cdot,-3)_3$ on $\Q_3^\times$, so $\chi_3(2)=-1$ and $\chi_3(3)=1$; and $\chi_3(\sqmt)=-i$ by the proof of Lemma~\ref{sE:lem:Dv}, which does not use the present lemma. The character $\psi':=\frac12\psi_{\Kf_3}$ is trivial on $\sqmt^{-1}\cO_{\Kf_3}$ but not on $\frac13\cO_{\Kf_3}$. Tate's local functional equation with the test function $\siChar(1+\sqmt\cO_{\Kf_3})$, whose Fourier transform is supported on $\frac13\cO_{\Kf_3}$, gives, as $\chi_3$ is ramified and $\psi'(\frac u3)=\psi_3(\frac a3)$ for $u\in a+\sqmt\cO_{\Kf_3}$ with $a\in\Z_3$, $\varepsilon(\frac12,\chi_3,\psi')=c\sum_{a\in\{1,2\}}\chi_3(a)^{-1}\psi_3(\frac a3)=c\,(e^{-2\pi i/3}-e^{-4\pi i/3})=-i\sqrt3\,c$ with $c>0$; as $|\varepsilon(\frac12,\chi_3,\psi')|=1$, $\varepsilon(\frac12,\chi_3,\psi')=-i$. So the left-hand side of (Y2.7) at $3$ is $(-i)(-i)=-1$, and $(\frac16,-3)_3=(6,-3)_3=(2,-3)_3=\legendre{2}{3}=-1$, as $(3,-3)_3=1$.
Hence (Y2.7) holds at every place, and, by Hilbert reciprocity and since $\chi$ is trivial on $\Kf^\times$, $\varepsilon(\frac12,\chi)=\prod_v(\frac16,-3)_v\,\chi_v(\sqmt)^{-1}=1$.
By Lemma~\ref{lem:split-hecke}(b), $L(s,\chi)=L(\Ep,s+\frac12)$, and by \cite[pp.~241--243, 245--246]{Gre83}, for the curve $\Ep$ with complex multiplication by $\cO$, $\varepsilon(\frac12,\chi)$ is also the sign of the functional equation of $L(\Ep,s)=L(\Hchar,s)$; by \cite[\S1, p.~2]{Riz03} that sign is $W(\Ep)=\prod_vW_v(\Ep)$, which is $+1$ by Lemma~\ref{lem:root-number}, in agreement with the above. This identification has been checked only in these secondary sources, not in Tate's local theory or in \cite{Del73} (see the section ``\ref{sec:status}''). It is used neither in this lemma nor in the proof of Theorem~\ref{thm:main2}; within this section it is used only in Remark~\ref{rem:split-BSD}.
\end{proof}

\emph{Local test functions.} At a split place $v$ write $\sqmt=(d_v,-d_v)\in\Kf_v=\Q_v\oplus\Q_v$; at $v=p$ the first coordinate is taken to be the place $\lambda_u$, so $d_p\equiv2u-1\pmod{p^2}$. By \cite[p.~32 and pp.~44--45]{Yang97} (the remark before Cor.~2.10, and Cor.~2.10(i)), $d_p$ and the character $\chi(g):=\chi((g,1))$ in $\omega_\chi(g)\phi(r)=\chi(g)|g|^{1/2}\phi(rg)$ refer to the same place; so the character occurring at $p$ is $\chi_{\lambda_u}$, whose restriction to $\Zp^\times$ is $\chi'$ (the other ordering corresponds to $u\mapsto1-u$). We take $\varphi=\otimes_v\varphi_v$ as in Table~\ref{s09:tab:local}.

\begin{table}[ht]
\caption{The local test functions $\varphi_v$ in Yang's formula.}\label{s09:tab:local}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
$v$ & $\varphi_v$ & property; reference\\
\midrule
$\infty$ & $3^{1/8}e^{-\pi\sqrt3\,r^2/2}$ & eigencharacter $1$; Proposition~\ref{prop:eigencharacters}\\
$3$ & $\siChar(\Z_3)$ & eigencharacter $1$; Proposition~\ref{prop:eigencharacters}\\
$\ell\equiv2\pmod3$, $\ell\ge5$ & $\siChar(\Z_\ell)$ & eigencharacter $1$; Proposition~\ref{prop:eigencharacters}\\
$\ell\equiv1\pmod3$, $\ell\ne p$ & $\siChar(\Z_\ell)$ & (Y2.18); \cite[(2.30), Cor.~2.12, 2.14]{Yang97}\\
$p$ & $\sqrt p\,\varrho\bigl(\siChar(1+p\Zp)\bigr)$, with the isometry $\varrho$ of \cite[(2.26)--(2.28)]{Yang97} & (Y2.18); \cite[(2.30), Cor.~2.13, 2.14]{Yang97}\\
$2$ & $\varphi_2$ of Lemma~\ref{lem:dyadic} & (Y2.18), eigencharacter $1$; Lemma~\ref{lem:dyadic}\\
\bottomrule
\end{tabularx}
\end{table}

At $\infty$, $\varphi_\infty(r)=(2|\sqmt^3\alpha|)^{1/4}e^{-\pi|\sqmt^3\alpha|r^2}$ with $|\sqmt^3\alpha|=\frac{\sqrt3}2$. At split $\ell\ne p$ everything is unramified ($\alpha$, $d_\ell$, $2$ are units); at $p$, $n_p=1$ (Lemma~\ref{lem:split-hecke}(c)). All $\varphi_v$ have norm $1$.

\begin{proposition}\label{prop:eigencharacters}
Let $v=\infty$, $v=3$ or $v=\ell$ with $\ell\equiv2\pmod3$, $\ell\ge5$, and let $\varphi_v$ be as in Table~\textup{\ref{s09:tab:local}}. Then $\omega_{\alpha,\chi}(g,1)\varphi_v=\varphi_v$ for all $g\in\siKo_v$, in the normalization of \cite[Lemma~2.1]{Yang97}. In particular, $\varphi_v$ satisfies \textup{(Y2.18)} with $\eta=1$.
\end{proposition}

The proof is given in Appendix~\ref{sec:split-local}. As at the place $2$ (Lemma~\ref{lem:dyadic}), $\varphi_v$ is an eigenfunction in every normalization, and a doubling formula, which uses \cite[Lemma~2.1]{Yang97} at $v$ as a citation (see Remark~\ref{s09:rem:hypothesis}), fixes the eigencharacter. The same eigencharacters are computed in \cite[Lemma~1.1, Prop.~1.2, Cor.~1.4]{Yang99} for a splitting following Kudla, and Yang applies Theorem~2.15 of his thesis (cited there as [Ya1], which we have not seen; according to \cite[p.~359]{Yang99}, part of it appeared in \cite{Yang97}, and judging from its use in \cite{Yang99}, the theorem corresponds to \cite[Thm.~2.15]{Yang97}, although the numberings differ elsewhere: [Ya1, Thm.~2.18], cited in \cite[Lemma~1.1]{Yang99}, is not \cite[Thm.~2.18]{Yang97}) with the functions of \cite[\S1]{Yang99} at the nonsplit places in the proof of \cite[Thm.~2.1]{Yang99} (p.~344, a sketch; in that application $2$ splits); we use \cite{Yang99} only for comparison.

\begin{remark}[The choice of $\chi$]\label{rem:choice-chi}
The character $\chi$ is formed with $\Hchar$, not with $\overline{\Hchar}$. Both $\chi$ and $\bar\chi=\overline{\Hchar}\,\|\cdot\|_{\A_{\Kf}}^{1/2}$ satisfy Yang's assumptions (their restriction to $\A_\Q^\times$ is $\varepsilon_{\Kf/\Q}$, and the global root number is $1$) and have the same $L$-function, but the choice is tied to the sign of $\alpha$: for fixed $\psi_v$ and $\sqmt$, the left-hand side of (Y2.7) for $\bar\chi$ is $\chi_v(-1)=(-1,-3)_v$ times the complex conjugate of that for $\chi$, hence $(-1,-3)_v$ times it, as the latter is a sign (Lemma~\ref{lem:yang-condition}); and $(-1,-3)_v=-1$ exactly for $v\in\{\infty,3\}$. So for $\alpha=\frac16$ only $\chi$ satisfies (Y2.7) (Lemma~\ref{lem:yang-condition}), and only with $\chi$ do the functions at $\infty$ and $3$ in Table~\ref{s09:tab:local} have trivial eigencharacter (Proposition~\ref{prop:eigencharacters}; see its proof). At $p$ the character in Yang's formula is then $\chi_{\lambda_u}$, and Lemma~\ref{lem:inertia} gives $\chi'=\siChi$. The conjugate choice, with $\alpha=-\frac16$ throughout, is the complex conjugate of the whole computation, as $\siPair{\,}{\,}$ depends only on $\alpha\sqmt$, and gives Proposition~\ref{prop:root-formula} for $1-u$ in place of $u$. Only a mixture ($\Hchar$ at $\infty$, $\overline{\Hchar}$ at $p$) would put the structural character at $p$, for which $T_{\chi_1}(\tau_u)=0$ (Proposition~\ref{prop:split-gauss}(1)), contradicting Corollary~\ref{cor:formula-3-1} when $L(\Ep,1)\ne0$.
\end{remark}

\subsection{The dyadic place}\label{s09:ss:dyadic}

At $v=2$ we write $x'e_W+y'f_W\leftrightarrow(x',y')$ for the elements of $\siW=\Kf_2$, so that $\siPair{(x_1,y_1)}{(x_2,y_2)}=x_1y_2-x_2y_1$; $\siKo_2$ acts on $\siW$ by right multiplication $w\mapsto wg$, and the Heisenberg group, with the law $(w,t)(w',t')=(w+w',t+t'+\frac12\siPair{w}{w'})$, acts on $S(\Q_2)$ by $\siHe((x',y'),t)\phi(r)=\psi_2(t+ry'+\frac12x'y')\phi(r+x')$.

\begin{lemma}\label{lem:dyadic}
Let $\varphi_2\in S(\Q_2)$ be $\varphi_2(r)=\chi_{-8}(2r)$ for $r\in\frac12\Z_2^\times$ and $\varphi_2(r)=0$ otherwise.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $g\in\siKo_2$ and let $A$ be an operator on $S(\Q_2)$ with $A^{-1}\siHe(w,t)A=\siHe(wg^{\pm1},t)$ for all $(w,t)$, with a fixed sign; for instance $A=\omega(g)$ for the Weil representation in any normalization. Then $A\varphi_2\in\C\varphi_2$.
\item Assume Hypothesis~\textup{\ref{hyp:yang}(ii)}. In the normalization $\omega'=\omega_{\alpha,\chi}$ of \cite[Lemma~2.1]{Yang97}, $\omega'(g)\varphi_2=\varphi_2$ for all $g\in\siKo_2$. In particular $\varphi_2$ satisfies \textup{(Y2.18)} at $v=2$, and $\int_{\siKo_2}\omega'(g)\varphi_2\,dg=\varphi_2$ for the Haar measure of total mass~$1$ on $\siKo_2$.
\end{enumerate}
\end{lemma}

The proof is given in Appendix~\ref{sec:split-local}: the function $\varphi_2$ is characterized by a quadratic refinement of Arf invariant~$1$ on $2\cO_2/4\cO_2$, which gives (i), and a doubling formula, evaluated at four elements of $\siKo_2$, fixes the eigencharacter. Read literally, Yang's Lemma~2.7 and Theorem~2.15(i), (ii) do not hold at the inert dyadic place of $\Kf/\Q$ (whether places above~$2$ were meant to be excluded is unclear), since no characteristic function of a lattice is an eigenfunction of $\omega(\rho)$ there (Remark~\ref{rem:yang-dyadic}); this is why we use $\varphi_2$ instead, and why the formula of \cite[Thm.~2.6]{Yang97} enters as a hypothesis.

\subsection{The root formula}\label{s09:ss:root}

We take $\siMeas(\siKo_v)=1$ for nonsplit $v$ (including $\infty$) and $\siMeas(\Z_v^\times)=1$ for split $v$; \eqref{s09:eq:yang} is invariant under rescaling of local measures, since $\siTam$ is a quotient and $|\theta_\varphi(1)(1)|^2/\siMeas([\siKo])^2$ is invariant. Let $U^1:=\prod_{v<\infty}\nu(\cO_{\Kf_v}^\times)\times\siKo_\infty$.

\begin{lemma}\phantomsection\label{lem:measures}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\siKo(\A)=\siKo(\Q)\,U^1$, and $\siKo(\Q)\cap U^1=\mu_3$.
\item $U^1_v=\siKo_v$ for inert $v$ and $v=\infty$; $U^1_3=\nu(\cO_{\Kf_3}^\times)$ has index $2$ in $\siKo_3=\{\pm1\}\,\nu(\cO_{\Kf_3}^\times)$; $U^1_v\cong\Z_v^\times$ for split $v$.
\item $\siMeas([\siKo])=\frac13\cdot\frac12=\frac16$, $\siTam(\siKo)=6$, and $\int_{[\siKo]}f=\frac13\int_{U^1}f$ for left $\siKo(\Q)$-invariant $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) At inert $v$, $z=\varpi^ku$ with $\varpi\in\Q_v$, so $z/\bar z=u/\bar u$; at $3$, $z=\sqmt^ku$ and $z/\bar z=(-1)^ku/\bar u$, and $-1=u/\bar u$ would give $u\in\sqmt\Q_3$, not a unit. (a) Locally $\nu\colon\Kf_v^\times\to\siKo_v$ is surjective (Hilbert~90), and for every finite $v\ne3$ we have $\nu(\cO_{\Kf_v}^\times)=\siKo_v\cap\cO_{\Kf_v}^\times$, the compact subgroup with respect to which $\siKo(\A)$ is a restricted product (at $3$ it has index~$2$, by (b)); so $\siKo(\A)=\nu(\A_{\Kf}^\times)$, and as $\Kf$ has class number $1$, $\A_{\Kf}^\times=\Kf^\times\prod_v\cO_{\Kf_v}^\times\C^\times$ gives $\siKo(\A)=\siKo(\Q)U^1$. If $\nu(z)\in U^1$ with $z\in\Kf^\times$, then $\operatorname{ord}_{\mathfrak l}z=\operatorname{ord}_{\bar{\mathfrak l}}z$ at split primes and $\operatorname{ord}_{\sqmt}z$ is even by (b), so $z\in\Q^\times(-3)^{\Z}\mu_6=\Q^\times\mu_6$ and $\nu(z)=\xi^2\in\mu_3$. (c) $[\siKo]=\mu_3\backslash U^1$ with free action, and $\siMeas(U^1)=\siMeas(U^1_3)=\frac12$.
\end{proof}

\begin{corollary}\label{cor:formula-3-1}
Assume Hypothesis~\ref{hyp:yang}. For $\varphi=\otimes_v\varphi_v$ as in Table~\textup{\ref{s09:tab:local}},
\[
\bigl|\theta_\varphi(1)(1)\bigr|^2=\frac{\sqrt3}{4\pi}\cdot\frac{p\,L(\Ep,1)}{(p-1)^2}.
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:yang-condition}, Table~\ref{s09:tab:local} with Proposition~\ref{prop:eigencharacters} and Lemma~\ref{lem:dyadic}(ii), the assumptions of \eqref{s09:eq:yang} hold. Here $S_1=\emptyset$ ($\chi$ is unramified at the inert place $2$ and at all other inert places, by Lemma~\ref{lem:split-hecke}(b), (c); the place $3$, where $\chi$ is ramified, is ramified in $\Kf/\Q$, so case (i) of \cite[Lemma~1.2]{Yang97} applies there and contributes no factor to $c(s)$), and $S_2=\{p\}$ with $n_p=1$ (Lemma~\ref{lem:split-hecke}(c)), so $c(0)=p/(p-1)^2$. Further $L(1,\varepsilon_{\Kf/\Q})=\pi/(3\sqrt3)$ (class number formula), $L(\frac12,\chi)=L(\Ep,1)$, $\siTam(\siKo)=6$ and $\siMeas([\siKo])=\frac16$; so \eqref{s09:eq:yang} gives $|\theta_\varphi(1)(1)|^2=\frac1{72}\cdot6\cdot\frac p{(p-1)^2}\cdot\frac{3\sqrt3}\pi L(\Ep,1)$.
\end{proof}

\begin{lemma}\label{lem:inertia}
For each prime ideal $\mathfrak l$ of $\cO$ above $p$ and each $b\in\Zp^\times=\cO_{\mathfrak l}^\times$, $\Hchar_{\mathfrak l}(b)=\siRes{b}{\mathfrak l}$ \textup{(}defined through the reduction modulo $\mathfrak l$\textup{)}. In particular $\chi'=\siRes{\cdot}{\lambda_u}=\siRes{\cdot}{\bar\lambda_u}^5=\siChi$.
\end{lemma}

The proof is given in Appendix~\ref{sec:split-local}. It compares $\Hchar(\mathfrak q)$, for primes $\mathfrak q$ of degree one, with the classical formula for the number of points of $y^2=x^3-16p$ over $\cO/\mathfrak q$ and with cubic reciprocity, both proved there (Lemma~\ref{lem:split-classical}), and uses Hecke's theorem on prime ideals of degree one in ray classes.

\begin{lemma}\label{lem:unfolding}
Assume Hypothesis~\textup{\ref{hyp:yang}(ii)}. For $\varphi=\otimes_v\varphi_v$ as in Table~\textup{\ref{s09:tab:local}}, $\theta_\varphi(1)(1)=C\cdot T_{\chi'}(\tau_u)$ with $|C|=3^{1/8}/(3(p-1))$.
\end{lemma}

\begin{proof}
Let $\omega=\bigotimes_v\omega_v$ with $\omega_v=\omega_{\alpha,\chi}$ at $v$. The function $g\mapsto\sum_{r\in\Q}\omega(g)\varphi(r)$ is left $\siKo(\Q)$-invariant; this invariance of the theta kernel is presupposed in \cite[(2.13), (2.14), p.~42]{Yang97}, and we use it as a standard fact without a checked reference (see the section ``\ref{sec:status}''). By Lemma~\ref{lem:measures}(c), compactness of $U^1$ and uniform absolute convergence,
\[
\theta_\varphi(1)(1)=\frac13\sum_{r\in\Q}\prod_v\int_{U^1_v}(\omega_v(g_v)\varphi_v)(r)\,dg_v .
\]
The local factor is $\varphi_v(r)$ at $\infty$ and at inert $\ell\ge5$ (eigencharacter $1$ by Proposition~\ref{prop:eigencharacters}, measure $1$), $\varphi_2(r)$ at $2$ (Lemma~\ref{lem:dyadic}(ii)), $\frac12\varphi_3(r)$ at $3$ ($U^1_3$ has index $2$, and the eigencharacter is trivial on all of $\siKo_3$ by Proposition~\ref{prop:eigencharacters}), $\varphi_\ell(r)$ at split $\ell\ne p$ ($\omega_\ell(g)\varphi_\ell=\varphi_\ell$ for $g\in\Z_\ell^\times$, as $\chi$ is unramified there), and $J_p(r):=\int_{\Zp^\times}(\omega_p(g)\varphi_p)(r)\,dg$ at $p$.

\emph{The factor at $p$.} By \cite[Cor.~2.10]{Yang97} and the equivariance of $\varrho$,
\[
\omega_p(g)\varphi_p=\sqrt p\,\chi_{\lambda_u}(g)\,\varrho\bigl(\siChar(g^{-1}+p\Zp)\bigr)\qquad(g\in\Zp^\times).
\]
The kernel of $\varrho$ is $\psi_p\bigl(\frac{c_p}2r^2+\epsilon_0c_prr'+\frac{c_p}4r'^2\bigr)$ with $c_p:=d_p^3\alpha$ and a sign $\epsilon_0=\pm1$. Here \cite[(2.28)]{Yang97} has $+$, and the exponent $\frac13$ of the factor $|c_p|^{1/3}$ there is to be replaced by $\frac12$, as in the proof of \cite[Prop.~1.7]{RVY99}, p.~551; as $c_p$ is a $p$-adic unit, this factor is $1$. In the Heisenberg convention of Section~\ref{s09:ss:dyadic}, applied at $p$, only $\epsilon_0=-1$ intertwines the two Schr\"odinger models; Yang's $+$ gives $\varrho^{(+)}=\varrho^{(-)}\circ P_1$ with $P_1f(y)=f(-y)$, and since $P_1$ commutes with $\omega_\chi(g)$ \cite[Cor.~2.10(i)]{Yang97}, both kernels give the same operators $\omega_p(g)$, and both functions $\varphi_p$ satisfy (Y2.18). The sign changes $J_p$ only by the factor $\chi'(-1)$. Since $\frac{c_p}4r'^2\in\Zp$ for $r'\in\Zp$, for $a\in\Zp^\times$ we get
\[
\varrho\bigl(\siChar(a+p\Zp)\bigr)(r)=p^{-1}\,\psi_p\bigl(\tfrac{c_p}2r^2+\epsilon_0c_par\bigr)\,\siChar(p^{-1}\Zp)(r).
\]
As $\chi_{\lambda_u}$ has conductor exponent $1$ (Lemma~\ref{lem:split-hecke}(c)), the integrand depends only on $g\bmod p$, and each class has measure $\frac1{p-1}$; so
\[
J_p(r)=\frac{p^{-1/2}}{p-1}\,\psi_p\bigl(\tfrac{c_p}2r^2\bigr)\,\siChar(p^{-1}\Zp)(r)\sum_{g\in\Fp^\times}\chi'(g)\,\psi_p(\epsilon_0c_pg^{-1}r).
\]
For $r\in\Zp$ this vanishes, as $\chi'$ is nontrivial. For $r=\frac m{2p}$ with $p\nmid m$, the substitution $h\equiv\epsilon_0c_pmg^{-1}/2\pmod p$ gives
\[
J_p\bigl(\tfrac m{2p}\bigr)=\frac{p^{-1/2}}{p-1}\,\chi'(\epsilon_0)\,\chi'\bigl(\tfrac{c_p}2\bigr)\,\mathcal G\,\chi'(m)\,\psi_p\Bigl(\frac{c_pm^2}{8p^2}\Bigr),
\]
where $\mathcal G:=\sum_{h\bmod p}\chi'^{-1}(h)e^{-2\pi ih/p}$ has $|\mathcal G|=\sqrt p$. As $\varphi_2(r)\ne0$ requires $v_2(r)=-1$, $\varphi_\ell(r)\ne0$ requires $r\in\Z_\ell$ ($\ell\ne2,p$) and $J_p(r)\ne0$ requires $v_p(r)=-1$, only $r=\frac m{2p}$ with $m$ odd and $p\nmid m$ contribute.

\emph{Phase.} $(2u-1)^2=4(u^2-u+1)-3\equiv-3\pmod{p^2}$, so $d_p^3\equiv-3(2u-1)\pmod{p^2}$ and $\frac{c_pm^2}{8p^2}\equiv t_0:=-\frac{(2u-1)m^2}{16p^2}$ modulo $\Zp$. As $t_0$ is integral at all $\ell\ne2,p$, the product formula gives $\psi_p(t_0)=e^{-2\pi it_0}\psi_2(t_0)^{-1}$. Since $\operatorname{Re}\tau_u=\frac{2u-1}{2p^2}$ and $\operatorname{Im}\tau_u=\frac{\sqrt3}{2p^2}$, $e^{-2\pi it_0}e^{-\pi\sqrt3\,r^2/2}=e^{\pi im^2\tau_u/4}$. As $m^2\equiv1\pmod8$ and $-(2u-1)p^{-2}\in\Z_2^\times$, $\psi_2(t_0)^{-1}=e^{2\pi i\{-(2u-1)/(16p^2)\}_2}\legendre{2}{m}$, and therefore $\varphi_2(r)\psi_2(t_0)^{-1}=c_2\,\chi_{-4}(m)$ with $c_2:=\chi_{-8}(p)\,e^{2\pi i\{-(2u-1)/(16p^2)\}_2}$, $|c_2|=1$.

\emph{Conclusion.} Altogether, terms with $2\mid m$ or $p\mid m$ being zero,
\[
\theta_\varphi(1)(1)=\frac{3^{1/8}}6\cdot\frac{p^{-1/2}}{p-1}\,\chi'(\epsilon_0)\chi'\bigl(\tfrac{c_p}2\bigr)\,\mathcal G\,c_2\sum_{m\in\Z}\chi_{-4}(m)\chi'(m)\,e^{\pi im^2\tau_u/4}.
\]
By Lemma~\ref{lem:inertia}, $\chi'=\siChi$ is odd, so $\chi_{-4}\chi'$ is even and $\sum_{m\in\Z}=2\sum_{m\ge1}$ (for even $\chi'$ the sum over $m$ would vanish); and $e^{\pi im^2\tau_u/4}=e^{2\pi im^2\tau_u/8}$. Hence $\theta_\varphi(1)(1)=C\,T_{\chi'}(\tau_u)$ with $|C|=\frac26\cdot3^{1/8}\cdot\frac{p^{-1/2}\sqrt p}{p-1}$.
\end{proof}

\begin{proposition}\label{prop:root-formula}
Assume Hypothesis~\ref{hyp:yang}. For every prime $p\equiv31\pmod{36}$ and both choices of $u$,
\[
\bigl|T_{\siChi}(\tau_u)\bigr|^2=\frac{3^{9/4}}{4\pi}\,p\,L(\Ep,1).
\]
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:unfolding} and~\ref{lem:inertia} and Corollary~\ref{cor:formula-3-1},
\[
|T_{\siChi}(\tau_u)|^2=\frac{9(p-1)^2}{3^{1/4}}\,|\theta_\varphi(1)(1)|^2=\frac{9\sqrt3}{3^{1/4}\cdot4\pi}\,p\,L(\Ep,1),
\]
and $9\sqrt3/3^{1/4}=3^{9/4}$. The choice of $u$, i.e., of $\lambda_u$ as the first coordinate at $p$, was arbitrary.
\end{proof}

\begin{remark}\label{s09:rem:root-formula}
Lemma~\ref{lem:inertia} is essential at the zeros of $L(\Ep,1)$: there Corollary~\ref{cor:formula-3-1} and Lemma~\ref{lem:unfolding} only give $T_{\chi'}(\tau_u)=0$, which would say nothing if $\chi'$ were the structural character, since $T_{\chi_1}(\tau_u)=0$ in any case (Proposition~\ref{prop:split-gauss}(1)). Numerically, $27$ of the $54$ primes $p\equiv31\pmod{36}$ below $5\,000$ are such zeros, for instance $p=31$ and $p=139$. The proof of Theorem~\ref{thm:main2} below uses Hypothesis~\ref{hyp:yang} only through the identity of Proposition~\ref{prop:root-formula}; so, for a given prime $p\equiv31\pmod{36}$, assertions (1)--(4) of Theorem~\ref{thm:main2} hold whenever that identity holds for one choice of $u$.
\end{remark}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:main2}}{Theorem 4}}\label{s09:ss:proof}

\begin{proposition}\label{prop:G0-form}
Assume Hypothesis~\ref{hyp:yang}. Then $|G_0|^2=2^{7/3}\,3^{3/2}\,p^{5/6}\,\LamP$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:theta-resolvent} with $|\bar\lambda|^4=p^2$ and $|g(\bar\chi_{\mathrm{ns}})|^2=p$ gives $|T_{\siChi}(\tau_u)|^2=\pi^2|\eta(\tau_u)|^6|G_0|^2/(p^3\OmL^2)$. By its proof, $\Z+\Z\tau_u=c\Lat$ with $|c|=|\bar\lambda|^2/(p^2\OmL)=1/(p\OmL)$, so Lemma~\ref{lem:split-lattice} gives $|\eta(\tau_u)|^6=(\frac{27}4)^{1/4}(p\OmL)^3(2\pi)^{-3}$ and
\[
|T_{\siChi}(\tau_u)|^2=\frac{(27/4)^{1/4}\,\OmL}{8\pi}\,|G_0|^2=\frac{3^{3/4}\,\Gamma(\frac13)^3}{2^{13/3}\,\pi^2}\,|G_0|^2 .
\]
With Proposition~\ref{prop:root-formula} and $L(\Ep,1)=2\OmN\LamP=\Gamma(\frac13)^3\LamP/(\pi p^{1/6})$ (Lemma~\ref{lem:periods}(iii)) this gives $|G_0|^2=\frac{3^{9/4}}{4\pi}\cdot\frac{\Gamma(\frac13)^3p^{5/6}\LamP}{\pi}\cdot\frac{2^{13/3}\pi^2}{3^{3/4}\Gamma(\frac13)^3}=2^{7/3}3^{3/2}p^{5/6}\LamP$.
\end{proof}

We restate Theorem~\ref{thm:main2} and prove it.

\begin{mainthm}{4}[conditional on Hypothesis~\ref{hyp:yang}]
Assume Hypothesis~\ref{hyp:yang}, that is, that the theta integral formula
\cite[Thm.~2.6]{Yang97} holds, as stated there, in the case of $\Kf$
\textup{(}in which $2$ is inert\textup{)} used in Section~\ref{sec:split}, and
that \cite[Lemma~2.1]{Yang97} holds at the place~$2$ with the
properties \textup{(i)(b)} and \textup{(ii)} stated there.
Let $p\equiv31\pmod{36}$ be a prime. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\LamP$ is a nonnegative integer;
\item if $p\mid\coefII$, then $p\mid\LamP$;
\item the following equivalences hold:
\[
L(\Ep,1)=0\iff p\mid\coefII\iff p\mid\BII ;
\]
\item if $\Ep(\Q)$ is infinite, then $p\mid\coefII$.
\end{enumerate}
\end{mainthm}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main2}}]
\emph{Rationality.} $\LamP\in\Q$ by the theorem of Manin and Drinfeld \cite{Man72}, \cite{Dri73} in the form \cite[(2.8.10), p.~31]{Cre97}: for the rational newform $\theta_\Hchar$ of level $\NE$ (Lemma~\ref{lem:split-modularity}(a)) and every prime $\ell\nmid\NE$, $L(\theta_\Hchar,1)/\Omega(\theta_\Hchar)=n(\ell,\theta_\Hchar)/(2(1+\ell-\aE{\ell}))$ with $n(\ell,\theta_\Hchar)\in\Z$ (Manin--Drinfeld as \cite[Thm.~2.1.3, p.~13]{Cre97}). Here $\Omega(\theta_\Hchar)$ is the period $\Omega(f)$ of \cite[p.~30]{Cre97} for $f=\theta_\Hchar$, that is, the real period of the curve $E_f$ attached to $f$ in \cite[pp.~24--25]{Cre97} (see \cite[p.~31]{Cre97}); further $L(\theta_\Hchar,1)=L(\Ep,1)$, and $\Ep$ is isogenous over $\Q$ to that curve by Lemma~\ref{lem:split-modularity}(b); that the curve $E_f$ of \cite{Cre97} is the curve $E_{\theta_\Hchar}$ of Lemma~\ref{lem:split-modularity}(b) over $\Q$ is routine, but it is not stated literally in the sources we used. Real periods of curves isogenous over $\Q$ differ by a nonzero rational factor (pull back the invariant differential along the isogeny; on real points kernel and index are finite), so $L(\Ep,1)/\OmN\in\Q$. Moreover $\LamP\ge0$ by Proposition~\ref{prop:root-formula}.

(1) By Proposition~\ref{prop:G0-form}, $\LamP=G_0\overline{G_0}/(2^{7/3}3^{3/2}p^{5/6})$, which is algebraic (Lemma~\ref{lem:compare}). Since $\LamP\in\Q$, it suffices to show for every prime $\ell$ that its valuation at one place above $\ell$ is $\ge0$. For $\ell\nmid6p$, $G_0$ and $\overline{G_0}$ are integral at all places above $\ell$ (Proposition~\ref{prop:split-gauss}(4)(a), and complex conjugation permutes these places), and the denominator is an $\ell$-unit. For $\ell=2$ and $\ell=3$, Proposition~\ref{prop:split-gauss}(4)(d) gives $v_2(G_0\overline{G_0})\ge\frac73=v_2(2^{7/3})$ and $v_3(G_0\overline{G_0})\ge\frac32=v_3(3^{3/2})$. For $\ell=p$, at the place given by $\iotap$, Proposition~\ref{prop:split-gauss}(2), (4)(b) give $v_p(\LamP)\ge\frac56+0-\frac56=0$. Hence $\LamP\in\Z_{\ge0}$.

(2) If $p\mid\coefII$, then $v_p(\iotap(G_0))\ge\frac{11}6$ (Proposition~\ref{prop:split-gauss}(2)), and with $v_p(\iotap(\overline{G_0}))\ge0$ (Proposition~\ref{prop:split-gauss}(4)(b)) the computation in (1) gives $v_p(\LamP)\ge\frac{11}6+0-\frac56=1$.

(3) If $L(\Ep,1)=0$, then $T_{\siChi}(\tau_u)=0$ by Proposition~\ref{prop:root-formula}, so $G_0=0$ (Lemma~\ref{lem:theta-resolvent}) and $p\mid\coefII$ (Proposition~\ref{prop:split-gauss}(3)); this direction uses neither Lemma~\ref{lem:split-bound} nor the rationality of $\LamP$. Conversely, if $p\mid\coefII$, then $p\mid\LamP$ by (2), and $0\le\LamP<p$ by Lemma~\ref{lem:split-bound}; so $\LamP=0$ and $L(\Ep,1)=0$. Finally, for $6k'+1<p$ the factorial $(6k'+1)!$ is a $p$-unit, so $p\mid\sigc{6k'+1}$ if and only if $p\mid\Bn{k'}$; with $k'=\frac{5p-11}{36}$ this is the second equivalence (divisibility in the sense of Convention~\ref{conv:divisibility}; note $\coefII\in\Zp\cap\Q=\Zpl$ by Lemma~\ref{lem:resolvent-integrality}(a)).

(4) If $\Ep(\Q)$ is infinite, then $L(\Ep,1)=0$ by \cite[Thm.~1]{CW77} ($\Ep$ has complex multiplication by the maximal order $\cO$ of $\Kf$, which has class number~$1$), and (3) gives $p\mid\coefII$.
\end{proof}

\begin{remark}\label{rem:split-no-MD}
Assertion (2) of Theorem~\ref{thm:main2} and the implication from $p\mid\coefII$ to $L(\Ep,1)=0$ do not need the theorem of Manin and Drinfeld. By Proposition~\ref{prop:split-gauss}(5), $G_0^6\in\Kf$, and since complex conjugation is the nontrivial automorphism of $\Kf$, $\LamP^6=N_{\Kf/\Q}(G_0^6)/(2^{14}3^9p^5)\in\Q$. The valuation estimates in the proof of (1) and (2) give $\LamP^6\in\Z_{\ge0}$ and, if $p\mid\coefII$, $v_p(\LamP^6)\ge6\cdot\frac{11}6-5=6$; this uses neither Lemma~\ref{lem:split-bound} nor the rationality of $\LamP$. With $0\le\LamP<p$ (Lemma~\ref{lem:split-bound}) we get $0\le\LamP^6<p^6$, hence $\LamP=0$. In particular $p\mid\LamP$, which is assertion~(2); in the weaker form $v_p(\LamP^6)\ge6$, assertion~(2) needs neither Lemma~\ref{lem:split-bound} nor the rationality of $\LamP$. For assertion (1), $\LamP\in\Z$, the rationality of $\LamP$ is still used.
\end{remark}

\begin{remark}\label{rem:split-BSD}
Assume Hypothesis~\ref{hyp:yang}. If $p\mid\coefII$, then $L(\Ep,1)=0$ by Theorem~\ref{thm:main2}. By Lemma~\ref{lem:split-modularity}(c), $L^*(\Ep,2-s)=W\,L^*(\Ep,s)$, and if $W=+1$, then $\ord_{s=1}L(\Ep,s)$ is even \cite[p.~30]{Cre97}. By \cite[\S1, p.~2]{Riz03}, as quoted in Section~\ref{sec:rank}, the sign of the functional equation is the root number, so $W=W(\Ep)=+1$ (Lemma~\ref{lem:root-number}); this identification has been checked only in secondary sources (see the proof of Lemma~\ref{lem:yang-condition}). Hence $\ord_{s=1}L(\Ep,s)\ge2$, and if the Birch--Swinnerton-Dyer conjecture holds for $\Ep$, then $\rank\Ep(\Q)\ge2$.
\end{remark}


\section{Remarks and outlook}\label{sec:outlook}

We collect statements that are not used in the proofs of the main results.
Their status is weaker than that of the main results; it is indicated in
each case and described in the section ``\ref{sec:status}''.

\begin{remark}[The duality for every supersingular curve]\label{rem:K-general}
We outline why an analogue of Proposition~\ref{prop:K-charp} holds without
complex multiplication; the argument is not given in full here. Let
$p\ge5$ and $E'\colon y^2=4x^3-g_2x-g_3$ with $g_2,g_3\in\Zpl$,
$g_2^3-27g_3^2\in\Zpl^\times$ and supersingular
reduction, that is, with vanishing Hasse invariant
$[x^{p-1}](4x^3-g_2x-g_3)^{(p-1)/2}\bmod p$ \cite[Thm.~V.4.1(a)]{AEC}.
Define $c_k$, $x_n$, $b_n$, $a_n$, $s_m$ for $E'$ as in
Section~\ref{sec:normalizations}, now with $c_2=g_2/20$ and $c_3=g_3/28$;
they are $p$-integral in the ranges of Lemma~\ref{lem:integrality}. Let
$\beta:=-\red{c}_{(p+1)/2}$, $e:=-\red{c}_{p}$ and $d:=\red{b}_{p-2}$ in
$\Fp$. Then $\beta\ne0$, $e=\beta d$, and for every
$v\in\red{E'}(\Fpbar)\smallsetminus\{O\}$, all $0\le j,b\le p-2$ and
$M:=pj+p-1-b$,
\begin{equation}\label{s10:eq:K-general}
-\frac{(\Hasse{M-1}x)(v)}{M}
=\frac{b!}{(-\beta)^{b}}\,
\red{\Phi^{\varepsilon}_{jb}}\Big|_{\rho_0=\Xi(v),\
\pi_i=(\partial^{i}x)(\Fr(v))}
-\delta_{j0}\,\delta_{b,p-2}\,\frac{(p-2)!}{(-\beta)^{p-2}}\,d ,
\end{equation}
where $\Xi=\partial^{p-2}x$ and the polynomials $\Phi_{jb}$ of the first
layer are formed for $E'$ as in Section~\ref{sec:charp}, except that
$\Phi^{\varepsilon}_{jb}$ contains the additional factor
$\mathrm{e}(-\varepsilon zw)$, with $\varepsilon\in\Zpl$ a lift of $e$, and
that the Hasse derivatives are defined by the group law,
$h(P\oplus T(t))=\sum_{M}(\Hasse{M}h)\,t^M$, with $P$ the generic point and
$T(t)$ the point with parameter $t$ in a coordinate $z$ at $O$ such that
$dz=dx/y$. (For $\Ecm$ we have not compared these operators with those of
Lemma~\ref{lem:hasse}; the remark does not use such a comparison.) For
$g_2=0$, $p\equiv2\pmod3$, and for $g_3=0$, $p\equiv3\pmod4$, one has
$e=d=0$. In general $e$, $d$ and the left-hand side depend on $E'$ modulo
$p^2$, not only on the reduction. Supersingular $j$-invariants in
$\Fq\smallsetminus\Fp$ are not covered.
\end{remark}

\begin{proof}[Outline]
Let $Q(s)=1-\frac{g_2}{4}s^4-\frac{g_3}{4}s^6$ and
$Q^{-1/2}=\sum_nF_ns^n$. As $Q^{-1/2}\equiv Q^{(p-1)/2}\,Q(s^p)^{-1/2}$
modulo $p$, the vanishing Hasse invariant and parity give
$F_{pm-1}\equiv0\pmod p$ for all $m\ge1$. This yields the integrality
statements and the coordinate $z$ of Lemma~\ref{lem:exact-coordinate}. As
the formal group law and its logarithm $\int dx/y$ are $p$-integral, the
latter below degree $p^2$ \cite[Ch.~IV, \S\S1, 5]{AEC}, the reduced group
law in the coordinate $z$ is $t_1+t_2$ modulo degree $p^2$, which gives the
rules of Lemma~\ref{lem:hasse}. If $\beta=0$, then $\partial\Xi=0$, so
$\Xi\in(\Frac R)^p$ (as $\partial x\ne0$ and $[\Frac R:(\Frac R)^p]=p$),
hence $\Xi=g^p$ with $g\in R$, as $R$ is integrally closed; since $\Xi$ has
a pole of order exactly $p$ at $O$ (as in Lemma~\ref{lem:xi}(b)), $g$ would
have a simple pole at $O$, which no element of $R$ has. Since the
coefficient of $z^p$ in $\iota(\Xi)$ is now $-e$, Lemma~\ref{lem:Dp-xi}
becomes $\Hasse{p}\Xi=-x^p-e$, and Lemmas~\ref{lem:first-layer}
and~\ref{lem:intertwining} hold with
$\mathfrak{d}\tilde\zeta=-\wp_0-\varepsilon$; this produces the factor
$\mathrm{e}(-\varepsilon zw)$. The identity of
Lemma~\ref{lem:global-identity} becomes $\mathcal L-\mathcal R=d\,w^{p-2}$;
its coefficient at $w^{1}$ gives $e=\beta d$, and $d$ survives only in the
row $j=0$, because $\Hasse{pj}$ annihilates constants for $j\ge1$.
\end{proof}

This remark is not used in the paper. Numerically,
\eqref{s10:eq:K-general} holds in all $202\,968$ entries of a first check
($74$ curves and lifts with $5\le p\le43$, with and without complex
multiplication) and in all $820\,108$ entries of a second one ($994$
combinations of a curve, a lift and a point, $5\le p\le47$). The argument
has been checked once by an AI review, with findings on the presentation
only (see the section ``\ref{sec:status}'').

\begin{remark}[Valuations of central values of a family of Hecke
characters]\label{rem:index-rule}
Let $p\equiv2\pmod3$, $p\ge5$, $q=p^2$, and use the notation of
Section~\ref{sec:lvalue} ($\iotap$, $\mathfrak s$, $\chi_p$, $P_s$, $\hat s$,
the Honda coordinate $\mathcal T$, $U_m$), which makes sense for all such
$p$. Let $\mathcal T_1:=\mathcal T(\iotap(P_1))$, let $v_p$ be the valuation
of $\Cp$ with $v_p(p)=1$, and define
$\omega_p\colon(\cO/p)^\times\to\mu_{q-1}(\Qbar)$ by
$\iotap(\omega_p(s))=\hat s$. For $2\le J\le p$ with $J\equiv2\pmod3$ put
$\Psi_J((\alpha)):=\mathfrak s(\alpha)\,\omega_p(\alpha)^{(p-1)J}\alpha$
for $\alpha\in\cO$ prime to $\fcond=\sqmt\,p$, and
$S_J:=\sum_{s\in(\cO/p)^\times}\omega_p(s)^{-(p-1)J}/x(P_s)$. We outline an
argument for the following statements.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Psi_J$ is a Hecke character of conductor $\fcond$ with real
coefficients; if $p\equiv23\pmod{36}$, then $\Psi_{\kidx}=\Hchar$.
\item $L(\Psi_J,1)=(-1)^J\,\OmL\,S_J/(6\sqrt6\,p)$ and
$\iotap(S_J)=(q-1)\,\mathcal T_1^{(p-1)J}\,U_{(p-1)J}$.
\item $v_p\big(\iotap(L(\Psi_J,1)/\OmL)\big)\ge-1+\frac{J}{p+1}$, with
equality if and only if $p\nmid\fc{(p-1)J}$. Hence, by
Theorem~\ref{thm:starstar}, for $J\le p-1$ equality holds if and only if
$p\nmid\sigc{J-1}$ when $J\equiv2\pmod6$, and never when $J\equiv5\pmod6$.
\end{enumerate}
\end{remark}

\begin{proof}[Outline]
(a) As $p-1\equiv4\pmod6$ and $\omega_p(\zeta)=\zeta$ for $\zeta\in\mu_6$,
we get $\mathfrak s(\zeta)\,\omega_p(\zeta)^{(p-1)J}=\zeta^{3+4J}=\zeta^{-1}$;
$\mathfrak s$ is nontrivial modulo $\sqmt$, and $(p+1)\nmid J$. Complex
conjugation induces the Frobenius on $\cO/p$,
$p(p-1)\equiv-(p-1)\pmod{q-1}$ and $\mathfrak s(\bar\alpha)=\mathfrak
s(\alpha)$, so $\Psi_J(\bar{\mathfrak a})=\overline{\Psi_J(\mathfrak a)}$. Finally
$\omega_p^{(p-1)\kidx}=\omega_p^{5(q-1)/6}=\chi_p^5$. (b) The proofs of
Propositions~\ref{prop:hecke-kronecker} and~\ref{prop:formula2} apply, with
$L(\bar\Psi_J,1)=L(\Psi_J,1)$ by (a); the only change is that
Lemma~\ref{lem:crt} now gives $\bar\varphi_J(c)=-u\,(-1)^J
\omega_p(s)^{-(p-1)J}$ for $\varphi_J:=\mathfrak s\,\omega_p^{(p-1)J}$,
because $\omega_p(\sqmt)^{p-1}=-1$ by Euler's criterion. The $p$-adic part
is Proposition~\ref{prop:resolvent} with $r=-(p-1)J$; it and
Lemmas~\ref{lem:formal-group}--\ref{lem:p-torsion} use only
$p\equiv2\pmod3$, $p\ge5$. (c) We have $v_p(\mathcal T_1)=1/(q-1)$
(Lemma~\ref{lem:p-torsion}), $U_m\in\Zp$ and $U_m\equiv\fc{m}\pmod p$
(Proposition~\ref{prop:resolvent}); $6\sqrt6$, $q-1$, $(J-1)!$ and $\beta$
are units, and $\sigc{J-1}\in\Zpl$.
\end{proof}

The normalization of $\omega_p$ by $\iotap$ is needed: for another embedding
$\omega'$ of the Teichm\"uller character that, like $\omega_p$, satisfies
$\omega'(\zeta)=\zeta$ for $\zeta\in\mu_6$ (as used in the outline of (a)),
the index $J$ in (c) can change (for $p=23$, $J=2$ and $J=14$ can be
interchanged). The remark is not used in the paper. Its argument has been
checked once by an AI review, which found that this normalization is
needed; with the normalization as given here, the argument has not been
reviewed again (see the section ``\ref{sec:status}'').

\begin{remark}[The fourth power of $\coefI$]\label{rem:Ca-squared}
Let $p\equiv23\pmod{36}$, $\kidx=\kval$, $\aidx=\aval$, and
$u_p:=2^{(23-p)/9}\,3^{(p+25)/12}$; the exponents are integers, so $u_p\in\Q$
is a $p$-unit. Then
\begin{equation}\label{s10:eq:twelfth}
\coefI^{12}\equiv\LamP^{6}\,u_p^{6}\pmod p .
\end{equation}
If in addition $\LamP\in\Q$, which holds by \cite[Cor.~(8.2)]{GS81}, then
\eqref{s10:eq:twelfth} is equivalent to
$\coefI^{4}\equiv\LamP^{2}\,u_p^{2}\pmod p$.
\end{remark}

\begin{proof}
By Theorem~\ref{thm:starstar} for $J=\kidx$ and
Proposition~\ref{prop:sextic},
$\fc{\aidx}^2\equiv(\kidx-1)!^2\,\coefI^4\,\beta^{2(1-\kidx)}$ and
$\fc{\aidx}^6\equiv2^{14}3^9\LamP^6$, where $\LamP^6\in\Q$ is $p$-integral.
So it suffices to show $X\equiv u_p^6$ for
$X:=2^{14}3^{9}\beta^{6(\kidx-1)}(\kidx-1)!^{-6}$. Let $n=\frac{p+1}6$ and
$m=\frac{p-1}2$ (odd); then $p-1-(\kidx-1)=n-1$ and $m-n=2n-1$, and
Wilson's theorem $r!\,(p-1-r)!\equiv(-1)^{r+1}$ gives
$(\kidx-1)!^2(n-1)!^2\equiv1\equiv m!^2$. By Proposition~\ref{prop:beta},
$\beta\equiv-\binom mn(-\frac18)^n$; with $\binom mn(2n-1)!\,(n-1)!=m!/n$,
$n\equiv\frac16$ and $64^n=2^{p+1}\equiv4$ this gives
$\beta^2(2n-1)!^2(n-1)!^2\equiv9$. Moreover $\beta^{6(\kidx-1)}=\beta^4$,
as $3(\kidx-1)=2(p-1)+\frac{p+3}2$ and $(\beta^2)^{(p-1)/2}=1$. The
duplication formula $(2j)!\equiv2^{2j}j!\,(m+j)!/m!$ for $j\le m$ (from
$2i-1\equiv2(i+m)$), applied with $j=n-1$, together with Wilson's theorem
for $(m+n-1)!$, where $p-1-(m+n-1)=\frac{p+1}3$, and with
$\frac{p-2}{p+1}\equiv-2$, gives
$\big((n-1)!/(2n-1)!^2\big)^2\equiv2^{-(2p-4)/3}$. Altogether
$X\equiv2^{14}3^{13}\big((n-1)!/(2n-1)!^2\big)^2\equiv2^{(46-2p)/3}\,3^{13}
=u_p^6\,3^{-(p-1)/2}$, and $3^{(p-1)/2}\equiv\legendre{3}{p}=1$. If
$\LamP\in\Q$, then $\LamP\in\Zpl$ by Proposition~\ref{prop:sextic}, and
cubing is injective on $\Fp$ since $3\nmid p-1$.
\end{proof}

The twelfth-power form uses only results of this paper, the fourth-power
form in addition the cited rationality of $\LamP$. The argument has been
checked once by an AI review; the citation of \cite[Cor.~(8.2)]{GS81}, which
closes a minor gap found there, has not been reviewed in this form (see the
section ``\ref{sec:status}''). The sign remains open:

\begin{conjecture}\label{s10:conj:sign}
For every prime $p\equiv23\pmod{36}$, with $u_p$ as in
Remark~\ref{rem:Ca-squared}, $\coefI^{2}\equiv\LamP\,u_p\pmod p$.
\end{conjecture}

If $L(\Ep,1)=0$, both sides vanish modulo $p$ (Theorem~\ref{thm:main1}).
The conjecture holds numerically for all $3\,984$ primes
$p\equiv23\pmod{36}$ below $10^6$ with $L(\Ep,1)\ne0$, and, given the
rationality of $\LamP$, Remark~\ref{rem:Ca-squared} proves it up to sign.

\begin{remark}[Integrality of $\LamP$]\label{rem:Lambda-integral}
Let $p\equiv23\pmod{36}$. We expect that $\LamP$ is an integer; this is not
used. With $\LamP\in\Q$ \cite[Cor.~(8.2)]{GS81}, the proof of
Proposition~\ref{prop:denominator} gives $v_3(\LamP)\ge0$ and
$v_2(\LamP)\ge-1$, that is, $2\LamP\in\Z$. An argument for the bound
$v_2(\LamP)\ge0$ uses the fixed point $i/(3p)$ of the Fricke involution on
$X_0(9p^2)$, a CM point whose image under a modular parametrization is, if
$L(\Ep,1)\ne0$, a real $2$-torsion point of $\Ep$, together with the oddness
of the Manin constant for odd conductor \cite[Thm.~A]{AU96}; that theorem is
stated for the strong Weil curve of the isogeny class, and the argument
transfers it to $\Ep$ along an isogeny of odd degree. This argument has been
checked by AI reviewers only; they found minor gaps, which have not been
worked in (see the section ``\ref{sec:status}'').
\end{remark}

\begin{conjecture}[A lemniscatic analogue of Theorem~\ref{thm:starstar}]%
\label{conj:lemniscatic}
Let $p\equiv3\pmod4$ be a prime, $p\ge7$. Let
$\wp_{1728}(z)=z^{-2}+\sum_{k\ge2}c^{(1728)}_kz^{2k-2}$ and
$\sigma_{1728}(z)=\sum_na^{(1728)}_nz^n$ be the Weierstrass functions with
$g_2=2$, $g_3=0$, that is, of $y^2=4x^3-2x$ ($j=1728$), let
$\beta_{1728}:=-c^{(1728)}_{(p+1)/2}\bmod p$, let $x_u\in\Qbar$ with
$x_u^2=-\frac12$, and let $\pfrak$ be a prime above $p$ of $\Zpl[x_u]$.
Then for $2\le J\le p-1$ the coefficient
$[z^{(p-1)J}]\,(\wp_{1728}(z)-x_u)^{-1}$ is $\pfrak$-integral, and if
$J\not\equiv1\pmod4$, then
\[
[z^{(p-1)J}]\,\frac{1}{\wp_{1728}(z)-x_u}\equiv
\begin{cases}
\dfrac{x_u^{(p-1)/2}}{2}\,(J-1)!\;\big(a^{(1728)}_{J-1}\big)^{2}\;
\beta_{1728}^{\,1-J},
& J\equiv2\pmod4,\\[6pt]
0, & J\equiv0,3\pmod4,
\end{cases}
\pmod{\pfrak}.
\]
\end{conjecture}

Here $a^{(1728)}_n$ ($n\le p$) and $c^{(1728)}_{(p+1)/2}$ are $p$-integral
and $\beta_{1728}\ne0$ by Remark~\ref{rem:K-general}, since
$(4x^3-2x)^{(p-1)/2}=x^{(p-1)/2}(4x^2-2)^{(p-1)/2}$ has no term $x^{p-1}$.
The conjecture holds numerically for all $28$ primes $p\equiv3\pmod4$ with
$7\le p\le251$ and all $J$. For $J\equiv1\pmod4$ we conjecture no formula:
for these primes and these $J$, the coefficient is not divisible by $\pfrak$
in $808$ of the $816$ cases; the exceptions are $(p,J)=(67,29)$, $(71,21)$,
$(71,33)$, $(71,57)$, $(71,69)$, $(127,29)$, $(239,69)$ and $(251,249)$. A
proof along the lines of
Theorem~\ref{thm:starstar} would combine Remark~\ref{rem:K-general}, applied
at a point $u_4$ of order $4$ with $\wp_{1728}(u_4)=x_u$ (where $e=d=0$),
with a lemniscatic analogue of Theorem~\ref{thm:D} at $u_4$, which we have
not established. The lemniscatic formulas \cite[Thm.~2.10]{Nom22} and
\cite[Thm.~7.1]{Yuan26} are statements about central $L$-values; we have not
checked whether, translated back as in Remark~\ref{rem:Lvalue-form}, they
give the required identity at~$u_4$.


\newcommand{\syEp}{E_{p^{\scriptstyle\ast}}}

\unnumberedsection{Status of verification}{sec:status}

This section records, for each result of the paper, what its proof rests on, how it has been checked and which points are open, as of \statusdate.

\emph{Nature of the checks.} The proofs were first written as proof documents: an integrated proof of Theorems~\ref{thm:main1}, \ref{thm:starstar}, \ref{thm:K} and~\ref{thm:D} with the intermediate results of Sections~\ref{sec:normalizations}--\ref{sec:rank}, revised after each round of reviews; a document for Theorem~\ref{thm:main2}; and one for the Selmer form in Corollary~\ref{cor:rank}. Sections~\ref{sec:normalizations}--\ref{sec:split} and Appendices~\ref{sec:proofs-A}--\ref{sec:split-local} condense these documents. The reviews of the proofs recorded in Table~\ref{tab:status} and in the notes below concern these documents, not the text of this paper. A follow-up review checks the changes made in response to earlier findings; a text is called cross-checked if, in addition, a further review has examined it independently. Findings are classified as fatal, serious, minor (a gap that can be closed by known arguments) or presentation. The text of this paper was examined separately. A draft, written on 10 and 11~December 2026, was examined by ten AI reviews on 11~December 2026; four of their findings were at first rated serious (two on the same unproved assertion in Corollary~\ref{cor:rank}(a), one on an incomplete condition in Theorem~\ref{thm:main2} and one on a statement on the status of Theorem~\ref{thm:main1} that was stronger than its source), were then rated minor by further AI reviews of these findings and were dealt with in the revision. The revised text was examined on the same day, first by four AI reviews (of the mathematics of Sections~\ref{sec:intro}--\ref{sec:rank} and Appendices~\ref{sec:proofs-A} and~\ref{sec:proofs-B}, in two parts; of the statements on status, provenance and literature; of the form), whose one serious finding concerned the incomplete statement of the limits of the literature search, and then by a final examination of $25$ independent AI checks (a review of each of Sections~\ref{sec:intro}--\ref{sec:split} and Appendices~\ref{sec:proofs-A}--\ref{sec:appendix}, three reviews based only on the paper, without the proof documents, three independent recomputations, two checks of the citations, and one check each of consistency, of the statements on status and of the form), which reported no fatal or serious finding, $59$ minor findings and $214$ findings on the presentation. The findings of these reviews were either worked in or declined with a recorded reason. The resulting changes were checked by six AI reviews of the differences, which together covered all changed files, and by one further AI review of the whole typeset paper, without the proof documents; these reported no fatal or serious finding, $10$ minor findings and $31$ findings on the presentation. Their findings were in turn worked in or declined with a recorded reason. On 12~December 2026 the resulting text was examined once more by a closing examination of $12$ independent AI checks (two reviews of the differences, which together covered all changed files; three reviews of the mathematics of the main results; three reviews of the typeset paper alone, without the proof documents; a search for counterexamples without the proofs; a numerical check; a check of the citations; and a check of the statements on status and disclosure), which reported one fatal and three serious findings, $24$ minor findings and $26$ findings on the presentation. The fatal and the serious findings all concerned the same entry of a table of the supplement, an internal name, not the mathematics; each of these four findings was examined by three further AI reviews, which rated all four serious by majority (ten of the twelve verdicts were serious, one minor, and one refuted the finding), and the name has been removed. The findings of the closing examination were worked in or declined with a recorded reason. On the same day, independently of that examination, the discussion of the literature was revised after a further literature search (see the paragraph ``Literature search'' below). Most of the changes made in response to the closing examination, and this revision, were checked by one further AI review of the differences, which reported no fatal or serious finding, $6$ minor findings and $7$ findings on the presentation. Its findings were worked in or declined with a recorded reason in a final revision, which also made the remaining corrections. On the same day the resulting text and the supplement were examined by a review of the final version of $11$ independent AI checks: six reviews of the typeset paper, one for each of six parts; one review each of the supplement, of the consistency of the paper and the supplement, and of the changes made in the final revision; a technical check (names of macros and labels, logs, links and cross-references, internal names); and a check of the citations added or changed since the closing examination against the original texts. Each minor finding of these checks was examined by a further AI review. One of the eleven checks, the review of Sections~\ref{sec:charp}--\ref{sec:bridge}, was stopped by an automatic safeguard of the AI system and gave no result; it was not repeated, and the text of these sections has not been changed since the closing examination. The other ten checks reported no fatal or serious finding, $15$ minor findings and $15$ findings on the presentation, several of them concerning the same places; the further reviews confirmed $11$ of the minor findings, rated $3$ as presentation findings and refuted one, and they found $2$ further minor findings. These findings were worked in or declined with a recorded reason, and the resulting changes were checked by two further AI reviews of the differences; they reported no fatal or serious finding, $3$ minor findings, all confirmed by a further AI review, and $4$ findings on the presentation; all of them were worked in. The changes made after these reviews, among them the statement of their result, are not covered by the reviews reported here, and errors may nevertheless have entered in the condensation and in these changes. Most places cited from research articles were checked against their text (full text or page images); the exceptions and the textbook places are named in note~\ref{sY:n:books} and where they enter the proofs. \emph{All checks were carried out by AI systems, all of them runs of the same model (Claude Opus~5.5) that produced the proofs (see the section ``\ref{sec:ai}''); their blind spots may coincide. No human has checked the mathematics of this paper.} The words \emph{Theorem}, \emph{Proposition}, \emph{Lemma} and \emph{Corollary} are used in the sense explained in Section~\ref{sec:intro}. Open minor points exist only where they are named below and where they enter the proofs; the supplement in the archive relates them to the identifiers used in the proof documents.

\begin{table}[tbp]
\footnotesize
\caption{Status of the results as of \statusdate. Here $L=L(\protect\syEp,1)$, and ``correct'' is the verdict of an AI review. The places of the citations are given where they are used; the dependencies between the results are shown in Table~\ref{tab:structure}. The last column refers to the notes below. Checking the textbook places of note~\ref{sY:n:books} against the books is an open minor point of every result whose proof uses them; this is not repeated in the rows.}\label{tab:status}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.09\textwidth}@{}}
\toprule
Statement & Proof rests on & AI reviews; numerical checks & Notes\\
\midrule
Theorem~\ref{thm:starstar}
& Theorems~\ref{thm:K}, \ref{thm:D}, Proposition~\ref{prop:beta}; \cite{WW}
& both rounds of reviews: presentation findings only; searches for counterexamples: none found
& \ref{sY:n:round}\\
\addlinespace[2pt]
Theorem~\ref{thm:K}; Proposition~\ref{prop:K-charp}
& Proposition~\ref{prop:K-charp}: only the theorems of Wilson and Lucas; Theorem~\ref{thm:K}: also \cite{WW}
& present proof: two complete reviews, presentation findings only; $2\,120\,416$ entries for $p=47,53,59$, no deviation
& \ref{sY:n:round}, \ref{sY:n:charp}\\
\addlinespace[2pt]
Theorem~\ref{thm:D}
& \cite{WW}
& both rounds of reviews: presentation findings only; exact check for $n\le400$; second proof (Remark~\ref{rem:second-proof}): see note~\ref{sY:n:remarks}
& \ref{sY:n:round}, \ref{sY:n:remarks}\\
\addlinespace[2pt]
Theorem~\ref{thm:main1}: \mbox{$L=0\Rightarrow p\mid\coefI$}; $\mbox{$p\mid\coefI$}\iff\mbox{$p\mid\fc{\aidx}$}$
& Theorem~\ref{thm:starstar}; Proposition~\ref{prop:sextic} with \cite{GS81,ATAEC,IR,AEC,LT65,Haz79,Hon70,WW}
& both rounds of reviews: presentation findings only; checked at all $811$ primes $p\equiv23\pmod{36}$ below $10^5$ by an agent that knew only the statement
& \ref{sY:n:round}, \ref{sY:n:books}\\
\addlinespace[2pt]
Theorem~\ref{thm:main1}: \mbox{$p\mid\coefI\Rightarrow L=0$}; Propositions~\ref{prop:denominator}, \ref{prop:size}
& in addition Lemma~\ref{lem:modularity} with \cite{Shi71,DDT,Rib80,Car86,Cre97}; \cite{AEC,AS64,DLMF}
& correct up to two minor findings, both since closed; the new step not cross-checked
& \ref{sY:n:round}, \ref{sY:n:size}, \ref{sY:n:books}\\
\addlinespace[2pt]
Corollary~\ref{cor:rank}(a), (b)
& (a) \cite[Thm.~1]{CW77}; (b) \cite[Thm.~A and Rem.~(3)]{Rub87}
& cited places checked at page images
& \ref{sY:n:books}\\
\addlinespace[2pt]
Lemma~\ref{lem:root-number}; Corollary~\ref{cor:analytic-rank}
& \cite{Roh93,Riz03,VA11}; the corollary also \cite[\S1]{Riz03}
& correct; for the corollary one minor point open; root number $+1$ for all $p\equiv23,31\pmod{36}$ below $2\cdot10^5$
& \ref{sY:n:round}, \ref{sY:n:books}, \ref{sY:n:sign}\\
\addlinespace[2pt]
Corollary~\ref{cor:rank}(c)
& the Birch--Swinnerton-Dyer conjecture for $\syEp$; Corollary~\ref{cor:analytic-rank}
& two independent points at all $2\,553$ primes $p\equiv23\pmod{36}$ below $10^6$ with $p\mid\coefI$
& \ref{sY:n:sign}\\
\addlinespace[2pt]
Corollary~\ref{cor:rank}(d), (e); Proposition~\ref{prop:selmer}; Corollary~\ref{cor:selmer-rank}
& \cite{Rub91,DD10,CW77,Rub87,Mil20}; Theorem~\ref{thm:main1}; Lemma~\ref{lem:root-number}; for (e) the finiteness of $\Sha(\syEp/\Q)[\ell^\infty]$ for one $\ell\equiv1\pmod3$
& correct; cited places checked at page images
& \ref{sY:n:books}, \ref{sY:n:selmer}\\
\addlinespace[2pt]
Theorem~\ref{thm:main2}
& Hypothesis~\ref{hyp:yang}; \cite{Yang97,MST06,Shi71,DDT,Rib80,Car86,Cre97,CW77}; the textbook places of note~\ref{sY:n:books}
& correct or correct with minor gaps, findings worked in; new proofs closing three earlier open points: correct (one review each); the computation at~$3$ in the proof of Lemma~\ref{lem:yang-condition}, added later, checked twice; minor points open; checked at all $54$ primes $p\equiv31\pmod{36}$ below $5\,000$
& \ref{sY:n:books}, \ref{sY:n:split}\\
\addlinespace[2pt]
Remarks and conjectures of Section~\ref{sec:outlook}
& see Section~\ref{sec:outlook}
& reviewed, within the limits of note~\ref{sY:n:remarks}; the conjectures are numerical only
& \ref{sY:n:remarks}\\
\bottomrule
\end{tabularx}
\end{table}

\emph{Notes to Table~\ref{tab:status}.}
\begin{enumerate}[label=(\alph*),ref=(\alph*),leftmargin=*,beginpenalty=10000]
\item \emph{Reviews of the integrated proof.}\label{sY:n:round} The first version was reviewed from three points of view (characteristic~$p$; characteristic~$0$ and $L$-values; citations). The changes in the revised version were checked once in an acceptance review in four parts (completeness, the closure of the citation gap of note~\ref{sY:n:size}, the root number, form), and the revised version was then reviewed, in a second round, again from the three points of view, with a supplement for the steps of Sections~\ref{sec:lvalue} and~\ref{sec:mainI} that use reduction modulo~$p$. No review found a fatal or serious error. The minor findings of the second round were the gap of note~\ref{sY:n:size}, the point of note~\ref{sY:n:sign} and an overstated check of \cite[5.1.20]{AS64} (the place has since been read at a page image); the citations in Lemma~\ref{lem:denominators}(b) were not covered by the review of citations. The second round also comprises numerical checks with separately written programs (Table~\ref{tab:rechecks}), among them searches for counterexamples to Theorems~\ref{thm:main1} and~\ref{thm:starstar} by agents that knew only the statements and a step-by-step check of the whole proof, all without deviation; the newform property in Lemma~\ref{lem:modularity} was checked algebraically only for $p=23$ and~$59$. All findings except the point of note~\ref{sY:n:sign} and the textbook numbering were worked into a second revision, which two follow-up reviews of the changed places found correct (presentation findings only). Its new proof texts, among them Step~1 of the proof of Lemma~\ref{lem:modularity} and the proofs of Lemma~\ref{lem:rQ} and of Lemma~\ref{lem:formal}(d), have not been cross-checked.

\item\label{sY:n:charp} \emph{Characteristic~$p$.} The present proof of Proposition~\ref{prop:K-charp} has had two complete reviews, in each of which every step was rederived, not only checked numerically, with presentation findings only. Four earlier reviews concerned an earlier proof by a formal group law, a Cartier operator and the Riemann--Roch theorem.

\item\label{sY:n:size} \emph{The size bound.} The implication $p\mid\coefI\Rightarrow L(\Ep,1)=0$ of Theorem~\ref{thm:main1} rests on the newform property of the theta series of $\Hchar$ (Lemma~\ref{lem:modularity}), which closes a citation gap of the first version (a functional equation attributed to Hecke in a form that the cited source does not contain). The closure was found correct by two reviews and correct up to one minor gap by the second review of citations: in Step~1 of the proof, the equality of two primitive Hecke characters that agree on almost all prime ideals was supported only by a place where Shimura argues in the same way. This step is now proved by the Chinese remainder theorem, without a density theorem and without a new source; a follow-up review found it correct and complete, and it has not been cross-checked. Residual risks without a finding: the version of \cite{DDT} used (9~September 2007), whose Theorem~1.22, used only to pass to $J_0(N)$, was not examined separately in the second round; the words ``over~$\Q$'' for $J_0(M)$, taken from \cite[Prop.~(2.3)]{Rib80}, which is stated for $J_1(N)$ and refers, for the degeneracy maps over~$\Q$, to work of Mazur that we have not consulted; and the identification of the structure over~$\Q$ of $J_0(\NE)$ in \cite{Shi71} with that in \cite{DDT} and \cite{Rib80}, used in Step~2 of the proof, which is routine but not stated literally there.

\item\label{sY:n:books} \emph{Textbook places and other unchecked places.} Confirmed only indirectly (errata, tables of contents, secondary literature), not against the books: \cite[Ch.~IV, \S\S1, 4, 5; Thm.~V.2.3.1; Prop.~VII.2.1, VII.2.2, VII.3.1]{AEC}, \cite[II.9.1, II.10.4, II.10.4.1, II.10.5(b)]{ATAEC} (the last is called Proposition~10.5 in Silverman's errata) and \cite[Ch.~9, \S3, Thm.~1; Ch.~18, \S3, Thm.~4]{IR}; only \cite[Prop.~IV.1.1(a), Rem.~VII.1.1]{AEC} were read in the book. Cited without a documented check of the location: \cite[Ch.~III, \S1; Thm.~V.4.1(a); Exercise~3.7; Prop.~VII.5.5; Thm.~X.4.2]{AEC}, the place in \cite[Ch.~VII, \S2]{AEC} that characterizes the kernel of reduction by the $x$-coordinate, \cite[Ch.~IV, \S9]{ATAEC}, \cite[Chs.~IV--VIII]{Cha}, \cite[Ch.~VI, \S2]{Ser}, the sources \cite{LT65}, \cite[Ch.~I, \S1]{dS87} and \cite[Ch.~IV]{AEC} for the Lubin--Tate theory used in Section~\ref{sec:split}, \cite{ST68}, \cite[Ch.~VII, \S13]{Neu92} (Hecke's theorem on prime ideals in ray classes; of this section only its title was seen, in the table of contents) and \cite[Ch.~I, \S\S5--6]{NSW} (the facts used were checked in \cite[Ch.~II]{Mil20}). The paper \cite{MT91} was not read, and \cite{Man72} only in part (\S\S3.5--3.7); their results enter only in the forms \cite[Thm.~1.3]{MST06} and \cite[(2.8.10)]{Cre97}. Section~\ref{sec:split} also uses, without a checked source, the conductor formula for $\Ep$ with its chain (the main theorem of complex multiplication, Ogg's formula), the Hasse bound and the invariance of the theta kernel presupposed in \cite[(2.13), (2.14)]{Yang97}. These facts are standard; where possible they were recomputed, and the reviewers checked content and hypotheses at each place of use. Checking these places against the books and original texts is an open minor point of every result whose proof uses them, among them Theorems~\ref{thm:main1} and~\ref{thm:main2}.

\item\label{sY:n:sign} \emph{The sign of the functional equation.} That the sign of the functional equation of $L(\Ep,s)$ is the product of the local root numbers was checked only at the secondary source \cite[\S1, p.~2]{Riz03}, not at primary sources such as \cite{Del73}. This affects Corollary~\ref{cor:analytic-rank} (the parity of $\ord_{s=1}L(\Ep,s)$, the implication $p\mid\coefI\Rightarrow\ord_{s=1}L(\Ep,s)\ge2$ and the assertion for infinite $\Ep(\Q)$), Remarks~\ref{rem:sign-W} and~\ref{rem:gzk}, and Corollary~\ref{cor:rank}(c); if the Birch--Swinnerton-Dyer conjecture is taken to include the finiteness of $\Sha(\Ep/\Q)$, the conclusion of Corollary~\ref{cor:rank}(c) also follows from Corollary~\ref{cor:rank}(e), without this secondary source (Section~\ref{sec:rank}). The identification does not enter Theorem~\ref{thm:main1}, and it enters the Selmer form only through the proof of \cite[Thm.~1.4]{DD10} (Thm.~4.19 there); for Theorem~\ref{thm:main2} see note~\ref{sY:n:split}.

\item\label{sY:n:selmer} \emph{The Selmer form.} The review found the proof correct; its one minor finding, a control computation of the parity of the analytic rank that was not independent, concerned no step of the proof and has been resolved, as a follow-up review confirmed; the presentation findings were worked in later, and this last revision has not been checked again. The proofs of the cited results (Rubin's main conjecture and control theorem, the parity theorem of \cite{DD10}) were not checked. The extension of Proposition~\ref{prop:selmer}(c) to further primes~$\ell$ in Remark~\ref{rem:selmer-further}(ii) is not used. For the primes $\ell\ge5$ with $\ell\equiv2\pmod3$ it rests on Rubin's nonsplit case, checked only in its wording, and for $\ell=p$ also on a twisting argument that is only sketched in \cite[proof of Thm.~11.17, p.~65]{Rub91}. For every prime~$\ell$, including $\ell\in\{2,3\}$, to which \cite[\S11]{Rub91} does not apply, it also follows from the rank zero converse theorem \cite[Thm.~1.1]{BT26}, of which we have checked only the statement; this derivation was added after the closing examination, and it has been checked by an AI review of the changes and again in the review of the final version.

\item\label{sY:n:split} \emph{Theorem~\ref{thm:main2}.} Part~(i) of Hypothesis~\ref{hyp:yang} is a case of \cite[Thm.~2.6]{Yang97} for $\Kf$, used as a black box; of the proof of that theorem only the dependencies at the inert dyadic place were checked (not affected; the two results of Remark~\ref{rem:yang-dyadic} do not enter). Part~(ii) is \cite[Lemma~2.1]{Yang97}, with its properties (i)(b) and (ii), at the place~$2$, whose proof refers to \cite{Kud94} and \cite{HKS96}, which we have not consulted; see the remark following the hypothesis. The proof document was reviewed for arithmetic, citations, analysis and numerics (correct or correct with minor gaps); the findings have been worked in, and the minor points listed at the end of this note remain open. New proofs, each found correct by a separate review, close three points that were open in earlier versions: the eigencharacters at the infinite place, at~$3$ and at the primes $\ell\equiv2\pmod3$, $\ell\ge5$, in the normalization of \cite{Yang97} (Proposition~\ref{prop:eigencharacters}); the modularity of $\Ep$ with level $9p^2$, the newform property and the eigenvalue of the Fricke involution used for the size bound (Lemma~\ref{lem:split-modularity}); and the classical inputs formerly cited from \cite{IR} (Lemma~\ref{lem:split-classical}). A follow-up review checked these texts as worked in (presentation findings only). The choice of $\Hchar$ rather than $\overline{\Hchar}$ is explained in Remark~\ref{rem:choice-chi}. Open minor points: (1)~that the sign of the functional equation is the product of the local root numbers and equals Yang's root number $\varepsilon(\frac12,\chi)$; this was checked only at secondary places (\cite[\S1, p.~2]{Riz03}; \cite[pp.~241--243, 245--246]{Gre83}) and is used only in Remark~\ref{rem:split-BSD}, not for Theorem~\ref{thm:main2}, since Lemma~\ref{lem:yang-condition} obtains the condition $\varepsilon(\frac12,\chi)=+1$ of \cite[Thm.~2.6]{Yang97} directly from the local root numbers \cite[pp.~26, 29]{Yang97} (the computation at the place~$3$ in its proof was added after the closing examination, and it has been checked by an AI review of the changes and again in the review of the final version); (2)~\cite[Lemma~2.1]{Yang97} at the infinite place, at~$3$ and at the primes $\ell\equiv2\pmod3$, $\ell\ge5$, used in Proposition~\ref{prop:eigencharacters}, whose proof also refers to \cite{Kud94} and \cite{HKS96}; at the infinite place and at~$3$ also the reading of the pairing in \cite[(2.3)]{Yang97} chosen in Appendix~\ref{sec:split-local}, which \cite[(2.8)]{Yang97} confirms (itself resting on references we have not consulted); (3)~the places of note~\ref{sY:n:books} used in Section~\ref{sec:split}, among them Deuring's theorem and the conductor formula (Lemma~\ref{lem:split-hecke}), the Hasse bound (Lemma~\ref{lem:split-bound}) and Hecke's theorem (Lemma~\ref{lem:inertia}); (4)~for part~(1) of Theorem~\ref{thm:main2}, the rationality of $\LamP$ by the theorem of Manin and Drinfeld in the form \cite[(2.8.10)]{Cre97} needs the routine identification of the curve attached to $\theta_\Hchar$ in \cite[pp.~24--25]{Cre97} with the curve $E_{\theta_\Hchar}$ of Lemma~\ref{lem:split-modularity}(b), which the sources we used do not state literally; without it, $\LamP^6\in\Z_{\ge0}$ (Remark~\ref{rem:split-no-MD}). Lemma~\ref{lem:split-modularity} carries, as Lemma~\ref{lem:modularity} does, the residual risks without a finding named in note~\ref{sY:n:size}. Proposition~\ref{prop:root-formula} was checked numerically in $1\,936$ cases (both choices of $u$ at all $947$ primes $p\equiv31\pmod{36}$ below $120\,000$ and at $21$ further primes up to $1.0007\cdot10^6$).

\item\label{sY:n:remarks} \emph{Remarks.} The second proof of Theorem~\ref{thm:D} (Remark~\ref{rem:second-proof}), which is not used, was examined in its document by four AI reviews; they found it correct up to minor gaps and proposed closures for them, which have not been worked into that document. The derivation of Remark~\ref{rem:Lvalue-form} from \cite[Thm.~1.17]{BK10} and Hecke's theory has been checked once; the proof of Remark~\ref{rem:K-general} has been reviewed once (correct; the places cited from \cite{AEC} were not checked against the book). Observation~\ref{obs:rvz} is numerical only. The arguments of Remarks~\ref{rem:index-rule} and~\ref{rem:Ca-squared} have each been reviewed once; the closures proposed by these reviews (the normalization of the Teichm\"uller character through $\iotap$; for the fourth-power form, the citation of \cite[Cor.~(8.2)]{GS81}, read at the text, p.~210) are used here but have not been reviewed in this form, and no assertion for root number~$-1$ is made. The argument of Remark~\ref{rem:Lambda-integral} rests on \cite[Cor.~(8.2)]{GS81}, \cite[Thm.~A]{AU96} and a computation at a CM point; its reviews found minor gaps, which have not been worked in. Conjecture~\ref{conj:lemniscatic} is supported numerically for the $28$ primes $p\equiv3\pmod4$ with $7\le p\le251$.

\item\label{sY:n:stopped} \emph{Tasks without result.} Some tasks ended without result because the run was stopped by an automatic safeguard of the AI system; they were not restarted in the same session. Of the tasks reported in this paper, the following are still missing for this reason: a numerical review of the first version of the integrated proof (replaced by the step-by-step check of note~\ref{sY:n:round}), an attempt to prove Conjecture~\ref{conj:lemniscatic}, the part of the review of the final version that concerned Sections~\ref{sec:charp}--\ref{sec:bridge} (see above) and the part of the repeated literature search of 14~December 2026 that concerned sources in Japanese, Chinese and Korean (see the paragraph ``Literature search'' below); the others, among them a part of the analytic review of Section~\ref{sec:split}, were carried out later.
\end{enumerate}

\emph{Literature search.} The search reflects the state of 14~December 2026, except that OpenAlex and most sources in Japanese, Chinese and Korean were not searched again after 12~December 2026 (see below). It was carried out by AI agents; no expert has been consulted, neither on the mathematics nor on the literature, and a negative result does not show that a statement is absent from the literature. The main searches, from 10 to 12~December 2026, comprised two preliminary searches; a first round along eight lines (by subject, by period, by language, and along citations forward and backward from the main references); an AI review of the coverage of that round; and a second round on traces of announced or unpublished work of K.~Bannai, S.~Kobayashi and their collaborators since 2006 and on new deposits up to 12~December 2026; in total well over $2\,000$ queries. The agents searched arXiv (by keywords and authors, and all titles of the new submissions and cross-lists in math.NT and math.AG from 7 to 11~December 2026), zbMATH Open, DataCite, OpenAlex, OpenCitations, Crossref, HAL, Zenodo, the Hexagon repository, GitHub, the OEIS, J-STAGE, CiNii, the KAKEN database (including the reports of grants since 2006), author pages, conference programs and archives (among them the English abstracts of the meetings of the Mathematical Society of Japan from 2017 to 2026, the programs of RIMS workshops from 2023 to 2026 and the Oberwolfach Reports) and the web, in English, Japanese, Chinese and Korean. Semantic Scholar, ResearchGate, CNKI and KCI were not accessible, and MathSciNet and Google Scholar were not used. The citation indices we used do not list recent preprints on Zenodo and Hexagon; we therefore searched these two repositories directly by keywords and also followed references from known preprints. Each of the 38 works and documents found closest was then compared with the statements of this paper by one or two further AI agents, reading the full text where it was accessible. None of them was judged to anticipate a main result as a whole; two overlap with parts of main results (\cite{GM26b} with a special case of Theorem~\ref{thm:K}, \cite{BF24} with part~(1) of Theorem~\ref{thm:main2}; see Section~\ref{sec:intro}), and the sources that could not be accessed are listed below. Many of these comparisons, among them those on \cite{GM26b}, \cite{Nom22}, \cite{BF24} and \cite{RV94}, rest on a single AI review. Katz's paper \cite{Kat81} was read completely, and \cite{Rub87a,Rub87,Rub92,AH06,AH05} were read at the relevant places, without finding Theorem~\ref{thm:starstar}, Theorem~\ref{thm:K} or Proposition~\ref{prop:sextic}; as far as we can see, \cite[Thm.~5.1]{Rub87} rests on the same mechanism as the proof of Proposition~\ref{prop:sextic}, applied to the central $L$-value modulo a prime (inert primes included), but it does not give the coefficient $\fc{\aidx}$ (compare Remark~\ref{rem:rubin83}). Of \cite{Yag89}, which according to its review in zbMATH may be close to Proposition~\ref{prop:sextic}, only that review, the first page and the list of references were accessible to us; \cite{Fuj88}, \cite{Coa83}, \cite{CNT87} and \cite{dS87} were not consulted, \cite{LQ25} is known to us only from its review, and of \cite{Fre85} we read only the first two pages, where the results cited in Section~\ref{sec:intro} are stated. The following sources could not be accessed: the doctoral thesis of K.~Nomoto (Kyushu University, 2023), whose rank-two criteria, as presented in the author's slides of a talk of 18~April 2025, are those of \cite{Nom22} and concern split primes, so that it seems unlikely, but cannot be excluded, that it treats cases of Theorem~\ref{thm:main1}; a talk of K.~Nomoto of 9~March 2026 on a differential equation satisfied by a Hecke $L$-function, of which only the title is available; the book of H.~Hida, A.~Burungale and S.~Jha, \emph{Elliptic Curves and Special Values of $L$-Functions} (World Scientific, 2026); a paper of A.~Sofer on the $p$-adic interpolation of square roots of central values of Hecke $L$-functions (Duke Math.\ J.\ \textbf{83} (1996)), known to us only from secondary sources such as \cite{RV94}; an unpublished manuscript of K.~Bannai and S.~Kobayashi on divisibilities of Eisenstein--Kronecker numbers and $p$-adic theta functions at supersingular primes, cited in work of Y.~\^Onishi; and a preprint \emph{Two variable divisibility on critical values of Hecke $L$-functions of imaginary quadratic fields}, apparently joint work of K.~Bannai and S.~Kobayashi, which is listed in the annual reports for the fiscal years 2007 and 2008 of a research grant of S.~Kobayashi (JSPS KAKENHI No.~18740006) but not in the list of preprints of its final report of 2009. A proof of formulas of the type of \cite[Thm.~3]{RVZ95} for the Hecke character of $x^3+y^3=1$, with recurrences of its own, is given in \cite[Thms.~2.15 and~3.6]{Nom22} (see Section~\ref{sec:intro}); we have checked neither that proof nor the comparison of normalizations. In the abstract of his talk of 1~June 2026 \cite{Kob26talk}, the second of the three talks in 2026 that we found (the third, on 4~July 2026, has the same title and, up to one clause, the same abstract), S.~Kobayashi announced ``more refined estimates and congruence relations'' for the coefficients of~$\sigma$ in the supersingular case. As of 14~December 2026 we have found no written account, slides or video of any of the three talks, so it cannot be decided whether they contain Theorems~\ref{thm:starstar}, \ref{thm:K} or~\ref{thm:D} in whole or in part (see Section~\ref{sec:intro}). On 14~December 2026 the searches for new work were repeated, with well over $1\,500$ further queries: all entries of the arXiv listings of that day in math.NT and math.AG (new submissions, cross-lists and replacements) and the titles of those in four further categories; arXiv by keywords and authors; new versions of the closest known works and the pages on the talks of S.~Kobayashi; Zenodo, HAL, the Hexagon repository, OSF, figshare, GitHub and collections of AI-generated mathematics; zbMATH Open, Crossref, DataCite, OpenCitations and CiNii; and the web. Further AI agents then checked the result of this repetition with other search terms and further sources, among them MathOverflow, listings of talks, catalogs of theses and new articles in mathematics journals. OpenAlex refused the queries of this repetition because its daily limit for requests without a key had been reached, and the part of the repetition that concerned sources in Japanese, Chinese and Korean ended without result (note~\ref{sY:n:stopped}); of these sources, only CiNii and pages on the work of K.~Bannai, S.~Kobayashi and their collaborators were searched again. Neither this repetition nor these checks found any work that affects the statements of this paper or that we consider necessary to cite.

\appendix

\section{Proofs of auxiliary results for Sections 2--5}\label{sec:proofs-A}

This appendix contains the proofs of those auxiliary results of Sections~\ref{sec:normalizations}--\ref{sec:bridge} that are routine computations: formal power series and the periods (Section~\ref{sB:sec:normalizations}), the exact coordinate and the Hasse derivatives in characteristic~$p$ (Section~\ref{sB:sec:charp}), and classical facts on theta functions (Section~\ref{sB:sec:theta}). Section~\ref{sB:sec:ranges} collects the index ranges. The notation is that of the sections in which the statements are made.

\subsection{Normalizations and periods}\label{sB:sec:normalizations}

\begin{proof}[Proof of Lemma~\ref{lem:rQ}]
We have $m^2+ml+l^2=\lvert m-l\rho\rvert^2$, and $(m,l)\mapsto m-l\rho$ is a bijection $\Z^2\to\cO$. The ring $\cO$ is Euclidean with respect to the norm $\alpha\mapsto\lvert\alpha\rvert^2$, hence a principal ideal domain, and its unit group is $\mu_6$. The rational primes decompose as follows. First, $3=-\rho^2(1-\rho)^2$, where $1-\rho$ is prime, as $\lvert1-\rho\rvert^2=3$. A prime $q\equiv2\pmod3$ remains prime, since $\lvert a+b\rho\rvert^2=a^2-ab+b^2\equiv(a+b)^2\pmod3$, so that no element $\alpha$ of $\cO$ has $\lvert\alpha\rvert^2=q$. Let $q\equiv1\pmod3$ be a prime. Since $\F_q^\times$ contains an element of order~$3$, the polynomial $X^2+X+1$ has a root $n$ modulo~$q$. Then $q$ divides $(n-\rho)(n-\bar\rho)=n^2+n+1$ but neither factor, since in the basis $1,\rho$ of $\cO$ their coefficients of $\rho$ are $-1$ and $1$ ($\bar\rho=-1-\rho$). Hence $q$ is not prime in $\cO$, and $q=\pi\bar\pi$ with a prime element $\pi$, $\lvert\pi\rvert^2=q$. The elements $\pi$ and $\bar\pi$ are not associate: otherwise $\pi=a+b\rho$ would divide $\pi-\bar\pi=b(\rho-\bar\rho)$, so $q=\lvert\pi\rvert^2$ would divide $\lvert b(\rho-\bar\rho)\rvert^2=3b^2$ and hence~$b$; then $q\mid a$, as $a^2-ab+b^2=q$, and $q^2\mid\lvert\pi\rvert^2=q$, a contradiction. Hence the number $r(N)$ of ideals $\alpha\cO$ with $\lvert\alpha\rvert^2=N$ is a multiplicative function with $r(3^e)=1$, $r(q^e)=e+1$ for $q\equiv1\pmod3$, and $r(q^e)=1$ or $0$ for $q\equiv2\pmod3$ and $e$ even or odd, respectively. The multiplicative function $N\mapsto\sum_{d\mid N}\chi(d)$ takes the same values on prime powers. Every nonzero ideal has exactly six generators, so $r_Q(N)=6r(N)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:periods}]
(i) By~\ref{s04:W3} with $c=\rho$, $g_2(\cO)=g_2(\rho\cO)=\rho^{-4}g_2(\cO)$, so $g_2(\cO)=0$. The sum $g_3(\cO)=140\sum'_{\gamma\in\cO}\gamma^{-6}$ is real as $\bar\cO=\cO$. The elements $\gamma$ with $\lvert\gamma\rvert^2=1$, $3$ and $4$ are $\varepsilon$, $\varepsilon(1-\rho)$ and $2\varepsilon$ with $\varepsilon\in\mu_6$; they contribute $6$, $6(1-\rho)^{-6}=-\frac{6}{27}$ (as $(1-\rho)^2=-3\rho$) and $\frac{6}{64}$. All other $\gamma\ne0$ have $\lvert\gamma\rvert^2\ge7$. By Lemma~\ref{lem:rQ}, there are $6\sum_{d\mid n}\chi(d)\le12\sqrt n$ elements $\gamma$ with $\lvert\gamma\rvert^2=n$ (an integer $n$ has at most $2\sqrt n$ divisors). So the remaining terms contribute at most $12\sum_{n\ge7}n^{-5/2}$ in absolute value, and this is at most $12\int_6^\infty t^{-5/2}\,dt<0.55$. Hence $\sum'\gamma^{-6}\ge6-\frac{6}{27}+\frac{6}{64}-0.55>0$. The rest follows from~\ref{s04:W3}: $g_2(\Lat)=\OmL^{-4}g_2(\cO)=0$ and $g_3(\Lat)=\OmL^{-6}g_3(\cO)=\frac12$.

(ii) Since $\OmL$ is real and $\bar\cO=\cO$, we have $\wp_{\Lat}(\bar z)=\overline{\wp_{\Lat}(z)}$ and $\wp'_{\Lat}(\bar z)=\overline{\wp'_{\Lat}(z)}$. The map $z\mapsto(\wp_{\Lat}(z),\wp'_{\Lat}(z))$ is a bijection from $(\C\setminus\Lat)/\Lat$ onto the affine points of $\Ecm(\C)$ (classical \cite[\S\S20$\cdot$13, 20$\cdot$21, 20$\cdot$32]{WW}: $\wp_\Lat$ is an even elliptic function of order~$2$, so it takes every value, and $\wp_\Lat(z)=\wp_\Lat(w)$ if and only if $z\equiv\pm w\pmod\Lat$; $\wp'_\Lat$ is odd, and $\wp'_\Lat(z)=0$ only if $2z\in\Lat$). Hence a point $z$ is mapped to $\Ecm(\R)$ if and only if $\bar z\equiv z\pmod\Lat$, i.e., $2i\operatorname{Im}z\in\Lat\cap i\R=\OmL\sqmt\,\Z$; as $\OmL\frac{1+\sqmt}{2}\in\Lat$, such $z$ are congruent to real numbers modulo~$\Lat$, and $\Lat\cap\R=\OmL\Z$. Since $dX/Y=dz$, the integral is $\OmL$; the two branches $Y=\pm(4X^3-\frac12)^{1/2}$, $X\ge\frac12$, of $\Ecm(\R)$ give the second expression. The substitution $X=\frac12t^{-1/3}$ turns it into $\frac{\sqrt2}{3}\mathrm{B}(\frac16,\frac12)$, with Euler's Beta function~$\mathrm{B}$, and the formulas $\Gamma(\frac16)=2^{-1/3}\sqrt{3/\pi}\,\Gamma(\frac13)^2$ and $\Gamma(\frac23)=2\pi/(\sqrt3\,\Gamma(\frac13))$ from \cite[(5.12.1), (5.5.3), (5.5.5)]{DLMF} give the last one.

(iii) With $u:=(128p)^{1/6}$, the map $(X,Y)\mapsto(x,y)=(u^2X,u^3Y/2)$ is an isomorphism over~$\R$ from $\Ecm$ onto $y^2=x^3-u^6/8$, which is $\Ep$ (as $u^6/8=16p$ and $\pst=-p$), and $dx/y=2u^{-1}\,dX/Y$. The model in $x',y'$ has integral coefficients because $\pst\equiv1\pmod4$; here the Weierstrass quantities are $b_2=b_4=0$, $b_6=\pst$, and $\Delta=-27b_6^2=-27p^2$. It is minimal since $v_\ell(\Delta)<12$ for all primes $\ell$ \cite[Rem.~VII.1.1]{AEC}, and $dx'/(2y'+1)=dx/y$. As $\Delta<0$, $\Ep(\R)$ is connected, and by~(ii),
\[
\OmN=\int_{\Ep(\R)}\Bigl|\frac{dx}{y}\Bigr|=2u^{-1}\int_{\Ecm(\R)}\Bigl|\frac{dX}{Y}\Bigr|=2u^{-1}\OmL=2^{-1/6}p^{-1/6}\OmL ;
\]
with the last formula of~(ii) this gives $2\OmN=\Gamma(\frac13)^3/(\pi p^{1/6})$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:formal}]
(a) Apart from the common leading term $6z^{-4}$, both $\wp''$ and $6\wp^2$ contain only the powers $z^{2k-4}$, $k\ge2$, with the coefficients $(2k-2)(2k-3)\wpc{k}$ and $6\bigl(2\wpc{k}+\sum_{m=2}^{k-2}\wpc{m}\wpc{k-m}\bigr)$. So $\wp''=6\wp^2$ is equivalent to $2(2k+1)(k-3)\wpc{k}=6\sum_{m=2}^{k-2}\wpc{m}\wpc{k-m}$ for all $k\ge2$: for $k\ge4$ this is the recursion, for $k=2$ it reads $-10\wpc2=0$, and for $k=3$ both sides vanish. Then $(\wp'^2-4\wp^3)'=2\wp'(\wp''-6\wp^2)=0$, so $\wp'^2-4\wp^3$ equals its constant term $-16\wpc3-12\wpc3=-28\wpc3=-\frac12$. The rest of (a) is the definition.

(b) If $3\nmid k$, then in each summand $\wpc{m}\wpc{k-m}$ one index is not divisible by~$3$; induction on $k$ gives $\wpc{k}=0$. Hence $\wpx{2k-2}=\wpc{k}\ne0$ forces $2k-2\equiv4\pmod 6$; the rest follows from $\zec{n}=-\wpx{n-1}/n$, $\coef{z^k}\kappa=\zec{k-1}/k$, from the fact that $\sigma/z=e^{\kappa}$ and $w/\sigma(w)=e^{-\kappa(w)}$ are power series in $z^6$ and $w^6$, and from $\finv=z^2(z^2\wp)^{-1}$ with $z^2\wp\in\Q[[z^6]]$.

(c) $\zec5=-\wpx4/5=-\wpc3/5=-\frac1{280}$ and $\coef{z^6}\kappa=\zec5/6=-\frac1{1680}$; this gives $\sigc1$, $\sigc7$ and $5040/1680^2=\frac1{560}$. The first terms of $\finv$ follow from $\wp=z^{-2}(1+\wpc3z^6+O(z^{12}))$. Finally $\finv'^2=\wp'^2/\wp^4=4\finv-\frac12\finv^4$; differentiate and divide by $2\finv'$.

(d) The function $\wp_\Lat$ is even, and $\wp_\Lat-z^{-2}$ is holomorphic at~$0$ with value~$0$; so $\wp_\Lat=z^{-2}+\sum_{k\ge2}\wpc{k}'z^{2k-2}$ near~$0$, with $\wpc{k}'\in\C$. By \cite[\S20$\cdot$22]{WW}, $\wp_\Lat'^2=4\wp_\Lat^3-g_2(\Lat)\wp_\Lat-g_3(\Lat)=4\wp_\Lat^3-\frac12$ (Lemma~\ref{lem:periods}(i)). Differentiating and dividing by $\wp_\Lat'$, first outside the isolated zeros of $\wp_\Lat'$ and then by continuity, gives $\wp_\Lat''=6\wp_\Lat^2-\frac12g_2(\Lat)=6\wp_\Lat^2$ on $\C\setminus\Lat$. By the comparison of coefficients in (a), $\wpc2'=0$ and the $\wpc{k}'$ satisfy the recursion for $k\ge4$, while the constant term of $\wp_\Lat'^2-4\wp_\Lat^3$ gives $-28\wpc3'=-\frac12$; hence $\wpc{k}'=\wpc{k}$ for all~$k$. Finally, $\zeta_\Lat$ is odd with $\zeta_\Lat'=-\wp_\Lat$ and principal part $z^{-1}$ at~$0$, and $\sigma_\Lat'/\sigma_\Lat=\zeta_\Lat$ with $\sigma_\Lat(z)=z+O(z^2)$ \cite[\S\S20$\cdot$4, 20$\cdot$42]{WW}; these properties are exactly the definitions of the series $\zeta$ and~$\sigma$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:integrality}]
Note that $F_n\in\Z[\frac12]\subset\Zpl$. (a) For $G\in\Zpl[[s]]$ we have $G(s)^p\equiv G(s^p)\pmod p$. With $P:=1-\frac{s^6}8$ we get $F=P^{(p-1)/2}F^p\equiv P^{(p-1)/2}F(s^p)$, hence $F_{pm-1}\equiv\sum_{i\ge0}F_i\,\coef{s^{p(m-i)-1}}P^{(p-1)/2}\pmod p$. The polynomial $P^{(p-1)/2}$ has degree $3(p-1)$ and only exponents divisible by~$6$, while the exponents $p(m-i)-1$ in $[0,3p-3]$ are $p-1\equiv4$ and $2p-1\equiv3\pmod 6$ (as $p\equiv5\pmod 6$). So all summands vanish.

(b) If $n+1=pm<p^2$, then $p\nmid m$, and $\frac{F_n}{n+1}=\frac{F_n/p}{m}\in\Zpl$ by~(a); the other coefficients of $\ell$ are $p$-integral anyway. So $\ell\in\Zpl[s]$ and $z(s)\equiv\ell(s)\pmod{s^{p^2}}$. The compositional inverse of a series $s+O(s^2)$ modulo $s^N$ depends only on its coefficients below $s^N$ and is $p$-integral if these are; so $s(z)$ is $p$-integral modulo $z^{p^2}$, and $s(z)/z$ and $(s(z)/z)^{-1}$ are $p$-integral modulo $z^{p^2-1}$. Now $\wp=z^{-2}(s(z)/z)^{-2}$ (Lemma~\ref{lem:s-coordinate}) gives $\wpx{n}\in\Zpl$ for $n\le p^2-4$, $\finv=z^2(s(z)/z)^2$ gives $\fc{n}\in\Zpl$ for $n\le p^2$, and $\zec{n}=-\wpx{n-1}/n$ gives the assertion on the $\zec{n}$. The coefficients $\coef{z^k}\kappa=\zec{k-1}/k$ are $p$-integral for $k\le p$: $\coef{z}\kappa=\zec0=0$, $\coef{z^k}\kappa=-\wpx{k-2}/(k(k-1))$ for $2\le k\le p-1$, and $\coef{z^p}\kappa=0$ as $6\nmid p$ (Lemma~\ref{lem:formal}(b)). Since $\kappa$ has no constant term, $\kappa^m/m!\equiv0$ modulo $z^p$ for $m\ge p$. Hence, modulo $z^p$, $\sigma/z=e^{\kappa}\equiv\sum_{m<p}\kappa^m/m!$ and $w/\sigma(w)=e^{-\kappa(w)}\equiv\sum_{m<p}(-\kappa(w))^m/m!$ (modulo $w^p$), and these truncations have $p$-integral coefficients, because they involve only the coefficients of $\kappa$ below degree~$p$ and the factors $1/m!$ with $m<p$. This gives $\sigc{n}\in\Zpl$ for $n\le p$ and $\sinv{m}\in\Zpl$ for $m\le p-1$. (The bound $k\le p$ for $\kappa$ is sharp: $\coef{z^{p+1}}\kappa=\zec{p}/(p+1)=-\wpx{p-1}/(p(p+1))$ is not $p$-integral, since $\wpx{p-1}\not\equiv0\pmod p$ by Proposition~\ref{prop:beta}.)
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:divided-powers}]
(a) Induction on $N$. If $N=0$, then $h$ is the constant $\coef{z^0}\iota_0(h)$ by Lemma~\ref{lem:expansion}. If $N=2i\ge2$, Lemma~\ref{lem:expansion} gives $h=u\,x^i+h'$ with $u=\coef{z^{-N}}\iota_0(h)\in\Zpl$ and $h'=0$ or of smaller pole order. The coefficients of $\iota_0(x^i)=z^{-2i}\bigl(1+\sum_{m\ge0}\wpx{m}z^{m+2}\bigr)^i$ in the degrees $-N\le n\le0$ are integral polynomials in the $\wpx{m}$ with $m\le n+2i-2\le N-2\le p^2-4$, hence lie in $\Zpl$ (Lemma~\ref{lem:integrality}(b)); so $h'$ satisfies the hypothesis, and $h'\in A$ by induction. If $N=2i+3$, then $h=u\,x^iy+h'$ with $-2u=\coef{z^{-N}}\iota_0(h)$, so $u\in\Zpl$ as $p\ne2$, and the same argument applies with $\iota_0(y)=-2z^{-3}+\sum_{m\ge1}m\,\wpx{m}z^{m-1}$ (it uses the $\wpx{m}$ with $m\le N-2$).

(b) We have
\[
\iota_0\Bigl(\frac{\partial^Mx}{M!}\Bigr)=\frac1{M!}\,\frac{d^M\wp}{dz^M}=(-1)^M(M+1)\,z^{-M-2}+\sum_{n\ge M}\binom nM\wpx{n}\,z^{n-M}.
\]
The only polar term is $(-1)^M(M+1)z^{-M-2}$, and the coefficient of $z^0$ is $\wpx{M}$. Both are $p$-integral for $M\le p^2-4$ by Lemma~\ref{lem:integrality}(b), and $N=M+2\le p^2-2$; now apply~(a).

(c) By (b), $\partial^My/M!=(M+1)\,\partial^{M+1}x/(M+1)!\in A$ for $M+1\le p^2-4$. For monomials $h=x^iy^\epsilon$ the claim follows from the Leibniz rule $\frac{\partial^M(gh)}{M!}=\sum_{j+r=M}\frac{\partial^jg}{j!}\,\frac{\partial^rh}{r!}$, and for general $h\in A$ by linearity.
\end{proof}

\subsection{Exact coordinate and Hasse derivatives}\label{sB:sec:charp}

In this subsection $p\equiv2\pmod 3$ is a prime, $p\ge5$, and the notation is that of Section~\ref{sec:charp}.

\begin{proof}[Proof of Lemma~\ref{lem:exact-coordinate}]
(a) We have $\frac{d}{ds}s^{pm}=0$, and $\red F_{pm-1}=0$ for $m\ge1$ by Lemma~\ref{lem:integrality}(a); hence $\frac{dz}{ds}=\sum_n\red F_ns^n=\red F$. If $n+1=pm<p^2$, then $1\le m\le p-1$ and $\frac{F_n}{n+1}=\frac{F_{pm-1}/p}{m}$; so the terms of $z$ of degree $<p^2$ are the reductions of those of $\ell$. As $\red F_n\ne0$ only if $6\mid n$, and $s^{pm}$ occurs only if $F_{pm-1}\ne0$, i.e., $6\mid pm-1$, all exponents in $z$ are $\equiv1\pmod 6$; the coefficient of $s$ is $\red F_0=1$. Finally, $\red F^{-1}\frac{d}{ds}$ is a continuous derivation of $\Fp((s))=\Fp((z))$ which maps $z$ to $\red F^{-1}\frac{dz}{ds}=1$; hence it maps $\sum_nh_nz^n$ to $\sum_nnh_nz^{n-1}$.

(b) As $\red F^{-2}=\red P$, we get $\iota(y)^2=4s^{-6}\red P=4\iota(x)^3-\frac12$; so $\iota$ is well defined. Next, $\frac{d}{dz}\iota(x)=\red F^{-1}\cdot(-2s^{-3})=\iota(y)$ and, using $\frac{d}{ds}\red F^{-1}=\frac12\red F\red P'$ and $\red P'=-\frac34s^5$,
\[
\tfrac{d}{dz}\iota(y)=\red F^{-1}\tfrac{d}{ds}\big(-2s^{-3}\red F^{-1}\big)
=6s^{-4}\red P-s^{-3}\red P'=6s^{-4}=\iota(6x^2).
\]
So the derivations $\iota\circ\partial$ and $\frac{d}{dz}\circ\iota$ along $\iota$ agree on $x$ and $y$, hence are equal. Injectivity follows from (d).

(c) The compositional inverse of a series $s+O(s^2)$ modulo $s^N$ depends only on its coefficients below $s^N$. By (a) and the $p$-integrality of $\ell$ and of $s_{\Q}$ modulo $z^{p^2}$ (Lemma~\ref{lem:integrality}(b)), the inverse series $s(z)$ of $z(s)$ is therefore congruent modulo $z^{p^2}$ to the reduction of $s_{\Q}(z)$. Hence $\iota(x)=z^{-2}(s/z)^{-2}$ and the reduction of $\wp=z^{-2}(s_{\Q}/z)^{-2}$ agree in all degrees $\le p^2-4$; in particular $\coef{z^{-1}}\iota(x)=0$.

(d) We have $\iota(x^i)=z^{-2i}(1+O(z))$ and $\iota(x^iy)=-2z^{-2i-3}(1+O(z))$. These pole orders are pairwise distinct (by parity between the two kinds of monomials), and the leading coefficients are nonzero (as $p\ne2$); so the leading terms cannot cancel, and for $0\ne h=g_0(x)+g_1(x)y$ the pole order of $\iota(h)$ is $\max(2\deg g_0,\,2\deg g_1+3)$. If $\iota(h)\in\Fp[[z]]$, then $h=0$, or $g_1=0$ and $\deg g_0\le0$; in both cases $h$ is a constant~$c$, and $c=\iota(c)=\coef{z^0}\iota(h)$.

(e) By (a), $z=s\,u(s^6)$ with $u\in\Fp[[T]]$, $u(0)=1$. The ansatz $s=z\,v(z^6)$ determines $v\in\Fp[[T]]$ uniquely by comparing coefficients in $1=v(T)\,u\bigl(T\,v(T)^6\bigr)$, $T=z^6$; since the inverse series is unique, $s\in z\,\Fp[[z^6]]$. So $\iota(x)\in z^{-2}\Fp[[z^6]]$ and, as $\red F\in\Fp[[s^6]]$, $\iota(y)\in z^{-3}\Fp[[z^6]]$; and $-2\equiv4$, $-3\equiv3\pmod 6$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:hasse}]
As $\partial^Mh/M!\in A$ for $h\in A$ and $M\le p^2-5$ (Lemma~\ref{lem:divided-powers}(c)), we have $\partial^M(pA)/M!\subseteq pA$; so $\Hasse{M}$ is well defined.

(a), (b): these are the Leibniz rule for $\partial^M/M!$, the identity $\frac{\partial^i}{i!}\frac{\partial^j}{j!}=\binom{i+j}{i}\frac{\partial^{i+j}}{(i+j)!}$ and $\partial^M\partial=\partial\partial^M$ in $A_{\Q}$, reduced modulo $p$; all operators occurring map $A$ into $A$.

(c) $\Hasse{1}=\partial$ by definition, and $\partial^i=i!\,\Hasse{i}$ by (b) and induction. For $j\ge0$, $0\le c\le p-1$ and $l\ge1$ we have $\binom{pj+c}{c}=\prod_{i=1}^{c}\frac{pj+i}{i}\equiv1$ and $\binom{(l+1)p}{p}=(l+1)\prod_{i=1}^{p-1}\frac{lp+i}{i}\equiv l+1\pmod p$ (two special cases of Lucas's theorem). Hence $\Hasse{pj}\Hasse{c}=\Hasse{pj+c}$ by (b), and inductively $(\Hasse{p})^j=\prod_{l=1}^{j-1}\binom{(l+1)p}{p}\,\Hasse{pj}=j!\,\Hasse{pj}$, where $pj\le p^2-p\le p^2-5$ for $j\le p-1$.

(d) In $A_{\Q}$, $\frac{\partial^N(h^p)}{N!}=\sum\prod_{l=1}^{p}\frac{\partial^{N_l}h}{N_l!}$, summed over all ordered $p$-tuples $(N_1,\dots,N_p)$ of nonnegative integers with sum $N$; all factors lie in $A$. Cyclic permutation of the tuples preserves the summands, and its orbits have length $p$ except for the constant tuples $(N/p,\dots,N/p)$; modulo $p$ only these contribute.

(e) $\partial$ is homogeneous of degree $-1$.

(f) By Taylor's formula, $\coef{t^m}\wp(u+t)=\wp^{(m)}(u)/m!$. Since $\wp''=6\wp^2$ on $\C\setminus\Lat$ (Lemma~\ref{lem:formal}(d)), the chain rule gives $\frac{d}{du}h(\wp(u),\wp'(u))=(\partial h)(\wp(u),\wp'(u))$ for $h\in A_{\Q}$, hence $\wp^{(m)}(u)/m!=(\partial^mx/m!)(\wp(u),\wp'(u))$. As $\partial^mx/m!\in A$ (Lemma~\ref{lem:divided-powers}(b)) and the point $(\wp(u),\wp'(u))\in\mathcal{O}'^2$ lies on $y^2=4x^3-\frac12$, this value lies in $\mathcal{O}'$, with residue class $(\Hasse{m}x)(\red u)$.
\end{proof}

\subsection{Classical facts on theta functions}\label{sB:sec:theta}

The notation is that of Section~\ref{sec:diagonal}: $\tau\in\sdH$, $\tau_2=\sdIm\tau$, $\sdQ=e^{2\pi i\tau}$, $\sdLt{\tau}=\Z+\Z\tau$, the quasi-period map $\eta_\Gamma$ of a lattice $\Gamma$, the theta function $\vartheta$, and the facts \ref{s04:W1}--\ref{s04:W3} and \ref{s04:T1}--\ref{s04:T4}. Several of these statements are classical (Section~\ref{sec:diagonal}); the proofs are included to fix the normalizations.

\emph{On the fact~\ref{s04:W1}.} Example~1 of \cite[\S20$\cdot$421]{WW} is stated with half-periods. Rewritten for a basis $(\omega_1,\omega_2)$ of $\Gamma$ as in~\ref{s04:W2} and $\omega=m\omega_1+n\omega_2$, it gives the sign $(-1)^{m+n}$ and the exponent $\eta_\Gamma(\omega)u+\frac{m^2}{2}\eta_\Gamma(\omega_1)\omega_1+mn\,\eta_\Gamma(\omega_1)\omega_2+\frac{n^2}{2}\eta_\Gamma(\omega_2)\omega_2$. By~\ref{s04:W2}, $mn\,\eta_\Gamma(\omega_1)\omega_2=\frac{mn}{2}\bigl(\eta_\Gamma(\omega_1)\omega_2+\eta_\Gamma(\omega_2)\omega_1\bigr)+mn\pi i$; so the exponent equals $\eta_\Gamma(\omega)(u+\omega/2)+mn\pi i$, and $(-1)^{m+n+mn}=-1$ if and only if $m$ or $n$ is odd, i.e., $\omega\notin2\Gamma$. This example is an exercise in \cite[\S20$\cdot$421]{WW}; it follows from the main text of that section by induction on $m$ and $n$. The expansion $\sigma_\Gamma(u)=u+O(u^5)$ follows from the product in \cite[\S20$\cdot$42]{WW}, since $\sum'_{\gamma\in\Gamma}\gamma^{-3}=0$; only $\sigma_\Gamma(u)=u+O(u^2)$ is used.

\begin{proof}[Proof of Lemma~\ref{lem:sigma-theta}]
Let $h(u)$ be the right-hand side of the first formula. By~\ref{s04:T2}, $h(u+1)=-e^{\eta_1(u+1/2)}h(u)$ and $h(u+\tau)=-e^{(\eta_1\tau-2\pi i)(u+\tau/2)}h(u)$, and $\eta_1\tau-2\pi i=\eta_\Gamma(\tau)$ by~\ref{s04:W2} for the basis $(1,\tau)$. Thus $h$ has the same multipliers as $\sigma_\Gamma$ (by~\ref{s04:W1}, as $1,\tau\notin2\Gamma$) and the same simple zeros (by~\ref{s04:W1} and~\ref{s04:T3}). Hence $\sigma_\Gamma/h$ is entire and doubly periodic, thus constant, and the constant is $1$ since $h(u)$ and $\sigma_\Gamma(u)$ are both $u+O(u^2)$. The second formula is the logarithmic derivative of the first.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:log-derivative}]
With $X=e^{2\pi iu}$, the right-hand side equals $h_1(u):=-\pi i-2\pi i\,B(X)$, where
\[
  B(X):=\sum_{n\ge0}\frac{\sdQ^nX}{1-\sdQ^nX}-\sum_{n\ge1}\frac{\sdQ^nX^{-1}}{1-\sdQ^nX^{-1}}
\]
is meromorphic on $\C^\times$ with simple poles exactly at $X\in\sdQ^{\Z}$; a shift of the summation index gives $B(\sdQ X)=B(X)+1$, and $B(X)+B(X^{-1})=-1$. Hence $h_1$ is meromorphic on $\C$, $1$-periodic and odd, satisfies $h_1(u+\tau)=h_1(u)-2\pi i$, and has simple poles exactly at $\sdLt{\tau}$, with residue $1$ at $0$. By~\ref{s04:T1}--\ref{s04:T3}, $\vartheta'/\vartheta$ has the same properties. The difference is entire, doubly periodic and odd, hence $0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:delta-n}]
(a) More generally, for $k\in\R$ and $n\ge0$,
\[
  \delta_{k+2n-2}\circ\dots\circ\delta_{k+2}\circ\delta_k=\sum_{i=0}^n\lambda_{n,i}\,\tau_2^{\,i-n}\sdD^i,\qquad
  \lambda_{n,i}:=\binom ni(i+k)_{n-i}\Bigl(-\frac{1}{4\pi}\Bigr)^{n-i},
\]
where $(x)_m:=x(x+1)\cdots(x+m-1)$. This follows by induction on $n$: from $\sdD(\tau_2^{-m})=\frac{m}{4\pi}\tau_2^{-m-1}$ one gets $\delta_{k+2n}(\tau_2^{-m}\sdD^if)=\tau_2^{-m}\sdD^{i+1}f+\frac{m-k-2n}{4\pi}\tau_2^{-m-1}\sdD^if$, hence the recursion $\lambda_{n+1,i}=\lambda_{n,i-1}-\frac{n+i+k}{4\pi}\lambda_{n,i}$, which the stated $\lambda_{n,i}$ satisfy because $i(i-1+k)+(n+i+k)(n+1-i)=(n+k)(n+1)$. For $k=1$ we have $(i+1)_{n-i}=n!/i!$.

(b) Let $j:=j_\gamma(\tau)$; then $\sdIm\gamma\tau=\tau_2/|j|^2$, and
\[
  \delta_k\bigl(j^{-k}f(\gamma\tau)\bigr)-j^{-k-2}(\delta_kf)(\gamma\tau)
  =k\,j^{-k-1}f(\gamma\tau)\Bigl(-\frac{\alpha_3}{2\pi i}-\frac{j}{4\pi\tau_2}+\frac{\bar j}{4\pi\tau_2}\Bigr)=0,
\]
since $\bar j-j=-2i\alpha_3\tau_2$. The second statement follows by iteration.

(c) Apply (a) with $\sdD^i\sdQ^N=N^i\sdQ^N$.
\end{proof}

\subsection{Index ranges}\label{sB:sec:ranges}

Table~\ref{sB:tab:ranges} lists the index ranges used in Sections~\ref{sec:normalizations}--\ref{sec:bridge} and, in its last two rows, in Sections~\ref{sec:lvalue} and~\ref{sec:mainI}, together with the statements that permit them. Every inequality in the other rows holds for all $p\ge5$ (for $p=5$: $p^2-p-2=18\le p^2-5=20$); in Sections~\ref{sec:lvalue} and~\ref{sec:mainI} we have $p\equiv23\pmod{36}$, so $p\ge23$.

\begin{table}[!ht]
\caption{Index ranges and the statements that permit them.}\label{sB:tab:ranges}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}@{}}
\toprule
Statement & Quantity & Range used & Permitted by\\
\midrule
Proposition~\ref{prop:beta} & $\wpx{p-1}$; coefficients in the coordinate $s$ (Lemma~\ref{lem:s-coordinate}) & degree $\le p+1$ & $p$-integral (Lemma~\ref{lem:integrality})\\
Lemma~\ref{lem:exact-coordinate}(c) & $\xi_n=\red{x}_n$ & $n\le p^2-4$ & Lemma~\ref{lem:integrality}(b)\\
Lemma~\ref{lem:xi} & $\xi_{p-1}$ & $p-1$ & $\le p^2-4$ (Lemma~\ref{lem:exact-coordinate}(c))\\
Lemma~\ref{lem:Dp-xi} & $\partial^px/p!$; $\xi_0$ & $M=p$; $n=0$ & \mbox{$M,n\le p^2-4$} (Lemmas~\ref{lem:divided-powers}(b), \ref{lem:exact-coordinate}(c))\\
Lemma~\ref{lem:global-identity} & $\xi_{k-2}$, $\coef{z^k}\kappa$, $\sinv{m}$ & $k,m\le p-1$ & $p$-integral (Lemmas~\ref{lem:integrality}(b), \ref{lem:exact-coordinate}(c))\\
Lemma~\ref{lem:hasse} & $\Hasse{M}$ & $M\le p^2-5$ & Lemma~\ref{lem:divided-powers}(c)\\
Lemma~\ref{lem:intertwining} & $(\Hasse{p})^j=j!\,\Hasse{pj}$ & $pj\le p(p-2)$ & $\le p^2-5$ (Lemma~\ref{lem:hasse}(c))\\
Proposition~\ref{prop:K-charp} & $\Hasse{pj}\Hasse{p-2-b}=\Hasse{M-1}$ & $M-1\le p^2-p-2$ & $\le p^2-5$ (Lemma~\ref{lem:hasse}(c))\\
Lemmas~\ref{lem:first-layer}, \ref{lem:theta-taylor}(d) & $\coef{z^i}\Pi_k$, $\pi^{(0)}_i$ (index of $\pi$ at most $2p-4$) & $i,k\le p-1$ & all ($P_i\in\Z[x,y]$)\\
Lemmas~\ref{lem:first-layer}, \ref{lem:theta-taylor}(d) & $\sinv{m}$ & $m\le b+1\le p-1$ & $p$-integral (Lemma~\ref{lem:integrality}(b))\\
Theorem~\ref{thm:K} & $\coef{t^{M-1}}\wp(\vz+t)$ & $M-1\le p^2-p-2$ & $\le p^2-5$ (Lemma~\ref{lem:hasse}(f))\\
Corollary~\ref{cor:F3} with Lemma~\ref{lem:R0} & $\fc{M}$ and $\coef{z^M}\RO=-\yz\fc{M}/2$ & \mbox{$M=(p-1)(n+1)$}, \mbox{$M\le(p-1)^2$} & $\le p^2$ (Lemma~\ref{lem:integrality}(b)); $p$-integral (Theorem~\ref{thm:K}; $\yz/2$ is a unit)\\
Theorem~\ref{thm:starstar} with Theorem~\ref{thm:D} & $\sigc{n}$; $c_{nn}$ & $n\le p-2$ & $\le p$ (Lemma~\ref{lem:integrality}(b)); $p$-integral (Lemma~\ref{lem:theta-taylor}(d))\\
Propositions~\ref{prop:resolvent}, \ref{prop:sextic} & $f'_m=\fc{m}$; $f'_n\in\Zpl$ & $m\le q-2$, resp.\ $m=\aidx$; $n\ge0$ & $\le q=p^2$; all (Lemma~\ref{lem:honda}(e))\\
Proof of Theorem~\ref{thm:main1} & Theorem~\ref{thm:starstar} at $J=\kidx$; $\sigc{\kidx-1}$; $\fc{m}$, $m=\aidx$ & \mbox{$\kidx\le p-1$} ($p\ge11$); \mbox{$\kidx-1\le p-2$}; \mbox{$\aidx=(p-1)\kidx$}, \mbox{$\aidx\le(p-1)^2$} & $J\le p-1$; $\le p$; $\le p^2$ (Theorem~\ref{thm:starstar}, Lemma~\ref{lem:integrality}(b))\\
\bottomrule
\end{tabularx}
\end{table}

The boundary cases are: $b=p-2$, where $M=pj+1$ (for $j=0$, both sides of \eqref{s03:eq:K-charp} equal $-x(v)$: by the proof of Proposition~\ref{prop:K-charp}, the right-hand side is $\frac{(p-2)!}{(-\bet)^{p-2}}\mathcal{L}_{p-2}(v)$, and $\mathcal{L}_{p-2}=\bet^{p-2}x$ by Lemma~\ref{lem:global-identity}, while $p-2$ is odd and $(p-2)!\equiv1\pmod p$); $b=0$, where $M=pj+p-1$; $j=p-2$; the diagonal entry $n=p-2$ of Corollary~\ref{cor:F3}, which corresponds to $J=p-1\equiv4\pmod 6$ in Theorem~\ref{thm:starstar}, where both sides vanish; $p=5$, where Theorem~\ref{thm:starstar} has content only for $J=2$; and $J=8$, which requires $p\ge11$. In the proof of Theorem~\ref{thm:main1}, Theorem~\ref{thm:starstar} is applied with $J=\kidx=\kval$; the smallest prime $p\equiv23\pmod{36}$ is $p=23$, with $\kidx=20$.

\makeatletter
\ifx\@deferlist\@empty\else\clearpage\fi
\makeatother


\section{Proofs of auxiliary results for Sections 6--8}\label{sec:proofs-B}

This appendix contains proofs of auxiliary results of Sections~\ref{sec:lvalue}--\ref{sec:rank} and our reading of the table of Rizzo that gives the local root number at~$3$. The notation is that of the respective section.

\subsection{Characters and the Hecke character}\label{sC:sec:hecke}
In this subsection and the next, $p\equiv23\pmod{36}$ is a prime, as in Sections~\ref{sec:lvalue} and~\ref{sec:mainI}.

\begin{proof}[Proof of Lemma~\ref{lem:arith-O}]
(i) For distinct $u,u'\in\mu_6$, $N(u-u')\in\{1,3,4\}$ is divisible neither by $9$ nor by $p^2$, so $u-u'$ is divisible neither by $3$ nor by $p$; and $\#(\cO/3)^\times=6$. As $\rho-1=-\rho^2\sqmt$, $\sfSgn(\pm\rho^j)=\pm1=(\pm\rho^j)^3$. (ii) With $p=23+36t$, $\frac{q-1}{6}=(22+36t)(4+6t)\equiv4\pmod6$, so $\sfChi(u)=u^4$ by (i). A generator of $(\cO/p)^\times$ has a $\sfChi$-value of order $6$, and $n^{(q-1)/6}=(n^{p-1})^{(p+1)/6}\equiv1\pmod p$ for $n\in\Z$, $p\nmid n$. (iii) $u^3u^{20}=u^{-1}$. (iv) $(\sqmt)^{(q-1)/6}=\bigl((-3)^{(p-1)/2}\bigr)^{(p+1)/6}\equiv\legendre{-3}{p}^{(p+1)/6}=1$, as $\legendre{-3}{p}=-1$ and $\frac{p+1}{6}=4+6t$ is even; and $2\equiv p\equiv-1\pmod3$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:traces}]
If $\Tr((u-u')\pi)=0$ with $u\ne u'$, then $(u-u')\pi\in\sqmt\,\Z$, the elements of trace $0$ in $\cO$; so $N(u-u')\,\ell=3c^2$ with $0\ne c\in\Z$ and $N(u-u')\in\{1,3,4\}$, which is impossible.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:deuring-chars}]
As in the proof of Lemma~\ref{lem:selmer-2}(a) below, the automorphism $(x,y)\mapsto(\rho x,y)$ of order~$3$ gives a ring isomorphism of $\cO$ onto the ring of endomorphisms of $E_D$ over $\Qbar$; so $E_D$ has complex multiplication by $\cO$, and (DE) applies.

(a) Let $\mathfrak q:=(\pi)$. Then $\ell\cO=\mathfrak q\bar{\mathfrak q}$ with $\mathfrak q\ne\bar{\mathfrak q}$ (otherwise $\ell$ would ramify, i.e., $\ell=3$), and $E_D$ has good reduction at $\ell$, its discriminant being $-2^43^3D^2$. By (DE), $\psi_D(\mathfrak q)$ generates $\mathfrak q$, so $|\psi_D(\mathfrak q)|^2=\ell$; and comparing the $\ell$-factors, $(1-\psi_D(\mathfrak q)\ell^{-s})(1-\psi_D(\bar{\mathfrak q})\ell^{-s})=1-a_\ell(E_D)\ell^{-s}+\ell^{1-2s}$ with $a_\ell(E_D)=\ell+1-\#E_D(\F_\ell)$. Hence $\psi_D(\bar{\mathfrak q})=\ell/\psi_D(\mathfrak q)=\overline{\psi_D(\mathfrak q)}$, and $\psi_D((\pi))$ is a generator of $(\pi)$ with trace $a_\ell(E_D)$, which by (PC) is also the trace of $-\sfRes{4D}{\pi}{6}^{-1}\pi$; Lemma~\ref{lem:traces} identifies it. For a prime $\ell\equiv2\pmod3$ with $\ell\nmid6D$, the map $x\mapsto x^3+D$ is bijective on $\F_\ell$, so $\#E_D(\F_\ell)=\ell+1$ and $a_\ell(E_D)=0$; as $(\ell)$ is a prime ideal of norm $\ell^2$, comparing the $\ell$-factors $(1+\ell^{1-2s})^{-1}$ and $(1-\psi_D((\ell))\ell^{-2s})^{-1}$ gives $\psi_D((\ell))=-\ell$.

(b) For primary $\pi$ whose norm $\ell=N\pi$ is a prime with $\ell\equiv1\pmod3$, $\sfRes{64}{\pi}{6}=1$ (as $64=2^6$), so $\psi_{16}((\pi))=-\pi\equiv1\pmod3$ by (a); for primes $\ell\equiv2\pmod3$, $\ell\ge5$, $\psi_{16}((\ell))=-\ell\equiv1\pmod3$. By multiplicativity, $\psi_{16}((\alpha))$ is a generator of $(\alpha)$ congruent to $1$ modulo $3$, and by Lemma~\ref{lem:arith-O}(i) the only such generator is $u_\alpha^{-1}\alpha$.

(c) Both sides are multiplicative, so we check prime ideals prime to $6p$. For $(\ell)$ with $\ell\equiv2\pmod3$, both sides are $-\ell$ by (a) and Lemma~\ref{lem:arith-O}(ii). Let $\pi$ be primary with $N\pi=\ell\nmid6p$. By (a) and $\sfRes{64}{\pi}{6}=1$, $\psi_{16\pst}((\pi))/\psi_{16}((\pi))=\sfRes{\pst}{\pi}{6}^{-1}$, and $\sfRes{\pst}{\pi}{6}=\sfRes{\pst}{\pi}{3}^2\sfRes{\pst}{\pi}{2}^{-1}$ since $\zeta=(\zeta^2)^2(\zeta^3)^{-1}$ for $\zeta\in\mu_6$. As $\cO/\pi\cong\F_\ell$, Euler's criterion and (QR) give $\sfRes{\pst}{\pi}{2}=\legendre{\pst}{\ell}=\legendre{\ell}{p}\equiv\ell^{(p-1)/2}\pmod p$, and $\ell=\pi\bar\pi\equiv\pi^{p+1}\pmod p$, as conjugation induces the Frobenius of $\cO/p\cong\Fq$; so $\sfRes{\pst}{\pi}{2}=\sfChi(\pi)^3$. By (CR), which applies as $p$ and $\pi$ are primary, $6\mid q-1$, $6\mid\ell-1$ and $q\ne\ell$, and as $-1=(-1)^3$, we get $\sfRes{\pst}{\pi}{3}=\sfRes{p}{\pi}{3}=\sfRes{\pi}{p}{3}\equiv\pi^{(q-1)/3}\pmod p$, so $\sfRes{\pst}{\pi}{3}=\sfChi(\pi)^2$. Hence $\sfRes{\pst}{\pi}{6}=\sfChi(\pi)$, and the quotient is $\sfChi(\pi)^5=\sfChi(-\pi)^5=\sfChi(\psi_{16}((\pi)))^5$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:hecke-char}]
(i) $\cO$ is a principal ideal domain, and $\varphi(u\alpha)u\alpha=\varphi(\alpha)\alpha$ for $u\in\mu_6$ by Lemma~\ref{lem:arith-O}(iii); if $\alpha\equiv1\ \mathrm{mod}^\times\fcond$, then $\varphi(\alpha)=1$. (ii) If the conductor divided $(p)$, then $\varphi(\alpha)=1$ for all $\alpha\equiv1\pmod p$ prime to $\fcond$; but $\alpha\equiv1\pmod p$ and $\alpha\equiv-1\pmod{\sqmt}$ give $\varphi(\alpha)=-1$. If it divided $(\sqmt)$, then $\varphi(\alpha)=1$ for all $\alpha\equiv1\pmod{\sqmt}$ prime to $\fcond$; but such $\alpha$ with $\sfChi(\alpha)=-\rho^2$ exist (Lemma~\ref{lem:arith-O}(ii)), and then $\varphi(\alpha)=(-\rho^2)^5\ne1$. (iii) For $\alpha$ prime to $6p$, Lemmas~\ref{lem:deuring-chars}(b), (c) and~\ref{lem:arith-O} give $\psi_{16\pst}((\alpha))=u_\alpha^{-1}\alpha\,\sfChi(u_\alpha^{-1}\alpha)^5=u_\alpha^{-21}\sfChi(\alpha)^5\alpha$, and $u_\alpha^{-21}=u_\alpha^3=\sfSgn(u_\alpha)=\sfSgn(\alpha)$.

(iv) For $\operatorname{Re}s>\frac32$ both sides are absolutely convergent Euler products over the rational primes $\ell$, and such a product determines its $\ell$-factors. For $\ell\nmid6p$, the curve $\Ep$ (that is, $E_D$ with $D=16\pst$) has good reduction at $\ell$, and by (DE) and (iii) its $\ell$-factor is $\prod_{\mathfrak q\mid\ell}(1-\Hchar(\mathfrak q)N\mathfrak q^{-s})^{-1}$. At $\ell=2$ the minimal model $y'^2+y'=x'^3+c$, $c=\frac{\pst-1}{4}$, of Lemma~\ref{lem:periods}(iii) has good reduction. For $x',y'\in\F_2$ we have $y'^2+y'=0$ and $x'^3=x'$, so over $\F_2$ the equation reduces to $x'+c=0$, which determines $x'$, while $y'$ is arbitrary; hence $\#\Ep(\F_2)=2+1=3$, $\aE{2}=0$, and the $2$-factor is $(1+2^{1-2s})^{-1}=(1-\Hchar((2))4^{-s})^{-1}$, as $\Hchar((2))=\sfSgn(2)\sfChi(2)^5\cdot2=-2$. At $\ell\in\{3,p\}$ this model has additive reduction: modulo $p$ it reads $(y'+\frac12)^2=x'^3$ (as $c+\frac14=-\frac p4$), and modulo $3$ it reads $Y^2=X^3$ with $Y=y'+2$, $X=x'+c+1$. So the $\ell$-factors of $L(\Ep,s)$ and of $L(\Hchar,s)$ are $1$, the latter because $(\sqmt)$ and $(p)$ divide $\fcond$. Finally, the coefficients are real, so $L(\overline{\Hchar},s)=L(\Hchar,s)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{s06:lem:fel}]
Let $\theta,\theta'\in T\mathcal{W}[[T]]$. If $\theta\equiv\theta'\pmod p$, then $\theta^{q^k}\equiv\theta'^{\,q^k}\pmod{p^{2k+1}}$, so $\sfHon(\theta)\equiv\sfHon(\theta')\pmod p$; and $\theta(T)^q\equiv\theta(T^q)\pmod p$, since $b^q\equiv b\pmod p$ for $b\in\mathcal{W}$. By the functional equation of $\sfHon$ at $X=\theta(T)$, the series $\sfHon(\theta(T))+p^{-1}\sfHon(\theta(T^q))-\theta(T)$ equals $p^{-1}\bigl(\sfHon(\theta(T^q))-\sfHon(\theta(T)^q)\bigr)$, and the difference in parentheses lies in $p\mathcal{W}[[T]]$ by the first step, applied to $\theta(T^q)\equiv\theta(T)^q$. As each coefficient of $\sfHon\circ\theta$ involves only finitely many terms of $\sfHon$ and so lies in $\mathcal{W}[\frac1p]$, we get $\sfHon\circ\theta\in\sfFE$. Clearly $\sfFE$ is a $\mathcal{W}$-module. Now let $\lambda\in\sfFE$ and $\psi:=\sfHon^{-1}\circ\lambda$; assume that the coefficients of $\psi$ in degrees $<n$ lie in $\mathcal{W}$ (for $n=1$ this holds, as $\psi(0)=0$), and let $\psi_{<n}$ be the truncation and $c_n$ the coefficient of $T^n$. Since $\sfHon(X)=X+O(X^q)$, the series $\lambda':=\lambda-\sfHon\circ\psi_{<n}\in\sfFE$ satisfies $\lambda'\equiv c_nT^n\pmod{T^{n+1}}$, so $c_n$ is the coefficient of $T^n$ in $\lambda'(T)+p^{-1}\lambda'(T^q)\in\mathcal{W}[[T]]$, and $c_n\in\mathcal{W}$.
\end{proof}

\subsection{Denominators and the series for \texorpdfstring{$L(\Ep,1)$}{L(E(p*),1)}}\label{sC:sec:denominators}
Here $P_s$, $\chi_p$ and $S$ are as in \eqref{eq:gauss-sum}.

\begin{proof}[Proof of Lemma~\ref{lem:denominators}]
(a) Since $\wp_{\Lat}(\rho z)=\rho^{-2}\wp_{\Lat}(z)=\rho\,\wp_{\Lat}(z)$, we have $x(P_{\rho s})=\rho\,x(P_s)$, and $\chi_p(\rho)=\rho^4=\rho$ by Lemma~\ref{lem:arith-O}(ii); moreover $x(P_{-s})=x(P_s)$ and $\chi_p(-1)=1$. Hence $\tau(us)=\tau(s)$ for all $u\in\mu_6$. The action is free because $\mu_6\to(\cO/p)^\times$ is injective (Lemma~\ref{lem:arith-O}(i)).

(b) We use two facts about an elliptic curve over a finite extension of $\Q_{\ell}$, given by a Weierstrass equation with integral coefficients and good reduction: reduction is injective on torsion points of order prime to $\ell$ \cite[Prop.~VII.3.1]{AEC}, and a point reduces to the origin if and only if its $x$-coordinate is not integral \cite[Ch.~VII, \S2]{AEC}. On a curve $y^2+a_3y=x^3+a_6$ the points with $x=0$ are inflection points, hence of order~$3$. We fix an embedding of $\Qbar$ into an algebraic closure of $\Q_\ell$ that induces $w$; via this embedding, all points and constants below lie in a finite extension of $\Q_{\ell}$ that contains the coordinates of $\Ecm[3p]$ and the elements $\varpi_3$ (if $\ell=3$) and $\upsilon_2$ (if $\ell=2$) introduced below. We write $\Ecm$ as $y_W^2=x^3-\frac18$ with $y_W=y/2$.

\emph{Case $\ell\ge5$.} The discriminant of $y_W^2=x^3-\frac18$ is $-\frac{27}{4}$, so the reduction is good. Since $P$ has order $p$, prime to $\ell$, it does not reduce to the origin, so $w(x(P))\ge0$. If $w(x(P))>0$, then $P$ has the same reduction as one of the $3$-torsion points $T_3=(0,\pm\sqrt{-1/8})$; then $P-T_3\in\Ecm[3p]$ reduces to the origin, so $P=T_3$, which is impossible since $P$ has order $p$. Hence $w(x(P))=0$.

\emph{Case $\ell=3$.} As $-\frac12\equiv1\pmod3$, Hensel's lemma gives $\upsilon_3\in\Z_3^\times$ with $\upsilon_3^2=-\frac12$, so that $\upsilon_3^6=-\frac18$. The substitution $x=\upsilon_3^2x_1$, $y_W=\upsilon_3^3y_1$ gives $y_1^2=x_1^3+1$. Over $\Q_3(\varpi_3)$ with $\varpi_3^4=3$, the substitution $x_1=\varpi_3^2\tilde x-1$, $y_1=\varpi_3^3\tilde y$ gives $\tilde y^2=\tilde x^3-\varpi_3^2\tilde x^2+\tilde x$, which has good reduction because $\tilde y^2=\tilde x^3+\tilde x$ is smooth over $\F_3$. Since $P$ has order prime to $3$, it does not reduce to the origin; so $\tilde x(P)$ is integral, $x_1(P)\equiv-1$ is a unit, and $w(x(P))=w(\upsilon_3^2x_1(P))=0$.

\emph{Case $\ell=2$.} Choose $\upsilon_2$ with $\upsilon_2^6=-\frac1{128}$. The substitution $x=4\upsilon_2^2x''$, $y_W=\upsilon_2^3(8y''+4)$ gives ${y''}^2+y''={x''}^3$, which has good reduction at~$2$. As in the case $\ell\ge5$, $x''(P)$ is a unit, so $w(x(P))=w(4\upsilon_2^2)=2-\frac73=-\frac13$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:L-series}\textup{(b)}, \textup{(c)}]
(b) By Lemma~\ref{lem:hecke-char}, $\aE{n}=\sum_{N\mathfrak a=n}\Hchar(\mathfrak a)$, the sum running over the ideals prime to $\fcond$, and $|\Hchar(\mathfrak a)|=N\mathfrak a^{1/2}$ since $\Hchar$ has infinity type $\alpha\mapsto\alpha$. This gives the first claim. Since every nonzero ideal has six generators and $N(\alpha)=|\alpha|^2$, we get $\sum_n r(n)\,n^{-1/2}e^{-nt}=\frac16\sgPhi(t)$, and the second claim follows.

(c) Let $\mathcal N(R):=\#\{\alpha\in\cO:|\alpha|\le R\}$. The Voronoi cell $V$ of $\cO$ is a regular hexagon of area $\frac{\sqrt3}{2}$ and circumradius $\frac1{\sqrt3}$; the translates $\alpha+V$ have pairwise disjoint interiors, and for $|\alpha|\le R$ they lie in the disk of radius $R+\frac1{\sqrt3}$. Hence $\mathcal N(R)\le C\,(R+\frac1{\sqrt3})^2$ with $C:=\frac{2\pi}{\sqrt3}$. Put $\mathcal N_0:=\mathcal N-1$, so that $\mathcal N_0(R)=0$ for $R<1$, and $h(r):=r^{-1}e^{-r^2t}$, which is positive and decreasing. Partial summation gives
\[
\sgPhi(t)=\int_1^\infty\mathcal N_0(r)\,\bigl(-h'(r)\bigr)\,dr\le\int_1^\infty\Bigl(C\bigl(r+\tfrac1{\sqrt3}\bigr)^2-1\Bigr)\bigl(-h'(r)\bigr)\,dr .
\]
Here $\int_1^\infty(-h'(r))\,dr=e^{-t}$, and integration by parts gives
\begin{align*}
\int_1^\infty\bigl(r+\tfrac1{\sqrt3}\bigr)^2\bigl(-h'(r)\bigr)\,dr
&=\bigl(1+\tfrac1{\sqrt3}\bigr)^2e^{-t}+2\int_1^\infty e^{-r^2t}\,dr+\frac{2}{\sqrt3}\int_1^\infty\frac{e^{-r^2t}}{r}\,dr\\
&\le\bigl(1+\tfrac1{\sqrt3}\bigr)^2e^{-t}+\sqrt{\pi/t}+\tfrac1{\sqrt3}\,\mathcal E(t),
\end{align*}
where $\mathcal E(t):=\int_t^\infty e^{-u}u^{-1}\,du$ is the exponential integral (denoted $E_1$ in \cite{AS64,DLMF}). Hence $\sgPhi(t)\le C\bigl[(1+\frac1{\sqrt3})^2e^{-t}+\sqrt{\pi/t}+\frac1{\sqrt3}\mathcal E(t)\bigr]-e^{-t}$, and (c) follows from $\mathcal E(t)<e^{-t}\log(1+1/t)$ \cite[5.1.20, p.~229]{AS64}, \cite[(6.8.1)]{DLMF}.
\end{proof}

\subsection{The root number at 3 and Galois descent}\label{sC:sec:rank}

\emph{The local root number at~$3$.} In the proof of Lemma~\ref{lem:root-number}, $\Ep$ is isomorphic over $\Q_3$ to $E^{(1)}\colon y^2=x^3+1$ if $p\equiv23\pmod{36}$ and to $E^{(-1)}\colon y^2=x^3-1$ if $p\equiv31\pmod{36}$, and $W_3(E^{(\pm1)})=+1$ is taken from \cite[Lemma~4.1]{VA11}. We explain how the same value is read off from Table~II of \cite[\S1.1, pp.~3--4]{Riz03}, on which \cite[Lemma~4.1]{VA11} is based. Rizzo's Table~II extends the table of Halberstadt \cite{Hal98} for the prime~$3$: it drops the restriction to minimal equations and adds the cases of good and (potentially) multiplicative reduction; by the modularity theorem, Halberstadt's result is unconditional \cite[p.~3]{Riz03}. We have not consulted \cite{Hal98}. By the formulas for $y^2=x^3+D$ in that proof, $E^{(\pm1)}$ has $c_4=0$, $c_6=\mp2^53^3$ and $\Delta=-2^43^3$, so $(v_3(c_4),v_3(c_6),v_3(\Delta))=(\infty,3,3)$. Table~II gives $W_3$ in terms of the smallest nonnegative triple $(r_4,r_6,r_{12})$ congruent to $(v_3(c_4),v_3(c_6),v_3(\Delta))$ modulo $(4,6,12)$ and of a condition on $c_6':=c_6/3^{v_3(c_6)}$ and $c_{4,2}:=c_4/3^{4\lfloor v_3(c_4)/4\rfloor+2}$ \cite[p.~2]{Riz03}. For $c_4=0$ this is undefined. As in \cite[p.~9, (9)]{VA11}, we subtract from $(\infty,3,3)$ a common multiple of $(4,6,12)$, as the rows of Table~II with $r_4\ge4$ require; here only $0$ is possible, so $(r_6,r_{12})=(3,3)$ with $r_4\ge2$, and only the row $(\ge2,3,3)$ applies. We put $c_{4,2}:=0$; this convention is ours, not Rizzo's: for $v_3(c_4)\in\{2,3\}$, Rizzo's $c_{4,2}$ equals $c_4/9$, and $0$ is the $3$-adic limit of $c_4/9$ as $c_4\to0$. Split by its condition, this row gives Kodaira type III, $v_3(N)=2$ and $W_3=+1$ if $c_6'^2+2\equiv3c_{4,2}\pmod9$, and otherwise type II, $v_3(N)=3$ and $W_3=+1$ exactly for $c_6'\equiv4,7,8\pmod9$. Here $c_6'=\mp32$ and $c_6'^2+2=1026\equiv0=3c_{4,2}\pmod9$; the first case applies, and $W_3(E^{(\pm1)})=+1$.

Only this value is used. The Kodaira type and $v_3(N)$ depend on the convention for $c_{4,2}$. For $E^{(1)}$ the value of $W_3$ does not: $c_6'=-32\equiv4\pmod9$, and the second case would also give $+1$. For $E^{(-1)}$, $c_6'=32\equiv5\pmod9$, and the second case would give $-1$; the case selected by the convention has type III and $v_3(N)=2$, in agreement with Tate's algorithm in Lemma~\ref{lem:split-local}(b). Applied to $\Ep$ directly, the table gives the same: $c_6'=2^9p\equiv-p\pmod9$, so $c_6'^2+2\equiv p^2+2\equiv0\pmod9$, as $p\equiv5$ resp.\ $4\pmod9$.

\begin{proof}[Proof of Lemma~\ref{lem:selmer-2}]
(a) The map $\tau\colon(x,y)\mapsto(\rho x,y)$ is an automorphism of order $3$ defined over $\Kf$. As $\End(\Ep)$ has no zero divisors, $(\tau-1)(\tau^2+\tau+1)=0$ gives $\tau^2+\tau+1=0$, so $\rho\mapsto\tau$ defines an injection $\iota\colon\cO\to\End(\Ep)$; it is onto, since $\End(\Ep)$ is an order of an imaginary quadratic field containing the maximal order $\cO$. For $\sigma\in G_{\Q}$ we have $\sigma\tau\sigma^{-1}(x,y)=(\sigma(\rho)x,y)$, and the $\alpha\in\cO$ with $\sigma\iota(\alpha)\sigma^{-1}=\iota(\sigma\alpha)$ form a subring containing $\rho$. For a continuous cocycle $\xi$ on $G_{\Kf}$, $(\sigma^*\xi)(g)=\sigma\xi(\sigma^{-1}g\sigma)$ defines an action of $G_{\Q}$ on $H^1(\Kf,\Ep[\ell^\infty])$ that is trivial on $G_{\Kf}$, hence an action of $G$ \cite[Rem.~II.1.28(b), \S II.4, Prop.~II.4.2]{Mil20}; as $\Ep$ is defined over $\Q$, $\sigma$ carries the local conditions at a place $w$ of $\Kf$ to those at $\sigma w$, and the last formula follows from the first part.

(b) Let $A=\Ep[\ell^\infty]$. For $i\ge1$ the groups $H^i(G,A^{G_{\Kf}})$ are $\ell$-primary and killed by $\#G=2$ \cite[Cor.~II.1.31]{Mil20}, hence zero; so inflation--restriction \cite[Prop.~II.1.34, Rem.~II.1.35(a)]{Mil20} (see also \cite[Ch.~I, \S\S5--6]{NSW}) gives $H^1(\Q,A)\cong H^1(\Kf,A)^G$. If $\xi\in H^1(\Q,A)$ restricts into $\Sel_{\ell^\infty}(\Ep/\Kf)$, then for every place $v$ of $\Q$ and $w\mid v$ its image in $H^1(\Q_v,\Ep)$ restricts to $0$ in $H^1(\Kf_w,\Ep)$; so, again by inflation--restriction, it lies in $H^1(\Gal(\Kf_w/\Q_v),\Ep(\Kf_w))$, which is killed by $[\Kf_w:\Q_v]\le2$, and it is $\ell$-primary, hence zero. This proves the first assertion. Next, $\iota(\sqmt)$ preserves $\Sel_{\ell^\infty}(\Ep/\Kf)$, is invertible on it as $\iota(\sqmt)^2=\iota(-3)$ and $\ell\ne3$, and anticommutes with $c^*$ by (a); so it interchanges the $(\pm1)$-eigenspaces of $c^*$, whose sum is $\Sel_{\ell^\infty}(\Ep/\Kf)$ as $2$ is invertible. Hence the corank is $2r_\ell$.

(c) By the Chinese remainder theorem, every $\ell$-primary $\cO$-module $M$ is $M[\mathfrak l^\infty]\oplus M[\bar{\mathfrak l}^\infty]$. As $G_{\Kf}$ commutes with $\iota(\cO)$, we get $\Ep[\ell^\infty]=\Ep[\mathfrak l^\infty]\oplus\Ep[\bar{\mathfrak l}^\infty]$ as $G_{\Kf}$-modules; $H^1(\Kf,\Ep[\mathfrak l^\infty])$ is $\mathfrak l$-primary (a continuous cocycle takes only finitely many values), and likewise for $\bar{\mathfrak l}$; and as the localization maps are $\cO$-linear, $\Sel_{\ell^\infty}(\Ep/\Kf)=S_{\mathfrak l}\oplus S_{\bar{\mathfrak l}}$. By (a), $\mathfrak l^n\xi=0$ implies $\bar{\mathfrak l}^nc^*\xi=0$, so $c^*S_{\mathfrak l}=S_{\bar{\mathfrak l}}$. Hence $\xi+\xi'$ with $\xi\in S_{\mathfrak l}$, $\xi'\in S_{\bar{\mathfrak l}}$ is $c^*$-invariant if and only if $\xi'=c^*\xi$, and $\xi\mapsto\xi+c^*\xi$ is a $\Z_\ell$-linear isomorphism $S_{\mathfrak l}\to\Sel_{\ell^\infty}(\Ep/\Kf)^{c^*=1}$. Now apply (b). (Compare \cite[\S12, p.~66]{Rub91} and \cite[p.~242]{Gre83}.)
\end{proof}


\section{The split case: arithmetic of the twist and the elliptic Gauss sum}\label{sec:split-arith}

Throughout this appendix $p\equiv31\pmod{36}$ is a prime, and the notation is that of Section~\ref{sec:split}; it is collected in Table~\ref{tab:split-notation}. We prove the lemmas of Section~\ref{sec:split} on the arithmetic of $\Ep$, on the elliptic Gauss sum and on modularity and the size bound whose proofs are not given there, and the valuation estimate used in the proof of Proposition~\ref{prop:split-gauss}(4) (Lemma~\ref{sD:lem:claim}). Several classical statements cited below have not been checked against the original texts; each is marked where it enters, and all are listed in the section ``\ref{sec:status}''.

\subsection{Notation}\label{sD:ss:notation}

Table~\ref{tab:split-notation} collects the notation of Section~\ref{sec:split}. As in Section~\ref{sec:normalizations}, $\Ecm$ is the curve $y^2=4x^3-\frac12$ with lattice $\Lat=\OmL\cO$, and $\sigma(z)=\sum_n\sigc{n}z^n$ is its $\sigma$-function.

\begin{table}[t]
\caption{Notation of Section~\ref{sec:split} ($p\equiv31\pmod{36}$). Symbols without a reference are defined in Section~\ref{s09:ss:notation}.}\label{tab:split-notation}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
Symbol & Meaning & Reference\\
\midrule
$\rho$, $\cO$, $\sqmt$, $\Kf$ & as in Section~\ref{sec:normalizations}; $\pi\in\cO$ is primary if $\pi\equiv2\pmod3$ & \\
$n_j$, $\coefII$, $\BII$ & $n_j=j\frac{p-1}6$ for $j\in\{1,5\}$; $\coefII=\sigc{n_5}$, $\BII=n_5!\,\coefII$ & \\
$u$, $\tau_u$ & $u^2-u+1\equiv0\pmod{p^2}$; $\tau_u=(u+\rho)/p^2$ & \\
$\bar\lambda_u$, $\lambda_u$; $\bar\lambda$, $\lambda$ & the prime ideals $(p,u+\rho)$, $(p,\rho-u+1)$ above $p$; generators with $\lambda\bar\lambda=p$ & \\
$\siRes{x}{\mathfrak l}$, $(x/\mathfrak l)_2$, $(x/\mathfrak l)_3$ & sextic, quadratic and cubic residue symbols & \\
$\chi_j$, $\siChi$ & $\siRes{\cdot}{\bar\lambda_u}^{j}$ for $j\in\{1,5\}$ (odd, of order $6$); $\siChi=\chi_5$, the nonstructural character & \\
$\chi_{-4}$, $\chi_{-8}$ & $\legendre{-1}{\cdot}$, $\legendre{-2}{\cdot}$ & \\
$T_{\chi''}(\tau)$, $g(\bar\chi'')$ & theta series and Gauss sum of a Dirichlet character $\chi''$ modulo $p$ & \\
$\operatorname{vol}(L')$ & the area of $\C/L'$ for a lattice $L'$ & \\
$\kappa$, $\varepsilon_{\Lat}$ & quasi-period map of $\Lat$ (the map $\eta_{\Lat}$ of Section~\ref{sec:diagonal}, not the series $\kappa$ of Lemma~\ref{lem:formal}); $\varepsilon_{\Lat}(w)=1$ if $w\in2\Lat$, and $-1$ otherwise & \\
$\siSig(z;L')$, $\siSig$ & $e^{-\pi|z|^2/(2\operatorname{vol}(L'))}\sigma(z;L')$; $\siSig=\siSig(\cdot\,;\Lat)$ & \\
$\eta$, $\Delta(\Lat)$ & the Dedekind eta function; $\Delta(\Lat)=g_2(\Lat)^3-27g_3(\Lat)^2=-\frac{27}4$ & Lemma~\ref{lem:split-lattice}\\
$z_1$, $P$ & $z_1=2p\OmL/\bar\lambda^2$, representing $P\in\Ecm[\bar\lambda]\smallsetminus\{O\}$ & \\
$G_0^{(j)}$, $G_0$ & elliptic Gauss sums $\sum_{b=1}^{p-1}\bar\chi_j(b)\siSig(bz_1)$; $G_0=G_0^{(5)}$ & \\
$\iotap$, $v_p$, $\siT$ & embedding $\Qbar\to\Cp$ with $v_p(\iotap(\bar\lambda))=1$; valuation with $v_p(p)=1$; Teichm\"uller character of $\Fp^\times$ & \\
$t$, $\siF$; $s$, $s_P$, $[a]$ & formal parameter, $\siF(t)=\sigma(z(t))$; canonical coordinate (not the $s$ of Lemma~\ref{lem:s-coordinate}), $s_P=s(\iotap P)$, endomorphisms $[a]$, $a\in\Zp$ & Lemmas~\ref{lem:mazur-tate}, \ref{lem:canonical-coordinate}\\
$\siLog$, $\siFt$, $\tilde a_j$, $G_p(\nu)$ & $\siLog(s)=\log_{\hat E}(t(s))$; $\siFt=\sigma\circ\siLog=\sum_j\tilde a_js^j$; $p$-adic resolvents & Lemma~\ref{lem:resolvent-integrality}\\
$\Ep$, $\OmN$, $\LamP$ & $y^2=x^3-16p$; its N\'eron period; $L(\Ep,1)/(2\OmN)$ & Lemma~\ref{lem:periods}\\
$\NE$, $\aE{n}$; $W_v$, $W(\Ep)$ & conductor $9p^2$, Fourier coefficients; local and global root numbers & Lemmas~\ref{lem:split-local}, \ref{lem:root-number}\\
$\Hchar$, $\Hchar(\mathfrak q)$, $\fcond$ & Hecke character of $\Ep$ over $\Kf$ with $\Hchar_\infty(z)=z^{-1}$; its value $\Hchar_{\mathfrak q}(\pi)$ at an unramified prime $\mathfrak q=(\pi)$; its conductor $\sqmt\,\lambda\bar\lambda$ & Lemma~\ref{lem:split-hecke}\\
$\chi$, $\chi'$ & Yang's unitary character $\Hchar\,\|\cdot\|_{\A_{\Kf}}^{1/2}$; $\chi'=\chi_{\lambda_u}|_{\Zp^\times}$ & \\
$\theta_{\Hchar}$, $\varepsilon_N$, $W$ & theta series of $\Hchar$; its eigenvalue under the Fricke involution $W_{\NE}$; $W=-\varepsilon_N$, the sign of the functional equation of $L(\Ep,s)$ & Lemma~\ref{lem:split-modularity}\\
$\siKo$, $[\siKo]$, $\nu$, $\psi_v$, $\siW$, $\omega_{\alpha,\chi}$ & Yang's setting, with $\alpha=\frac16$ & before Hypothesis~\ref{hyp:yang}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local data and the Hecke character}\label{sD:ss:local}

We prove Lemma~\ref{lem:split-local}, using Tate's algorithm for part~(b), and then Lemma~\ref{lem:split-hecke}.

\begin{proof}[Proof of Lemma~\ref{lem:split-local}\textup{(a)}, \textup{(b)}]
(a) By Lemma~\ref{lem:periods}(iii), which applies as $p\equiv3\pmod4$, the model $y'^2+y'=x'^3-\frac{p+1}4$ of $\Ep$ is a global minimal model with discriminant $-27p^2$; so $\Ep$ has good reduction at every prime $\ell\notin\{3,p\}$. Modulo~$2$, $y'^2+y'=0$ for both $y'\in\F_2$, and $x'^3-\frac{p+1}4\equiv x'-\frac{p+1}4$ has exactly one root in $\F_2$; so $\#\Ep(\F_2)=2+1=3$ and $\aE{2}=2+1-3=0$.

(b) At $p$, the model $y^2=x^3-16p$ is minimal ($v_p(\Delta)=2$), with reduction $y^2=x^3$; its coefficients are divisible by $p$, and $p^2\nmid16p$. Tate's algorithm \cite[Ch.~IV, \S9]{ATAEC} (location not checked against the text) gives type~II and $f_p=v_p(\Delta)=2$. At $3$: $16p\equiv1\pmod9$, as $p\equiv4\pmod9$, and $(\Z_3^\times)^6=1+9\Z_3$ (as $\Z_3^\times=\{\pm1\}\times(1+3\Z_3)$ and $1+3\Z_3\cong\Z_3$ via the logarithm); so $16p=c^6$ with $c\in\Z_3^\times$, and $(x,y)\mapsto(c^2x,c^3y)$ maps $y^2=x^3-1$ isomorphically onto $\Ep$ over $\Q_3$. This model has $\Delta=-2^43^3$ and is minimal; after $x\mapsto x+1$ it reads $y^2=x^3+3x^2+3x$, and in Tate's notation (with Weierstrass coefficients $a_i$, not the $\sigc{n}$) $3\mid a_3,a_4,a_6$, $3\mid b_2=12$, $9\mid a_6$ and $v_3(b_8)=v_3(-a_4^2)=2$. So Tate's algorithm gives type~III and $f_3=v_3(\Delta)-1=2$. With (a), $\NE=3^2p^2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:split-hecke}]
We prove (a), (c) and (b) in this order. Let $c$ denote complex conjugation; it acts on ideals and, componentwise, on ideles.

(a) By Lemma~\ref{lem:split-local}(a), (b), $\Ep$ has good reduction exactly at the primes $\ell\nmid3p$, so $\Hchar$ is unramified at all prime ideals not dividing $3p$ (see \cite{ST68}; the precise location has not been checked). By Deuring's theorem \cite[II.10.5(b)]{ATAEC} (location confirmed only by secondary sources), $L(\Ep,s)=L(\Hchar,s)$, and for $\mathfrak q=(\pi)$ as in (a), $\Hchar(\mathfrak q)$ is a root of $X^2-\aE{q}X+q$ that lies in $\Kf$ (that $\Hchar(\mathfrak q)\in\Kf$ is part of Deuring's theorem as we use it; it does not follow from the quadratic equation alone). Triviality of $\Hchar$ on $\Kf^\times$, applied to the principal idele $\pi$, gives $1=\prod_v\Hchar_v(\pi)$, where $\Hchar_\infty(\pi)=\pi^{-1}$, $\Hchar_v(\pi)=1$ for finite $v\nmid\fcond\mathfrak q$, and $\Hchar_v(\pi)$ is a root of unity for $v\mid\fcond$. Hence
\[
\Hchar(\mathfrak q)=\Hchar_{\mathfrak q}(\pi)=\pi\prod_{v\mid\fcond}\Hchar_v(\pi)^{-1}\in\pi\mu_\infty\cap\Kf=\pi\mu_6\subset\mathfrak q .
\]
Only one root of $X^2-\aE{q}X+q$ lies in $\mathfrak q$, as $\mathfrak q\ne\bar{\mathfrak q}$. Further, $\Hchar(\bar{\mathfrak a})=\overline{\Hchar(\mathfrak a)}$ for $\mathfrak a$ prime to $3p$, as $\Ep$ is defined over $\Q$; it suffices to check this for prime ideals. For $\mathfrak q$ as in (a), $\Hchar(\bar{\mathfrak q})$ is the root of $X^2-\aE{q}X+q$ lying in $\bar{\mathfrak q}$, which is $\overline{\Hchar(\mathfrak q)}$; for inert $\ell$, the comparison of $\ell$-factors in the proof of (b) below, which uses only $L(\Ep,s)=L(\Hchar,s)$, gives the real value $\Hchar(\ell\cO)=-\ell$. Finally, $\Hchar\circ c$ and $\overline{\Hchar}$ both have the component $\bar z^{-1}$ at $\infty$, and they agree at all prime ideals prime to $3p$; so their quotient is a character of the idele class group that is trivial at $\infty$ and at all places outside $\{\sqmt,\lambda,\bar\lambda\}$, hence trivial by weak approximation. Thus $\Hchar\circ c=\overline{\Hchar}$ as idele class characters.

(c) By the main theorem of complex multiplication, the rational $\ell$-adic Tate module of $\Ep$ is induced from the $\ell$-adic character of $\Gal(\Qbar/\Kf)$ attached to $\Hchar$; $\NE$ is its Artin conductor; and at places $v\nmid\ell$ the conductor of this character is that of $\Hchar_v$. With the conductor formula for induced representations \cite[Ch.~VI, \S2]{Ser}, this gives $\NE=|d_{\Kf}|\,N(\fcond)=3N(\fcond)$. (These standard facts are used without a reference checked against the text.) As $\NE=9p^2$ (Lemma~\ref{lem:split-local}(b)), $N(\fcond)=3p^2$. The character $\Hchar\circ c$ has conductor $\bar\fcond$, and $\overline{\Hchar}$ has the same conductor as $\Hchar$; so $\bar\fcond=\fcond$ by (a). By (a), only $\sqmt$, $\lambda$ and $\bar\lambda$ can divide $\fcond$; hence $\fcond=(\sqmt)^a(\lambda\bar\lambda)^b$ with $3^ap^{2b}=3p^2$, i.e., $a=b=1$.

(b) We have $\chi_\infty(z)=z^{-1}(z\bar z)^{1/2}=|z|/z$, and $L(s,\chi)=\sum_{(\mathfrak a,\fcond)=1}\Hchar(\mathfrak a)N\mathfrak a^{-s-1/2}=L(\Hchar,s+\frac12)$, which is $L(\Ep,s+\frac12)$ by (a); at $3$ and $p$ both Euler factors are $1$, as $\Ep$ has additive reduction there (Lemma~\ref{lem:split-local}(b)) and $\chi$ is ramified at the primes above $3$ and $p$ by (c). Comparing the $\ell$-factors in (a) for primes $\ell\nmid3p$ gives $\Hchar(\mathfrak l)\Hchar(\bar{\mathfrak l})=\ell$ if $\ell\cO=\mathfrak l\bar{\mathfrak l}$ splits, and $\aE{\ell}=0$, $\Hchar(\ell\cO)=-\ell$ if $\ell$ is inert. For $\ell=2$ (inert, $\aE{2}=0$ by Lemma~\ref{lem:split-local}(a)) this gives $\Hchar(2\cO)=-2$, so $\chi_2$ is unramified with $\chi_2(2)=-2\cdot4^{-1/2}=-1$. Now let $\xi$ be the product of the restriction of $\chi$ to $\A_\Q^\times$ with $\varepsilon_{\Kf/\Q}$. Then $\xi_\infty(x)=x^{-1}|x|\operatorname{sgn}(x)=1$, and for every prime $\ell\nmid3p$, $\xi_\ell$ is unramified with $\xi_\ell(\ell)=1$: for split $\ell$, $\chi(\mathfrak l)\chi(\bar{\mathfrak l})=\Hchar(\mathfrak l)\Hchar(\bar{\mathfrak l})/\ell=1$, and for inert $\ell$, $\chi(\ell\cO)=\Hchar(\ell\cO)/\ell=-1$, which is the value of $\varepsilon_{\Kf/\Q}$ at $\ell$. So $\xi$ comes from a Dirichlet character modulo a product of powers of $3$ and $p$ that takes the value $1$ at all primes $\ell\nmid3p$; hence $\xi$ is trivial, i.e., the restriction of $\chi$ to $\A_\Q^\times$ is $\varepsilon_{\Kf/\Q}$.
\end{proof}

\subsection{The elliptic Gauss sum}\label{sD:ss:gauss}

We prove Lemmas~\ref{lem:mazur-tate}--\ref{lem:compare}, and then a valuation estimate for the values of $\siSig$ at the nonzero points of $\Ecm[\bar\lambda]$ and $\Ecm[\lambda]$ (Lemma~\ref{sD:lem:claim}).

\begin{proof}[Proof of Lemma~\ref{lem:mazur-tate}]
$\Ecm$ has good ordinary reduction at $p$, as $y_W^2=x^3-\frac18$ is $p$-integral with unit discriminant, $j=0$ and $p\equiv1\pmod3$. By \cite[Thm.~1.3]{MST06} (the form of the result of \cite{MT91} given there) there are a unique odd series $\sigma_p\in t+t^2\Zp[[t]]$ and a unique $c\in\Zp$ with $x(t)+c=-\frac{d}{\omega_{\mathrm{inv}}}\bigl(\frac1{\sigma_p}\frac{d\sigma_p}{\omega_{\mathrm{inv}}}\bigr)$. Take $\xi\in\Zp$ with $\xi^2+\xi+1=0$; then $\alpha_\xi\colon(x,y_W)\mapsto(\xi x,y_W)$ is an automorphism over $\Zp$ with $\alpha_\xi^*\omega_{\mathrm{inv}}=\xi\omega_{\mathrm{inv}}$, $t\circ\alpha_\xi=\xi t$ and $d(h\circ\alpha_\xi)/\omega_{\mathrm{inv}}=\xi\,(dh/\omega_{\mathrm{inv}})\circ\alpha_\xi$ for functions $h$. So the odd series $\xi^{-1}\sigma_p(\xi t)\in t+t^2\Zp[[t]]$ satisfies the same equation with $\xi^2(x+c)\circ\alpha_\xi=x+\xi^2c$ in place of $x+c$, and uniqueness gives $\xi^2c=c$, hence $c=0$ as $\xi^2\ne1$. As $x=\wp(z)$ for this model (its Weierstrass coefficients $a_1$, $a_2$ vanish), the equation reads $-\frac{d^2}{dz^2}\log\sigma_p(t(z))=\wp(z)=-\frac{d^2}{dz^2}\log\sigma(z)$; so $\sigma_p(t(z))=\sigma(z)e^{\gamma z+\delta}$, and oddness and normalization give $\gamma=0$ and $e^{\delta}=1$. Thus $\siF(t)=\sigma(z(t))=\sigma_p(t)\in t+t^2\Zp[[t]]$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:canonical-coordinate}]
The first assertion is Lubin--Tate theory \cite{LT65}, \cite[Ch.~I, \S1]{dS87}, \cite[Ch.~IV]{AEC} (locations not checked against the text). (a) The average is a coordinate since $p-1$ is a unit, and $s([\xi']t)=\xi's(t)$ for $\xi'\in\mu_{p-1}$ by reindexing. (b) $\bar\lambda$ acts purely inseparably on the reduction, so $\Ecm[\bar\lambda]$ reduces to $O$: the linear terms of $[\iotap(\bar\lambda)]$ and $[\iotap(\lambda)]$ have valuations $1$ and $0$, $[\lambda]$ is an automorphism of $\hat E$, and $\ker[\bar\lambda]=\ker[p]$ has exactly $p$ elements in $\hat E(\mathfrak m_{\Cp})$. Hence $\iotap(\Ecm[\bar\lambda])$ is the set of points of $\iotap(\Ecm[p])$ that reduce to $O$. In the coordinate $s$, $[\iotap(\bar\lambda)](s)=\sum_{i\in1+(p-1)\Z}e_is^i$ with $v_p(e_1)=1$ and $e_p\in\Zp^\times$, and the Newton polygon gives $p-1$ nonzero roots of valuation $\frac1{p-1}$. On $\hat E[\bar\lambda]\cong\Z/p\Z$, $[b]$ acts through $b\bmod p$, and there $[b]=[\siT(b)]$, because $[1+px]$ acts trivially ($[p]=[\lambda][\bar\lambda]$). (c) $[\alpha_1]=[1]+[\beta_1][\bar\lambda]$ with $\beta_1\in\cO$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:resolvent-integrality}]
By Lemma~\ref{lem:canonical-coordinate}(a), the inverse series $t(s)$ of $s(t)$ lies in $s+s^2\Zp[[s]]$; with Lemma~\ref{lem:mazur-tate} this gives $\siFt(s)=\siF(t(s))\in s+s^2\Zp[[s]]$. (a) $\siLog(\xi s)=\xi\siLog(s)$ for $\xi\in\mu_{p-1}$, so only exponents $\equiv1\pmod{p-1}$ occur in $\siLog$. The term $\sigc{m}\siLog(s)^m$ of $\siFt(s)=\sum_m\sigc{m}\siLog(s)^m$ contributes to $s^j$ only if $m\le j$ and $m\equiv j\pmod{p-1}$, which for $j\le p-2$ forces $m=j$; so $\tilde a_j=\sigc{j}$, and these lie in $\Zp$. (b) $\siFt(\xi s)=\sigma(\xi\siLog(s))=\xi\siFt(s)$ for $\xi\in\mu_6\subset\mu_{p-1}$. (c) By the orthogonality of the characters $\siT^{j-\nu}$, $G_p(\nu)=(p-1)\sum_{i\ge0}\tilde a_{\nu+i(p-1)}s_P^{\nu+i(p-1)}$, where $\tilde a_\nu=\sigc{\nu}$ by (a), all $\tilde a_j$ lie in $\Zp$, and $v_p(s_P^{i(p-1)})=i$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:compare}]
We use the identities, valid for $z\in\C$ and in $\Kf((z))$: (F1) $\sigma(mz)=\psi_m(z)\sigma(z)^{m^2}$ for $m\in\Z$, with the division polynomial $\psi_m\in\Q[\wp,\wp']$ \cite[Chs.~IV--V]{Cha} (location not checked against the text); (F2) $\sigma(\alpha_1z)=\psi_{\alpha_1}(z)\sigma(z)^{N\alpha_1}$ for $\alpha_1\in\cO$, with $\psi_{\alpha_1}\in\Kf[\wp,\wp']$. For (F2), $\sigma(\alpha_1z)/\sigma(z)^{N\alpha_1}$ is periodic, because $\kappa(\alpha_1w)=\bar\alpha_1\kappa(w)$ by \eqref{s09:eq:kappa} and $\varepsilon_{\Lat}(\alpha_1w)=\varepsilon_{\Lat}(w)^{N\alpha_1}$ (since $2$ is inert, $\alpha_1w\in2\Lat$ if and only if $2\mid\alpha_1$ or $w\in2\Lat$, and $N\alpha_1$ is odd if and only if $2\nmid\alpha_1$), and its Laurent series at $0$ has coefficients in $\Kf$. Hence $\siSig(mz)=\psi_m(z)\siSig(z)^{m^2}$ and $\siSig(\alpha_1z)=\psi_{\alpha_1}(z)\siSig(z)^{N\alpha_1}$ (the Gaussian factors match, as $|\alpha_1z|^2=N\alpha_1|z|^2$), and, by the quasi-periodicity of $\sigma$ and \eqref{s09:eq:kappa},
\begin{equation}\label{sD:eq:quasi}
\siSig(z+w)=\varepsilon_{\Lat}(w)\,\exp\bigl(\pi i\operatorname{Im}(z\bar w)/\operatorname{vol}(\Lat)\bigr)\,\siSig(z)\qquad(w\in\Lat).
\end{equation}
Let $X:=\siSig(z_1)\ne0$. (R1) $pz_1=2\OmL\lambda^2\in2\Lat$ and $z_1\overline{pz_1}\in\R$, so by \eqref{sD:eq:quasi} $\siSig((p+1)z_1)=X$ and $\siSig((p-1)z_1)=\siSig(-z_1)=-X$; by (F1), $X^{p(p+2)}\psi_{p+1}(P)=1$ and $X^{p(p-2)}\psi_{p-1}(P)=-1$. (R2) Choose $\alpha_1=a'+b'\rho\in\cO$ with $\alpha_1\equiv1\pmod{\bar\lambda}$ and $\alpha_1\equiv2\pmod\lambda$; then $N\alpha_1\equiv2\pmod p$ and $w:=(\alpha_1-1)z_1=2\OmL\lambda(\alpha_1-1)/\bar\lambda\in2\Lat$. As $|z_1|^2=4\OmL^2$, $\operatorname{Im}(z_1\bar w)/\operatorname{vol}(\Lat)=|z_1|^2\operatorname{Im}(\bar\alpha_1)/\operatorname{vol}(\Lat)=-4b'$, so the phase in \eqref{sD:eq:quasi} is $1$, $\siSig(\alpha_1z_1)=X$, and (F2) gives $X^{N\alpha_1-1}\psi_{\alpha_1}(P)=1$, where $\psi_{\alpha_1}(P)\ne0$ as $\alpha_1P=P\ne O$. From (R1), $X^{4p}=-\psi_{p-1}(P)/\psi_{p+1}(P)$ and $X^{p(p+2)}=\psi_{p+1}(P)^{-1}$, so $X^p$ is determined, since $\gcd(4,p+2)=1$; as $\gcd(p,N\alpha_1-1)=1$, writing $c'p+d'(N\alpha_1-1)=1$ we get $X=(X^p)^{c'}\psi_{\alpha_1}(P)^{-d'}$. Thus $X$ is the unique solution of (R1), (R2), it is algebraic, and so is $\siSig(bz_1)=\psi_b(P)X^{b^2}$.

In the $p$-adic setting, substitute $z=\siLog(s)$ in (F1), (F2). Since $\siLog([a]s)=a\siLog(s)$, $\wp(\siLog(s))=x(s)$ and $\wp'(\siLog(s))=y(s)$, we get $\siFt([m]s)=\psi_m(s)\siFt(s)^{m^2}$ and $\siFt([\alpha_1]s)=\psi_{\alpha_1}(s)\siFt(s)^{N\alpha_1}$ in $\Qp((s))$. All series converge at $s_P$, as $v_p(s_P)>0$: $\siFt$ and the series $[a](s)$ have coefficients in $\Zp$ (Lemmas~\ref{lem:resolvent-integrality} and~\ref{lem:canonical-coordinate}), and $x\in t^{-2}\Zp[[t]]$, $y_W\in t^{-3}\Zp[[t]]$ for the model $y_W^2=x^3-\frac18$ with $t=-x/y_W$, whose coefficients lie in $\Z[\frac12]\subset\Zp$ \cite[Prop.~IV.1.1(a)]{AEC}; so $x(s)\in s^{-2}\Zp[[s]]$ and $y(s)=2y_W(s)\in s^{-3}\Zp[[s]]$. As $[p\pm1]s_P=\pm s_P$, $[\alpha_1]s_P=s_P$ (Lemma~\ref{lem:canonical-coordinate}(c)) and $\siFt(-s)=-\siFt(s)$, the number $X_p:=\siFt(s_P)\ne0$ satisfies the same three equations with $\iotap(\psi_{p\pm1}(P))$ and $\iotap(\psi_{\alpha_1}(P))$; hence $X_p=\iotap(X)$. Finally $\siFt(\siT(b)s_P)=\siFt([b]s_P)=\psi_b(\iotap P)X_p^{b^2}=\iotap(\siSig(bz_1))$, and $\iotap\circ\bar\chi_j=\siT^{-n_j}$ gives $\iotap(G_0^{(j)})=G_p(n_j)$.
\end{proof}

The following estimate is used in the proof of Proposition~\ref{prop:split-gauss}(4)(a), (d); here $\Delta(\Lat)=-\frac{27}4$ (Lemma~\ref{lem:split-lattice}).

\begin{lemma}\label{sD:lem:claim}
Let $\ell\ne p$ be a prime and $\mathfrak L$ a place of $\Qbar$ above $\ell$, with valuation $v_{\mathfrak L}$ normalized by $v_{\mathfrak L}(\ell)=1$. Let $R\in\Ecm[p]\smallsetminus\{O\}$ have a representative $z_R\in\{bz_1,b\bar z_1\}$ with $b\in\Z$, $p\nmid b$. Then $\siSig(z_R)$ is a nonzero algebraic number, and
\[
v_{\mathfrak L}(\siSig(z_R))=-\tfrac1{12}v_\ell(\Delta(\Lat))=\begin{cases}\frac16,&\ell=2,\\-\frac14,&\ell=3,\\0,&\ell\ge5.\end{cases}
\]
\end{lemma}

\begin{proof}
As $pz_R\in2\Lat$ and $z_R\overline{pz_R}\in\R$, \eqref{sD:eq:quasi} gives $\siSig((p+1)z_R)=\siSig(z_R)$, and (F1) gives $\siSig(z_R)^{p(p+2)}\psi_{p+1}(R)=1$, as in (R1) in the proof of Lemma~\ref{lem:compare}. The number $\psi_{p+1}(R)$ is algebraic, since the coordinates of the torsion point $R$ are; so $\siSig(z_R)$ is algebraic and nonzero. As $j(\Ecm)=0$, $\Ecm$ has potentially good reduction everywhere \cite[Prop.~VII.5.5]{AEC} (location not checked against the text). Let $F'$ be a finite extension of the completion of $\Q(R,\siSig(z_R))$ at $\mathfrak L$ over which $\Ecm$ has a model with good reduction, let $v$ be the valuation of $F'$ extending $v_{\mathfrak L}$, and let $c'dz$, $c'\in F'^\times$, be the invariant differential of that model. We argue algebraically, relative to pairs (curve, invariant differential). The discriminant relative to $(\Ecm,c'dz)$ is $c'^{-12}\Delta(\Lat)$ (a Weierstrass discriminant depends only on the invariant differential, and for $y^2=4x^3-g_2x-g_3$ with $dz$ it is $g_2^3-27g_3^2$), and it is a unit; so $v(c')=\frac1{12}v_\ell(\Delta(\Lat))$. The $m$-th division polynomial relative to a Weierstrass curve with invariant differential $\omega$ (cf.\ \cite[(1.2)]{MST06}) satisfies $\psi_m^{(u\omega)}=u^{1-m^2}\psi_m^{(\omega)}$, being isobaric of weight $m^2-1$ and invariant under the changes of coordinates with parameters $r,s,t$. The $\psi_m$ of (F1) agrees up to sign with this division polynomial relative to $(\Ecm,dz)$: both have divisor $[m]^*(O)-m^2(O)$, and their expansions at $0$ begin with $mz^{1-m^2}$ and $\pm mz^{1-m^2}$, respectively (the sign is $(-1)^{m+1}$ for the normalization of \cite[Exercise~3.7]{AEC}; location not checked against the text). Signs do not affect the valuations below. For the good model, $\psi_{p+1}(R)$ is a unit: $R$ reduces to a point $\tilde R$ of order $p\ne\ell$, so $(p+1)\tilde R=\tilde R\ne O$, and in every characteristic $\psi_m(Q)=0$ if and only if $mQ=O$ for $Q\ne O$, since $\operatorname{div}\psi_m=[m]^*(O)-m^2(O)$ (as $x\circ[m]=\phi_m/\psi_m^2$ has degree $m^2=\deg\phi_m$ in $x$, $\phi_m$ and $\psi_m^2$ are coprime); this covers $\ell=2$, where $m=p+1$ is even. So $v(\psi_{p+1}(R))=p(p+2)\,v(c')$ and $v(\siSig(z_R))=-v(c')$. Finally $v_2(-\frac{27}4)=-2$ and $v_3(-\frac{27}4)=3$.
\end{proof}

\subsection{Modularity and the size bound}\label{sD:ss:modularity}

The proof of Lemma~\ref{lem:split-modularity} follows that of Lemma~\ref{lem:modularity} and uses the results (Sh), (NF), (Ca), (Cr) quoted before Lemma~\ref{lem:modularity}; we write out the steps that differ. Following \cite[\S4, p.~202]{Shi71}, for a nonzero integral ideal $\mathfrak m$ of $\cO$ let $I_{\mathfrak m}$ be the group of fractional ideals prime to $\mathfrak m$, and let $\mathcal H_{\mathfrak m}$ (Shimura's $\Lambda^1_{\mathfrak m}$) be the set of homomorphisms $\mu\colon I_{\mathfrak m}\to\C^\times$ with $\mu((\alpha))=\alpha$ for all $\alpha\in\Kf^\times$ with $\alpha\equiv1\ \operatorname{mod}^{\times}\mathfrak m$. Every $\mu\in\mathcal H_{\mathfrak m}$ has a \emph{conductor}: the unique divisor $\mathfrak c$ of $\mathfrak m$ such that $\mu$ is the restriction of an element of $\mathcal H_{\mathfrak c}$ and no proper divisor of $\mathfrak c$ has this property; $\mu$ is \emph{primitive} if $\mathfrak c=\mathfrak m$ (\emph{loc.\ cit.}). For ideals prime to $\fcond$, $\Hchar$ is defined multiplicatively from its values at prime ideals; for $\alpha\in\Kf^\times$ prime to $\fcond$, the triviality of $\Hchar$ on $\Kf^\times$ and $\Hchar_\infty(\alpha)=\alpha^{-1}$ give
\begin{equation}\label{sD:eq:principal}
\Hchar((\alpha))=\alpha\prod_{v\mid\fcond}\Hchar_v(\alpha)^{-1}.
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:split-modularity}]
\emph{(1) $\Hchar$ is primitive with conductor $\fcond$.} If $\alpha\equiv1\ \operatorname{mod}^{\times}\fcond$, then $\Hchar_v(\alpha)=1$ for $v\mid\fcond$, as the exponent of $\fcond$ at each such $v$ is $1$ (Lemma~\ref{lem:split-hecke}(c)); so $\Hchar((\alpha))=\alpha$ by \eqref{sD:eq:principal}, and $\Hchar\in\mathcal H_{\fcond}$. Suppose that $\Hchar$ is the restriction of some $\mu\in\mathcal H_{\mathfrak d}$ with a proper divisor $\mathfrak d$ of $\fcond$, and choose $\mathfrak q\in\{(\sqmt),(\lambda),(\bar\lambda)\}$ with $\mathfrak d\mid\fcond\mathfrak q^{-1}$. For $\alpha\in\cO$ prime to $\fcond$ with $\alpha\equiv1\pmod{\fcond\mathfrak q^{-1}}$, \eqref{sD:eq:principal} gives $\alpha=\mu((\alpha))=\Hchar((\alpha))=\alpha\,\Hchar_{\mathfrak q}(\alpha)^{-1}$, so $\Hchar_{\mathfrak q}(\alpha)=1$. By the Chinese remainder theorem these $\alpha$ meet every class of $(\cO/\mathfrak q)^\times$; so $\Hchar_{\mathfrak q}$ would be trivial on the local units at $\mathfrak q$, contrary to Lemma~\ref{lem:split-hecke}(c).

\emph{(2) Shimura's character.} As in Step~1 of the proof of Lemma~\ref{lem:modularity}, $\End(\Ep)\otimes\Q\cong\Kf$. Let $\lambda_{\mathrm{Sh}}$, primitive with conductor $\mathfrak c$, be the Hecke character given by (Sh) for $E'=\Ep$ (we write $\lambda_{\mathrm{Sh}}$, as $\lambda$ denotes a prime element above $p$). The Euler products $L(\lambda_{\mathrm{Sh}},s)$, $L(\Ep,s)$ and $L(\Hchar,s)$ coincide (Lemma~\ref{lem:split-hecke}(a)) and converge absolutely for $\operatorname{Re}s>\frac32$, so their factors at each prime $\ell$ coincide. For $\ell\nmid3p$ the curve $\Ep$ has good reduction (Lemma~\ref{lem:split-local}(a)), so its $\ell$-factor has degree $2$ in $\ell^{-s}$, while the $\ell$-factor of $L(\lambda_{\mathrm{Sh}},s)$ has degree $\sum\log_\ell N\mathfrak q$, summed over the prime ideals $\mathfrak q\mid\ell$ not dividing $\mathfrak c$; hence no prime ideal above $\ell$ divides $\mathfrak c$. So $\mathfrak c$, like $\fcond$, is divisible only by prime ideals above $3$ and $p$. For inert $\ell\nmid3p$ we get $\lambda_{\mathrm{Sh}}((\ell))=\Hchar((\ell))$, and for split $\ell=\pi\bar\pi\nmid3p$ we get $\{\lambda_{\mathrm{Sh}}((\pi)),\lambda_{\mathrm{Sh}}((\bar\pi))\}=\{\Hchar((\pi)),\Hchar((\bar\pi))\}$; as in Step~1 of the proof of Lemma~\ref{lem:modularity}, $\lambda_{\mathrm{Sh}}((\pi))/\pi$ and $\Hchar((\pi))/\pi$ are roots of unity, and $\lambda_{\mathrm{Sh}}((\pi))=\Hchar((\bar\pi))\ne\Hchar((\pi))$ would give $(\pi)=(\bar\pi)$. Hence $\lambda_{\mathrm{Sh}}(\mathfrak a)=\Hchar(\mathfrak a)$ for every ideal $\mathfrak a$ prime to $3p$.

We show $\lambda_{\mathrm{Sh}}=\Hchar$ without a density theorem. Put $\mathfrak m:=\mathfrak c\fcond$; then $I_{\mathfrak m}=I_{\fcond}$ is the group of fractional ideals prime to $3p$. For $\mathfrak n\mid\mathfrak m$, restriction $\mathcal H_{\mathfrak n}\to\mathcal H_{\mathfrak m}$ is injective: every $\mathfrak a\in I_{\mathfrak n}$ is $(\alpha_1/\alpha_2)$ with $\alpha_1,\alpha_2\in\cO$ prime to $\mathfrak n$; by the Chinese remainder theorem there are $\gamma_i\in\cO$ with $\gamma_i\equiv\alpha_i\pmod{\mathfrak n}$ and $\gamma_i\equiv1$ modulo every prime ideal that divides $\mathfrak m$ but not $\mathfrak n$; then $\gamma:=\gamma_1/\gamma_2$ satisfies $(\gamma)\in I_{\mathfrak m}$ and $\alpha_1/(\alpha_2\gamma)\equiv1\ \operatorname{mod}^{\times}\mathfrak n$, so $\mu(\mathfrak a)=\mu((\gamma))\,\alpha_1/(\alpha_2\gamma)$ for every $\mu\in\mathcal H_{\mathfrak n}$. By the preceding paragraph, $\lambda_{\mathrm{Sh}}$ and $\Hchar$ have the same restriction $\chi_0\in\mathcal H_{\mathfrak m}$. The conductor of $\chi_0$ is $\mathfrak c$: if $\chi_0$ were the restriction to $I_{\mathfrak m}$ of some $\mu\in\mathcal H_{\mathfrak d}$ with a proper divisor $\mathfrak d$ of $\mathfrak c$, then the restriction of $\mu$ to $I_{\mathfrak c}$ would be $\lambda_{\mathrm{Sh}}$ by injectivity, contrary to the primitivity of $\lambda_{\mathrm{Sh}}$. In the same way, by (1), the conductor of $\chi_0$ is $\fcond$. As the conductor is unique, $\mathfrak c=\fcond$, and $\lambda_{\mathrm{Sh}}=\Hchar$ by injectivity. Thus $M=|d_{\Kf}|\,N\fcond=3\cdot3p^2=\NE$, the series of (Sh) is $\theta_{\Hchar}$, and (Sh) gives an elliptic curve $E^{\mathrm{Sh}}\subset J_0(\NE)$ over $\Q$ that is isogenous over $\Q$ to $\Ep$.

\emph{(3) A newform; the coefficients.} Steps~2 and~3 of the proof of Lemma~\ref{lem:modularity} apply verbatim, with Lemma~\ref{lem:split-hecke}(a) in place of Lemma~\ref{lem:hecke-char}(iv): there is a newform $g$ of some level $N_g\mid\NE$ with rational coefficients such that $\Ep$, $E^{\mathrm{Sh}}$ and the elliptic curve $A_g=E_g$ of (NF) are isogenous over $\Q$, and $g=\theta_{\Hchar}$; in particular the coefficients of $\theta_{\Hchar}$ are the integers $\aE{n}$, and $L(\theta_{\Hchar},s)=L(\Ep,s)=L(\Hchar,s)$. Here we use that $J_0(\NE)$ carries the same structure over $\Q$ in \cite{Shi71} as in \cite{DDT} and \cite{Rib80}; this is routine, but it is not stated literally there.

\emph{(4) The level.} The coefficients $\aE{3}$, $\aE{9}$, $\aE{p}$ and $\aE{p^2}$ of $\theta_{\Hchar}$ vanish: the ideals of norm $3$ and $9$ are $(\sqmt)$ and $(3)=(\sqmt)^2$, those of norm $p$ are $(\lambda)$ and $(\bar\lambda)$, and those of norm $p^2$ are $(\lambda)^2$, $(p)$ and $(\bar\lambda)^2$; none of them is prime to $\fcond$. (Unlike the inert case, there are ideals of norm $p$; here $\aE{p}=0$ because $\Hchar$ is ramified at $\lambda$ and at $\bar\lambda$.) The rest of Step~4 of the proof of Lemma~\ref{lem:modularity} applies verbatim and gives $N_g=\NE$.

\emph{(5) Fricke eigenvalue and functional equation.} By (Cr)(i) with $N=\NE$, $\theta_{\Hchar}|W_{\NE}=\varepsilon_N\theta_{\Hchar}$ with $\varepsilon_N\in\{\pm1\}$; put $W:=-\varepsilon_N$. By (Cr)(iii), $L(\theta_{\Hchar},s)$ is entire; it agrees with $L(\Ep,s)=L(\Hchar,s)$ for $\operatorname{Re}s>\frac32$, so it gives the analytic continuation of $L(\Ep,s)$, and any other continuation agrees with it by the identity theorem. Again by (Cr)(iii), $L^*(\Ep,s)=\NE^{s/2}(2\pi)^{-s}\Gamma(s)L(\Ep,s)$ satisfies $L^*(\Ep,2-s)=W\,L^*(\Ep,s)$; so $W$ is the sign of the functional equation of $L(\Ep,s)$. Finally, \cite[pp.~37--38, remark after Prop.~2.11.1, with $A=1$]{Cre97} and $\sqrt{\NE}=3p$ give
\[
L(\Ep,1)=(1+W)\sum_{n\ge1}\frac{\aE{n}}n\,e^{-2\pi n/(3p)} ;
\]
in particular $W=+1$ if $L(\Ep,1)\ne0$. Whether $W$ equals the root number $W(\Ep)=\prod_vW_v(\Ep)=+1$ of Lemma~\ref{lem:root-number} is not used, here or in the proof of Lemma~\ref{lem:split-bound}.
\end{proof}

\begin{remark}\label{sD:rem:nebentypus}
The triviality of the character in (Sh) can also be seen directly. For $a\in\Z$ prime to $3p$, \eqref{sD:eq:principal} gives $\Hchar((a))=a\,[\Hchar_{\sqmt}(a)\Hchar_\lambda(a)\Hchar_{\bar\lambda}(a)]^{-1}$. By Lemma~\ref{lem:split-hecke}(a), $\Hchar\circ c=\overline{\Hchar}$, so $\Hchar_{\bar\lambda}(a)=\overline{\Hchar_\lambda(a)}$, and $|\Hchar_\lambda(a)|=1$; hence $\Hchar_\lambda(a)\Hchar_{\bar\lambda}(a)=1$, although, unlike the inert case, $\Hchar_\lambda$ is not trivial on $\Zp^\times$ (Lemma~\ref{lem:split-hecke}(c)). In the same way the global unit $-1$ gives $1=\Hchar_\infty(-1)\Hchar_{\sqmt}(-1)=-\Hchar_{\sqmt}(-1)$, and $\Hchar_{\sqmt}$ factors on units through $(\cO/\sqmt)^\times=\{\pm1\}$; so $\Hchar_{\sqmt}(a)=\legendre{a}{3}$. Thus $\Hchar((a))=\legendre{a}{3}a$, and Shimura's character $a\mapsto\legendre{-3}{a}\Hchar((a))/a$ \cite[Lemma~3]{Shi71} is trivial.
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:split-bound}]
By Lemma~\ref{lem:split-modularity}(c), with the sign $W=-\varepsilon_N\in\{\pm1\}$ given there by the eigenvalue $\varepsilon_N$ of $\theta_{\Hchar}$ under the Fricke involution $W_{\NE}$, and with $\sqrt{\NE}=3p$,
\[
L(\Ep,1)=(1+W)\sum_{n\ge1}\frac{\aE{n}}n\,e^{-2\pi n/(3p)},
\]
and we only use $|1+W|\le2$. Hasse's bound $|\aE{q}|\le2\sqrt q$ at primes $q$ of good reduction (a standard fact, used without a reference checked against the text) and multiplicativity give $|\aE{n}|\le d(n)\sqrt n$, where $d(n)$ is the number of divisors of $n$ (as $|\aE{q^i}|\le(i+1)q^{i/2}$ at good primes $q$, and $\aE{q^i}=0$ for $q\in\{3,p\}$). Hence $|L(\Ep,1)|\le2B(x)$ for $x:=\frac{2\pi}{3p}$, where
\[
B(x):=\sum_{n\ge1}\frac{d(n)}{\sqrt n}\,e^{-nx}=\sum_{m_1,m_2\ge1}\frac{e^{-m_1m_2x}}{\sqrt{m_1m_2}} .
\]
For fixed $m_1$, comparison with $\int_0^\infty t^{-1/2}e^{-m_1xt}\,dt$ and with a geometric series gives
\[
\sum_{m_2\ge1}m_2^{-1/2}e^{-m_1m_2x}\le\min\Bigl(\sqrt{\frac{\pi}{m_1x}},\,\frac1{m_1x}\Bigr).
\]
Splitting the sum over $m_1$ at $M:=1/(\pi x)=3p/(2\pi^2)\ge1$, we get
\[
B(x)\le\sqrt{\frac\pi x}\sum_{m\le M}\frac1m+\frac1x\sum_{m>M}m^{-3/2}\le\sqrt{\frac\pi x}\,(1+\log M)+\frac{3M^{-1/2}}x=\sqrt{\frac\pi x}\,(4+\log M),
\]
since $\sum_{m\ge m_0}m^{-3/2}\le m_0^{-3/2}+2m_0^{-1/2}\le3M^{-1/2}$ for $m_0=\lfloor M\rfloor+1$, $1/x=\pi M$ and $\sqrt{\pi/x}=\pi\sqrt M$. With $\sqrt{\pi/x}=\sqrt{3p/2}$ and $\frac3{2\pi^2}=0.15198\ldots<0.152$ the first bound follows. Division by $2\OmN=\Gamma(\frac13)^3/(\pi p^{1/6})$ (Lemma~\ref{lem:periods}(iii)) gives the second, as $\sqrt6\,\pi/\Gamma(\frac13)^3=0.400255\ldots<0.4003$ and $p^{1/2+1/6}=p^{2/3}$. Finally, $h(t):=t^{1/3}-0.4003\,(4+\log(0.152\,t))$ has $h(31)=0.9196\ldots>0$ and $h'(t)=\frac13t^{-2/3}-0.4003/t>0$ for $t\ge31$ (equivalently $t^{1/3}>1.2009$); so the bound is $<p$ for all $p\ge31$.
\end{proof}


\section{The split case: local computations for Yang's formula}\label{sec:split-local}

This appendix contains the local computations for Section~\ref{sec:split}: the proofs of Proposition~\ref{prop:eigencharacters}, of Lemma~\ref{lem:dyadic} (with a remark on \cite[Lemma~2.7, Thm.~2.15]{Yang97} at the place $2$) and of Lemma~\ref{lem:inertia}, together with the classical inputs of the last proof (Lemma~\ref{lem:split-classical}). The notation is that of Section~\ref{sec:split} (Table~\ref{tab:split-notation}).

\subsection{Eigencharacters at the nonsplit places other than \texorpdfstring{$2$}{2}}\label{sE:ss:eigen}

\emph{Conventions for this subsection and the next.} Let $v$ be a place of $\Q$ that does not split in $\Kf$, so $v=\infty$, $v=2$, $v=3$ or $v=\ell\equiv2\pmod3$, $\ell\ge5$. Put $\psi:=\psi_v$, $\chi:=\chi_v$, let $N$ be the norm of $\Kf_v/\Q_v$, and let $\omega'(g):=\omega_{\alpha,\chi}(g,1)$ ($g\in\siKo_v$) be the Weil representation in the normalization of \cite[Lemma~2.1]{Yang97} (Section~\ref{s09:ss:yang}). Points of $\siW_v=\Kf_v$ have the coordinates $x'e_W+y'f_W\leftrightarrow(x',y')$, $\siKo_v$ acts by right multiplication, and $\siHe$ is the Schr\"odinger model of the Heisenberg group on $S(\Q_v)$, given by the formula before Lemma~\ref{lem:dyadic} with $\psi_v$ in place of $\psi_2$. Following \cite[pp.~29--30]{Yang97}, let $W=\Kf$ carry the skew-Hermitian form $\langle x,y\rangle=\sqmt x\bar y$ and $W_-=\Kf$ the form $-\langle\,,\rangle$, and let $W+W_-$ carry the orthogonal sum of the two forms; the symplectic space $\siW+\siW_-$ is $W+W_-$ with the form $\siPair{\,}{\,}:=\frac\alpha2\Tr\langle\,,\rangle$ \cite[p.~30]{Yang97}. Let $\siW_d:=\{(w,-w)\}$ and $\siW^d:=\{(w,w)\}$, $e_H:=\frac1{2\sqmt}(1,-1)\in\siW_d$ and $f_H:=(1,1)\in\siW^d$, so that $\langle e_H,f_H\rangle=1$. On $S(\siW_d)$ the Heisenberg group of $\siW+\siW_-$ acts by the formula before Lemma~\ref{lem:dyadic} for the polarization $\siW_d\oplus\siW^d$, i.e., $\siHe(x+y,t)\Upsilon(z)=\psi\bigl(t+\siPair{z}{y}+\frac12\siPair{x}{y}\bigr)\Upsilon(z+x)$ for $x,z\in\siW_d$ and $y\in\siW^d$. Matrices in $H=G(W+W_-)=U(1,1)$ refer to $(e_H,f_H)$, rows being images: $m(a)\colon e_H\mapsto ae_H$, $f_H\mapsto\bar a^{-1}f_H$; $n(b)\colon e_H\mapsto e_H+bf_H$, $f_H\mapsto f_H$; $w_0\colon e_H\mapsto f_H$, $f_H\mapsto-e_H$; and $i(g_1,g_2)$ is the embedding of \cite[(0.10), (0.11)]{Yang97}. Sections of $I(s,\chi)$ satisfy $\Phi(n(b)m(a)h)=\chi(a)|a\bar a|^{s+1/2}\Phi(h)$ \cite[(0.15)]{Yang97}. Let $\omega_H$ be the Weil representation of $H$ on the model $S(\siW_d)$ and $\delta_\psi\colon S(\Q_v)\otimes S(\Q_v)\to S(\siW_d)$ Yang's intertwining isometry \cite[(2.3)]{Yang97}; we identify $(w,-w)\in\siW_d$ with $w\in\Kf_v$, write $w=x_1\sqmt+y_1$, and use $dw=dx_1\,dy_1$ (self-dual measures).

\begin{lemma}\label{sE:lem:eigenfunction}
Let $v\ne2$ be a nonsplit place and $\varphi_v$ the function of Table~\ref{s09:tab:local}, that is, $\varphi_\infty(r)=3^{1/8}e^{-\pi\sqrt3\,r^2/2}$ and $\varphi_v=\siChar(\Z_v)$ for finite $v$. Let $g\in\siKo_v$ and let $A$ be a continuous operator on $S(\Q_v)$ with $A^{-1}\siHe(w,t)A=\siHe(wg^{\pm1},t)$ for all $(w,t)$, with a fixed sign; for instance $A=\omega'(g)$, in any normalization. Then $A\varphi_v\in\C\varphi_v$.
\end{lemma}

\begin{proof}
\emph{Case $v$ finite.} As $v$ is odd, $M:=\Z_ve_W\oplus\Z_vf_W=\Z_v[\sqmt]=\cO_{\Kf_v}$. For $(x',y')\in M$ and $r\in\Z_v$ we have $\psi(ry'+\frac12x'y')=1$, so $\siHe(m,0)\varphi_v=\varphi_v$ for $m\in M$. Conversely, $\siHe((x',0),0)f=f$ for all $x'\in\Z_v$ forces $f$ to be $\Z_v$-periodic, and $\siHe((0,y'),0)f=f$ for all $y'\in\Z_v$ forces $f$ to be supported in $\Z_v$; so the $\siHe(M)$-invariant vectors form $\C\varphi_v$. As $\siKo_v\subset\cO_{\Kf_v}^\times$ preserves $M$, $\siHe(m,0)A\varphi_v=A\,\siHe(mg^{\pm1},0)\varphi_v=A\varphi_v$ for $m\in M$.
\emph{Case $v=\infty$.} For $w=(x',y')$ let $d\siHe(w)f:=\frac{d}{ds}\siHe(sw,0)f|_{s=0}=x'f'+2\pi iy'rf$, extended $\C$-linearly to $\siW_\infty\otimes_\R\C$, and let $w_+:=e_W-\frac{i\sqrt3}2f_W$. Then $d\siHe(w_+)f=f'+\pi\sqrt3\,rf$, whose kernel in $S(\R)$ is $\C\varphi_\infty$, and $w_+g^{\pm1}=(x\pm i\sqrt3\,y)\,w_+$ for $g=x+y\sqmt$. Differentiating the assumption gives $d\siHe(w_+)A\varphi_\infty=(x\pm i\sqrt3\,y)\,A\,d\siHe(w_+)\varphi_\infty=0$.
\end{proof}

\begin{lemma}\label{sE:lem:doubling}
Let $v$ be a nonsplit place; if $v=2$, assume part~\textup{(ii)} of Hypothesis~\ref{hyp:yang}. For $g=x+y\sqmt\in\siKo_v\smallsetminus\{\pm1\}$ put $a(g):=1/(\sqmt(\bar g-1))$ and $b(g):=-y/(2(1-x))$. Then $g\mapsto b(g)$ is a bijection from $\siKo_v\smallsetminus\{\pm1\}$ onto $\Q_v^\times$, with inverse $b\mapsto(1+2b\sqmt)/(2b\sqmt-1)$, and $a(g)=-(1+2b\sqmt)/(2\sqmt)$, $a(g)\overline{a(g)}=(1+12b^2)/12$ for $b=b(g)$. There is a constant $c_{0,v}\in\C$ such that
\begin{equation}\label{sE:eq:doubling}
\langle\omega'(g)\phi,\phi'\rangle=c_{0,v}\,\chi(a(g))\,\bigl|a(g)\overline{a(g)}\bigr|_v^{1/2}\int_{\Kf_v}\psi\bigl(b(g)N(w)\bigr)\,\Upsilon_{\phi,\phi'}(w)\,dw
\end{equation}
for all $g\in\siKo_v\smallsetminus\{\pm1\}$ and all $\phi,\phi'\in S(\Q_v)$ \textup{(}for $v=\infty$: for $\phi=\phi'=\varphi_\infty$\textup{)}, where
\[
\Upsilon_{\phi,\phi'}:=\delta_\psi(\phi\otimes\bar\phi'),\qquad\Upsilon_{\phi,\phi'}(x_1\sqmt+y_1)=\int_{\Q_v}\psi(-uy_1)\,\phi(u+x_1)\,\overline{\phi'(u-x_1)}\,du .
\]
\end{lemma}

\begin{proof}
(1) The diagram of \cite[Lemma~2.1(ii)]{Yang97} with $g_2=1$ (the twist $\chi^{-1}$ sits on the second factor only) and \cite[(2.4)]{Yang97} give $\langle\omega'(g)\phi,\phi'\rangle=[\omega_H(i(g,1))\Upsilon_{\phi,\phi'}](0)$; this is Yang's argument in the proof of \cite[Lemma~2.3(ii)]{Yang97}.
(2) In $H$,
\[
n(b)m(a)w_0n(b)=\begin{pmatrix}-b\bar a^{-1}&a-b^2\bar a^{-1}\\-\bar a^{-1}&-b\bar a^{-1}\end{pmatrix},\qquad i(g,1)=\frac12\begin{pmatrix}g+1&\frac{g-1}{2\sqmt}\\2\sqmt(g-1)&g+1\end{pmatrix};
\]
comparing entries gives $a=a(g)$ and $b=\frac{g+1}{2\sqmt(g-1)}$, and the upper right entries agree as $\bar g=g^{-1}$: $a+b^2\sqmt(g-1)=\frac{(g+1)^2-4g}{4\sqmt(g-1)}=\frac{g-1}{4\sqmt}$. As $N(g-1)=2(1-x)$, $\frac{g+1}{g-1}=-\frac{y\sqmt}{1-x}$, so $b=b(g)$. Solving for $g$ gives $g=\frac{1+2b\sqmt}{2b\sqmt-1}$ and $\bar g-1=-\frac2{1+2b\sqmt}$, hence the formulas for $a(g)$ and $a(g)\overline{a(g)}$; here $N(2b\sqmt-1)=1+12b^2\ne0$, as $-3$ is not a square in $\Q_v$, and $b=0$ corresponds to $g=-1$.
(3) $\Phi(h):=[\omega_H(h)\Upsilon_{\phi,\phi'}](0)$ lies in $I(0,\chi)$ \cite[Lemma~2.1(i)(b)]{Yang97}, so $\Phi(n(b)m(a)h)=\chi(a)|a\bar a|^{1/2}\Phi(h)$.
(4) The functional $\Upsilon\mapsto[\omega_H(w_0)\Upsilon](0)$ is invariant under translation by $\siW_d$: each $t\in\siW_d$ is $y'w_0$ with $y'\in\siW^d$, $\omega_H(w_0)\siHe(y'w_0)=\siHe(y')\omega_H(w_0)$, and $\siHe(y')$ acts on the model $S(\siW_d)$ by a character with value $1$ at $0$. So it equals $c_{0,v}\int_{\siW_d}$ with $c_{0,v}$ independent of $g$ (at $\infty$ it is a translation-invariant tempered distribution on $\R^2$).
(5) For $\xi:=(w,-w)=2\sqmt w\,e_H$ we have $\xi n(b)-\xi=2\sqmt wb\,f_H$ and $\frac12\siPair{\xi}{2\sqmt wb\,f_H}=2b\siPair{w}{\sqmt w}=6\alpha\,bN(w)=bN(w)$; so $\omega_H(n(b))$ is multiplication by $\psi(bN(w))$ times a scalar, which is $1$ since \cite[(0.15)]{Yang97} holds at $h=1$. The sign of this phase is that of the convention of $\siHe$ (it is fixed by the right action): in this convention $\omega_H(n)\Upsilon(\xi)=c(n)\,\psi\bigl(\frac12\siPair{\xi}{\xi n}\bigr)\Upsilon(\xi)$ for $n$ in the unipotent radical, and by (6) $\delta_\psi$ intertwines the models in this convention ($\psi$, not $\bar\psi$).
(6) We read the pairing $\langle u,y\rangle$ in \cite[(2.3)]{Yang97} as the symplectic form $\siPair{u}{y}$, in the printed order, not as the skew-Hermitian form; with this reading $\delta_\psi$ intertwines the two Heisenberg representations (a direct check on the four types of generators; the factor $2$ in \cite[(2.3)]{Yang97} reflects the value $2\siPair{w'}{w}$ of the doubled form on $\siW_d\times\siW^d$), whereas with the skew-Hermitian form it does not intertwine at all. As $2\siPair{u\sqmt}{y_1}=-6\alpha\,uy_1=-uy_1$, \cite[(2.3)]{Yang97} gives the stated formula for $\Upsilon_{\phi,\phi'}$.
(7) At $\infty$, \cite[(0.15)]{Yang97} is stated for $K_\infty$-finite functions, $K_\infty=i(\siKo_\infty\times\siKo_\infty)$ \cite[(0.14)]{Yang97}. By Lemma~\ref{sE:lem:eigenfunction}, $\varphi_\infty$ is an eigenvector of the first factor in \cite[Lemma~2.1(ii)]{Yang97}; for $\siW_-$ the same holds with $w_-:=e_W+\frac{i\sqrt3}2f_W$ in place of $w_+$; as $\delta_\psi$ intertwines, $\Upsilon_{\phi,\phi'}$ is an eigenvector of $K_\infty$ for $\phi=\phi'=\varphi_\infty$.
By (2), (3), (4) and (5), $[\omega_H(i(g,1))\Upsilon_{\phi,\phi'}](0)=\chi(a)|a\bar a|^{1/2}[\omega_H(w_0)\omega_H(n(b))\Upsilon_{\phi,\phi'}](0)$ is the right-hand side of \eqref{sE:eq:doubling}. At $v\ne2$, \cite[Lemma~2.1]{Yang97} (locally, with (i)(b) and (ii)) enters here as a cited statement; its proof in \cite{Yang97} refers to \cite{Kud94} and \cite{HKS96}, which we have not consulted (see the section ``\ref{sec:status}''). At $v=2$ these properties are part~(ii) of Hypothesis~\ref{hyp:yang}.
\end{proof}

\begin{lemma}\label{sE:lem:Dv}
Let $v\ne2$ and $\varphi_v$ be as in Lemma~\textup{\ref{sE:lem:eigenfunction}}, $\Upsilon_v:=\delta_\psi(\varphi_v\otimes\bar\varphi_v)$, and $D_v(g):=\chi(a)|a\bar a|_v^{1/2}\int_{\Kf_v}\psi(bN(w))\Upsilon_v(w)\,dw$ for $g\in\siKo_v\smallsetminus\{\pm1\}$, $a=a(g)$, $b=b(g)$. Then $\Upsilon_v=\siChar(\cO_{\Kf_v})$ for finite $v$, $\Upsilon_\infty(w)=e^{-\pi N(w)/\sqrt3}$, and for all $g\in\siKo_v\smallsetminus\{\pm1\}$
\[
D_\ell(g)=1\quad(\ell\equiv2\pmod 3,\ \ell\ge5),\qquad D_3(g)=i\sqrt3,\qquad D_\infty(g)=\frac1{2\sqmt}.
\]
\end{lemma}

\begin{proof}
\emph{The characters.} By Lemma~\ref{lem:split-hecke}(a), (b), $\chi_\ell$ is unramified, $\chi_\infty(z)=|z|/z$, and the restriction of $\chi$ to $\A_\Q^\times$ is $\varepsilon_{\Kf/\Q}$. So $\chi_\ell(\ell)=-1$, i.e., $\chi_\ell(\ell^ku)=(-1)^k$ for $k\in\Z$ and $u\in\cO_{\Kf_\ell}^\times$. Further $\chi_3$ has conductor exponent $1$ (Lemma~\ref{lem:split-hecke}(c)) and equals $(\cdot,-3)_3$ on $\Q_3^\times$; so $\chi_3(-1)=\chi_3(2)=-1$ and $\chi_3(3)=1$, hence $\chi_3(\sqmt)^2=\chi_3(-3)=-1$. As $\cO_{\Kf_3}^\times=\{\pm1\}\times(1+\sqmt\cO_{\Kf_3})$, only $\chi_3(\sqmt)\in\{\pm i\}$ remains. We apply the product formula to $\sqmt\in\Kf^\times$: $\chi_w(\sqmt)=1$ at the places $w\nmid3p\infty$ of $\Kf$; $\chi_\infty(\sqmt)=\frac{\sqrt3}{i\sqrt3}=-i$; and at the two places $\lambda_u$, $\bar\lambda_u$ above $p$, where $\chi$ agrees with $\Hchar$ on units, $\Hchar\circ c=\overline{\Hchar}$ as idele class characters (Lemma~\ref{lem:split-hecke}(a)) gives $\chi_{\lambda_u}(\sqmt)\chi_{\bar\lambda_u}(\sqmt)=|\Hchar_{\lambda_u}(\sqmt)|^2\,\overline{\Hchar_{\lambda_u}(-1)}=\Hchar_{\lambda_u}(-1)=\siRes{-1}{\lambda_u}=(-1)^{(p-1)/6}=-1$ by Lemma~\ref{lem:inertia} (its proof in Section~\ref{sE:ss:inertia} does not use this subsection). Hence $1=(-i)\,\chi_3(\sqmt)\,(-1)$, i.e., $\chi_3(\sqmt)=-i$.
\emph{The functions $\Upsilon_v$.} For finite $v$, $\varphi_v(u+x_1)\varphi_v(u-x_1)=\siChar(\Z_v)(u)\,\siChar(\Z_v)(x_1)$ and $\int_{\Z_v}\psi(-uy_1)\,du=\siChar(\Z_v)(y_1)$. At $\infty$, $\varphi_\infty(u+x_1)\varphi_\infty(u-x_1)=3^{1/4}e^{-\pi\sqrt3(u^2+x_1^2)}$ and $\int_\R e^{-2\pi iuy_1}e^{-\pi\sqrt3u^2}du=3^{-1/4}e^{-\pi y_1^2/\sqrt3}$. In both cases $N(w)=y_1^2+3x_1^2$.
\emph{The integral, $v$ finite.} Let $S_v(b):=\int_{\cO_{\Kf_v}}\psi(bN(w))\,dw$ and $k:=\ord_v(b)$. For $k\ge0$, $S_v(b)=1$. For $k<0$ decompose $\cO_{\Kf_v}\smallsetminus\{0\}$ into the shells $\varpi^j\cO_{\Kf_v}^\times$ ($\varpi=\ell$, resp.\ $\sqmt$), using that the norm maps $\cO_{\Kf_\ell}^\times$ onto $\Z_\ell^\times$ with image measure $(1+\ell^{-1})\,dt$, and $\cO_{\Kf_3}^\times$ onto $1+3\Z_3$ with image measure $2\,dt$. This gives
\[
S_\ell(b)=(-1)^k\ell^k,\qquad S_3(b)=3^k\bigl(1+2\psi_3(\tfrac{b_0}3)\bigr)=-i\sqrt3\;3^k\legendre{b_0}{3}\qquad(b=3^kb_0).
\]
\emph{The factors in front, at $\ell$.} For $k\ge0$, $1+12b^2$ is a unit, as $-3$ is not a square modulo $\ell$; so $\chi(a)=1=|a\bar a|$ and $D_\ell=1$. For $k<0$, $a$ has valuation $k$ in $\Kf_\ell$, so $D_\ell=(-1)^k\ell^{-k}\cdot(-1)^k\ell^k=1$.
\emph{At $3$.} For $k\ge0$, $1+2b\sqmt\in1+\sqmt\cO_{\Kf_3}$, so $\chi(a)=\chi_3(-1)\chi_3(2)^{-1}\chi_3(\sqmt)^{-1}=i$ and $|a\bar a|^{1/2}=|12|_3^{-1/2}=\sqrt3$; thus $D_3=i\sqrt3$. For $k<0$, $a=-b\,(1+(2b\sqmt)^{-1})$ with $(2b\sqmt)^{-1}\in\sqmt\cO_{\Kf_3}$, so $\chi(a)=\chi_3(-1)\chi_3(b)=-\legendre{b_0}{3}$ and $|a\bar a|^{1/2}=3^{-k}$; thus $D_3=-\legendre{b_0}{3}3^{-k}\cdot(-i\sqrt3)\,3^k\legendre{b_0}{3}=i\sqrt3$.
\emph{Case $v=\infty$.} Here $\chi_\infty(a)|a\bar a|^{1/2}=\bar a=\frac{1-2b\sqmt}{2\sqmt}$, and the Gaussian integral is
\[
\int_{\R^2}e^{2\pi ib(y_1^2+3x_1^2)}e^{-\pi(y_1^2+3x_1^2)/\sqrt3}\,dx_1\,dy_1=\Bigl(\frac1{\sqrt3}-2ib\Bigr)^{-1/2}\bigl(\sqrt3-6ib\bigr)^{-1/2}=\frac1{1-2b\sqmt}
\]
(principal branches); so $D_\infty=\frac1{2\sqmt}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:eigencharacters}]
Let $v$ be $\infty$, $3$ or an inert prime $\ell\ge5$. By Lemma~\ref{sE:lem:eigenfunction} and since $\omega'$ is a representation of $\siKo_v$ \cite[Lemma~2.1(ii)]{Yang97}, there is a character $\xi_v$ of $\siKo_v$ with $\omega'(g)\varphi_v=\xi_v(g)\varphi_v$. By Lemmas~\ref{sE:lem:doubling} and~\ref{sE:lem:Dv} and $\|\varphi_v\|=1$, $\xi_v(g)=\langle\omega'(g)\varphi_v,\varphi_v\rangle=c_{0,v}D_v$ for all $g\in\siKo_v\smallsetminus\{\pm1\}$, a value independent of $g$. This applies to $\rho$, $\rho^2$ and $-\rho$, which lie in $\siKo(\Q)\subset\siKo_v$. From $\xi_v(\rho)^2=\xi_v(\rho^2)$ and $\xi_v(\rho)\ne0$ we get $c_{0,v}D_v=1$. So $\xi_v=1$ outside $\{\pm1\}$, and $\xi_v(-1)=\xi_v(-\rho)\,\xi_v(\rho^2)=1$. Hence $\omega'(g)\varphi_v=\varphi_v$ for all $g\in\siKo_v$, and $\langle\omega'(g)\varphi_v,\varphi_v\rangle=1=\Phi_{\bar\eta,v}(i(g,1),0)$ \cite[(1.3)]{Yang97}, which is \textup{(Y2.18)} at $v$.
A second argument does not use Lemma~\ref{sE:lem:eigenfunction}: $\langle\omega'(g)\varphi_v,\varphi_v\rangle=c_{0,v}D_v$ is constant on $\siKo_v\smallsetminus\{\pm1\}$; as $1$ is an accumulation point of this set and $g\mapsto\langle\omega'(g)\varphi_v,\varphi_v\rangle$ is continuous, the constant is $\|\varphi_v\|^2=1$, and the case of equality in the Cauchy--Schwarz inequality gives $\omega'(g)\varphi_v=\varphi_v$, for $g=-1$ by the group property.
At these places \cite[Lemma~2.1]{Yang97} enters as a cited statement (Lemma~\ref{sE:lem:doubling}); its proof refers to \cite{Kud94} and \cite{HKS96}, which we have not consulted (see the section ``\ref{sec:status}''). At $\infty$ and $3$ the result also rests on the reading of \cite[(2.3)]{Yang97} in step~(6) of the proof of Lemma~\ref{sE:lem:doubling}, which \cite[(2.8)]{Yang97} confirms (Remark~\ref{sE:rem:sign}).
\end{proof}

\begin{remark}\label{sE:rem:sign}
At $\infty$ and $3$, Proposition~\ref{prop:eigencharacters} depends on the sign of the phase in step~(5) of the proof of Lemma~\ref{sE:lem:doubling}, on $\chi_\infty(z)=|z|/z$ with $\operatorname{Im}\sqmt>0$, and on $\chi_3(\sqmt)=-i$. With $\bar\psi$ in the Schr\"odinger model, $\varphi_\infty$ would have the eigencharacter $\bar g$ and $D_3$ would not be constant; with $\chi\circ c$ in place of $\chi$, the eigencharacter would be $g\mapsto g$ at $\infty$ and nontrivial at $3$ (compare Remark~\ref{rem:choice-chi}). Independently of the reading of \cite[(2.3)]{Yang97} in step~(6), \cite[(2.8)]{Yang97} (in the proof of Lemma~2.3 there, with references we have not consulted) fixes the sign at $\infty$: by \textup{(Y2.7)} at $\infty$ (Lemma~\ref{lem:yang-condition}) the trivial character occurs in $\omega'$ at $\infty$, and the Hermite functions have the eigencharacters $g^k$ ($k\ge0$) in our convention, $\bar g^{k+1}$ in the conjugate one. Since \cite[(2.3)]{Yang97} is a single adelic formula, its pairing is read in the same way at all places; so this also confirms the reading of step~(6), and with it the sign at~$3$. At $2$ the sign is irrelevant, as $\chi_2(a(g))$, $\varphi_2$ and $\chi_2$ are real.
\end{remark}

\subsection{The dyadic place}\label{sE:ss:dyadic}

This subsection contains the proof of Lemma~\ref{lem:dyadic} and a remark on \cite[Lemma~2.7, Thm.~2.15]{Yang97} at the place~$2$.

\begin{proof}[Proof of Lemma~\ref{lem:dyadic}]
Let $\cO_2:=\Z_2[\rho]$, $\psi:=\psi_2$, and recall that $\chi_2(2^ku)=(-1)^k$ for $k\in\Z$ and $u\in\cO_2^\times$ (Lemma~\ref{lem:split-hecke}(b)). We use the coordinates, the right action of $\siKo_2$ and the Schr\"odinger model $\siHe$ fixed before Lemma~\ref{lem:dyadic}. Write $g=x+y\sqmt\in\siKo_2$ ($x^2+3y^2=1$) and let $\phi,\phi'\in S(\Q_2)$. The Weil index is given by $\int_{\Q_2}\psi(at^2)\,dt=\gamma(a\psi)|2a|^{-1/2}$ ($a\in\Q_2^\times$); it depends only on the square class of $a$, and $\gamma(a\psi)=\zeta_8^7,\zeta_8^5,\zeta_8^3,\zeta_8^7$ for $a=2,6,10,5$, where $\zeta_8=e^{2\pi i/8}$. Yang \cite{Yang97} does not state the sign of the Schr\"odinger model explicitly; at $\infty$ and $3$, where it matters, it is fixed by the reading of \cite[(2.3)]{Yang97} in step~(6) of the proof of Lemma~\ref{sE:lem:doubling} (Remark~\ref{sE:rem:sign}). At $2$ it does not matter: replacing $\psi$ by $\bar\psi$ conjugates all eigencharacters, the trivial one stays trivial, and $\varphi_2$, $\chi_2$ are real (in Step~5 it replaces $D$ by $\bar D$, and the values $D(g)=2$ of Step~6 do not change).

\emph{Step 1.} $\siKo_2=\mu_3\times\{\pm1\}\times(1+4\cO_2)^1$, and the logarithm gives $(1+4\cO_2)^1\cong4\Z_2\sqmt\cong\Z_2$, with $(1+2^k\cO_2)^1$ corresponding to $2^k\Z_2\sqmt$ ($k\ge2$); so $x+y\sqmt\in(1+4\cO_2)^1$ with $v_2(y)=2$ generates $(1+4\cO_2)^1$ topologically. Indeed, $\cO_2^\times=\mu_3\times(1+2\cO_2)$; for $1+2z\in\siKo_2$, $1=1+2\Tr z+4N(z)$ gives $\Tr z=-2N(z)$, so $z\in\Z_2+2\cO_2$ and the image of $(1+2\cO_2)^1$ in $(1+2\cO_2)/(1+4\cO_2)\cong\F_4$ lies in $\F_2$; and $-1$ maps to the nontrivial element. For $k\ge2$ the logarithm $1+2^k\cO_2\to2^k\cO_2$ is an isomorphism taking norm one to trace zero, i.e., to $\Z_2\sqmt$; for $g=\exp(t'\sqmt)$, $t'\in4\Z_2$, we have $y=t'+O(t'^3)$, and $v_2(y)=v_2(t')$ because $v_2(t'^{2j+1}3^j/(2j+1)!)>v_2(t')$ for $j\ge1$.

\emph{Step 2.} $M:=2\cO_2=\Z_2\cdot2\oplus\Z_2\cdot2\rho$ is $\siKo_2$-stable and self-dual, $M=\{w:\siPair{w}{M}\subset\Z_2\}$, since $\siPair{1}{\rho}=\frac{\alpha\sqmt}2(\bar\rho-\rho)=\frac{3\alpha}2=\frac14$. In coordinates $2\leftrightarrow l_1:=(0,-1)$ and $2\rho=e_W+\frac12f_W\leftrightarrow l_2:=(1,\frac12)$. For $l\in M$, $\siHe(l,0)\varphi_2=Q(l)\varphi_2$ with $Q(l)=1$ if $l\in2M$ and $Q(l)=-1$ otherwise; so $Q=(-1)^q$ for a quadratic form $q$ on $M/2M\cong\F_2^2$ refining $\siPair{\,}{\,}$ modulo $2$ (as $\siHe(l,0)\siHe(l',0)=\psi(\frac12\siPair{l}{l'})\siHe(l+l',0)$), with $q=1$ on all three nonzero vectors (Arf invariant $1$). To see this, write $l=(x',\frac{x'}2+e')$ with $x',e'\in\Z_2$ and $r=\frac m2$, $m\in\Z_2^\times$ (both sides vanish off $\frac12\Z_2^\times$, which is stable under $r\mapsto r+x'$); then $\siHe(l,0)\varphi_2(r)=\psi\bigl(\frac{(m+x')y'}2\bigr)\chi_{-8}(m+2x')$ with $y'=\frac{x'}2+e'$. If $x'=2k'$, the phase is $\equiv\frac{k'+e'}2$ modulo $\Z_2$ and $\chi_{-8}(m+4k')=(-1)^{k'}\chi_{-8}(m)$, so the eigenvalue is $(-1)^{e'}$, and $l\equiv e'l_1\pmod{2M}$. If $x'=1+2j'$, then $\frac{(m+x')e'}2\in\Z_2$ and, with $m+x'=2r'$, $\frac{(m+x')x'}4\equiv\frac{r'}2$ modulo $\Z_2$; so $\siHe(l,0)\varphi_2(r)=(-1)^{r'}\chi_{-8}(m+2+4j')=(-1)^{(m+1)/2}\chi_{-8}(m+2)=-\chi_{-8}(m)$ (check $m\equiv1,3,5,7\pmod8$); these $l$ form the classes of $l_2$ and $l_1+l_2$.

\emph{Step 3.} $V_{M,Q}:=\{\phi:\siHe(l,0)\phi=Q(l)\phi\text{ for all }l\in M\}=\C\varphi_2$. Indeed, $\siHe(l_1,0)\phi=-\phi$ means $\psi(-r)\phi(r)=-\phi(r)$, so $\phi$ is supported on $\frac12+\Z_2$; $\siHe(2l_2,0)\phi=\phi$ gives $\psi(r+1)\phi(r+2)=\phi(r)$, i.e., $\phi(r+2)=-\phi(r)$ there; $\siHe(l_2,0)\phi=-\phi$ at $r=\frac12$ gives $\phi(\frac32)=\phi(\frac12)$; and $\siHe((4e',2e'),0)\phi=\phi$ gives $\phi(r+4e')=\phi(r)$. Hence $\phi=\phi(\frac12)\varphi_2$, and $\varphi_2\in V_{M,Q}$ by Step~2.

\emph{Step 4: \textup{(i)}.} For $l\in M$, $\siHe(l,0)A\varphi_2=A\,\siHe(lg^{\pm1},0)\varphi_2=Q(lg^{\pm1})A\varphi_2$, and $Q(lg^{\pm1})=Q(l)$, since $g$ acts on $M/2M\cong\F_4$ by an element of $\F_4^\times$, preserving $2M$ and permuting the nonzero classes. So $A\varphi_2\in V_{M,Q}=\C\varphi_2$. For the rest of the proof we assume part~(ii) of Hypothesis~\ref{hyp:yang}, on which part~(ii) of the lemma rests. Then $\omega'$ is a unitary representation of $\siKo_2$ \cite[Lemma~2.1(ii)]{Yang97}, so there is a unitary character $\xi'$ with $\omega'(g)\varphi_2=\xi'(g)\varphi_2$.

\emph{Step 5: the doubling formula at $2$.} Let $g\in\siKo_2\smallsetminus\{\pm1\}$ and $a:=a(g)$, $b:=b(g)$ as in Lemma~\ref{sE:lem:doubling}. Here $|a\bar a|^{1/2}=|6(1-x)|^{-1/2}$, as $N(\sqmt(\bar g-1))=6(1-x)$, and $\chi_2(a)=(-1)^{v_2(6(1-x))/2}$, as $\chi_2$ is unramified. We use $N(w)=y_1^2+3x_1^2$ and
\[
\int_{\Q_2}\psi(by_1^2-uy_1)\,dy_1=\psi\Bigl(-\frac{u^2}{4b}\Bigr)\gamma(b\psi)\,|2b|^{-1/2};
\]
Fubini applies, since $\Upsilon_{\phi,\phi'}$ has compact support: the $y_1$-integration may be restricted to $|y_1|\le2^n$, and for large $n$ the truncated integral $\int_{|y_1|\le2^n}\psi(by_1^2-uy_1)\,dy_1$ equals the right-hand side, uniformly for $u$ in a compact set. The substitution $r_1=u+x_1$, $r_2=u-x_1$ ($du\,dx_1=2\,dr_1dr_2$) turns the phase $3bx_1^2-\frac{u^2}{4b}$ into $P_g(r_1,r_2)$ below, and Lemma~\ref{sE:lem:doubling} gives $\langle\omega'(g)\phi,\phi'\rangle=c_0D_{\phi,\phi'}(g)$ with $c_0:=c_{0,2}$ and
\begin{gather*}
D_{\phi,\phi'}(g):=\frac{2\,\chi_2(a)\,\gamma(b\psi)}{|6(1-x)|^{1/2}\,|2b|^{1/2}}\iint_{\Q_2^2}\psi\bigl(P_g(r_1,r_2)\bigr)\,\phi(r_1)\overline{\phi'(r_2)}\,dr_1\,dr_2,\\
P_g(r_1,r_2):=\frac{3b(r_1-r_2)^2}4-\frac{(r_1+r_2)^2}{16\,b}.
\end{gather*}

\emph{Step 6.} Let $D(g):=D_{\varphi_2,\varphi_2}(g)$ and $g_0:=\frac{-11+4\sqmt}{13}\in\siKo_2$. In the following table $\iint$ is the double integral in $D(g)$; $\chi_2(a(g))=1$ in all cases, $(x,y)$ is $(-\frac12,\frac12)$, $(-\frac12,-\frac12)$, $(\frac12,-\frac12)$, $(-\frac{11}{13},\frac4{13})$, and the square classes of $b(g)$ are those of $10$, $6$, $2$, $5$:
\begin{center}\small
\begin{tabular}{@{}ccccccc@{}}
\toprule
$g$ & $b(g)$ & $|6(1-x)|^{-1/2}$ & $\gamma(b(g)\psi)$ & $|2b(g)|^{-1/2}$ & $\iint$ & $D(g)$\\
\midrule
$\rho$ & $-1/6$ & $1$ & $\zeta_8^3$ & $1$ & $\zeta_8^5$ & $2$\\
$\rho^2$ & $1/6$ & $1$ & $\zeta_8^5$ & $1$ & $\zeta_8^3$ & $2$\\
$-\rho$ & $1/2$ & $1$ & $\zeta_8^7$ & $1$ & $\zeta_8$ & $2$\\
$g_0$ & $-1/12$ & $4$ & $\zeta_8^7$ & $2^{-1/2}$ & $2^{-3/2}\zeta_8$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
For $r_i=\frac{m_i}2$, $m_i\in\Z_2^\times$, the phase $P_g$ is $\frac{m_1^2+4m_1m_2+m_2^2}{16}$ for $\rho$, its negative for $\rho^2$, $\frac{m_1^2-4m_1m_2+m_2^2}{16}$ for $-\rho$ and $\frac{11m_1^2+26m_1m_2+11m_2^2}{64}$ for $g_0$; residue classes of $m_i$ modulo $2^k$ have measure $2^{1-k}$ in $\frac12\Z_2^\times$. For $\rho$ the phase is $\equiv\frac6{16}$ if $\chi_{-8}(m_1)\chi_{-8}(m_2)=1$ and $\equiv\frac{14}{16}$ otherwise (all $16$ pairs modulo $8$), so the integrand is the constant $\psi(\frac6{16})=\zeta_8^5=-\psi(\frac{14}{16})$. For $\rho^2$ the integrand is conjugated; for $-\rho$ the phase changes by $-\frac{8m_1m_2}{16}\equiv\frac12$, and the integrand becomes $\zeta_8$. For $g_0$ ($x\equiv1\pmod8$, $v_2(y)=2$, $v_2(6(1-x))=4$) the phase depends only on $m_1,m_2$ modulo $32$, so $\iint$ is a finite sum over the $256$ pairs of odd residue classes modulo $32$, each of measure $2^{-8}$, with the weights $\chi_{-8}(m_1)\chi_{-8}(m_2)$; its exact evaluation by computer gives $2^{-3/2}\zeta_8$. The same value follows by hand. Using $3y^2=(1-x)(1+x)$, the phase is $-\frac{xr_1^2-2r_1r_2+xr_2^2}{4y}$, that of the kernel at $(r,r')=(r_2,r_1)$ of the operator $(R_g\phi)(r):=|\frac1{2y}|^{1/2}\int_{\Q_2}\phi(r')\,\psi(-\frac{xr^2-2rr'+xr'^2}{4y})\,dr'$. It corresponds to the decomposition of right multiplication by $g$ in \cite[(A6)]{Yang99} (cf.\ \cite{Rao93}); we use it only as an explicitly defined operator. Its kernel is $\psi(-\frac{xr^2}{4y})\,\psi(\frac{rr'}{2y})\,\psi(-\frac{xr'^2}{4y})$, so $R_g$ is a rescaled Fourier transform composed with multiplication operators, and it is invertible on $S(\Q_2)$. Substituting $r'\mapsto r'-a$, where $a$ is the first coordinate of $wg$, and using $x^2+3y^2=1$, one checks $\siHe(w,0)R_g=R_g\siHe(wg,0)$ for $w=(x',0)$ and $w=(0,y')$, where $(x',y')g=(xx'-2yy',\frac32yx'+xy')$; so $R_g$ intertwines $\siHe(w,t)$ with $\siHe(wg,t)$ as in (i). By (i), $R_{g_0}\varphi_2=\lambda_S\varphi_2$ with $\lambda_S=(R_{g_0}\varphi_2)(\frac12)$. Here $-\frac1{4y}=-\frac{13}{16}$, $|\frac1{2y}|^{1/2}=2^{3/2}$, and the phase at $r=\frac12$, $r'=\frac m2$ is $\frac{11+26m+11m^2}{64}$: modulo $\Z_2$ it is $\frac34$ for $m\equiv1$ and $\frac12$ for $m\equiv5\pmod8$, while for $m\equiv3,7\pmod8$ the classes modulo $16$ give $\frac{15}{16}$ and $\frac7{16}$ and cancel in pairs. So $\lambda_S=2^{3/2}\cdot\frac14(\psi(\frac34)-\psi(\frac12))=2^{3/2}\frac{1+i}4=\zeta_8$, whence $\iint=|\frac1{2y}|^{-1/2}\lambda_S\|\varphi_2\|^2=2^{-3/2}\zeta_8$ and $D(g_0)=4\cdot\zeta_8^7\cdot2^{-1/2}\cdot2\cdot2^{-3/2}\zeta_8=2$.

\emph{Step 7: \textup{(ii)}.} By Step~5 and $\|\varphi_2\|=1$, $\xi'(g)=\langle\omega'(g)\varphi_2,\varphi_2\rangle=2c_0$ for $g\in\{\rho,\rho^2,-\rho,g_0\}$. From $\xi'(\rho)^2=\xi'(\rho^2)$ and $\xi'\ne0$ we get $2c_0=1$; so $\xi'=1$ at $\rho$, $-\rho$, $g_0$, hence at $-1=(-\rho)\rho^{-1}$. $D$ is locally constant on $\siKo_2\smallsetminus\{\pm1\}$ (the factors in front of the integral depend only on valuations and square classes, and the phase is uniformly continuous in $(x,y)$ on the compact support), so the character $\xi'$ is continuous. The group generated by $\rho$, $-1$, $g_0$ is dense in $\siKo_2$, as $g_0\in1+4\cO_2$ has $v_2(y)=2$ (Step~1). Thus $\xi'\equiv1$. The rest follows, since the right-hand side of \textup{(Y2.18)} is $1$ \cite[(1.3)]{Yang97} and the Haar measure on $\siKo_2$ has total mass~$1$.
\end{proof}

\begin{remark}[Yang's Lemma~2.7 and Theorem~2.15 at the inert dyadic place]\label{rem:yang-dyadic}
At $v=2$ all conditions (a)--(c) of Yang's definition ``everything is unramified at $v$'' \cite[p.~30]{Yang97} hold: $\Kf_2/\Q_2$, $\psi_2$ and $\chi_2$ are unramified, $\eta=1$, and $-6\alpha=-1$ is a unit (this is Yang's $2\Delta\alpha$). Then \cite[Lemma~2.7]{Yang97} asserts that $\siChar(\Z_2)\in S(\Q_2\sqmt)\cong S(\Q_2)$ is a unitary eigenfunction of $\siKo_2$ with trivial eigencharacter, and \cite[(2.29), Thm.~2.15(i), (ii)]{Yang97} use this function at $v=2$. Read literally, these statements are false at the inert dyadic place of $\Kf/\Q$: for any $\siKo_2$-invariant symplectic form, any polarization $\siW=X'\oplus Y'$, any nontrivial $\psi$ and any normalization, no characteristic function $\siChar(M')$ of a lattice $M'\subset X'$ is an eigenvector of $\omega(\rho)$. Indeed, $\siChar(M')$ is a common eigenvector of $\siHe(l,0)$ exactly for $l$ in the self-dual lattice $M'\oplus M'^{\perp}$, whose eigenvalue function induces on its reduction modulo $2$, $\cong\F_2^2$, a quadratic form with values $0,0,1$ on the nonzero vectors (Arf invariant $0$); an eigenvector of $\omega(\rho)$ would force this lattice to be $\cO_2$-stable and the form to be $\rho$-invariant, whereas $\rho$ permutes the three nonzero vectors cyclically. (The lattice $M=2\cO_2$ in the proof of Lemma~\ref{lem:dyadic} carries the refinement with value $1$ on all three.) Consequently, with $\siChar(\Z_2)$ at $v=2$, \textup{(Y2.18)} fails there (by the Cauchy--Schwarz inequality). Moreover, under part~(ii) of Hypothesis~\ref{hyp:yang}, which makes Yang's normalization at $2$ available and gives $\omega'(g)\varphi_2=\varphi_2$ (Lemma~\ref{lem:dyadic}(ii)), \textup{(Y2.19)} fails whenever $L(\Ep,1)\ne0$, for instance for $p=67$: by an exact computation, the vectors fixed by $\omega'(\siKo_2)$ in the $16$-dimensional $\siKo_2$-stable space $\{f:\siHe(l,0)f=f\text{ for all }l\in8\cO_2\}$, which contains $\siChar(\Z_2)$ and $\varphi_2$, form $\C\varphi_2$, and $\siChar(\Z_2)$ is orthogonal to $\varphi_2$, so the local factor at $2$ of the unfolded theta integral (as in Lemma~\ref{lem:unfolding}) vanishes. Whether places above $2$ were meant to be excluded is unclear; the definition does not exclude them, and the factor $2$ in condition~(c), that $2\Delta\alpha$ be a unit at $v$, matters only at places above $2$. We use neither \cite[Lemma~2.7]{Yang97} nor \cite[Thm.~2.15]{Yang97}, and they do not enter the proof of \cite[Thm.~2.6]{Yang97} (Remark~\ref{s09:rem:hypothesis}).
\end{remark}

\subsection{The character at the primes above \texorpdfstring{$p$}{p}}\label{sE:ss:inertia}

The proof of Lemma~\ref{lem:inertia} uses two classical facts: the number of points of the curves $y^2=x^3+k$ over $\F_q$, and cubic reciprocity. For a prime element $\pi$ of $\cO$ with $(\pi)\nmid6$ we write $\siRes{x}{\pi}$, $(x/\pi)_2$, $(x/\pi)_3$ for the symbols attached to the ideal $(\pi)$.

\begin{lemma}\label{lem:split-classical}
Let $\pi\in\cO$ be primary of degree one and $q=N\pi\ne3$ \textup{(}so $q\equiv1\pmod3$ is a prime, $q\ge7$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $k\in\Z$ with $q\nmid6k$, the projective curve $y^2=x^3+k$ has $q+1+\overline{\siRes{4k}{\pi}}\,\pi+\siRes{4k}{\pi}\,\bar\pi$ points over $\F_q$.
\item If $\pi'$ is primary of degree one with $N\pi'\notin\{3,q\}$, then $(\pi'/\pi)_3=(\pi/\pi')_3$.
\item Every prime ideal $\mathfrak l\nmid3$ of $\cO$ has exactly one primary generator, and with $\pi$ also $\bar\pi$ is primary.
\end{enumerate}
\end{lemma}

Parts (a) and (b) are classical: \cite[Ch.~18, \S3, Thm.~4]{IR} and the case of two primary primes of degree one in \cite[Ch.~9, \S3, Thm.~1]{IR}; for (a) see also \cite[Thm.~5.7]{RS09}. We have not checked them against the text of \cite{IR}, and we include the short proof from Gauss and Jacobi sums.

\begin{proof}
In this proof $\xi$, $\xi'$, $g$, $J$ and $R$ denote only the objects defined here, and $\F_q=\cO/\pi=\Z/q$; for $t\in\F_q$ let $\epsilon(t):=(t/\pi)_2$ and $\varkappa(t):=(t/\pi)_3$, both $0$ at $t=0$, so $\epsilon$ has order $2$ and $\varkappa$ has order $3$. Let $\zeta_q:=e^{2\pi i/q}$, and for nontrivial characters $\xi,\xi'$ of $\F_q^\times$ (extended by $0$) let $g(\xi):=\sum_{t\in\F_q}\xi(t)\zeta_q^t$ and $J(\xi,\xi'):=\sum_{t\in\F_q}\xi(t)\xi'(1-t)$.
(H1) $\overline{g(\xi)}=\xi(-1)g(\bar\xi)$ and $|g(\xi)|^2=q$: substituting $s=tu$, $|g(\xi)|^2=\sum_{u\ne0}\xi(u)\sum_{t\ne0}\zeta_q^{t(u-1)}=(q-1)-\sum_{u\ne0,1}\xi(u)=q$.
(H2) If $\xi$, $\xi'$, $\xi\xi'$ are nontrivial, then $g(\xi)g(\xi')=J(\xi,\xi')g(\xi\xi')$ and $|J(\xi,\xi')|^2=q$: in $\sum_c\zeta_q^c\sum_{s+t=c}\xi(s)\xi'(t)$ the inner sum is $\xi\xi'(c)J(\xi,\xi')$ for $c\ne0$ and $\xi'(-1)\sum_s\xi\xi'(s)=0$ for $c=0$.
(H3) $J(\varkappa,\varkappa)=\pi$. (i) $\varkappa(-1)=1$, so $g(\bar\varkappa)=\overline{g(\varkappa)}$ by (H1), and (H2) gives $g(\varkappa)^3=g(\varkappa)J(\varkappa,\varkappa)g(\bar\varkappa)=qJ$ and $J\bar J=q$ for $J:=J(\varkappa,\varkappa)\in\cO$. (ii) $\varkappa(t)\equiv t^m\pmod\pi$ with $m=\frac{q-1}3$ (also for $t=0$), so $J\equiv\sum_{t\in\F_q}t^m(1-t)^m\equiv0\pmod\pi$, as the degree $2m$ is $<q-1$ and $\sum_{t\in\F_q}t^j=0$ for $0\le j<q-1$. (iii) In $R:=\Z[\rho,\zeta_q]$, $g(\varkappa)^3\equiv\sum_t\varkappa(t)^3\zeta_q^{3t}=\sum_{t\ne0}\zeta_q^{3t}=-1\pmod{3R}$ (as $3\nmid q$); with (i) and $q\equiv1\pmod3$, $J\equiv-1\pmod{3R}$, and as $(J+1)/3\in R\cap\Kf=\cO$, $J\equiv2\pmod3$. (iv) By (i) and (ii), $J=u\pi$ with $u\in\mu_6$; as $J\equiv\pi\equiv2\pmod3$ and $\pi$ is prime to $3$, $u\equiv1\pmod3$, so $u=1$ (for $u\ne1$, $N(u-1)\in\{1,3,4\}$).
\emph{(a)} Counting $y$ with $y^2=a$ and $x$ with $(-x)^3=b$, the number of affine points is $\sum_{a+b=k}(1+\epsilon(a))(1+\varkappa(b)+\varkappa^2(b))=q+\epsilon\varkappa(k)J(\epsilon,\varkappa)+\epsilon\varkappa^2(k)J(\epsilon,\varkappa^2)$ (here $k\ne0$ in $\F_q$, and sums over a single nontrivial character vanish). As $t(1-t)=c$ has $1+\epsilon(1-4c)$ solutions, $J(\varkappa,\varkappa)=\sum_c\varkappa(c)(1+\epsilon(1-4c))=\sum_c\varkappa(c)\epsilon(1-4c)=\bar\varkappa(4)J(\epsilon,\varkappa)$; with (H3), $J(\epsilon,\varkappa)=\varkappa(4)\pi$, and $J(\epsilon,\varkappa^2)=\overline{J(\epsilon,\varkappa)}$. Since $\epsilon(k)=\epsilon(4k)$ and $\epsilon\varkappa=\siRes{\cdot}{\pi}^{3+2}=\overline{\siRes{\cdot}{\pi}}$, the number of affine points is $q+\overline{\siRes{4k}{\pi}}\pi+\siRes{4k}{\pi}\bar\pi$; the point at infinity adds $1$.
\emph{(b)} Let $\pi_1,\pi_2$ be primary of degree one with norms $q_1\ne q_2$, $\varkappa_1:=(\cdot/\pi_1)_3$ on $\F_{q_1}$, $g_1:=g(\varkappa_1)$ and $R_1:=\Z[\rho,e^{2\pi i/q_1}]$. By (H3), $g_1^3=q_1\pi_1$. Modulo $q_2R_1$, $g_1^{q_2}\equiv\sum_t\varkappa_1(t)^{q_2}e^{2\pi iq_2t/q_1}=\overline{\varkappa_1(q_2)}\,g_1$ (as $q_2\equiv1\pmod3$ and $t\mapsto q_2t$ is a bijection of $\F_{q_1}$); multiplying by $\bar g_1$ ($g_1\bar g_1=q_1$ is invertible modulo $q_2$) gives $g_1^{q_2-1}\equiv\overline{\varkappa_1(q_2)}\pmod{q_2R_1}$. The left-hand side is $(q_1\pi_1)^{(q_2-1)/3}\in\cO$, and $q_2R_1\cap\cO=q_2\cO$; modulo $\pi_2$ the left-hand side is $\equiv(q_1\pi_1/\pi_2)_3$. As $\mu_6\to(\cO/\pi_2)^\times$ is injective, $(q_1/\pi_2)_3(\pi_1/\pi_2)_3=(q_2/\pi_1)_3^{-1}$. So $(\pi_1/\pi_2)_3=(q_1/\pi_2)_3^{-1}(q_2/\pi_1)_3^{-1}$, which is symmetric in $1$ and $2$; hence $(\pi_1/\pi_2)_3=(\pi_2/\pi_1)_3$.
\emph{(c)} $(\cO/3)^\times$ has $6$ elements, and $\mu_6\to(\cO/3)^\times$ is injective, since $N(u-u')\in\{1,3,4\}$ for distinct $u,u'\in\mu_6$; so for each generator $\alpha_0$ of $\mathfrak l$ there is exactly one $u\in\mu_6$ with $u\alpha_0\equiv2\pmod3$. As $\overline{3\cO}=3\cO$, $\bar\pi\equiv2\pmod3$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:inertia}]
(1) Let $\pi$ be primary of degree one, $q=N\pi\notin\{2,3,p\}$. By Lemma~\ref{lem:split-classical}(a) with $k=-16p$ (so $q\nmid6k$), $\#\Ep(\F_q)=q+1+\bar s_\pi\pi+s_\pi\bar\pi$ with $s_\pi:=\siRes{-64p}{\pi}$; so $\aE{q}=-(\bar s_\pi\pi+s_\pi\bar\pi)$, the roots of $X^2-\aE{q}X+q$ are $-\bar s_\pi\pi$ and $-s_\pi\bar\pi$, and the root in $(\pi)$ is $\pi_F=-\bar s_\pi\pi$. Since $\siRes{64}{\pi}=1$, $\pi/\pi_F=-s_\pi=-\siRes{-1}{\pi}\siRes{p}{\pi}$.
(2) Fix $\mathfrak l$. For every prime element $\pi$ of degree one with $q=N\pi\notin\{2,3,p\}$, primary or not, let $\pi_F$ be the root of $X^2-\aE{q}X+q$ in $(\pi)$. As $\Hchar$ is unramified outside $\sqmt\cO$, $\mathfrak l$, $\bar{\mathfrak l}$, Lemma~\ref{lem:split-hecke}(a) gives $\Hchar_{\mathfrak l}(\pi)\Hchar_{\bar{\mathfrak l}}(\pi)\Hchar_{\sqmt}(\pi)=\pi/\pi_F\in\mu_6$.
(3) Let $N_0$ bound the conductor exponents of $\Hchar$. For $b\in\Z$ prime to $p$ there is, by Hecke's theorem as in (5), a prime element $\pi$ of degree one with $\pi\equiv b\pmod{\mathfrak l^{N_0}}$ and $\pi\equiv1\pmod{(\bar{\mathfrak l}\sqmt)^{N_0}}$; then (2) gives $\Hchar_{\mathfrak l}(b)=\pi/\pi_F\in\mu_6$. By density and continuity $\Hchar_{\mathfrak l}$ has values in $\mu_6$ on $\Zp^\times$, so it is trivial on the pro-$p$ group $1+p\Zp$; the conductor exponent at $\mathfrak l$, and likewise at $\bar{\mathfrak l}$, is at most $1$ (as also follows from Lemma~\ref{lem:split-hecke}(c)).
(4) By Lemma~\ref{lem:split-classical}(c), $\mathfrak l=(\lambda_0)$ with $\lambda_0$ primary; then $\bar\lambda_0$ is primary and $p=\lambda_0\bar\lambda_0$. As $\zeta=\zeta^3\zeta^{-2}$ on $\mu_6$, $\siRes{p}{\pi}=(p/\pi)_2(p/\pi)_3^{-1}$. Quadratic reciprocity gives $(p/\pi)_2=\legendre{p}{q}=\legendre{q}{p}(-1)^{(p-1)(q-1)/4}$, and $\legendre{q}{p}=(q/\mathfrak l)_2=(\pi/\mathfrak l)_2(\bar\pi/\mathfrak l)_2=(\pi/\mathfrak l)_2(\pi/\bar{\mathfrak l})_2$, as $(\bar\pi/\mathfrak l)_2=\overline{(\pi/\bar{\mathfrak l})_2}$ (Section~\ref{s09:ss:notation}) and the values are $\pm1$. Lemma~\ref{lem:split-classical}(b), applied to $(\lambda_0,\pi)$ and $(\bar\lambda_0,\pi)$, gives $(p/\pi)_3=(\lambda_0/\pi)_3(\bar\lambda_0/\pi)_3=(\pi/\mathfrak l)_3(\pi/\bar{\mathfrak l})_3$. Hence $\siRes{p}{\pi}=\siRes{\pi}{\mathfrak l}\siRes{\pi}{\bar{\mathfrak l}}(-1)^{(p-1)(q-1)/4}$.
(5) Let $b\in\Z$ be prime to $p$. As $\Kf$ has class number $1$, the ray class group modulo $12p$ is $(\cO/12p)^\times$ modulo the image of $\cO^\times$, and by Hecke's theorem every ray class contains infinitely many primes of degree one (see \cite[Ch.~VII, \S13]{Neu92}; this location was confirmed only from the table of contents, see the section ``\ref{sec:status}''), each with a generator in any prescribed residue class modulo $12p$ representing the ray class. Choose $\pi\equiv b\pmod{\mathfrak l}$, $\pi\equiv1\pmod{\bar{\mathfrak l}}$ and $\pi\equiv-1\pmod{12}$, with $q\notin\{2,3,p\}$. Then $\pi$ is primary; $\Hchar_{\bar{\mathfrak l}}(\pi)=1$ and $\Hchar_{\mathfrak l}(\pi)=\Hchar_{\mathfrak l}(b)$ by (3); $\Hchar_{\sqmt}(\pi)=\Hchar_{\sqmt}(-1)=:c_3$, since $\pi\equiv-1\pmod3$, $3=-\sqmt^2$ and the conductor exponent at $\sqmt$ is $1$ (Lemma~\ref{lem:split-hecke}(c)); $\siRes{\pi}{\bar{\mathfrak l}}=1$, $\siRes{\pi}{\mathfrak l}=\siRes{b}{\mathfrak l}$; and $q\equiv1\pmod{12}$ gives $\siRes{-1}{\pi}=(-1)^{(q-1)/6}=1$ and $(-1)^{(p-1)(q-1)/4}=1$. Inserting (1) and (4) into (2): $\Hchar_{\mathfrak l}(b)\,c_3=-\siRes{b}{\mathfrak l}$. For $b=1$ this gives $c_3=-1$; so $\Hchar_{\mathfrak l}(b)=\siRes{b}{\mathfrak l}$ for $b\in\Z$ prime to $p$, and by continuity on $\Zp^\times$.
(6) For $\mathfrak l=\lambda_u$: $\siRes{b}{\bar\lambda_u}=\siRes{b}{\lambda_u}^{-1}$ on $\Z$, so $\siRes{\cdot}{\bar\lambda_u}^5=\siRes{\cdot}{\lambda_u}=\siChi$; and $\chi_{\lambda_u}=\Hchar_{\lambda_u}$ on units.
\end{proof}


\section{Numerical checks}\label{sec:appendix}

This appendix summarizes the numerical checks that accompany the proofs
(Sections~\ref{sA:sec:steps} and~\ref{sA:sec:rechecks}), describes how
$\fc{m}\bmod p$ was computed independently of the proofs
(Section~\ref{sA:sec:lagrange}), and gives examples for
Theorem~\ref{thm:main1} together with the numerical evidence on the rank
(Section~\ref{sA:sec:examples}). The computations are evidence for the
statements, not proofs of them. No computation made for this work has shown
a deviation from a statement of this paper.

Coefficients were computed exactly (in $\Q$, in $\Q(\yz)$ or modulo $p$),
$L$-values, periods and theta series in multiprecision floating-point
arithmetic, mostly with PARI/GP \cite{PARI}, version 2.19.1 (usually 38 to 80
digits; some analytic checks used higher precision, in some cases $150$
digits or more). The quantities $\fc{\aidx}$, $\sigc{n}$ and $\LamP$ were each
computed by at least two methods, which share the definitions and the model
that wrote the code. A \emph{control variant} is a deliberately altered form
of a statement (for instance with $v$ in place of $\Fr(v)$) that the same
program is expected to reject; the control variants tried failed, apart from
a few in which the altered statement turned out to be true as well (such as a
change of sign in a Hilbert symbol in the checks of Lemma~\ref{lem:dyadic}). An
\emph{entry} is one index pair $(j,b)$ at one point or prime ideal. All
programs were written and run by AI agents of the model that produced the
proofs (see the section ``\ref{sec:ai}''), and no human has
checked them. The tables below are condensed; their numbers of checks and
entries are those recorded in the logs of the archive. The full tables, with
the individual ranges, are in the supplement to this paper (the file
\texttt{supplement\_tables.pdf}), which is part of the archive together with
the scripts, logs and data (see the section ``\ref{sec:data}''). The supplement also relates the names and the
identifiers of review findings used in the proof documents and review reports
of the archive to the numbering of this paper.

\subsection{Checks of the individual steps}\label{sA:sec:steps}

Tables~\ref{tab:numerics} and~\ref{sA:tab:numerics-split} list, for the main
results and for the steps on which their proofs rest, the quantity checked
and the range, from the computations made while the proofs were assembled and
from earlier AI reviews. Unless stated otherwise, $p$ runs through the primes
$p\equiv2\pmod 3$, $p\ge5$, in the rows on
Sections~\ref{sec:normalizations}--\ref{sec:bridge}, through the primes
$p\equiv23\pmod{36}$ in those on Sections~\ref{sec:lvalue}--\ref{sec:rank}
and through the primes $p\equiv31\pmod{36}$ in
Table~\ref{sA:tab:numerics-split}; ``the twist'' is $\Ep$, and GRH is the
generalized Riemann hypothesis. For instance, \eqref{eq:J8} gives
$\fc{80}\equiv4\pmod{11}$, $\fc{128}\equiv6\pmod{17}$ and
$\fc{176}\equiv14\pmod{23}$, as does a direct computation of these
coefficients.

\begin{table}[tbp]
\footnotesize
\caption{Numerical checks of the steps in
Sections~\ref{sec:normalizations}--\ref{sec:rank} (condensed).}\label{tab:numerics}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}%
>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
Statement & Quantity checked & Range; result\\
\midrule
Section~\ref{sec:normalizations} & series, vanishing pattern modulo~$6$;
integrality bounds; six expressions for $\bet$ & exact up to degree $260$;
bounds sharp ($p\le29$); $\bet\ne0$ ($221$ primes $p\le3\,000$)\\
Lemmas of Section~\ref{sec:charp} & exact coordinate; Hasse derivatives;
global identity; first layer & $p\le59$; $495\,006$ checks of single rules;
$2\,592$ entries in a general version ($18$ curves and lifts,
$p=5,7,11,13$)\\
Proposition~\ref{prop:K-charp} & at random points over $\Fq$, with
$\Hasse{M}$ from characteristic $0$ & $p\le29$: $4\,920$ entries; control
variants fail in $66$ to $99\,\%$ of them\\
Section~\ref{sec:diagonal}, Theorem~\ref{thm:D} & analytic chain;
quasi-periodicity \cite[\S20$\cdot$421, Example~1]{WW}; Cauchy integrals;
exact identity in $\Q(\yz)$ & $n\le61$; deviations $\le5\cdot10^{-75}$;
$n\le13$; exact up to $n\le400$ (four programs, with ranges $n\le67$,
$100$, $150$, $400$)\\
Lemma~\ref{lem:theta-taylor}, Theorem~\ref{thm:K} & representations,
grading, reduction of $\Th$; all $0\le j,b\le p-2$ & $9$ primes $p\le59$:
$11\,700$ and $11\,424$ entries\\
Theorem~\ref{thm:starstar} & all $2\le J\le p-1$; $J=2,8,14$; closed forms
for $J=8$ & $p\le400$; $94$ primes $11\le p<1\,150$ ($16\,278$ cases with
$J\equiv2\pmod 3$); $1\,632$ primes $11\le p\le30\,000$; $1\,135$ primes
$11\le p\le20\,000$\\
\addlinespace
Lemmas~\ref{lem:deuring-chars}, \ref{lem:hecke-char},
Proposition~\ref{prop:hecke-kronecker} & coefficients of $L(\Hchar,s)$ and
of the twist; conductor; comparison with \texttt{lfun} & $n\le4\,000$ at $16$
primes; $25$ primes; $8$ primes\\
Proposition~\ref{prop:formula4} & the sum $S$ against
$12\sqrt3\cdot2^{1/3}p^{5/6}\LamP$ & $6$ primes $p\le311$: deviation
$\le2\cdot10^{-72}$; $186$ primes below $20\,000$\\
Proposition~\ref{prop:sextic} & $\fc{\aidx}^6\equiv2^{14}3^9\LamP^6\pmod p$;
\eqref{eq:sextic-exact} & $353$ primes below $40\,000$ and $7$ up to
$55\,103$; \eqref{eq:sextic-exact} modulo $p^3$ or $p^4$ at the $8$ primes
$p\le383$\\
Lemmas~\ref{lem:denominators}, \ref{lem:modularity}, \ref{lem:L-series} &
Newton polygons of the $p$-division polynomials; conductor; the series
against \texttt{lfun}; newform of level $4761$ ($p=23$) & all $15$ primes
$5\le p\le59$ and $p=71$, $83$; $6$ primes $p\le311$, deviations
$\le3.5\cdot10^{-76}$\\
Proposition~\ref{prop:size} & the bound divided by $p$ & at most $0.14192$
for all $6\,537$ primes $p<10^6$\\
Corollary~\ref{cor:vanishing}, Theorem~\ref{thm:main1} &
$\LamP=0\iff p\mid\fc{\aidx}\iff p\mid\coefI$ & the $360$ primes above;
$\LamP=0\iff p\mid\coefI$ at all $6\,537$ primes $p<10^6$\\
Lemma~\ref{lem:root-number} & local root numbers $(-1,1,1,-1)$ with
\texttt{ellrootno} (its computation of $W_3$ not checked) & $1\,505$ primes
below $2\cdot10^5$, $200$ more up to $229\,127$\\
Corollary~\ref{cor:analytic-rank}, Remark~\ref{rem:rank-details} & sign of
the functional equation without tables; order at $s=1$ (computed with the
sign $+1$, which fixes its parity) & below $10^4$: sign $+1$ at all $104$
primes (and at all $103$ with $p\equiv31\pmod{36}$; $-1$ in a control class);
orders $0$, $2$, $4$, at least $2$ exactly when $p\mid\coefI$; $p=3299$:
rank $\ge4$, $=4$ under GRH\\
Proposition~\ref{prop:selmer} & its hypotheses (root number, ordinary
reduction at the primes $\ell\equiv1\pmod 3$ up to $43$, torsion, data at
$2$) & $34$ primes below $3\,000$\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[tbp]
\footnotesize
\caption{Numerical checks of the steps in Section~\ref{sec:split}, and of
Section~\ref{sec:outlook} (condensed).}\label{sA:tab:numerics-split}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}%
>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.4\textwidth}@{}}
\toprule
Statement & Quantity checked & Range; result\\
\midrule
Lemmas~\ref{lem:split-local}, \ref{lem:root-number} & conductor, root number & all $6\,544$ primes
below $10^6$\\
Proposition~\ref{prop:split-gauss} & valuations of the elliptic Gauss sum &
$2\,054$ cases at $1\,027$ primes $p\equiv7,31\pmod{36}$ up to $60\,000$ and
near $2\cdot10^5$, $514$ of them with $p\equiv31\pmod{36}$ (for
$p\equiv7\pmod{36}$ the analogous statements)\\
Lemmas~\ref{lem:split-modularity}, \ref{lem:split-bound} & conductor,
Fricke relation, newform property (algebraically only at $p=31$ and $67$);
the bound & $5$ primes $31\le p\le211$ (relation to $6\cdot10^{-54}$); the
bound at sample values of $p$ up to $10^5$\\
Proposition~\ref{prop:eigencharacters}, Lemmas~\ref{lem:dyadic},
\ref{lem:inertia}, \ref{lem:split-classical} & local constants in finite
models (that they are Yang's splittings is not checked); dyadic
eigenvectors (one case of the proof computer-assisted); Frobenius tests;
point counts, cubic reciprocity & deviations $\le4\cdot10^{-36}$; $38$ elements, exact;
$501\,818$ tests; $27\,736$ direct counts and $28\,038$ comparisons with
\texttt{ellap}; $87\,024$ pairs\\
Proposition~\ref{prop:root-formula} & the formula, both choices of $u$ &
all $947$ primes below $120\,000$ and $21$ up to $1.0007\cdot10^6$ ($968$
primes, $1\,936$ cases): relative deviation
$\le5.8\cdot10^{-28}$ where the $L$-value is nonzero; ball arithmetic at $11$
primes\\
Theorem~\ref{thm:main2} & $\LamP$ a nonnegative integer; the equivalences &
$54$ primes below $5\,000$ ($27$ with $\LamP=0$, otherwise $\LamP\in\{1,4\}$);
$237$ between $3\cdot10^4$ and $6\cdot10^4$ ($92$ with $\LamP=0$, otherwise
$\LamP\in\{1,4,9\}$); $\LamP\in\{1,4,9\}$ also at the $568$ primes with
nonzero $L$-value among the $968$ of Proposition~\ref{prop:root-formula}\\
\addlinespace
Remark~\ref{rem:Lambda-integral} & $\LamP\in\Z$ & the $360$ primes of
Table~\ref{tab:numerics} (values $0,1,4,9$); all $811$ primes
$p\equiv23\pmod{36}$ below $10^5$ (also $16$)\\
Conjecture~\ref{conj:lemniscatic} & the conjectured congruence & all $28$
primes $p\equiv3\pmod 4$, $7\le p\le251$\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Re-checks and the step-by-step check}\label{sA:sec:rechecks}

Table~\ref{tab:rechecks} lists re-checks with separately written programs,
which do not use the code behind Tables~\ref{tab:numerics}
and~\ref{sA:tab:numerics-split}; those of Theorems~\ref{thm:main1},
\ref{thm:starstar} and~\ref{thm:D} were written from the statements and
normalizations alone, without access to the proofs. In each re-check at least
one side was computed in two independent ways.

\begin{table}[tbp]
\footnotesize
\caption{Re-checks with separately written programs (condensed).}\label{tab:rechecks}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}%
>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Statement & Method & Range; result\\
\midrule
Proposition~\ref{prop:K-charp} & all $0\le j,b\le p-2$ at $125$ resp.\
$775$ points over $\Fp$, $\Fq$ and $\F_{p^3}$; left-hand side in two independent
ways & $p\le41$: $61\,976$ entries; $p=47,53,59$: $2\,120\,416$ entries; no
deviation; control variants fail\\
Theorem~\ref{thm:K}, Corollary~\ref{cor:F3} & each prime ideal
$\pfrak\mid p$ of $\Zpl[\yz]$ separately; exact values in $\Q(\yz)$;
left-hand side by direct Taylor expansion & all $5\le p\le59$: $11\,424$ and $267$
index pairs ($16\,744$ and $387$ entries, each prime ideal counted
separately), no deviation\\
Theorem~\ref{thm:D} & two exact methods (one implemented twice); Cauchy
integrals at $150$ digits & exact for $n\le200$; at $7$ representatives of
$\pm\vz$ for $n\le31$, agreement to at least $93$ digits\\
Theorem~\ref{thm:starstar} & two implementations of the variant in
Section~\ref{sA:sec:lagrange} (only one for $p\le83$ and for
$491<p<1\,150$), validated by exact rational and $p$-adic computations &
all $J$ for all $5\le p<1\,150$ ($16\,279$ comparisons with
$J\equiv2\pmod 3$; for the other $J$, $\fc{(p-1)J}=\sigc{J-1}=0$ by
Lemma~\ref{lem:formal}(b)); $J\le50$ for the $242$ primes
$1\,150<p<5\,000$; $J\in\{2,5,8,11,14\}$ for $40$ primes near $30\,000$; no
counterexample\\
Theorem~\ref{thm:main1} & $\coefI\bmod p$ by two independent methods;
$L$-value and ranks with PARI/GP & all $811$ primes $p\equiv23\pmod{36}$
below $10^5$: the $L$-value vanishes exactly at the $346$ with
$p\mid\coefI$; there the analytic rank is $2$ ($331$ times) or $4$ ($15$),
equal to the rank from a $2$-descent (whose upper bound assumes the
generalized Riemann hypothesis)\\
\bottomrule
\end{tabularx}
\end{table}

\emph{Step-by-step check.} In the second round of AI reviews, the proofs of
Theorems~\ref{thm:main1}, \ref{thm:starstar}, \ref{thm:K} and~\ref{thm:D}
were in addition checked step by step, in seven parts covering
Sections~\ref{sec:normalizations}--\ref{sec:rank}, by AI agents that wrote new
programs from the statements and the proof texts; for instance,
Proposition~\ref{prop:size} was checked at all $811$ primes below $10^5$ (the
bound divided by $p$ is largest, $0.1419127$, at $p=23$),
Theorem~\ref{thm:main1} at all $186$ primes below $20\,000$, and
Lemma~\ref{lem:root-number} at all $811$ primes below $10^5$ by three
methods, one of them without tables. All parts confirmed the statements
checked, as did the re-checks of Table~\ref{tab:rechecks}, which belong to
the same round; there was no deviation, and all control variants failed. In
Lemma~\ref{lem:modularity} the newform property was checked algebraically only
for $p=23$ and $p=59$, and only numerically for the other four primes up to
$311$. The ranges of all parts are listed in the supplement.

\par\vskip 0pt plus 4\baselineskip\penalty-100\vskip 0pt plus -4\baselineskip
\vskip 4\baselineskip\penalty9999\vskip -4\baselineskip\vskip 0pt
\subsection{Computing \texorpdfstring{$\fc{m}$}{f\_m} modulo
\texorpdfstring{$p$}{p}}\label{sA:sec:lagrange}

\begin{remark}\label{sA:rem:lagrange}
The following tool computes $\fc{m}\bmod p$ from
Lemma~\ref{lem:s-coordinate} alone, without
Sections~\ref{sec:charp}--\ref{sec:bridge}. It is used only in the numerical
checks, not in the proofs, and it is stated as a remark because its proof has
not been examined in a separate AI review. Let
$h(X):=\sum_{k\ge0}\binom{2k}{k}X^k/\bigl(32^k(6k+1)\bigr)\in\Q[[X]]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $m\ge2$ with $m\equiv2\pmod 6$,
\begin{equation}\label{sA:eq:lagrange}
\fc{m}=\frac{2}{m}\,[X^{(m-2)/6}]\,h(X)^{-m}.
\end{equation}
\item Let $p\equiv2\pmod 3$, $p\ge5$, be prime. Then $[X^k]\,h\in\Zpl$ for
$0\le k<(p^2-1)/6$ \textup(as $z(s)=s\,h(s^6)$ in the notation of
Lemma~\ref{lem:s-coordinate}, this is also the first assertion of
Lemma~\ref{lem:integrality}(b); the proof below does not use it\textup). Let
$h_p\in\Zpl[X]$ be the truncation of $h$ at degree
$(p^2-1)/6-1$. If $m\equiv2\pmod 6$, $p\nmid m$ and $(m-2)/6<(p^2-1)/6$ (for
instance $m\le(p-1)^2$), then $\fc{m}=\frac2m\,[X^{(m-2)/6}]\,h_p(X)^{-m}$
with $\frac2m\in\Zpl$ and $h_p(X)^{-m}\in\Zpl[[X]]$; thus $\fc{m}\bmod p$ can
be computed in $\Fp[X]/(X^{(p^2-1)/6})$.
\end{enumerate}
\end{remark}

\begin{proof}
(a) By Lemma~\ref{lem:s-coordinate}, $\finv=s(z)^2$, where $s(z)$ is the
inverse series of
\[
z(s)=\sum_{k\ge0}\binom{2k}{k}\frac{s^{6k+1}}{32^k(6k+1)}=s\,h(s^6),
\qquad \frac{dz}{ds}=\Big(1-\frac{s^6}{8}\Big)^{-1/2}.
\]
Formal residues are invariant under the change of coordinate $z=s\,h(s^6)$,
as in the proof of Proposition~\ref{prop:beta}. Hence, for $m\ge1$,
\[
\fc{m}=\Res_z\,\finv(z)\,z^{-m-1}\,dz=\Res_s\,s^2z^{-m-1}\,\frac{dz}{ds}\,ds
=-\frac1m\Res_s\,s^2\,d\big(z^{-m}\big)=\frac1m\Res_s\,2s\,z^{-m}\,ds,
\]
since $\Res_s d(s^2z^{-m})=0$. With $z^{-m}=s^{-m}h(s^6)^{-m}$ the last
residue is $2\,[s^{m-2}]\,h(s^6)^{-m}$, and
$[s^{m-2}]\,h(s^6)^{-m}=[X^{(m-2)/6}]\,h(X)^{-m}$ for $m\equiv2\pmod 6$.
This is the Lagrange--B\"urmann formula.

(b) Let $0\le k<(p^2-1)/6$. Then $6k+1<p^2$, so $v_p(6k+1)\le1$, and $32^k$
is a $p$-unit; it suffices to show $p\mid\binom{2k}{k}$ when $p\mid6k+1$.
Write $k=k_1p+k_0$ with $0\le k_0<p$. Then $p\mid6k_0+1$, $1\le6k_0+1<6p$ and
$6k_0+1\equiv1\pmod 6$. As $p\equiv5\pmod 6$, the multiples $jp$ with
$1\le j\le5$ satisfy $jp\equiv-j\pmod 6$; hence $6k_0+1=5p$, that is,
$k_0=(5p-1)/6$, and $p\le2k_0<2p$. Since $2k<p^2$, no integer in $[1,2k]$ is
divisible by $p^2$, so $v_p(n!)=\lfloor n/p\rfloor$ for $n\le2k$ and
\[
v_p\tbinom{2k}{k}=\Big\lfloor\frac{2k}{p}\Big\rfloor-2\Big\lfloor\frac kp\Big\rfloor
=2k_1+\Big\lfloor\frac{2k_0}{p}\Big\rfloor-2k_1=1.
\]
Thus $[X^k]\,h\in\Zpl$. Now
$h\equiv h_p\pmod{X^{(p^2-1)/6}}$ and $h_p(0)=1$, so
$h_p(X)^{-m}\in\Zpl[[X]]$, and the coefficient of $X^{(m-2)/6}$ in $h^{-m}$
equals that in $h_p^{-m}$ when $(m-2)/6<(p^2-1)/6$; this holds for
$m\le(p-1)^2$. Finally $\frac2m\in\Zpl$ because $p\nmid 2m$, and (a) gives
the assertion.
\end{proof}

For $2\le J\le p-1$ the index $m=(p-1)J$ satisfies $m\le(p-1)^2$ and
$p\nmid m$; as $p-1\equiv4\pmod 6$, it satisfies $m\equiv2\pmod 6$ exactly
when $J\equiv2\pmod 3$, and for the other $J$ both $\fc{m}$ and $\sigc{J-1}$
vanish by Lemma~\ref{lem:formal}(b). For $p\equiv23\pmod{36}$ these indices
include $\aidx=(p-1)\kidx$. So
Remark~\ref{sA:rem:lagrange}(b) gives the left-hand side of \eqref{eq:starstar}
and $\fc{\aidx}\bmod p$ without Theorems~\ref{thm:K} and~\ref{thm:D}; it was
the main method for these coefficients in the checks of
Theorem~\ref{thm:main1} and Proposition~\ref{prop:sextic} and, for
$p\le400$, of Theorem~\ref{thm:starstar} (three other methods for
$\fc{\aidx}$ were used for small $p$ only). As a self-test, it was compared
with the exact coefficients $\fc{m}$ for all $552$ pairs $(p,m)$ with
$p\le41$, $8\le m<p^2$, $m\equiv2\pmod 6$ and $p\nmid m$, without
discrepancy. The re-check of
Theorem~\ref{thm:starstar} in Table~\ref{tab:rechecks} used the form
\[
\fc{m}=[X^{(m-2)/6}]\,\Big(1-\frac X8\Big)^{-1/2}h(X)^{-m-1}
\qquad(m\equiv2\pmod 6),
\]
which follows from the same substitution without the integration by parts
and avoids the division by $m$. For $m=(p-1)J$ it was combined with
$h(X)^{-m-1}=h(X)^{-pJ}h(X)^{J-1}$ and
$h(X)^{-pJ}\equiv\big(h^{-J}\big)(X^p)\pmod p$, which holds for the
coefficients up to the degree needed, since these are $p$-integral.

\subsection{Examples and the rank}\label{sA:sec:examples}

Table~\ref{tab:examples} gives, for the first twelve primes
$p\equiv23\pmod{36}$ and for $p=2903$ (the only such prime below $3\,000$
with $\LamP\notin\{0,1\}$), the indices $(5p-1)/6$ and $(5p-7)/36$ of
$\coefI$ and $\BI$ in Theorem~\ref{thm:main1}, the residues of $\coefI$ and of
$\fc{\aidx}$ modulo $p$ (exact), the value $\LamP$ (computed at 40 digits; it
differs from the integer shown by less than $10^{-20}$) and the rank. As
Theorem~\ref{thm:main1} asserts, the residues vanish exactly where
$\LamP=0$; they also satisfy \eqref{eq:starstar} for $J=\kidx$. For
$p\nmid\coefI$ the rank is $0$ by Corollary~\ref{cor:rank}(a); for
$p\mid\coefI$ see Observation~\ref{sA:obs:rank}.

\begin{table}[tbp]
\footnotesize
\caption{Examples for Theorem~\ref{thm:main1}.}\label{tab:examples}
\begin{tabular}{@{}rrrrrrc@{}}
\toprule
$p$ & $\frac{5p-1}{6}$ & $\frac{5p-7}{36}$ & $\coefI\bmod p$ &
$\fc{\aidx}\bmod p$ & $\LamP$ & Rank\\
\midrule
23 & 19 & 3 & 0 & 0 & 0 & $\ge2$\\
59 & 49 & 8 & 0 & 0 & 0 & $\ge2$\\
131 & 109 & 18 & 128 & 127 & 1 & 0\\
167 & 139 & 23 & 115 & 92 & 1 & 0\\
239 & 199 & 33 & 0 & 0 & 0 & $\ge2$\\
311 & 259 & 43 & 239 & 184 & 1 & 0\\
347 & 289 & 48 & 81 & 170 & 1 & 0\\
383 & 319 & 53 & 214 & 148 & 1 & 0\\
419 & 349 & 58 & 0 & 0 & 0 & $\ge2$\\
491 & 409 & 68 & 0 & 0 & 0 & $\ge2$\\
563 & 469 & 78 & 0 & 0 & 0 & $\ge2$\\
599 & 499 & 83 & 349 & 439 & 1 & 0\\
2903 & 2419 & 403 & 2064 & 673 & 4 & 0\\
\bottomrule
\end{tabular}
\end{table}

\begin{observation}\label{sA:obs:rank}
Of the $6\,537$ primes $p\equiv23\pmod{36}$ below $10^6$, exactly $2\,553$
satisfy $p\mid\coefI$. For each of these, two independent points of
$\Ep(\Q)$ have been found with PARI/GP \cite{PARI}: for $2\,547$ of them by a
$2$-descent; for the other six ($p=349\,907$, $656\,303$, $726\,611$,
$810\,023$, $865\,499$, $966\,803$) the second point was obtained from a
point on the $3$-isogenous curve $y^2=x^3+432p$, and for these six the
$2$-Selmer rank is $2$, certified without assuming the generalized Riemann
hypothesis, so that their rank is exactly $2$. The independence of the two
points is certified with exact arithmetic, as in
Remark~\ref{rem:rank-details}: $\Ep(\Q)$ has no torsion, and the images of
the points in $\prod_\ell\Ep(\F_\ell)/2\Ep(\F_\ell)$, for at most eleven
auxiliary primes $\ell\nmid6p$, are linearly independent over $\F_2$. For
instance, $(8,12)$ and $(32,180)$ lie on $y^2=x^3-368$ ($p=23$), and their
height pairing matrix has determinant $1.04\ldots$ (computed numerically with
PARI/GP); here the primes $19$ and $5$ suffice, as the reduction of $(8,12)$
modulo $19$ does not lie in $2\Ep(\F_{19})$, and the reductions of $(32,180)$
and of the sum $(9,-19)$ of the two points modulo $5$ do not lie in
$2\Ep(\F_5)$. Together with
Corollary~\ref{cor:rank}(a), this gives $p\mid\coefI\iff\rank\Ep(\Q)\ge2$ for
all primes $p\equiv23\pmod{36}$ below $10^6$. Likewise, for each of the
$2\,565$ primes $p\equiv31\pmod{36}$ below $10^6$ with $p\mid\coefII$, two
independent points have been found (for $12$ of them with the help of the
$3$-isogeny; there the rank is again exactly $2$), and their independence is
certified in the same way (the proof of the triviality of the torsion in
Section~\ref{sec:rank} applies without change to these primes). These are checks at
individual primes, not a proof of the implication
$p\mid\coefI\Rightarrow\rank\Ep(\Q)\ge2$ or of its analogue
$p\mid\coefII\Rightarrow\rank\Ep(\Q)\ge2$ for $p\equiv31\pmod{36}$; they agree with
Corollary~\ref{cor:rank}(c) and Remark~\ref{rem:split-BSD}. The data are part
of the archive (see the section ``\ref{sec:data}'').
\end{observation}


\unnumberedsection{Use of AI tools and provenance}{sec:ai}

\emph{Summary.} The research reported in this paper and its text were produced entirely by an AI system. The author initiated the work and is responsible for its publication but did not contribute to its mathematical content. No human has checked the proofs or the computations.

\emph{System.} The results, all proofs, all computations reported here (PARI/GP, Python and C programs), the literature searches, the reviews and the text, including the bibliography, were produced by Claude Opus~5.5 (Anthropic; model identifier \texttt{claude-opus-5-5}), run in Claude Code with multi-agent workflow orchestration on a single workstation (Apple M3 Ultra, 32 CPU cores, 256\,GB RAM), with PARI/GP, Python, a C compiler and web access for the literature searches. All agents whose work enters this paper, including all reviewers, ran on this model.

\emph{Provenance.} The work continues a preceding project of the same kind on the Taylor coefficients of the Weierstrass $\sigma$-function at supersingular primes (to be reported separately). From 6~December 2026 on, the system related the vanishing of $\coefI$ modulo~$p$ numerically to the vanishing of $L(\Ep,1)$ and checked the resulting criterion at all relevant primes below~$10^6$. Proposition~\ref{prop:sextic}, the bounds for $\LamP$ and the reduction of Theorem~\ref{thm:main1} to Theorem~\ref{thm:starstar} at one index followed by 9~December 2026; Theorems~\ref{thm:K} and~\ref{thm:D}, the proof of Proposition~\ref{prop:root-formula} under \cite[Thm.~2.6]{Yang97}, the integrated proof with its reviews and revision, the documents for Theorem~\ref{thm:main2} and for the Selmer form, and the start of a second round of reviews followed on 10~December 2026. On 11~December 2026 the reports of the second round of reviews were completed (the citations in Lemma~\ref{lem:denominators}(b) were outside their scope; see the section ``\ref{sec:status}''), and the integrated proof was revised accordingly; the documents for Theorem~\ref{thm:main2} and for the Selmer form were completed, and \cite[Lemma~2.1]{Yang97} at the place~$2$ became part of the hypothesis of Theorem~\ref{thm:main2}. This text was drafted on 10~December 2026 from the proof documents, one section per agent under common conventions, assembled by a further agent on 10 and 11~December 2026, revised on 11~December 2026 after AI reviews of the draft, again one file per agent under common conventions, revised once more after AI reviews of the revised text, file by file and in a final integration by a further agent, and corrected in the same way after AI reviews of these changes. On 12~December 2026 the discussion of the literature was revised after a further literature search, and the text was examined once more by AI reviews and corrected after them; the resulting final version was examined by AI reviews on the same day and corrected after them, and these corrections were checked by further AI reviews. On 14~December 2026 the searches for new work were repeated (see the section ``\ref{sec:status}''); since they found no work that affects the statements of this paper, only the statements on the literature search and the dates of this version were changed in response, and these changes are not covered by the reviews reported above. Minor corrections made on the same day for other reasons are not covered by them either.

\emph{Human input.} The human input consisted of prompts in natural language and a standard rule file for version control; no data, code or mathematical arguments were supplied by a human. Copies of \cite{BKY17} and \cite{MB26}, which were not freely accessible to the system, had been obtained by its human operator at the system's request during the preceding project and were also used here. Contacts with other mathematicians and all decisions on publication are left to the author.

\emph{Context.} The results were found during a research project of Forlem Adventures GmbH on a new harness for AI-assisted scientific research. The work reported here was carried out in a research phase of that project; this phase tested how far an AI model gets in a general-purpose agent environment (see the paragraph ``System''), without such a harness and with no human input beyond that described in the paragraph ``Human input''.

\emph{Extent.} Over the whole research phase described in the paragraph ``Context'', which also produced work not reported here, the orchestrating sessions had started, as of 12 December 2026, 03:55 CET, \aiworkflows{} workflows with \aiagents{} sub-agent instances (including aborted and restarted ones); together they produced about \aiturns{} model responses with about \aitoolcalls{} tool calls and about \aitokens{} million output tokens. Nine of these model responses, in a part of that research phase not reported here, were served by an earlier Claude model (\texttt{claude-opus-4-8}).

\emph{Checking.} The proof documents were examined by adversarial AI reviewers, each a separate run of the same model instructed to search for errors, from several points of view (characteristic~$p$; complex analysis and $L$-values; citations; numerics, with independently written code; for Theorems~\ref{thm:main1} and~\ref{thm:starstar} also searches for counterexamples by agents that knew only the statements). Their findings were worked into revised documents, which were reviewed again; most findings of these later reviews were also worked in, and most of the resulting changes were checked in follow-up reviews. Three new proofs that close earlier open points in the proof of Theorem~\ref{thm:main2} were each examined by one separate review. The text of this paper was examined separately by AI reviews, as a draft and again after its revision; the changes made in response to the reviews of the revised text were checked by six AI reviews of the differences and by one further AI review of the typeset paper; the resulting text was examined once more by a closing examination of $12$ AI checks, and most of the changes made after it, among them a revision of the discussion of the literature, by one further AI review of the differences; after a final revision, the text and the supplement were examined by a review of the final version of $11$ AI checks, one of which was stopped by an automatic safeguard of the AI system and gave no result, and the corrections made after it were checked by two further AI reviews of the differences. Details, including the open points and the changes not covered by these reviews, are given in the section ``\ref{sec:status}''. All these checks were carried out by AI systems, by the same model that produced the proofs; their blind spots may coincide, and they do not replace peer review.

\unnumberedsection{Data availability}{sec:data}

\begingroup\Urlmuskip=0mu plus 1mu\relax
The archive accompanying this paper (a dataset at Hugging Face, \archiveURL) contains the proof documents (in German), among them the second proof of Theorem~\ref{thm:D} mentioned in Remark~\ref{rem:second-proof}, and the reports of the AI reviews (also in German) on which the section ``\ref{sec:status}'' is based; the programs used for the computations reported in this paper (PARI/GP~\cite{PARI}, Python and C), their outputs and logs, and the data computed with them, among them the data behind Tables~\ref{tab:numerics}--\ref{tab:examples}; the explicit points behind the rank evidence in Appendix~\ref{sec:appendix} with their certificates and the programs that check them (the runs of the $2$-descent that found most of these points are not included); and a supplement in English, the file \texttt{supplement\_tables.pdf}, with the full tables of the numerical checks, which also relates the names and identifiers used in the proof documents and reviews to the numbering of this paper. In the archived documents, local file paths, technical details of the AI system's runs and, in a few places, details about third parties have been replaced by marked placeholders; files that are not included (among them downloaded third-party texts and build files) are listed in the file \texttt{supplement/NOT\_INCLUDED.md} of the archive.
\par\endgroup


\end{document}